\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{f0ea8fb17a3a4ad8dfbd62c2306ec46d816fb025c134a02b17719b48297ca8c5}
\newcommand{\revB}{f519f9093cfec594b6c3d04103c1ba9d388cb35e02ba3de453eeeae96c463545}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\Zm}[1]{\mathbb Z/#1}
\newcommand{\cn}[1]{\mathsf{#1}}
\newcommand{\ind}[1]{[\,#1\,]}
\newcommand{\nset}[1]{[#1]}
\newcommand{\lst}[1]{\langle #1\rangle}
\newcommand{\wrd}[1]{\overline{#1}}
\newcommand{\inv}[1]{#1^{-1}}
\newcommand{\cm}{\rightleftarrows}
\DeclareMathOperator{\val}{val}
\DeclareMathOperator{\Grp}{Grp}
\DeclareMathOperator{\size}{size}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\row}{row}
\DeclareMathOperator{\rhs}{rhs}
\DeclareMathOperator{\rowprod}{rp}
\DeclareMathOperator{\coeff}{coeff}
\DeclareMathOperator{\normrow}{norm}
\DeclareMathOperator{\rn}{rn}
\DeclareMathOperator{\cj}{cj}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\minfac}{minFac}
\DeclareMathOperator{\dropl}{init}
\DeclareMathOperator{\lastl}{last}
\newcommand{\Hil}{\mathcal H}
\newcommand{\Bop}[1]{\mathcal B(#1)}
\newcommand{\UB}[1]{\mathcal U(\mathcal B(#1))}
\newcommand{\Ud}[1]{\mathrm U(#1)}
\newcommand{\omU}[2]{\omega_{#1}1_{#2}}
\newcommand{\SG}[1]{\Gamma(#1)}
\newcommand{\IG}[3]{\Gamma_{#1}(#2,#3)}
\newcommand{\dA}[1]{A_{#1}}
\newcommand{\db}[1]{b_{#1}}
\newcommand{\czero}[1]{\cn{zero}(#1)}
\newcommand{\ctri}[4]{\cn{tri}(#1,#2,#3,#4)}
\newcommand{\Co}{\mathcal C}
\newcommand{\ok}[1]{o_{#1}}
\newcommand{\Arr}{\mathcal A}
\newcommand{\CmIdx}{\mathcal N}
\newcommand{\Tri}{\mathcal T}
\newcommand{\coList}{\mathrm{co}}
\newcommand{\arrList}{\mathrm{arr}}
\newcommand{\TV}{\mathcal V}
\newcommand{\TR}{\mathcal W}
\newcommand{\pathArr}{\varpi}
\newcommand{\Pref}{\mathcal{P}\!\mathit{ref}}
\newcommand{\NPref}{\mathcal{P}\!\mathit{ref}^{+}}
\newcommand{\RelIdx}{\mathcal{R}\!\mathit{el}}
\newcommand{\relWords}{\mathrm{relw}}
\newcommand{\Letter}{\mathcal{L}}
\newcommand{\Lamp}{\mathcal{M}}
\newcommand{\LampPair}{\mathcal{M}^{(2)}}
\newcommand{\CtlIdx}{\mathcal{K}}
\newcommand{\CInst}{\mathcal{I}^{\mathrm c}}
\newcommand{\Inst}{\mathcal{I}}
\newcommand{\GVar}{\mathcal{X}}
\newcommand{\GRow}{\mathcal{Y}}
\DeclareMathOperator{\side}{side}
\DeclareMathOperator{\letter}{letter}
\DeclareMathOperator{\idx}{idx}
\DeclareMathOperator{\src}{src}
\DeclareMathOperator{\tgt}{tgt}
\DeclareMathOperator{\vLamp}{vl}
\DeclareMathOperator{\fixed}{fix}
\DeclareMathOperator{\incoming}{inc}
\DeclareMathOperator{\sign}{sign}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\outPref}{out}
\newcommand{\letters}[1]{\lambda_{#1}}
\newcommand{\glue}[1]{\theta_{#1}}
\newcommand{\Red}[3]{\mathrm{Red}_{#1}(#2,#3)}
\newcommand{\Lin}[3]{\mathrm{Lin}_{#1}(#2,#3)}
\newcommand{\LinOf}[2]{\mathcal L_{#1}(#2)}
\DeclareMathOperator{\expand}{exp}
\newcommand{\LVar}[1]{\mathcal Z(#1)}
\newcommand{\sig}[2]{\sigma_{#1}(#2)}
\newcommand{\sigv}[2]{\sigma'_{#1}(#2)}
\newcommand{\bs}{\mathrm{BS}}
\newcommand{\bsw}{w_{\mathrm{BS}}}
\DeclareMathOperator{\seg}{seg}
\newcommand{\sX}{\sigma_X}
\newcommand{\sY}{\sigma_Y}
\DeclareMathOperator{\canon}{can}
\newcommand{\Coord}{\mathcal D}
\DeclareMathOperator{\kpath}{kp}
\DeclareMathOperator{\cmap}{cm}
\DeclareMathOperator{\ctlCoef}{cc}
\DeclareMathOperator{\emb}{emb}
\DeclareMathOperator{\assign}{as}
\DeclareMathOperator{\ctlNest}{cn}
\DeclareMathOperator{\letterOp}{op}
\DeclareMathOperator{\leftWord}{lw}
\DeclareMathOperator{\rightWord}{rw}
\newcommand{\RL}[3]{\mathcal R_{#1}(#2,#3)}
\newcommand{\Lift}[3]{\mathrm{Lift}_{#1}(#2,#3)}
\newcommand{\Bin}[2]{\mathrm{Bin}(#1,#2)}
\newcommand{\PrS}[3]{\mathrm{Pr}_{#1}(#2,#3)}
\newcommand{\BVar}{\mathcal X^{\mathrm b}}
\newcommand{\BRow}{\mathcal Y^{\mathrm b}}
\newcommand{\Gad}{\mathcal G}
\newcommand{\AuxS}[1]{\mathrm{Aux}(#1)}
\newcommand{\gadA}{\mathfrak a}
\DeclareMathOperator{\Det}{Det}
\DeclareMathOperator{\rt}{rt}
\DeclareMathOperator{\blk}{blk}
\DeclareMathOperator{\ci}{ci}
\DeclareMathOperator{\cv}{cv}
\DeclareMathOperator{\pos}{pos}
\DeclareMathOperator{\stc}{st}
\DeclareMathOperator{\enc}{en}
\DeclareMathOperator{\bc}{bc}

\title{Operator solutions of linear systems over every modulus detect nontrivial words in
finitely presented groups}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Operator solutions of linear systems over every modulus}

\hypersetup{
  pdftitle={Operator solutions of linear systems over every modulus detect nontrivial words in finitely presented groups},
  pdfauthor={Yifeng Li},
  pdfsubject={For every odd prime p an explicit map sends a finite presentation and a word w to a linear system over Z/p such that w is nontrivial if and only if the system has an operator solution, and w survives in a finite quotient if and only if the system has a finite-dimensional operator solution; for every odd m at least 3 the same holds for lists of constraints x = 0 and x + y + z = c over Z/m; for every m at least 2, even moduli and prime powers included, a third map gives lists of such constraints over Z/m whose element J is trivial or has order m according as w is trivial or not, has image of order m in some finite quotient and some finite-dimensional unitary representation or trivial image in all of them according as w survives in a finite quotient or not, and which have an operator solution exactly when w is nontrivial and a finite-dimensional operator solution exactly when w survives in a finite quotient; for the Baumslag-Solitar group BS(2,3) this gives, for every m at least 2, integer linear systems whose element J has order m and is sent to 1 by every finite-dimensional unitary representation; Problem 2.10 of Slofstra and Zhang asks for such systems, for some 2 < p at most infinity in place of m, with phi(J) not of order p in place of phi(J) = 1, and the third map answers it for every m at least 3, since the trivial image has order 1 and not m; for even m at least 4 Zixuan He earlier states systems whose element J has order m and phi(J) to the power m/2 equal to 1 for every finite-dimensional unitary representation phi, and that they answer the problem},
  pdfkeywords={linear system games, solution groups, operator solutions, finitely presented groups, finite quotients, Baumslag-Solitar groups, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
For every odd prime $p$ we give an explicit map that sends a finite presentation of a group $\Pi$ and
a word $w$ to a linear system over $\Zm p$ whose solution group $\Gamma$ has a distinguished central
element $J$, such that $J\ne1$ in $\Gamma$ exactly when $w\ne1$ in $\Pi$, and $J$ survives in a finite
quotient of $\Gamma$ exactly when $w$ survives in a finite quotient of $\Pi$. Equivalently, the system
has an operator solution exactly when $w\ne1$ in $\Pi$, and a finite-dimensional operator solution
exactly when $w$ survives in a finite quotient of $\Pi$. The numbers of variables and of equations are
each at most $2^{4p+6}N^2$, where $N$ is one plus the numbers of generators and relators plus the
total length of the relators and of $w$. For every odd $m\ge3$ a second map gives the same two
equivalences for operator solutions of lists of at most $2^{8q+8}N^2$ constraints $x=0$ and
$x+y+z=c$ over $\Zm m$ in at most $2^{8q+8}N^2$ variables, where $q$ is the least prime factor of $m$. For every modulus $m\ge2$, even moduli
and prime powers included, a third map sends the finite presentation and $w$ to a list of such constraints over $\Zm m$
for whose integer form $Ax=b$ the element $J$ is trivial in $\Gamma_m(A,b)$ if $w=1$ and has order
$m$ if $w\ne1$; if $w$ survives in a finite quotient of $\Pi$, the image of $J$ has order $m$ in
some finite quotient and in some finite-dimensional unitary representation of $\Gamma_m(A,b)$, and
otherwise $J$ is sent to $1$ by every finite quotient and every finite-dimensional unitary
representation; the list has an operator solution exactly when $w\ne1$, and a finite-dimensional
operator solution exactly when $w$ survives in a finite quotient. Applied to the Baumslag--Solitar
group $\bs(2,3)$ and the word $[tat^{-1},a]$, the third map gives, for every $m\ge2$, an integer
linear system $Ax=b$ whose element $J$ has order $m$ in $\Gamma_m(A,b)$ and is sent to $1$ by every
finite-dimensional unitary representation, and the first map gives, for every odd prime $p$, a
linear system over $\Zm p$ with the same two properties for its own solution group.
Problem~2.10 of Slofstra and Zhang asks for such a system for some $2<p\le+\infty$ in place of $m$,
with the image of $J$ under every finite-dimensional unitary representation of order different from
$p$ in place of trivial image; since the trivial image has order $1\ne m$, the third map answers it
with $p=m$ for every $m\ge3$, and the second map, with nontrivial images allowed, for every odd
$m\ge3$. For even $m\ge4$, Zixuan He earlier states systems in which $J$ has order $m$ and
$\varphi(J)^{m/2}=1$ for every finite-dimensional unitary representation $\varphi$, and that they
answer the problem. The results are formalised in
Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\subsection{Linear systems, solution groups and operator solutions}

Cleve, Liu and Slofstra study the nonlocal games associated with systems of linear equations, the
linear system games, and attach to a system $Mx=b$ over $\Zm2$ its
solution group, generated by elements $g_i$ for the variables and a central element $J$ with
$g_i^2=J^2=1$, with $g_i\cm g_j$ whenever $x_i$ and $x_j$ occur in a common equation, and with one
relation $g_1^{M_{l1}}\cdots g_n^{M_{ln}}=J^{b_l}$ for every equation \cite[Definition~3,
p.~4]{CleveLiuSlofstra2017}. They prove that a binary system has a perfect commuting-operator strategy
if and only if it has an operator solution, possibly on an infinite-dimensional Hilbert space, if and
only if $J\ne1$ in the solution group \cite[Theorem~4, p.~4]{CleveLiuSlofstra2017}, and they record,
with attribution to Cleve and Mittal \cite{CleveMittal2014}, that a perfect tensor-product strategy
exists if and only if a finite-dimensional operator solution exists, if and only if the solution
group has a finite-dimensional representation that does not send $J$ to $1$
\cite[Theorem~5, p.~4]{CleveLiuSlofstra2017}. They state that all their results generalise to linear
systems over $\Zm p$ for a prime $p$ \cite[Section~1, p.~3]{CleveLiuSlofstra2017} and sketch the
changes \cite[Section~4, p.~9]{CleveLiuSlofstra2017}. Qassim and Wallman prove that a linear system
over $\Zm d$, $d>1$, has a quantum solution if and only if $J$ has order $d$ in its solution group
\cite[Theorem~4, p.~6, and Appendix~A]{QassimWallman2020}, and they note that for a prime $d$ this
condition is $J\ne1$ \cite[p.~6]{QassimWallman2020}. Slofstra and Zhang define operator solutions over
$\Zm p$ and the group $\Gamma_p(A,b)$ of a linear system $Ax=b$ with integer coefficients
\cite[Definitions~1.1 and~1.2, pp.~1--2]{SlofstraZhang2026}.

In this paper a linear system $S$ over $\Zm q$ has a finite set $V_S$ of variables and a finite set
$R_S$ of rows (\cref{def:linsys}); its solution group $\SG S$ has generators $x_v$, $v\in V_S$, and a
central generator $J=J_S$ (\cref{def:solgroup}); an operator solution is a family of unitary
operators on a nonzero complex Hilbert space $\Hil$ that satisfies the rows with $J$ replaced by the
scalar $\omega_q$, where $\omega_q=\exp(2\pi i/q)$ for $q\ge1$ (\cref{def:opsol}). For $m,k,n\in\N$,
$A\in\Z^{k\times n}$ and
$b\in\Z^k$, the group $\IG mAb$ is the solution group of the system $Ax=b$ modulo $m$
(\cref{def:intsys}), and a list of constraints modulo $m$ consists of constraints $x=0$ and $x+y+z=c$
(\cref{def:lincons,def:linlist}). In $\IG mAb$ the generators of two variables commute whenever both
variables have nonzero integer coefficients in a common row of $A$, also when such a coefficient is
divisible by $m$, and in a list of constraints the integer coefficient of a variable in a constraint is
its number of occurrences in the constraint (\cref{def:intsys,def:lincons}). For $d\in\N$ we write $\Ud d$ for the group of unitary complex
$d\times d$ matrices, and for an element $g$ of a group, $\ord g$ is its order, with $\ord g=0$ if $g$
has infinite order. A finite presentation $P$ with $n_P$ generators presents the group $\Grp(P)$,
a word $w$ over $n_P$ letters has the image $\wrd w\in\Grp(P)$, and $\size_P(w)$ is one plus the
number of generators, the number of relators, the total length of the relators and the length of $w$
(\cref{def:presentation}). An element $g$ of a group survives in a finite quotient if some
homomorphism to a finite group does not send $g$ to $1$ (\cref{def:survives}).

\subsection{Main results}

For every odd prime $p$ we define a linear system $\Red pPw$ over $\Zm p$ from a finite presentation
$P$ and a word $w$ (\cref{def:reduce}), and for every odd $m\ge3$ a list of constraints $\Lin mPw$
modulo $m$ (\cref{def:linof}). The first theorem says that the solution group and the operator
solutions of $\Red pPw$ detect whether $\wrd w\ne1$, and that its finite quotients and its
finite-dimensional operator solutions detect whether $\wrd w$ survives in a finite quotient.

\begin{theorem}\label{thm:modp}
Let $p\ge3$ be a prime, let $P$ be a finite presentation and let $w$ be a word over $n_P$ letters. Let
$S=\Red pPw$, $J=J_S\in\SG S$ and $N=\size_P(w)$. Then:
\begin{enumerate}[label=(\arabic*)]
\item $\wrd w\ne1$ in $\Grp(P)$ if and only if $J\ne1$ in $\SG S$;
\item $J\ne1$ if and only if $S$ has an operator solution;
\item $\wrd w$ survives in a finite quotient if and only if $J$ survives in a finite quotient;
\item $J$ survives in a finite quotient if and only if there are $d\in\N$ and a homomorphism
$\varphi\colon\SG S\to\Ud d$ with $\varphi(J)\ne1$;
\item $J$ survives in a finite quotient if and only if $S$ has a finite-dimensional operator
solution;
\item $|V_S|\le2^{4p+6}N^2$;
\item $|R_S|\le2^{4p+6}N^2$.
\end{enumerate}
\end{theorem}

The second theorem gives the same two equivalences for lists of constraints with at most three terms,
for every odd modulus $m\ge3$.

\begin{theorem}\label{thm:linm}
Let $m\ge3$ be odd, let $P$ be a finite presentation and let $w$ be a word over $n_P$ letters. Let
$L=\Lin mPw$ and $N=\size_P(w)$. Then:
\begin{enumerate}[label=(\arabic*)]
\item $L$ has an operator solution if and only if $\wrd w\ne1$ in $\Grp(P)$;
\item $L$ has a finite-dimensional operator solution if and only if $\wrd w$ survives in a finite
quotient;
\item $|V_L|\le2^{8m+8}N^2$;
\item $|\cn{cons}_L|\le2^{8m+8}N^2$.
\end{enumerate}
\end{theorem}

By \cref{def:lincons}, every constraint of $\Lin mPw$ is of the form $\czero x$, standing for $x=0$, or
$\ctri xyzc$, standing for $x+y+z=c$ with variables $x,y,z$ that need not be distinct and
$c\in\Zm m$. In (3) and (4), $m$ may be replaced by its least prime factor (\cref{cor:linm-size}).

The third theorem applies the first two to the presentation $\bs$ of the Baumslag--Solitar group
$\bs(2,3)=\langle a,t\mid ta^2t^{-1}=a^3\rangle$ and the word $\bsw$ with $\wrd{\bsw}=[tat^{-1},a]$
(\cref{def:bs}). For a list of constraints $L$, $\dA L$ and $\db L$ are its integer coefficient matrix
and right-hand side (\cref{def:linlist}), and for a linear system $S$, $\dA S$ and $\db S$ are those of
\cref{def:dense}.

\begin{theorem}\label{thm:separating}
\leavevmode
\begin{enumerate}[label=(\arabic*)]
\item For every odd $m\ge3$ there are $k,n\in\N$, $A\in\Z^{k\times n}$ and $b\in\Z^k$ such that
$\ord J=m$ in $\IG mAb$, and $\ord\varphi(J)\ne m$ for every $d\in\N$ and every homomorphism
$\varphi\colon\IG mAb\to\Ud d$.
\item For every odd $m\ge3$, with $L=\Lin m{\bs}{\bsw}$, $A=\dA L$ and $b=\db L$: $\ord J=m$ in
$\IG mAb$, and $\ord\varphi(J)\ne m$ for every $d\in\N$ and every homomorphism
$\varphi\colon\IG mAb\to\Ud d$.
\item For every prime $p\ge3$, with $S=\Red p{\bs}{\bsw}$: $\ord J_S=p$ in $\SG S$;
$\varphi(J_S)=1$ for every $d\in\N$ and every homomorphism $\varphi\colon\SG S\to\Ud d$;
$\ord J=p$ in $\IG p{\dA S}{\db S}$; and $\varphi(J)=1$ for every $d\in\N$ and every homomorphism
$\varphi\colon\IG p{\dA S}{\db S}\to\Ud d$.
\end{enumerate}
\end{theorem}

For a prime $p$, item (3) gives $\varphi(J)=1$. For composite $m$ the system of item (2) does not have
this property: with $q=\minfac m$, $\varphi(J)^{m/q}=1$ for every finite-dimensional unitary
representation $\varphi$, and some one-dimensional unitary representation sends $J$ to an element of
order $m/q$, and $m/q\ge2$ (\cref{cor:separating-composite}(a),(b),(d)). Slofstra and Zhang ask, as Problem~2.10, whether there are
$2<p\le+\infty$ and a linear system $Ax=b$ over $\Z$ such that $J$ has order $p$ in $\Gamma_p(A,b)$
while no finite-dimensional representation $\varphi\colon\Gamma_p(A,b)\to\Ud d$ has
$\varphi(J)$ of order $p$, and they add that they are especially interested in examples with $p$
prime \cite[Problem~2.10, p.~10]{SlofstraZhang2026}. Item (1) of \cref{thm:separating} answers this
question positively, with $p=m$ for every odd $m\ge3$, and items (2) and (3) name the systems.
\Cref{thm:separating-everymod} gives, for every $m\ge2$, systems in which $J$ has order $m$ and
$\varphi(J)=1$ for every finite-dimensional unitary representation $\varphi$; since
$\ord1=1\ne m$, they answer the question with $p=m$ for every $m\ge3$
(\cref{cor:problem-2-10}). Earlier, a preprint of Zixuan He dated 1~December 2026 states, for every even
$m\ge4$, a linear system $Ax=b$ over $\Z$ such that $J$ has order $m$ in $\Gamma_m(A,b)$ and
$\varphi(J)^{m/2}=1$ for every finite-dimensional unitary representation $\varphi$, the orders of the
elements $\varphi(J)$ being exactly the positive divisors of $m/2$; it states a positive answer to
Problem~2.10, says that the modulus $4$ suffices for the existence asked for there, and says that odd
primes and the infinite modulus are outside its result \cite[abstract]{He2026}. For even $m\ge4$, \cref{thm:separating-everymod} has
$\varphi(J)=1$ in place of $\varphi(J)^{m/2}=1$.

For every $m\in\N$, a finite presentation $P$ and a word $w$ over $n_P$ letters we define a list of
constraints $\RL mPw$ modulo $m$ (\cref{def:reducelin}), by recursion on $m$ that splits off the least
prime factor of $m$, from the linear system $\Bin Pw$ over $\Zm2$ (\cref{def:binary}), the systems $\Red pPw$ for
$p\ne2$ (\cref{def:primesys}) and the lift of \cref{def:lift}. The fourth theorem holds for every modulus $m\ge2$.

\begin{theorem}\label{thm:everymod}
Let $m\ge2$, let $P$ be a finite presentation and let $w$ be a word over $n_P$ letters. Let
$L=\RL mPw$, $\Gamma=\IG m{\dA L}{\db L}$ and let $J\in\Gamma$ be its central generator. Then:
\begin{enumerate}[label=(\arabic*)]
\item if $\wrd w=1$ in $\Grp(P)$, then $J=1$;
\item if $\wrd w\ne1$ in $\Grp(P)$, then $\ord J=m$;
\item if $\wrd w$ survives in a finite quotient, then there are a finite group $F$ and a homomorphism
$\varphi\colon\Gamma\to F$ with $\ord\varphi(J)=m$;
\item if $\wrd w$ survives in a finite quotient, then there are $d\in\N$ and a homomorphism
$\varphi\colon\Gamma\to\Ud d$ with $\ord\varphi(J)=m$;
\item if $\wrd w$ does not survive in a finite quotient, then $\varphi(J)=1$ for every finite group
$F$ and every homomorphism $\varphi\colon\Gamma\to F$;
\item if $\wrd w$ does not survive in a finite quotient, then $\varphi(J)=1$ for every $d\in\N$ and
every homomorphism $\varphi\colon\Gamma\to\Ud d$;
\item $L$ has an operator solution if and only if $\wrd w\ne1$ in $\Grp(P)$;
\item $L$ has a finite-dimensional operator solution if and only if $\wrd w$ survives in a finite
quotient.
\end{enumerate}
\end{theorem}

By \cref{def:lincons}, every constraint of $\RL mPw$ is of the form $\czero x$ or $\ctri xyzc$. The
fifth theorem applies \cref{thm:everymod} to $\bs$ and $\bsw$.

\begin{theorem}\label{thm:separating-everymod}
\leavevmode
\begin{enumerate}[label=(\arabic*)]
\item For every $m\ge2$ there are $k,n\in\N$, $A\in\Z^{k\times n}$ and $b\in\Z^k$ such that
$\ord J=m$ in $\IG mAb$, and $\varphi(J)=1$ for every $d\in\N$ and every homomorphism
$\varphi\colon\IG mAb\to\Ud d$.
\item For every $m\ge2$, with $L=\RL m{\bs}{\bsw}$, $A=\dA L$ and $b=\db L$: $\ord J=m$ in
$\IG mAb$, and $\varphi(J)=1$ for every $d\in\N$ and every homomorphism
$\varphi\colon\IG mAb\to\Ud d$.
\end{enumerate}
\end{theorem}

For an odd prime $p$ the list $\RL pPw$ is $\LinOf p{\Red{\minfac p}Pw}$, that is, $\Lin pPw$
(\cref{cor:reducelin-odd-prime}); for $m=2$ and for composite $m$ the list $\RL mPw$ is defined
differently from $\Lin mPw$. Items (1) to (6) are statements about $J$ in $\IG m{\dA L}{\db L}$, its
images in finite groups and its images under finite-dimensional unitary representations, which
\cref{thm:linm} does not make; \cref{cor:everymod} states the equivalences that follow from them.

\subsection{Earlier work}

\paragraph{Modulus two.} Slofstra proves that for a finitely presented group $G$ with a central
element $J'$ satisfying $(J')^2=1$, where $J'=1$ is allowed, and finitely many further elements
$w_1,\dots,w_n$ of $G$ with $w_i^2=1$, there are a linear system over $\Zm2$ and an embedding of $G$
into its solution group that sends $J'$ to $J$ and every $w_i$ to the generator of a variable
\cite[Theorem~3.1, p.~11]{Slofstra2020}. Slofstra's Corollary~3.3 states that it is undecidable to
determine whether a binary linear system game has a perfect commuting-operator strategy
\cite[Corollary~3.3, p.~13]{Slofstra2020}. In its proof a finite presentation $K$ and a word $w$ are turned, by a construction of Rabin
applied to $K\times\Z$ and a further extension by elements $x$ and $J'$, with $(J')^2=1$, $J'$
commuting with all generators and the commutator of $x$ with the generator of $\Z$ equal to $J'$,
into a finitely presented group in which $J'\ne1$ if and only if $w\ne1$ in $K$,
and Theorem~3.1 is applied to this group \cite[proof of Corollary~3.3, pp.~13--14]{Slofstra2020}.
At the modulus $2$ the analogue of item (1) of \cref{thm:modp}, that is, the dichotomy of items (1)
and (2) of \cref{thm:everymod}, $J=1$ if $w=1$ and $J\ne1$, hence of order $2$, if $w\ne1$, and the
equivalence of item (7) of \cref{thm:everymod}, for the linear system over $\Zm2$ constructed there, are thus due to
Slofstra \cite[proof of Corollary~3.3, pp.~13--14, with Theorems~2.3 and~3.1, p.~11]{Slofstra2020},
with the criterion of Cleve, Liu and Slofstra \cite[Theorem~4, p.~4]{CleveLiuSlofstra2017}; in
Slofstra's paper the equivalence is stated with perfect commuting-operator strategies
\cite[Theorem~2.3, p.~11]{Slofstra2020}. Finite quotients are not considered in the proof of Corollary~3.3. Coudron
and Slofstra adjoin to a finitely presented group $G$ with a word $w$ elements $x$, $t$ and $J'$ with
$(J')^2=1$, $J'$ commuting with $x$, $t$ and all elements of $G$, and $[t,[x,w]]=J'$, and prove that
$w=1$ in $G$ if and only if $J'=1$ in the resulting group \cite[Definition~2.3 and Lemma~2.4,
pp.~8--9]{CoudronSlofstra2019}; they use it together with a version of Slofstra's embedding theorem
that gives a linear system over $\Zm2$ with exactly three nonzero entries in every row and bounds on
its dimensions in terms of the size of the presentation \cite[Section~4 and Theorem~4.1,
p.~15]{CoudronSlofstra2019}. Wang
and Zhou prove that for a finitely presented group $Q$ and a letter $j$ representing a central element
of order two there is an explicit linear system over $\Zm2$, with three variables in every equation
and one inhomogeneous row, whose solution group contains $Q$ with $j$ sent to $J$, and that this
inclusion induces the full profinite topology on $Q$ \cite[Corollary~2.4, p.~5]{WangZhou2026}. For a
central element of order two in place of $w$, we credit to this corollary at the modulus $2$ the
equivalence between the survival of $j$ in a finite quotient of $Q$ and the survival of $J$ in a
finite quotient of the solution group, which is the analogue of item (3) of \cref{thm:modp} and, in
the terms of \cref{thm:everymod}, of its items on finite quotients, items (3) and (5)
\cite[Corollary~2.4, p.~5]{WangZhou2026}; the corollary itself is stated for the profinite topology
of $Q$ and not for the single element $j$. Their system, with
three variables in every equation, is also the modulus-$2$ predecessor of \cref{thm:linm}, for a central element of
order two in place of $w$ and with an embedding of the group that induces its full profinite
topology. For a restricted class of groups, the
linear-plus-conjugacy groups, Slofstra had given $fa^*$-embeddings into solution groups over $\Zm2$
\cite[Definitions~2.5 and~2.7, pp.~6--7, and Proposition~4.2, p.~16]{Slofstra2019}.

\Cref{thm:modp,thm:linm} concern odd moduli and \cref{thm:everymod} every modulus
$m\ge2$; they take an arbitrary word $w$ of an arbitrary finite presentation as input, assert
equivalences and implications for this word, and do not assert that $\Grp(P)$ embeds into a
solution group.

\paragraph{The criterion for operator solutions.} Item (2) of \cref{thm:modp} is, for the system
$S=\Red pPw$, the criterion of Cleve, Liu and Slofstra \cite[Theorem~4, p.~4, with Sections~1 and~4, pp.~3
and~9]{CleveLiuSlofstra2017} and of Qassim and Wallman \cite[Theorem~4, p.~6]{QassimWallman2020},
which holds for every linear system over $\Zm p$. The system of Qassim and Wallman is given by a
matrix with entries in $\Zm d$, and their solution group has commutation relations for the variables with
nonzero entries in a common row \cite[Definition~1, p.~3]{QassimWallman2020}. Slofstra and Zhang
state the criterion, for $2\le p<+\infty$, for the group $\Gamma_p(A,b)$ of a system with integer
coefficients \cite[Definition~1.2 and the paragraph after it, p.~2]{SlofstraZhang2026}. Item (7) of
\cref{thm:everymod}, combined with its items (1) and (2), is, for the list $\RL mPw$, the criterion of Qassim and Wallman in the form of
Slofstra and Zhang; for lists of constraints, \cref{prop:order-J} proves that an operator solution gives
$\ord J=m$, and \cref{prop:listsol-opsol} proves the direction from a solution with $\ord j=m$ to an
operator solution. Item (4) of \cref{thm:modp} rests on
\cref{thm:malcev}, which is proved in \cref{sec:operators}, and so do items (3) and (6) of
\cref{thm:everymod}, item (3) through \cref{prop:finite-order}; van Dobben de Bruyn and Slofstra
state, and attribute to Mal'cev \cite{Malcev1940Matrix}, the form used for item (4) of \cref{thm:modp}: a finitely generated group has a finite-dimensional unitary
representation that does not kill a given element if and only if it has a finite quotient that does
not kill it \cite[proof of Corollary~2.13, p.~9]{vanDobbendeBruynSlofstra2026}.

\paragraph{Odd moduli.} Slofstra and Zhang give conditions of small cancellation type under which
$J$ has order $p$ in $\Gamma_p(A,b)$ for every $b$ \cite[Theorem~1.3, p.~2]{SlofstraZhang2026}, and
examples of systems over $\Zm p$ without classical solution that have operator solutions; they state
that they do not know whether these examples have finite-dimensional operator solutions
\cite[Examples~1.4 and~1.5, p.~3]{SlofstraZhang2026}. For every integer $d\ge2$, van Dobben de Bruyn,
van Dobben de Bruyn and Zeman give a linear system over $\Zm d$ that has no classical solution and has
a finite-dimensional operator solution \cite[Theorem~1.3, p.~2]{vanDobbendeBruyn2026Magic}, and
they attribute the first such systems, for small odd primes, to work of van Dobben de Bruyn and
Roberson that they list as in preparation \cite[p.~2]{vanDobbendeBruyn2026Magic}; Ciardo
proves that for every $n\ge2$ there are unsatisfiable systems of linear equations modulo $n$ whose
game has a perfect quantum strategy on $\C^{2n}$ \cite[Theorem~1, p.~1]{Ciardo2026}; and Frembs
proves that for $n\ge2$ and $d\in\N$ some linear system over $\Zm n$ without classical solution has
a $d$-dimensional quantum solution if and only if $\gcd(n,d)>1$ and $d\ge3$
\cite[Theorem~6, p.~18]{Frembs2026}. These
results concern the existence of finite-dimensional operator solutions of systems without classical
solution; they do not relate operator solutions to words in finitely presented groups.

Ciardo's structure $\mathrm{Lin}_n$ has the domain $\Zm n$, the unary relation $\{0\}$ and, for every
$b\in\Zm n$, the ternary relation $y_1+y_2+y_3=b$, and variables may occur more than once in an
equation \cite[Section~2, p.~2]{Ciardo2026}; these are the two forms of constraints in
\cref{thm:linm,thm:everymod}. Ciardo notes that the complexity of quantum linear equations modulo $n$ is known to
be undecidable for $n=2$, by the work of Slofstra \cite[Corollary~1.4, p.~5]{Slofstra2019}, and
remains open in general \cite[Section~6, last paragraph, p.~6]{Ciardo2026}; his quantum strategies
are finite-dimensional. \Cref{thm:linm} for odd moduli and \cref{thm:everymod} for every modulus
$m\ge2$ relate operator solutions and finite-dimensional operator solutions of such lists to words
in finitely presented groups; they contain no statement about decision procedures.

\paragraph{The separating systems.} The group $\bs(2,3)$ and the word $\bsw$ come from Fritz, who
proves that unitaries $U,V$ on a finite-dimensional Hilbert space with $V^{-1}U^2V=U^3$ satisfy
$UV^{-1}UV=V^{-1}UVU$, while on an infinite-dimensional Hilbert space there are unitaries with
$V^{-1}U^2V=U^3$ for which this identity fails \cite[Theorem~1, pp.~2--3]{Fritz2013}. Fritz relates
the theorem to the group $\bs(2,3)=\langle u,v\mid v^{-1}u^2v=u^3\rangle$ and its element
$uv^{-1}uvu^{-1}v^{-1}u^{-1}v$, which is nontrivial and acts trivially in every finite-dimensional
unitary representation, and he states that the theorem essentially follows from the proofs of Meskin
\cite{Meskin1972} that this group of Baumslag and Solitar \cite{BaumslagSolitar1962} is not
residually finite \cite[p.~3]{Fritz2013}. With $u=a$ and $v=t^{-1}$ the relation becomes
$ta^2t^{-1}=a^3$ and this element becomes the inverse of $\wrd{\bsw}$. Slofstra and Vidick use the same group and the same element
\cite[Example~3.1, p.~8]{SlofstraVidick2018}. At the modulus $2$, Slofstra's proof of his Corollary~3.2
produces a linear system over $\Zm2$ whose element $J$ is nontrivial in the solution group and is sent
to $1$ by every finite-dimensional representation \cite[Corollary~3.2 and its proof,
pp.~12--13]{Slofstra2020}, and a second example at the modulus $2$ is given in
\cite[Proposition~5.1, p.~22]{Slofstra2019}. The existence at the modulus $2$ asserted by item (1)
of \cref{thm:separating-everymod} is thus due to Slofstra, with $\varphi(J)=1$ for every
finite-dimensional representation $\varphi$ and not only for unitary ones \cite[Corollary~3.2 and
its proof, pp.~12--13]{Slofstra2020}. Gao, Yu and Zhi give an explicit linear system over $\Zm2$
with exactly three nonzero entries in every row whose game has commuting-operator value $1$ and
equal quantum and approximate quantum values smaller than $1$ \cite[Theorems~1.1 and~1.2,
p.~3]{GaoYuZhi2026}. Problem~2.10 of Slofstra and Zhang asks for $2<p$, so the systems at the
modulus $2$ above lie outside it. What
\cref{thm:separating,thm:separating-everymod} add to the result of Fritz is the passage from the
element $\wrd{\bsw}$ of $\bs(2,3)$ to the element $J$ of the solution groups of the systems in these
theorems, for every odd $m\ge3$ and for every $m\ge2$ respectively.

\paragraph{What is new.} Relative to the works above, the new content consists of
\cref{thm:modp,thm:linm,thm:everymod}, which take an arbitrary word of an arbitrary finite
presentation as input at every odd prime, every odd modulus and every modulus $m\ge2$ respectively,
with explicit size bounds in the first two, and assert equivalences and implications for this word
rather than an embedding of $\Grp(P)$ into a solution group. At
the modulus $2$ the dichotomy for $J$ and the equivalence for operator solutions are due to
Slofstra \cite[proof of Corollary~3.3, pp.~13--14, with Theorems~2.3 and~3.1, p.~11]{Slofstra2020},
with the criterion of Cleve, Liu and Slofstra \cite[Theorem~4, p.~4]{CleveLiuSlofstra2017}, the items on
finite quotients are due to Wang and Zhou for a central element of order two in place of $w$
\cite[Corollary~2.4, p.~5]{WangZhou2026}, and Coudron and Slofstra pass from a word $w$ to a central
element $J'$ with $(J')^2=1$ that is trivial if and only if $w$ is trivial
\cite[Definition~2.3 and Lemma~2.4, pp.~8--9]{CoudronSlofstra2019}, as described above. At the
modulus $2$, \cref{sec:binary} gives a construction, the system $\Bin Pw$, in the same framework as the
construction for odd primes, and the induction on the modulus uses it as its system at the prime
$2$. \Cref{thm:separating} gives, for every odd $m\ge3$, integer systems as asked for in
Problem~2.10 of Slofstra and Zhang, and \cref{thm:separating-everymod} gives, for every $m\ge2$,
integer systems in which $J$ has order $m$ and is sent to $1$ by every finite-dimensional unitary
representation, which answer the problem for every $m\ge3$ (\cref{cor:problem-2-10}); at the modulus
$2$ such systems are due to Slofstra \cite[Corollary~3.2 and its proof, pp.~12--13]{Slofstra2020},
and for even $m\ge4$ systems in which $J$ has order $m$ and $\varphi(J)^{m/2}=1$, in place of
$\varphi(J)=1$, for every finite-dimensional unitary representation $\varphi$, stated there as an
answer to Problem~2.10, are earlier and due to He \cite[abstract]{He2026}.
The proofs of \cref{thm:modp,thm:linm,thm:separating} rest on a system of rows that forces a
right-nested commutator of $p$ group elements, although each row only relates pairwise commuting
elements (\cref{thm:template}), and on a solution of the whole system by matrices over a group ring
(\cref{thm:completeness}); those of \cref{thm:everymod,thm:separating-everymod} add an induction on
the modulus that splits off its least prime factor and, at the modulus $2$, a gadget in place of the template.
The next subsection describes these steps.

\subsection{Outline of the proof}

\paragraph{The difficulty.} A row of a linear system over $\Zm p$ only states that the values of its
variables commute pairwise and that a product of powers of these values is a power of $j$. The
relators of $P$ and the word $w$ are products of letters that need not commute. The construction
therefore needs rows that force a relation between noncommuting elements, and the relation it uses
is the right-nested commutator
$\rn\lst{g_0,\dots,g_{p-1}}=[g_0,[g_1,\dots[g_{p-2},g_{p-1}]\dots]]$ of $p$ elements
(\cref{sec:comm}).

\paragraph{Commutators from commuting rows.} An arrow is a pair $(e_1,e_2)$ of subsets of $\nset p$ with
$|e_2|=|e_1|+1$, and $\pathArr_0,\dots,\pathArr_{p-1}$ are the arrows between the initial segments
$\{0,\dots,j-1\}$ (\cref{def:cube}). The group $G_p$ of \cref{def:steinberg} has a generator $y_e$
for every arrow $e$ and relators $y_e^p$, the commutators of $y_e$ and $y_{e'}$ for arrows that do
not touch, and one commutation relation between two products of two generators or their inverses for
each triangle. The relators $y_e^p$ hold for all values of a solution, and each of the other relations
says that two elements commute, so it can be imposed by rows: these are the template rows $\cn{cm}$, $\cn{rr}$, $\cn{ss}$ and $\cn{tt}$ of \cref{def:template}. For $p\ge3$ the
relations imply the Steinberg relations of the nested commutators along initial segments
(\cref{prop:steinberg}), and the homomorphism $y_e\mapsto x_e(1)$ into $\GL_{\Co_p}(\Zm p)$ is
injective (\cref{thm:faithful}). Hence every identity among the elementary matrices $x_e(1)$ holds
for every family of elements of a group that satisfies the relations of $G_p$
(\cref{cor:transfer}). In the matrix model the right-nested commutator of the matrices of the path
arrows is the transvection $1+T$, where $T$ is the matrix unit at $(\emptyset,\nset p)$
(\cref{lem:path-model}). It remains to write $1+T$ as a product of powers of elements that rows can
express.

\paragraph{The cube.} \Cref{sec:cube} does this. Let $X_i$ be the matrix on the subsets of
$\nset p$ that removes the element $i$ (\cref{def:cube-matrices}), let $\nabla=\sum_iX_i$ and
$\sX=\prod_i(1+X_i)$. For a prime $p$, $\sX-T$ is the truncated exponential
$\sum_{j<p}(j!)^{-1}\nabla^j$ (\cref{lem:zeta}): the product of the commuting factors $1+X_i$
contains every degree of $\nabla$ below $p$, and in degree $p$, which the truncated exponential
lacks, it has the single entry $T$. An idempotent $\Theta$ commuting with $\nabla$ gives the
involution $C=1-2\Theta$, which commutes with $\sX-T$ and satisfies $CTC=-T$
(\cref{lem:pmat,lem:cmat}). Hence $\sY=C\sX C=\prod_i(1+CX_iC)$ equals $\sX(1-2T)$
(\cref{lem:sigma}), and with $\sX^p=1$ one obtains $\sX^{(p+1)/2}\sY^{(p-1)/2}=1+T$ for every prime
$p\ge3$ (\cref{prop:top}). Each factor $1+X_i$ and $1+CX_iC$ is, layer by layer, a product of
commuting elementary matrices along arrows (\cref{lem:layer-factor,lem:cube-ops}); the template rows
$\cn{bk}$, $\cn{cb}$, $\cn{fm}$ and $\cn z$ record these products and the last identity, and these
matrices give an explicit solution of all template rows (\cref{prop:canon}). Combining this with
\cref{cor:transfer}, \cref{thm:template} shows that in every group the template rows force the
value of $\cn z$ to be the right-nested commutator of the values of the path arrows.

\paragraph{Letter operators.} The system $\Red pPw$ contains copies of the template, the instances,
whose path arrows are glued to variables of the reduction (\cref{def:letters,def:grow}). For a
prefix $b$ of a relator, of an inverse pair of letters or of $w$, let $h_b$ be the value of the lamp
$\cn{lamp}(0,0,b)$. The path arrows of a control instance are glued to $p-1$ control variables and to
one lamp, the incoming lamp, and its output row equates the value of $\cn z$ with a power, with
exponent $1$ or $-1$, of a second lamp, the fixed lamp. The rows $\cn{fx}$ make every control value commute with the fixed lamp, so the right-nested
commutator $g$ of the $p-1$ control values commutes with it, and by \cref{thm:template} the
commutator of $g$ with the incoming lamp is the fixed lamp or its inverse, as given by the table of
\cref{def:cinst} (\cref{lem:one-instance}). For each side and letter the control variables with index $k\in\nset4$ give the right-nested
commutators $g_0,\dots,g_3$, and the product $g_2g_3g_2g_0g_1g_0$, the letter
operator, conjugates $h_a$ to $h_b$ through an intermediate lamp of the side (\cref{lem:six-fold}):
on the left side from $h_{\lst{}}$ to $h_{\lst l}$ for a letter $l$, on the right side from
$h_{\dropl d}$ to $h_d$ for a nonempty prefix $d$ (\cref{lem:letter-ops}).

\paragraph{Two commuting actions.} The rows $\cn{lr}$ make every left letter operator commute with
every right letter operator (\cref{lem:letter-ops}). Conjugation by the product of the right letter
operators of a prefix $b$ moves $h_{\lst{}}$ to $h_b$, and the left and right products of a word move
$h_{\lst{}}$ to the same element (\cref{lem:words}). Let $O$ be the set of images of $h_{\lst{}}$
under conjugation by products of right letter operators. For a relator $r$ the rows $\cn{rel}$ give
$h_r=h_{\lst{}}$, so the left product of $r$ fixes $h_{\lst{}}$, and since it commutes with all right
products it fixes every point of $O$. Hence conjugation by the left letter operators defines a
homomorphism from $\Grp(P)$ to the permutations of $O$ (\cref{thm:soundness}). If $\wrd w$ acts
trivially, then $h_w=h_{\lst{}}$; the two output instances, whose path arrows are glued to the same
variables except that one has the lamp of $w$ where the other has the lamp of the empty word, then
have equal outputs, and the row $\cn{readout}$ gives $j=1$. Applied to the solution group and to its
finite quotients, this gives that $\wrd w=1$ implies $J=1$ and that survival of $J$ in a finite
quotient implies that of $\wrd w$ (\cref{cor:soundness}).

\paragraph{Completeness over a group ring.} For a homomorphism $\chi$ from $\Grp(P)$ to a group $Q$,
\cref{def:assign} assigns to the variables invertible matrices over the group ring
$K=(\Zm p)[Q]$, indexed by a finite set of coordinates. A lamp $(i,j,b)$ is sent to an elementary
matrix with coefficient $T_b=[\chi(\wrd b)]$, so that concatenation of words becomes multiplication
of coefficients, $T_{bb'}=T_bT_{b'}$ (\cref{lem:group-ring}). The path arrows of every instance are
sent to elementary matrices along a path of distinct coordinates (\cref{lem:coords,lem:letters-outputs}),
and the private variables of the instance receive the matrices of \cref{prop:canon}, transported to
the same path by a corner homomorphism (\cref{lem:corner}). Commutators of elementary matrices
multiply coefficients along paths over every ring, $[x_{ij}(u),x_{jk}(v)]=x_{ik}(uv)$ for distinct
$i,j,k$ (\cref{lem:elementary,lem:path}). The value of $\cn z$ in an instance is the image of $1+T$,
an elementary matrix from the first to the last coordinate of its path, and for a control instance the coefficients
attached to the coordinates are chosen so that its coefficient is the product of a control
coefficient and the coefficient of the incoming lamp, in this order for left instances and in the
reverse order for right instances. This product is the coefficient of the fixed lamp up to sign
(\cref{lem:letters-outputs}), which is the output row of the instance; as $K$ is not commutative
when $Q$ is not, the order matters. The value of $j$ is the transvection with coefficient $T_w-1$,
which is not $1$ if $\chi(\wrd w)\ne1$ (\cref{thm:completeness,cor:completeness}). Taking for $\chi$
the identity of $\Grp(P)$ and homomorphisms to finite groups, whose group rings are finite, gives
the converse implications (\cref{cor:completeness}).

\paragraph{Every modulus.} Let $m\ge2$, $p=\minfac m$ and $r=m/p$. The system $\PrS pPw$ is
$\Bin Pw$ for $p=2$ and $\Red pPw$ otherwise (\cref{def:primesys}). If $r\ge2$, the list $\RL mPw$
is $\LinOf m{\Lift m{\RL rPw}{\PrS pPw}}$, the list of \cref{def:linof} for the lift of
\cref{def:lift} of the list $\RL rPw$ modulo $r$ and the system $\PrS pPw$, and otherwise it is $\LinOf m{\PrS mPw}$ (\cref{def:reducelin}). The lift imposes
the constraints of a list modulo $r$ modulo $m$ up to error terms $\cn{aux}(d)$, and its rows make
each error term the second component of a solution of a private copy of the system over $\Zm p$
(\cref{prop:lift-copies}); a solution of the lift in which all error terms are trivial gives a
solution of the list modulo $r$ with the same second component (\cref{prop:lift-sound}). The
induction carries the invariant $\Det$ of \cref{def:detects}, whose positive clauses ask for
solutions in the unit groups of nontrivial, possibly finite-dimensional, $\C$-algebras with second component
$\omega_q\cdot1$; such solutions of the two ingredients of the lift combine in a tensor product to a
solution of the lift (\cref{thm:lift-complete}), with $p$-th roots supplied by spectral roots and
block elements in a $\C$-algebra (\cref{lem:spectral-roots,lem:blocks}). At the modulus $2$ the
template is replaced by a gadget of seven rows on eight private involutions that forces a
commutator (\cref{prop:gadget-sound,prop:gadget-complete,prop:gadget-matrix}), and soundness goes
through an abstract form of the orbit argument above (\cref{lem:prefix-action}). Slofstra's equations
for a conjugacy relation $x_ix_jx_i=x_k$ \cite[proof of Proposition~4.2 and equation~(4.1),
p.~18]{Slofstra2019} are printed after \cref{def:binary} for comparison with the gadget; for $j=k$ his system is the Mermin--Peres magic square
\cite[p.~19]{Slofstra2019}, and Coladangelo and Stark prove that in the solution group of the magic
square the commutator of the generators of two variables that occur in no common equation, under the
conditions of their lemma, is $J$ \cite[Lemma~6.13, p.~33]{ColadangeloStark2019}. Finally, a solution $(X,j)$ of a list of constraints modulo $m$ in a
group with $\ord j=m$ gives an operator solution, finite-dimensional if the
group is finite (\cref{prop:listsol-opsol}); a finite-dimensional operator solution makes $J$ survive
in a finite quotient (\cref{prop:finopsol-survives}); and if $\wrd w$ survives in a finite quotient,
the finite-dimensional algebra given by the invariant yields a homomorphism from the solution group
to some $\GL_d(\C)$ under which $J$ has order $m$, which \cref{prop:finite-order} turns into a
homomorphism to a finite group under which $J$ has order $m$.

\paragraph{Lifting through a prime factor.} The passage from a system over $\Zm q$ to the modulus $m$ in
\cref{sec:threeterm} multiplies the right-hand sides by $m/q$ and adds the constraints that force
$q$-torsion; this is the lifting through a prime factor of the modulus that van Dobben de Bruyn, van
Dobben de Bruyn and Zeman use in the proof of their Theorem~1.3 \cite[p.~9]{vanDobbendeBruyn2026Magic}.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batches \href{https://github.com/clareLab/math/tree/\rev/batches/B0040}{\texttt{B0040}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) and
\href{https://github.com/clareLab/math/tree/\revB/batches/B0064}{\texttt{B0064}} (commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where
\cref{thm:modp,thm:linm,thm:separating,thm:everymod,thm:separating-everymod} are the results
\texttt{R0091}, \texttt{R0092}, \texttt{R0093}, \texttt{R0135} and \texttt{R0136}, and in the Lake
projects \href{https://github.com/yifen9/math/tree/main/papers/P0011/lean}{\texttt{papers/P0011/lean}}
and \href{https://github.com/yifen9/math/tree/main/papers/P0011/lean-moduli}{\texttt{papers/P0011/lean-moduli}}
of \cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

\section{Presentations and linear systems}\label{sec:defs}

This section defines finite presentations, linear systems over $\Zm q$ with their solution groups
and operator solutions, the solution groups of integer systems, and lists of constraints with at most
three terms.

\subsection{Conventions}

Groups are written multiplicatively. The commutator of elements $g,h$ of a group is
$[g,h]=gh\inv g\inv h$, the conjugate of $x$ by $g$ is $\cj_g(x)=gx\inv g$, and we write $g\cm h$ if
$gh=hg$. For a set $O$, $\Sym(O)$ is the group of bijections $O\to O$ with the product
$(\sigma\tau)(z)=\sigma(\tau(z))$. For $n\in\N$ we write $\nset n=\{0,1,\dots,n-1\}$. The elements of
$\nset n$ and the positions in a list are numbered from $0$; a list may nevertheless be written with
subscripts starting at $1$, as in $\lst{g_1,\dots,g_k}$. When a difference $a-b$ of natural numbers
specifies the size of a finite index set, as in $\nset{p-1}$, it denotes $\max(a-b,0)$. Rings are
associative with identity and need not be commutative. A list is a finite sequence
$\lst{a_0,\dots,a_{k-1}}$, its length is $|\lst{a_0,\dots,a_{k-1}}|=k$, and $\ell\ell'$ denotes the
concatenation of lists $\ell$ and $\ell'$. Products over lists are taken in the order of the list,
from left to right: $\prod_{a\in\lst{a_0,\dots,a_{k-1}}}f(a)=f(a_0)f(a_1)\cdots f(a_{k-1})$, and the
empty product is $1$. For $q\ge1$ and $a\in\Zm q$, $\val a\in\{0,\dots,q-1\}$ is the least
nonnegative integer representing $a$; for $q=0$, $\Zm0=\Z$ and $\val a=|a|$. Whenever an element of
$\Zm q$ occurs as an exponent, the exponent is $\val$ of it. For a statement $\Phi$ we write
$\ind{\Phi}$ for $1$ if $\Phi$ holds and $0$ otherwise. All groups and Hilbert spaces that occur in the statements, as parameters or in
existential statements, have underlying sets in a fixed universe of sets; in particular the group
$Q$ of \cref{sec:completeness} and the Hilbert space $\Hil$ of \cref{prop:linof}(a) are taken from
it, and existential statements about groups and Hilbert spaces range over this universe.

\subsection{Finite presentations}

\begin{definition}\label{def:presentation}
Let $n\in\N$. A \emph{word} over $n$ letters is a list of pairs $(i,\varepsilon)$ with
$i\in\nset n$ and $\varepsilon\in\{\cn{true},\cn{false}\}$; the pair $(i,\cn{true})$ stands for the
letter $x_i$ and the pair $(i,\cn{false})$ for the letter $\inv{x_i}$. A \emph{finite presentation}
$P$ consists of a number $n=n_P\in\N$ of generators and a list $\cn{rels}_P$ of words over $n$
letters, the \emph{relators}. Let $F_n$ be the free group on $x_0,\dots,x_{n-1}$ and, for a word
$u$, let $[u]\in F_n$ be the product of its letters. The group presented by $P$ is
\[
\Grp(P)=F_n/\langle\langle [u] : u\in\cn{rels}_P\rangle\rangle,
\]
the quotient by the normal subgroup generated by the elements $[u]$, and for a word $w$ over $n$
letters, $\wrd w\in\Grp(P)$ is the image of $[w]$. The \emph{size} of $P$ and $w$ is
\[
\size_P(w)=1+n+|\cn{rels}_P|+\sum_{u\in\cn{rels}_P}|u|+|w|.
\]
\end{definition}

\begin{definition}\label{def:survives}
An element $g$ of a group $G$ \emph{survives in a finite quotient} if there are a finite group $F$
and a homomorphism $\varphi\colon G\to F$ with $\varphi(g)\ne1$.
\end{definition}

\subsection{Linear systems over \texorpdfstring{$\Zm q$}{Z/q}}

\begin{definition}\label{def:linsys}
Let $q\in\N$. A \emph{linear system} $S$ over $\Zm q$ consists of finite sets $V=V_S$ of
\emph{variables} and $R=R_S$ of \emph{rows}, for each row $r\in R$ a list $\row_S(r)$ of pairs
$(v,a)\in V\times\Zm q$ whose first components are pairwise distinct and whose second components are
nonzero, and for each row $r$ a \emph{right-hand side} $\rhs_S(r)\in\Zm q$. The row $r$ stands for
the equation $\sum_{(v,a)\in\row_S(r)}a\,v=\rhs_S(r)$.
\end{definition}

\begin{definition}\label{def:normrow}
Let $V$ be a set and $\ell$ a list of pairs in $V\times\Zm q$. Let $\lst{v_0,\dots,v_{k-1}}$ be the
list of the distinct first components of $\ell$, ordered by the positions of their last occurrences
in $\ell$. The \emph{normal form} $\normrow(\ell)$ of $\ell$ is the list obtained from
\[
\Bigl\langle\Bigl(v_0,\sum_{(v,a)\in\ell,\,v=v_0}a\Bigr),\dots,
\Bigl(v_{k-1},\sum_{(v,a)\in\ell,\,v=v_{k-1}}a\Bigr)\Bigr\rangle
\]
by deleting the pairs whose second component is $0$. Its first components are pairwise distinct and
its second components are nonzero. For finite sets $V$, $R$, a list $\ell_r$ of pairs in
$V\times\Zm q$ for each $r\in R$, and $c\colon R\to\Zm q$, the linear system
$\cn{ofRaw}(V,R,\ell,c)$ over $\Zm q$ has variables $V$, rows $R$, $\row(r)=\normrow(\ell_r)$ and
$\rhs(r)=c(r)$.
\end{definition}

\begin{definition}\label{def:solution}
Let $S$ be a linear system over $\Zm q$ and $H$ a group. For $X\colon V_S\to H$ and a row $r$, the
\emph{row product} is
\[
\rowprod_X(r)=\prod_{(v,a)\in\row_S(r)}X(v)^{\val a}.
\]
A \emph{solution} of $S$ in $H$ is a pair $(X,j)$ of a map $X\colon V_S\to H$ and an element $j\in H$
such that
\begin{enumerate}[label=(\roman*)]
\item $X(v)^q=1$ for every $v\in V_S$, and $j^q=1$;
\item $X(v)\cm j$ for every $v\in V_S$;
\item $X(u)\cm X(v)$ whenever $u$ and $v$ are first components of pairs in a common row
$\row_S(r)$;
\item $\rowprod_X(r)=j^{\val\rhs_S(r)}$ for every row $r$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:solgroup}
Let $S$ be a linear system over $\Zm q$. Its \emph{solution group} $\SG S$ is the group with
generators $x_v$ ($v\in V_S$) and $J$ and the relators
\begin{enumerate}[label=(\roman*)]
\item $x_v^q$ for $v\in V_S$, and $J^q$;
\item $[x_v,J]$ for $v\in V_S$;
\item $[x_u,x_v]$ whenever $u$ and $v$ are first components of pairs in a common row $\row_S(r)$;
\item $\bigl(\prod_{(v,a)\in\row_S(r)}x_v^{\val a}\bigr)\bigl(J^{\val\rhs_S(r)}\bigr)^{-1}$ for
every row $r$.
\end{enumerate}
We write $J=J_S$ and $x_v$ also for the images of these generators in $\SG S$.
\end{definition}

\begin{definition}\label{def:opsol}
For $q\in\N$ let $\omega_q=\exp(2\pi i/q)\in\C$ if $q\ge1$, and $\omega_0=1$. Then
$\overline{\omega_q}\,\omega_q=1$. For a complex Hilbert space $\Hil$ let $\UB\Hil$ be the group of
unitary bounded operators on $\Hil$, and let $\omU q\Hil\in\UB\Hil$ be the operator
$\xi\mapsto\omega_q\xi$. A linear system $S$ over $\Zm q$ \emph{has an operator solution} if there
are a nonzero complex Hilbert space $\Hil$ and a map $X\colon V_S\to\UB\Hil$ such that
$(X,\omU q\Hil)$ is a solution of $S$ in $\UB\Hil$. It \emph{has a finite-dimensional operator
solution} if this holds with a nonzero finite-dimensional complex Hilbert space $\Hil$.
\end{definition}

\begin{definition}\label{def:dense}
Let $S$ be a linear system over $\Zm q$. For a row $r$ and a variable $v$ let
\[
\coeff_S(r,v)=\sum_{(u,a)\in\row_S(r),\,u=v}\val a\in\Z.
\]
Let $e_V\colon\nset{|V_S|}\to V_S$ and $e_R\colon\nset{|R_S|}\to R_S$ be the bijections fixed with
the finite sets $V_S$ and $R_S$. The \emph{dense form} of $S$ is the integer matrix
$\dA S\in\Z^{|R_S|\times|V_S|}$ and the integer vector $\db S\in\Z^{|R_S|}$ given by
\[
(\dA S)_{ij}=\coeff_S(e_R(i),e_V(j)),\qquad (\db S)_i=\val\rhs_S(e_R(i)).
\]
\end{definition}

\subsection{Integer systems}

\begin{definition}\label{def:intsys}
Let $m,k,n\in\N$, $A\in\Z^{k\times n}$ and $b\in\Z^k$. The group $\IG mAb$ has generators
$x_0,\dots,x_{n-1}$ and $J$ and the relators
\begin{enumerate}[label=(\roman*)]
\item $J^m$, and $x_j^m$ for $j\in\nset n$;
\item $[x_j,J]$ for $j\in\nset n$;
\item $[x_j,x_l]$ for all $j,l\in\nset n$ for which there is $i\in\nset k$ with $A_{ij}\ne0$ and
$A_{il}\ne0$;
\item $x_0^{A_{i0}}x_1^{A_{i1}}\cdots x_{n-1}^{A_{i,n-1}}\bigl(J^{b_i}\bigr)^{-1}$ for
$i\in\nset k$, with integer exponents.
\end{enumerate}
We write $J$ also for the image of the generator $J$ in $\IG mAb$.
\end{definition}

\subsection{Lists of constraints with three terms}

\begin{definition}\label{def:lincons}
Let $V$ be a set and $m\in\N$. A \emph{constraint} over $V$ modulo $m$ is either $\czero x$ with
$x\in V$ or $\ctri xyzc$ with $x,y,z\in V$, not necessarily distinct, and $c\in\Zm m$; the first
stands for the equation $x=0$ and the second for $x+y+z=c$. For a group $G$, $X\colon V\to G$ and
$j\in G$, the constraint $\czero x$ \emph{holds} for $(X,j)$ if $X(x)=1$, and $\ctri xyzc$ holds for
$(X,j)$ if $X(x)\cm X(y)$, $X(y)\cm X(z)$, $X(x)\cm X(z)$ and $X(x)X(y)X(z)=j^{\val c}$. The
coefficient of $v\in V$ and the right-hand side of a constraint are the integers
\begin{gather*}
\coeff(\czero x)(v)=\ind{x=v},\qquad
\coeff(\ctri xyzc)(v)=\ind{x=v}+\ind{y=v}+\ind{z=v},\\
\rhs(\czero x)=0,\qquad \rhs(\ctri xyzc)=\val c.
\end{gather*}
\end{definition}

\begin{definition}\label{def:linlist}
Let $m\in\N$. A \emph{list of constraints} $L$ modulo $m$ consists of a finite set $V=V_L$ of
variables and a list $\cn{cons}_L=\lst{c_0,\dots,c_{k-1}}$ of constraints over $V_L$ modulo $m$. For a
complex Hilbert space $\Hil$, a map $X\colon V_L\to\UB\Hil$ is an \emph{operator solution} of $L$ on
$\Hil$ if $X(v)^m=1$ for every $v\in V_L$ and every constraint of $\cn{cons}_L$ holds for
$(X,\omU m\Hil)$. The list $L$ \emph{has an operator solution} if it has one on some nonzero complex
Hilbert space, and \emph{has a finite-dimensional operator solution} if it has one on some nonzero
finite-dimensional complex Hilbert space. With the bijection $e_V\colon\nset{|V_L|}\to V_L$ fixed
with $V_L$, the \emph{dense form} of $L$ is $\dA L\in\Z^{k\times|V_L|}$ and $\db L\in\Z^k$,
\[
(\dA L)_{ij}=\coeff(c_i)(e_V(j)),\qquad(\db L)_i=\rhs(c_i).
\]
\end{definition}

\section{The construction}\label{sec:construction}

This section defines the objects of the construction: the subsets of $\nset p$ with the matrices
indexed by them and the template rows built from them, the linear system $\Red pPw$ over $\Zm p$
assigned to a finite presentation $P$ and a word $w$, the rewriting of a linear system into a list of
constraints with at most three terms, and the presentation of the Baumslag--Solitar group
$\bs(2,3)$ with the word used in \cref{thm:separating}.

\subsection{Subsets, arrows and triangles}

\begin{definition}\label{def:cube}
Let $p\in\N$. We write $\Co_p$ for the set of subsets of $\nset p$ and, for $k\in\N$,
$\ok k=\{i\in\nset p: i<k\}\in\Co_p$. An \emph{arrow} is a pair $e=(e_1,e_2)\in\Co_p\times\Co_p$
with $|e_2|=|e_1|+1$; no containment $e_1\subseteq e_2$ is required, and $\Arr_p$ is the set of
arrows. Two pairs $e=(e_1,e_2)$ and $e'=(e'_1,e'_2)$ in $\Co_p\times\Co_p$ \emph{touch} if $e_2=e'_1$
or $e_1=e'_2$. We write $\CmIdx_p$ for the set of ordered pairs $(e,e')\in\Arr_p\times\Arr_p$ with
$e\ne e'$ such that $e$ and $e'$ do not touch. A \emph{triangle} is a triple
$t=(a,b,d)\in\Co_p^3$ with $|b|=|a|+1$, $|d|=|b|+1$ and $b\ne\ok{|a|+1}$, and $\Tri_p$ is the set of
triangles. For a triangle $t=(a,b,d)$ with $o=\ok{|a|+1}$ we write
\[
t^{ao}=(a,o),\qquad t^{ab}=(a,b),\qquad t^{od}=(o,d),\qquad t^{bd}=(b,d);
\]
these are arrows by \cref{lem:cube-card}. For $j\in\nset p$ the \emph{path arrow} is
$\pathArr_j=(\ok j,\ok{j+1})\in\Arr_p$.
\end{definition}

\begin{lemma}\label{lem:cube-card}
Let $p\in\N$. Then $|a|\le p$ for every $a\in\Co_p$, and $|\ok k|=k$ for every $k\le p$. In
particular, for every triangle $t=(a,b,d)$ one has $|\ok{|a|+1}|=|a|+1$.
\end{lemma}

\begin{proof}
A subset of $\nset p$ has at most $p$ elements, and for $k\le p$ the set $\ok k$ is
$\{0,1,\dots,k-1\}$, which has $k$ elements. For a triangle $t=(a,b,d)$ we have
$|a|+1=|b|\le p$, so the second claim applies to $k=|a|+1$.
\end{proof}

\begin{definition}\label{def:cube-matrices}
Let $p\in\N$. The following matrices have rows and columns indexed by $\Co_p$ and entries in
$\Zm p$. For $i\in\nset p$ and $R,S\in\Co_p$,
\[
(X_i)_{R,S}=\ind{i\in S\text{ and }R=S\setminus\{i\}},\qquad
\Theta_{R,S}=\begin{cases}(-1)^{|S|-1}&\text{if }|R|=|S|,\ |S|\ge1\text{ and }0\in S,\\
0&\text{otherwise,}\end{cases}
\]
and $C=1-2\Theta$. For $f\in\{\cn{false},\cn{true}\}$ and $i\in\nset p$ let $M_{\cn{false},i}=X_i$ and
$M_{\cn{true},i}=CX_iC$.
\end{definition}

\begin{definition}\label{def:cube-lists}
Let $p\in\N$. The list $\coList_p$ consists of the subsets $S$ of $\nset p$, each once, in increasing order of
$\sum_{i\in S}2^i$. The list $\arrList_p$ is obtained from the list of
all pairs $(a,b)$ with $a$ running through
$\coList_p$ and, for each $a$, $b$ running through $\coList_p$, keeping the pairs with
$|b|=|a|+1$ and then keeping only the last occurrence of every arrow. Let
$\eta_p\in\Zm p$ be the residue of the natural number $\lfloor(p+1)/2\rfloor$.
\end{definition}

\subsection{The template rows}

\begin{definition}\label{def:template}
Let $p\in\N$. The set $\TV_p$ of \emph{template variables} consists of the symbols
\[
\cn{arr}(e),\ \cn{cm}(e,e'),\ \cn{rr}(t),\ \cn{ss}(t),\ \cn{tt}(t),\ \cn{bk}(f,i,k),\
\cn{cb}(f,i),\ \cn{fm}(f),\ \cn z
\]
for $e\in\Arr_p$, $(e,e')\in\CmIdx_p$, $t\in\Tri_p$, $f\in\{\cn{false},\cn{true}\}$ and
$i,k\in\nset p$. The set $\TR_p$ of \emph{template rows} consists of the same symbols except
$\cn{arr}(e)$. Each template row $\rho$ has the following list $\row(\rho)$ of pairs in
$\TV_p\times\Zm p$, where $M=M_{f,i}$ in the row $\cn{bk}(f,i,k)$:
\begin{align*}
\row(\cn{cm}(e,e'))&=\lst{(\cn{arr}(e),1),(\cn{arr}(e'),1),(\cn{cm}(e,e'),-1)},\\
\row(\cn{rr}(t))&=\lst{(\cn{arr}(t^{ao}),1),(\cn{arr}(t^{ab}),1),(\cn{rr}(t),-1)},\\
\row(\cn{ss}(t))&=\lst{(\cn{arr}(t^{od}),1),(\cn{arr}(t^{bd}),-1),(\cn{ss}(t),-1)},\\
\row(\cn{tt}(t))&=\lst{(\cn{rr}(t),1),(\cn{ss}(t),1),(\cn{tt}(t),-1)},\\
\row(\cn{bk}(f,i,k))&=\lst{(\cn{arr}(e),M_{e_1,e_2})}_{e}\,\lst{(\cn{bk}(f,i,k),-1)},\\
\row(\cn{cb}(f,i))&=\lst{(\cn{bk}(f,i,0),1),\dots,(\cn{bk}(f,i,p-1),1),(\cn{cb}(f,i),-1)},\\
\row(\cn{fm}(f))&=\lst{(\cn{cb}(f,0),1),\dots,(\cn{cb}(f,p-1),1),(\cn{fm}(f),-1)},\\
\row(\cn z)&=\lst{(\cn{fm}(\cn{false}),\eta_p),(\cn{fm}(\cn{true}),-\eta_p),(\cn z,-1)}.
\end{align*}
In the row $\cn{bk}(f,i,k)$ the arrows $e$ run through the arrows of the list $\arrList_p$ with
$|e_1|=k$ and $M_{e_1,e_2}\ne0$, in the order of $\arrList_p$. Template rows have no right-hand side of
their own; the rows $\cn{tpl}(\iota,\rho)$ built from them in \cref{def:grow} have right-hand side $0$.
\end{definition}

\subsection{The reduction}

Throughout this subsection $P$ is a finite presentation with $n$ generators and $w$ is a word over
$n$ letters.

\begin{definition}\label{def:prefixes}
The set of \emph{letters} is $\Letter_P=\nset n\times\{\cn{true},\cn{false}\}$; a letter is a word of
length one. The list $\relWords_P$ consists of the relators $\cn{rels}_P$ followed by the words
\[
\lst{(i,\cn{true}),(i,\cn{false})},\ \lst{(i,\cn{false}),(i,\cn{true})}\qquad(i=0,1,\dots,n-1),
\]
in this order. The set $\Pref_P(w)$ of \emph{prefixes} consists of the prefixes of the words of
$\relWords_P$ and of $w$, including the empty word and the words themselves. We write
$\NPref_P(w)$ for the set of nonempty prefixes and $\RelIdx_P(w)$ for the set of prefixes that are
nonempty words of the list $\relWords_P$. For a nonempty word $d$, $\lastl d$ is its last letter; for a word
$d$, $\dropl d$ is $d$ with the last letter removed if $d$ is nonempty and the empty word if $d$ is
empty. Finally $\outPref(\cn{true})=w$ and
$\outPref(\cn{false})$ is the empty word.
\end{definition}

\begin{lemma}\label{lem:prefixes}
A word $u$ lies in $\Pref_P(w)$ if and only if it is a prefix of a word of $\relWords_P$ or of $w$.
The empty word, the word $w$, every letter $l\in\Letter_P$ and every word of $\relWords_P$ lie in
$\Pref_P(w)$, and $\dropl d\in\Pref_P(w)$ for every $d\in\Pref_P(w)$.
\end{lemma}

\begin{proof}
The first claim is the definition. The empty word is a prefix of every word, and $w$ and every word
of $\relWords_P$ are prefixes of themselves. A letter $(i,\varepsilon)$ is a prefix of the word
$\lst{(i,\varepsilon),(i,\bar\varepsilon)}$ of $\relWords_P$, where $\bar\varepsilon$ is the other
element of $\{\cn{true},\cn{false}\}$. If $d$ is a prefix of a word $u$, then $\dropl d$ is a prefix
of $d$ and hence of $u$.
\end{proof}

\begin{definition}\label{def:indices}
Let $p\in\N$. The set of \emph{lamps} is $\Lamp=\{0,1\}\times\{0,1\}\times\Pref_P(w)$, and
$\LampPair$ is the set of ordered pairs of distinct lamps. The set of \emph{control indices} is
$\CtlIdx=\Letter_P\times\nset4\times\nset{p-1}$. The two \emph{sides} are $\cn L$ and $\cn R$. The
set $\CInst$ of \emph{control instances} consists of the symbols $\cn{left}(l,k)$ with
$l\in\Letter_P$, $k\in\nset4$, and $\cn{right}(d,k)$ with $d\in\NPref_P(w)$, $k\in\nset4$. The set
$\Inst$ of \emph{instances} consists of the symbols $\cn{ctl}(\iota)$ with $\iota\in\CInst$ and
$\cn{out}(\beta)$ with $\beta\in\{\cn{true},\cn{false}\}$.
\end{definition}

\begin{definition}\label{def:cinst}
For a control instance $\iota$ the side, the letter, the index, the source and the target are
\begin{align*}
&\side\cn{left}(l,k)=\cn L,&&\letter\cn{left}(l,k)=l,&&\idx\cn{left}(l,k)=k,\\
&\src\cn{left}(l,k)=\lst{},&&\tgt\cn{left}(l,k)=l,\\
&\side\cn{right}(d,k)=\cn R,&&\letter\cn{right}(d,k)=\lastl d,&&\idx\cn{right}(d,k)=k,\\
&\src\cn{right}(d,k)=\dropl d,&&\tgt\cn{right}(d,k)=d.
\end{align*}
For a side $s$ and $x\in\Pref_P(w)$ let $\vLamp(\cn L,x)=(1,0,x)$ and $\vLamp(\cn R,x)=(0,1,x)$. With
$s=\side\iota$, $a=\src\iota$ and $b=\tgt\iota$, the fixed lamp $\fixed\iota\in\Lamp$, the incoming
lamp $\incoming\iota\in\Lamp$ and the sign $\sign\iota\in\Z$ are given by the table
\begin{center}
\begin{tabular}{cccc}
\toprule
$\idx\iota$ & $\fixed\iota$ & $\incoming\iota$ & $\sign\iota$\\
\midrule
$0$ & $(0,0,a)$ & $\vLamp(s,a)$ & $-1$\\
$1$ & $\vLamp(s,a)$ & $(0,0,a)$ & $1$\\
$2$ & $(0,0,b)$ & $\vLamp(s,a)$ & $1$\\
$3$ & $\vLamp(s,a)$ & $(0,0,b)$ & $-1$\\
\bottomrule
\end{tabular}
\end{center}
and $\sgn\iota=\sign\iota$ if $\side\iota=\cn L$, $\sgn\iota=-\sign\iota$ if $\side\iota=\cn R$.
\end{definition}

\begin{definition}\label{def:gvar}
Let $p\in\N$. The set $\GVar=\GVar_p(P,w)$ of variables of the reduction consists of the symbols
\[
\cn{lamp}(x),\ \cn{lc}(x,y),\ \cn{ctl}(s,c),\ \cn{fx}(\iota,i),\ \cn{lr}(c,c'),\ \cn{end}(i'),\
\cn{out}(\beta),\ \cn{priv}(\iota,v)
\]
for $x\in\Lamp$, $(x,y)\in\LampPair$, sides $s$, $c,c'\in\CtlIdx$, $\iota\in\CInst$,
$i\in\nset{p-1}$, $i'\in\nset p$, $\beta\in\{\cn{true},\cn{false}\}$; in $\cn{priv}(\iota,v)$,
$\iota\in\Inst$ is an instance and $v\in\TV_p$.
\end{definition}

\begin{definition}\label{def:letters}
Let $p\in\N$. For a control instance $\iota$ with $l=\letter\iota$ and $k=\idx\iota$, the letters
$\letters\iota\colon\nset p\to\GVar$ are given, for $t\in\nset p$, by
\begin{align*}
\text{if }\side\iota=\cn L:&\quad\letters\iota(t)=\cn{ctl}(\cn L,(l,k,t))\ \ (t<p-1),
\qquad\letters\iota(t)=\cn{lamp}(\incoming\iota)\ \ (t=p-1);\\
\text{if }\side\iota=\cn R:&\quad\letters\iota(0)=\cn{lamp}(\incoming\iota),
\qquad\letters\iota(t)=\cn{ctl}(\cn R,(l,k,t-1))\ \ (t\ge1).
\end{align*}
The letters of an instance $\iota\in\Inst$ are $\letters\iota=\letters{\iota'}$ if
$\iota=\cn{ctl}(\iota')$, and for $\iota=\cn{out}(\beta)$ the map
$\letters{\cn{out}(\beta)}\colon\nset p\to\GVar$ is given, for $t\in\nset p$, by
\[
\letters{\cn{out}(\beta)}(t)=\begin{cases}\cn{end}(0)&\text{if }t=0,\\
\cn{lamp}(0,0,\outPref(\beta))&\text{if }t=1,\\
\cn{end}(t-1)&\text{if }t\ge2.\end{cases}
\]
For $p=0$ all these maps are the empty map.
For an instance $\iota\in\Inst$ the \emph{glueing map} $\glue\iota\colon\TV_p\to\GVar$ is
\[
\glue\iota(\cn{arr}(e))=\begin{cases}\letters\iota(|e_1|)&\text{if }e_1=\ok{|e_1|}\text{ and }
e_2=\ok{|e_2|},\\ \cn{priv}(\iota,\cn{arr}(e))&\text{otherwise,}\end{cases}
\qquad \glue\iota(v)=\cn{priv}(\iota,v)\ \text{ for the other }v\in\TV_p;
\]
here $|e_1|=|e_2|-1<p$ by \cref{lem:cube-card}.
\end{definition}

\begin{definition}\label{def:grow}
Let $p\in\N$. The set $\GRow=\GRow_p(P,w)$ of rows of the reduction consists of the symbols
\[
\cn{lc}(x,y),\ \cn{rel}(r),\ \cn{fx}(\iota,i),\ \cn{lr}(c,c'),\ \cn{tpl}(\iota,\rho),\
\cn{output}(\iota),\ \cn{readout}
\]
for $(x,y)\in\LampPair$, $r\in\RelIdx_P(w)$, $\iota\in\CInst$, $i\in\nset{p-1}$,
$c,c'\in\CtlIdx$, and for $\cn{tpl}(\iota,\rho)$ and $\cn{output}(\iota)$ an instance
$\iota\in\Inst$ and $\rho\in\TR_p$. Their lists of pairs in $\GVar\times\Zm p$
are
\begin{align*}
\cn{lc}(x,y)&:\ \lst{(\cn{lamp}(x),1),(\cn{lamp}(y),1),(\cn{lc}(x,y),-1)},\\
\cn{rel}(r)&:\ \lst{(\cn{lamp}(0,0,r),1),(\cn{lamp}(0,0,\lst{}),-1)},\\
\cn{fx}(\iota,i)&:\ \lst{(\cn{ctl}(\side\iota,(\letter\iota,\idx\iota,i)),1),
(\cn{lamp}(\fixed\iota),1),(\cn{fx}(\iota,i),-1)},\\
\cn{lr}(c,c')&:\ \lst{(\cn{ctl}(\cn L,c),1),(\cn{ctl}(\cn R,c'),1),(\cn{lr}(c,c'),-1)},\\
\cn{tpl}(\iota,\rho)&:\ \lst{(\glue\iota(v),a):(v,a)\in\row(\rho)},\\
\cn{output}(\cn{ctl}(\iota))&:\ \lst{(\cn{priv}(\cn{ctl}(\iota),\cn z),1),
(\cn{lamp}(\fixed\iota),-\sgn\iota)},\\
\cn{output}(\cn{out}(\beta))&:\ \lst{(\cn{priv}(\cn{out}(\beta),\cn z),1),(\cn{out}(\beta),-1)},\\
\cn{readout}&:\ \lst{(\cn{out}(\cn{true}),1),(\cn{out}(\cn{false}),-1)},
\end{align*}
where $-\sgn\iota\in\Z$ is read in $\Zm p$ and $\lst{(\glue\iota(v),a):(v,a)\in\row(\rho)}$ is
the list $\row(\rho)$ with every variable $v$ replaced by $\glue\iota(v)$. The right-hand side of
$\cn{readout}$ is $1$, and the right-hand side of every other row is $0$.
\end{definition}

\begin{definition}\label{def:reduce}
For $p\in\N$, a finite presentation $P$ and a word $w$ over $n_P$ letters, $\Red pPw$ is the linear
system $\cn{ofRaw}(\GVar,\GRow,\ell,c)$ over $\Zm p$ of \cref{def:normrow}, where $\ell_\varrho$ is
the list of the row $\varrho\in\GRow$ in \cref{def:grow} and $c(\varrho)$ its right-hand side.
\end{definition}

\subsection{Rewriting into constraints with three terms}

Throughout this subsection $S$ is a linear system over $\Zm q$.

\begin{definition}\label{def:expand}
For a row $r$ of $S$ the \emph{expansion} $\expand_S(r)$ is the list obtained from $\row_S(r)$ by
replacing every pair $(v,a)$ by $\val a$ copies of $v$; we write
$\expand_S(r)=\lst{e_{r,0},\dots,e_{r,L_r-1}}$ and $\row_S(r)=\lst{(v_{r,0},a_{r,0}),\dots}$. The set
$\LVar S$ consists of the symbols
\[
\cn{base}(v),\ \cn o,\ \cn{pr}(r,i,i'),\ \cn{sm}(r,i''),\ \cn{ng}(r,i''),\ \cn{sm}'(v,i'''),\
\cn{ng}'(v,i''')
\]
for $v\in V_S$, rows $r$, distinct positions $i,i'\in\nset{|\row_S(r)|}$, $i''\in\nset{L_r}$ and
$i'''\in\nset q$. For a row $r$, a variable $v$ and $i\in\N$ let
\[
\sig ri=\begin{cases}\cn{sm}(r,i-1)&\text{if }0<i\le L_r,\\ \cn o&\text{otherwise,}\end{cases}\qquad
\sigv vi=\begin{cases}\cn{sm}'(v,i-1)&\text{if }0<i\le q,\\ \cn o&\text{otherwise.}\end{cases}
\]
\end{definition}

\begin{definition}\label{def:rowcons}
Let $m\in\N$. For a row $r$ of $S$ let $c_r\in\Zm m$ be the residue of the natural number
$\lfloor m/q\rfloor\cdot\val\rhs_S(r)$, where $\lfloor m/0\rfloor=0$. The list $\cn{rowCons}_m(r)$ consists of
\begin{enumerate}[label=(\roman*)]
\item the constraints $\ctri{\cn{base}(v_{r,i})}{\cn{base}(v_{r,i'})}{\cn{pr}(r,i,i')}0$ for the
ordered pairs $(i,i')$ of distinct positions of $\row_S(r)$, in the order of a fixed enumeration of
the finite set of these pairs;
\item then, for $i=0,1,\dots,L_r-1$, the two constraints
$\ctri{\sig ri}{\cn{base}(e_{r,i})}{\cn{ng}(r,i)}0$ and $\ctri{\cn{ng}(r,i)}{\cn{sm}(r,i)}{\cn o}0$;
\item finally the constraint $\ctri{\sig r{L_r}}{\cn o}{\cn o}{c_r}$.
\end{enumerate}
For $v\in V_S$ the list $\cn{varCons}_m(v)$ consists, for $i=0,1,\dots,q-1$, of the two constraints
$\ctri{\sigv vi}{\cn{base}(v)}{\cn{ng}'(v,i)}0$ and $\ctri{\cn{ng}'(v,i)}{\cn{sm}'(v,i)}{\cn o}0$,
followed by the constraint $\ctri{\sigv vq}{\cn o}{\cn o}0$.
\end{definition}

\begin{definition}\label{def:linof}
Let $m\in\N$. The list of constraints $\LinOf mS$ modulo $m$ has the variables $\LVar S$ and the
constraints
\[
\czero{\cn o}\ \text{ followed by }\ \cn{rowCons}_m(r)\ \text{for all rows }r\
\text{ followed by }\ \cn{varCons}_m(v)\ \text{for all }v\in V_S,
\]
where the rows and the variables are taken in the order of fixed enumerations of the finite sets
$R_S$ and $V_S$. For $m\in\N$, a finite presentation $P$ and a word $w$ over $n_P$ letters,
\[
\Lin mPw=\LinOf m{\Red{\minfac m}Pw},
\]
where $\minfac m$ is the least prime factor of $m$ for $m\ge2$, $\minfac0=2$ and $\minfac1=1$.
\end{definition}

\subsection{The Baumslag--Solitar group}

\begin{definition}\label{def:bs}
The finite presentation $\bs$ has two generators $a=x_0$ and $t=x_1$ and the single relator
$taat^{-1}a^{-1}a^{-1}a^{-1}$; its group $\Grp(\bs)$ is the Baumslag--Solitar group
$\bs(2,3)=\langle a,t\mid ta^2t^{-1}=a^3\rangle$. The word $\bsw$ is $tat^{-1}ata^{-1}t^{-1}a^{-1}$;
by the convention for commutators, $[\bsw]=[tat^{-1},a]$ in $F_2$.
\end{definition}

\section{Commutator calculus and elementary matrices}\label{sec:comm}

This section collects identities between commutators in an arbitrary group and the calculus of
elementary matrices over an arbitrary ring. The commutator identities are used in
\cref{sec:steinberg} to derive the Steinberg relations of the cube from commutation relations, and
in \cref{sec:template,sec:soundness} to evaluate nested commutators of variables of a solution. The
elementary matrices are the images of the generators in the matrix models of
\cref{sec:steinberg,sec:cube,sec:template,sec:completeness}, and \cref{lem:path} is the identity
that makes a nested commutator along a path of indices an elementary matrix.

\subsection{Commutators}

Let $G$ be a group. The \emph{right-nested commutator} of a list of elements of $G$ is defined by
$\rn\lst{}=1$, $\rn\lst g=g$ and
\[
\rn\lst{g,h,g_1,\dots,g_k}=[g,\rn\lst{h,g_1,\dots,g_k}]
\]
for $g,h,g_1,\dots,g_k\in G$. Thus $\rn\lst{g_1,\dots,g_k}=[g_1,[g_2,\dots[g_{k-1},g_k]\dots]]$ for
$k\ge2$.

\begin{lemma}\label{lem:basic}
Let $G$ and $H$ be groups.
\begin{enumerate}[label=(\alph*)]
\item For all $g,h\in G$, $ghg^{-1}=[g,h]\,h$.
\item For all $x,g,h\in G$ with $x\cm g$ and $x\cm h$, one has $x\cm[g,h]$.
\item For $x\in G$ and a list $\gamma$ of elements of $G$ such that $x\cm g$ for every entry $g$
of $\gamma$, one has $x\cm\rn\gamma$.
\item For every homomorphism $f\colon G\to H$ and every list $\lst{g_1,\dots,g_k}$ of elements of
$G$, $f(\rn\lst{g_1,\dots,g_k})=\rn\lst{f(g_1),\dots,f(g_k)}$.
\item Let $\alpha,\beta\in G$ with $[\alpha,\beta]\cm\alpha$. Then
$\alpha^i\beta(\alpha^i)^{-1}=[\alpha,\beta]^i\beta$ for every $i\in\N$. If moreover $n\in\N$ and
$\alpha^n=1$, then $[\alpha,\beta]^n=1$.
\item For all $a,b,k\in G$ with $k\cm a$ and $k\cm b$,
$abka^{-1}b^{-1}=[a,b]\,k$.
\item For $g\in G$ and a nonempty list $\gamma$ of elements of $G$, writing $g\gamma$ for the list
with first entry $g$ followed by $\gamma$, one has $\rn(g\gamma)=[g,\rn\gamma]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $[g,h]h=ghg^{-1}h^{-1}h=ghg^{-1}$.

(b) $[g,h]=ghg^{-1}h^{-1}$ is a product of elements commuting with $x$, since $x\cm g$ implies
$x\cm g^{-1}$, and likewise for $h$.

(c) Induction on $\gamma$ along the three cases of the definition. For $\gamma=\lst{}$,
$\rn\gamma=1$ commutes with $x$. For $\gamma=\lst g$, $\rn\gamma=g$ and $x\cm g$ by hypothesis. For
$\gamma=\lst{g,h,g_1,\dots,g_k}$, $\rn\gamma=[g,\rn\lst{h,g_1,\dots,g_k}]$; by induction
$x\cm\rn\lst{h,g_1,\dots,g_k}$, and $x\cm g$, so (b) gives $x\cm\rn\gamma$.

(d) The same induction, using $f(1)=1$ and $f([a,b])=[f(a),f(b)]$ for $a,b\in G$.

(e) Induction on $i$; for $i=0$ both sides equal $\beta$. Since $[\alpha,\beta]$ commutes with
$\alpha$, so does $[\alpha,\beta]^i$, hence $\alpha[\alpha,\beta]^i\alpha^{-1}=[\alpha,\beta]^i$.
Using the induction hypothesis and (a),
\[
\alpha^{i+1}\beta(\alpha^{i+1})^{-1}
=\alpha\bigl(\alpha^i\beta(\alpha^i)^{-1}\bigr)\alpha^{-1}
=\bigl(\alpha[\alpha,\beta]^i\alpha^{-1}\bigr)\bigl(\alpha\beta\alpha^{-1}\bigr)
=[\alpha,\beta]^i\,[\alpha,\beta]\beta
=[\alpha,\beta]^{i+1}\beta .
\]
If $\alpha^n=1$, the identity for $i=n$ reads $\beta=[\alpha,\beta]^n\beta$, so
$[\alpha,\beta]^n=1$.

(f) From $k\cm a$ and $k\cm b$ we get $k\cm a^{-1}b^{-1}$, so
$abka^{-1}b^{-1}=ab\,a^{-1}b^{-1}k=[a,b]\,k$.

(g) Write $\gamma=\lst{h,g_1,\dots,g_k}$; then $\rn(g\gamma)=[g,\rn\gamma]$ is the third case of the
definition.
\end{proof}

\begin{lemma}\label{lem:zero-product}
Let $\alpha,\alpha',\beta,\beta'$ be elements of a group with $\alpha\cm\alpha'$, $\beta\cm\beta'$,
$\alpha\cm\beta'$, $\alpha'\cm\beta$ and $\alpha\alpha'\cm\beta\beta'^{-1}$. Then
$[\alpha',\beta']=[\alpha,\beta]$, and $[\alpha,\beta]$ commutes with each of $\alpha$, $\beta$,
$\alpha'$ and $\beta'$.
\end{lemma}

\begin{proof}
Put $K=\alpha'\beta'^{-1}\alpha'^{-1}\beta'$. Each factor of $K$ commutes with $\alpha$, by
$\alpha\cm\alpha'$ and $\alpha\cm\beta'$, so $K\cm\alpha$; each factor of $K$ commutes with $\beta$,
by $\alpha'\cm\beta$ and $\beta\cm\beta'$, so $K\cm\beta$. By \cref{lem:basic}(f),
$\alpha\beta K\alpha^{-1}\beta^{-1}=[\alpha,\beta]K$. On the other hand, using
$\beta\alpha'=\alpha'\beta$ and $\beta'\alpha^{-1}=\alpha^{-1}\beta'$,
\[
\alpha\beta K\alpha^{-1}\beta^{-1}
=\alpha(\beta\alpha')\beta'^{-1}\alpha'^{-1}(\beta'\alpha^{-1})\beta^{-1}
=\alpha\alpha'\beta\beta'^{-1}\alpha'^{-1}\alpha^{-1}\beta'\beta^{-1}
=[\alpha\alpha',\beta\beta'^{-1}],
\]
which is $1$ by the last hypothesis. Hence $[\alpha,\beta]K=1$, that is,
$[\alpha,\beta]=K^{-1}$, and $[\alpha,\beta]$ commutes with $\alpha$ and $\beta$ because $K$ does.
Since $\alpha'$ commutes with $\alpha$ and $\beta$, \cref{lem:basic}(b) gives
$[\alpha,\beta]\cm\alpha'$; since $\beta'$ commutes with $\alpha$ and $\beta$, it gives
$[\alpha,\beta]\cm\beta'$. Finally $K^{-1}=\beta'^{-1}\alpha'\beta'\alpha'^{-1}$, so
\[
[\alpha',\beta']=\alpha'\beta'\alpha'^{-1}\beta'^{-1}=\beta'K^{-1}\beta'^{-1}
=\beta'[\alpha,\beta]\beta'^{-1}=[\alpha,\beta],
\]
the last step by $[\alpha,\beta]\cm\beta'$.
\end{proof}

\begin{lemma}\label{lem:rotation}
Let $A,B,C$ be elements of a group with $A\cm C$, $[A,B]\cm[B,C]$ and $[B,C]\cm C$. Then
$[A,[B,C]]=[[A,B],C]$.
\end{lemma}

\begin{proof}
Put $D=[A,B]$ and $E=[B,C]$. By \cref{lem:basic}(a), $ABA^{-1}=DB$ and $BCB^{-1}=EC$, and
$ACA^{-1}=C$ since $A\cm C$. As $E\cm D$ and $E\cm C$, \cref{lem:basic}(b) gives $E\cm[D,C]$.
Conjugation by $A$ is an automorphism, so
\[
AEA^{-1}=[ABA^{-1},ACA^{-1}]=[DB,C]=D(BCB^{-1})D^{-1}C^{-1}=DECD^{-1}C^{-1}
=EDCD^{-1}C^{-1}=E\,[D,C],
\]
using $DE=ED$. Hence $[A,E]=AEA^{-1}E^{-1}=E[D,C]E^{-1}=[D,C]$, since $E\cm[D,C]$.
\end{proof}

\subsection{Elementary matrices}

Let $D$ be a finite set and $K$ a ring. For $i,j\in D$ and $u\in K$ let $E_{ij}(u)$ be the
$D\times D$ matrix with entry $u$ at $(i,j)$ and $0$ elsewhere, and let $\GL_D(K)$ be the group of
invertible $D\times D$ matrices over $K$; for $d\in\N$ we write $\GL_d(K)=\GL_{\nset d}(K)$. For
$i\ne j$ the matrix $1+E_{ij}(u)$ is invertible with inverse $1+E_{ij}(-u)$ by
\cref{lem:elementary}(a) below, and we define the \emph{elementary matrix}
\[
x_{ij}(u)=\begin{cases}1+E_{ij}(u)\in\GL_D(K)&\text{if }i\ne j,\\ 1\in\GL_D(K)&\text{if }i=j.\end{cases}
\]
For $i,j,k,l\in D$ and $u,v\in K$ we use the products of matrix units
$E_{ij}(u)E_{kl}(v)=0$ if $j\ne k$ and $E_{ij}(u)E_{jl}(v)=E_{il}(uv)$.

\begin{lemma}\label{lem:elementary}
Let $D$ be a finite set, $K$ a ring, $i,j,k,l\in D$ and $u,v\in K$.
\begin{enumerate}[label=(\alph*)]
\item If $i\ne j$, then $E_{ij}(u)E_{ij}(v)=0$ and $(1+E_{ij}(u))(1+E_{ij}(v))=1+E_{ij}(u+v)$. For
all $i,j$, $1+E_{ij}(0)=1$ and $x_{ij}(0)=1$. If $i\ne j$, then the matrix of $x_{ij}(u)$ is
$1+E_{ij}(u)$, and
\[
x_{ij}(u)x_{ij}(v)=x_{ij}(u+v),\qquad x_{ij}(u)^{-1}=x_{ij}(-u),\qquad x_{ij}(u)^n=x_{ij}(nu)
\]
for every $n\in\N$ and also for every $n\in\Z$.
\item If $j\ne k$ and $l\ne i$, then $(1+E_{ij}(u))(1+E_{kl}(v))=(1+E_{kl}(v))(1+E_{ij}(u))$ and
$x_{ij}(u)\cm x_{kl}(v)$.
\item If $i\ne j$, $j\ne k$ and $i\ne k$, then $[x_{ij}(u),x_{jk}(v)]=x_{ik}(uv)$.
\item Let $R$ be a ring. If $a,b\in R$ satisfy $a^2=0$, $b^2=0$ and $ba=0$, then
$(1+a)(1+b)(1+(-a))(1+(-b))=1+ab$. If $X,Y\in R$ satisfy $XY=0$ and $YX=0$, then
$(1+X)(1+Y)=(1+Y)(1+X)$. If $x_1,x_2,y_1,y_2\in R$ satisfy $x_1x_2=0$, $y_1y_2=0$,
$(x_1+x_2)(y_1+y_2)=0$ and $(y_1+y_2)(x_1+x_2)=0$, then $(1+x_1)(1+x_2)$ and $(1+y_1)(1+y_2)$
commute.
\item If $i',j'\in D$ and $u'\in K$ satisfy $i=i'$, $j=j'$ and $u=u'$, then $x_{ij}(u)=x_{i'j'}(u')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $E_{ij}(u)E_{ij}(v)=0$ because $j\ne i$. Expanding,
$(1+E_{ij}(u))(1+E_{ij}(v))=1+E_{ij}(u)+E_{ij}(v)+0=1+E_{ij}(u+v)$, and $E_{ij}(0)=0$. In
particular $1+E_{ij}(u)$ and $1+E_{ij}(-u)$ are mutually inverse, so $x_{ij}(u)$ is well defined,
and for $i\ne j$ its matrix is $1+E_{ij}(u)$ by definition. The identity
$x_{ij}(u)x_{ij}(v)=x_{ij}(u+v)$ for $i\ne j$ follows by comparing matrices. If $i=j$ then
$x_{ij}(0)=1$ by definition, and if $i\ne j$ its matrix is $1+E_{ij}(0)=1$. The product formula and
$x_{ij}(0)=1$ give $x_{ij}(u)x_{ij}(-u)=1$, so $x_{ij}(u)^{-1}=x_{ij}(-u)$. For $n\in\N$, induction
on $n$ gives $x_{ij}(u)^n=x_{ij}(nu)$, with $x_{ij}(u)^0=1=x_{ij}(0)$ and
$x_{ij}(u)^{n+1}=x_{ij}(nu)x_{ij}(u)=x_{ij}((n+1)u)$. For $n=-(s+1)$ with $s\in\N$,
$x_{ij}(u)^n=(x_{ij}(u)^{s+1})^{-1}=x_{ij}((s+1)u)^{-1}=x_{ij}(-(s+1)u)=x_{ij}(nu)$.

(b) Expanding, $(1+E_{ij}(u))(1+E_{kl}(v))=1+E_{ij}(u)+E_{kl}(v)$ since
$E_{ij}(u)E_{kl}(v)=0$ by $j\ne k$, and $(1+E_{kl}(v))(1+E_{ij}(u))=1+E_{kl}(v)+E_{ij}(u)$ since
$E_{kl}(v)E_{ij}(u)=0$ by $l\ne i$. If $i=j$ then $x_{ij}(u)=1$, and if $k=l$ then $x_{kl}(v)=1$; in
both cases the two elements commute. Otherwise $i\ne j$ and $k\ne l$, the matrices of $x_{ij}(u)$
and $x_{kl}(v)$ are $1+E_{ij}(u)$ and $1+E_{kl}(v)$, and they commute by the first claim.

(d) Since $ba=0$ and $a^2=b^2=0$, also $aba=0$ and $ab^2=0$. Expanding
$(1+a+b+ab)(1-a-b+ab)$ term by term, the product of $1$ with the second factor is $1-a-b+ab$, of $a$
with it is $a-ab$ (the terms $a^2$, $a^2b$ vanish), of $b$ with it is $b$ (the terms $ba$, $b^2$,
$bab$ vanish), and of $ab$ with it is $ab$ (the terms $aba$, $ab^2$, $abab$ vanish). The sum is
$1+ab$. For the second claim, $(1+X)(1+Y)=1+X+Y=(1+Y)(1+X)$ by $XY=0=YX$. For the third,
$(1+x_1)(1+x_2)=1+(x_1+x_2)$ and $(1+y_1)(1+y_2)=1+(y_1+y_2)$ by $x_1x_2=0=y_1y_2$, and the second
claim applies to $X=x_1+x_2$ and $Y=y_1+y_2$.

(c) By (a), $x_{ij}(u)^{-1}=x_{ij}(-u)$ and $x_{jk}(v)^{-1}=x_{jk}(-v)$, so the matrix of the
commutator is $(1+a)(1+b)(1+(-a))(1+(-b))$ with $a=E_{ij}(u)$ and $b=E_{jk}(v)$, where
$E_{ij}(-u)=-a$ and $E_{jk}(-v)=-b$. Here $a^2=0$ and $b^2=0$ by (a), and $ba=E_{jk}(v)E_{ij}(u)=0$
because $k\ne i$. By (d) the matrix is $1+ab=1+E_{ik}(uv)$, which is the matrix of $x_{ik}(uv)$
because $i\ne k$.

(e) This is substitution of equals.
\end{proof}

\begin{lemma}\label{lem:path}
Let $D$ be a finite set, $K$ a ring, $r\in\N$, let $\kappa_0,\dots,\kappa_{r+1}\in D$ be pairwise
distinct and $u_0,\dots,u_r\in K$. Then
\[
\rn\lst{x_{\kappa_0\kappa_1}(u_0),x_{\kappa_1\kappa_2}(u_1),\dots,x_{\kappa_r\kappa_{r+1}}(u_r)}
=x_{\kappa_0\kappa_{r+1}}(u_0u_1\cdots u_r).
\]
\end{lemma}

\begin{proof}
Induction on $r$. For $r=0$ both sides are $x_{\kappa_0\kappa_1}(u_0)$. For the step from $r$ to
$r+1$, the induction hypothesis applied to $\kappa_1,\dots,\kappa_{r+2}$ and $u_1,\dots,u_{r+1}$
gives
$\rn\lst{x_{\kappa_1\kappa_2}(u_1),\dots,x_{\kappa_{r+1}\kappa_{r+2}}(u_{r+1})}
=x_{\kappa_1\kappa_{r+2}}(u_1\cdots u_{r+1})$. This list is nonempty, so by
\cref{lem:basic}(g) the left side for $r+1$ is
$[x_{\kappa_0\kappa_1}(u_0),x_{\kappa_1\kappa_{r+2}}(u_1\cdots u_{r+1})]$, which is
$x_{\kappa_0\kappa_{r+2}}(u_0u_1\cdots u_{r+1})$ by \cref{lem:elementary}(c), since
$\kappa_0$, $\kappa_1$ and $\kappa_{r+2}$ are pairwise distinct.
\end{proof}

\section{Solution groups}\label{sec:solgroups}

This section records the universal property of the solution group $\SG S$ of a linear system $S$
(\cref{def:solgroup}), the effect of the normal form of \cref{def:normrow} on rows that are already
normal, and the isomorphism between $\SG S$ and the solution group of the dense form of $S$
(\cref{def:dense,def:intsys}). The universal property is used throughout: in
\cref{sec:operators} to pass between solutions and operator solutions, in
\cref{sec:soundness,sec:completeness,sec:proofs} to map solution groups to other groups, and in
\cref{sec:intform}.
\Cref{lem:normal-rows} identifies the rows of the system $\Red pPw$ in \cref{sec:rows}, and
\cref{lem:dense} transfers the statements about $\SG S$ to the integer form in \cref{sec:proofs}.

Throughout, $S$ is a linear system over $\Zm q$ for some $q\in\N$. The group $\SG S$ is the
quotient of the free group on the set consisting of the symbols $x_v$ ($v\in V_S$) and the symbol
$J$ by the normal subgroup generated by the relators (i) to (iv) of \cref{def:solgroup}.

\begin{lemma}\label{lem:universal}
Let $S$ be a linear system over $\Zm q$.
\begin{enumerate}[label=(\alph*)]
\item Let $H$ be a group and $(X,j)$ a solution of $S$ in $H$. There is a homomorphism
$\varphi_{X,j}\colon\SG S\to H$ with $\varphi_{X,j}(x_v)=X(v)$ for every $v\in V_S$ and
$\varphi_{X,j}(J_S)=j$.
\item The pair $(x,J_S)$, where $x\colon V_S\to\SG S$ is $v\mapsto x_v$, is a solution of $S$ in
$\SG S$.
\item Let $f\colon H\to K$ be a homomorphism of groups. For every $X\colon V_S\to H$ and every row
$r$, $f(\rowprod_X(r))=\rowprod_{f\circ X}(r)$. If $(X,j)$ is a solution of $S$ in $H$, then
$(f\circ X,f(j))$ is a solution of $S$ in $K$. If $f$ is injective, $X\colon V_S\to H$, $j\in H$
and $(f\circ X,f(j))$ is a solution of $S$ in $K$, then $(X,j)$ is a solution of $S$ in $H$.
\item $J_S\ne1$ in $\SG S$ if and only if there are a group $H$ and a solution $(X,j)$ of $S$ in
$H$ with $j\ne1$.
\item $J_S$ survives in a finite quotient if and only if there are a finite group $H$ and a
solution $(X,j)$ of $S$ in $H$ with $j\ne1$.
\item $\SG S$ is finitely generated.
\end{enumerate}
\end{lemma}

\begin{proof}
We prove (c) first. For a homomorphism $f$, $f(\rowprod_X(r))$ is the product over
$(v,a)\in\row_S(r)$ of $f(X(v)^{\val a})=f(X(v))^{\val a}$, which is $\rowprod_{f\circ X}(r)$. Let
$(X,j)$ be a solution in $H$. Then $f(X(v))^q=f(X(v)^q)=1$ and $f(j)^q=1$; homomorphisms preserve
commuting pairs, which gives conditions (ii) and (iii); and
$\rowprod_{f\circ X}(r)=f(\rowprod_X(r))=f(j^{\val\rhs_S(r)})=f(j)^{\val\rhs_S(r)}$. Now let $f$ be
injective and $(f\circ X,f(j))$ a solution. Each of the conditions (i) to (iv) for $(X,j)$ is an
equation $g=g'$ in $H$, namely $X(v)^q=1$, $j^q=1$, $X(v)j=jX(v)$, $X(u)X(v)=X(v)X(u)$ and
$\rowprod_X(r)=j^{\val\rhs_S(r)}$, and $f(g)=f(g')$ is the corresponding condition for
$(f\circ X,f(j))$, using the first claim for the row products. Injectivity of $f$ gives $g=g'$.

(a) Let $F$ be the free group on the symbols $x_v$ ($v\in V_S$) and $J$, and let
$\tilde\varphi\colon F\to H$ be the homomorphism with $x_v\mapsto X(v)$ and $J\mapsto j$. By (c),
$\tilde\varphi$ sends the row product $\prod_{(v,a)\in\row_S(r)}x_v^{\val a}$ formed in $F$ to
$\rowprod_X(r)$. Therefore $\tilde\varphi$ sends the relators of \cref{def:solgroup} to
$X(v)^q$, $j^q$, $[X(v),j]$, $[X(u),X(v)]$ (for $u,v$ in a common row) and
$\rowprod_X(r)(j^{\val\rhs_S(r)})^{-1}$, and each of these is $1$ by the conditions (i) to (iv) of a
solution, a commutator being $1$ exactly when the two elements commute. Hence $\tilde\varphi$
factors through $\SG S$, and the induced homomorphism $\varphi_{X,j}$ has the stated values on the
generators.

(b) Every relator of \cref{def:solgroup} maps to $1$ in $\SG S$, and by (c) the image in $\SG S$ of
the row product $\prod_{(v,a)\in\row_S(r)}x_v^{\val a}$ formed in the free group is
$\rowprod_x(r)$. Hence $x_v^q=1$, $J_S^q=1$, $[x_v,J_S]=1$, $[x_u,x_v]=1$ for $u,v$ in a common row,
and $\rowprod_x(r)(J_S^{\val\rhs_S(r)})^{-1}=1$ in $\SG S$; these are the conditions (i) to (iv).

(d) If $J_S\ne1$, take $H=\SG S$ and the solution of (b). Conversely, let $(X,j)$ be a solution in
$H$ with $j\ne1$; if $J_S=1$, then $j=\varphi_{X,j}(J_S)=\varphi_{X,j}(1)=1$ by (a), a contradiction.

(e) If $\varphi\colon\SG S\to F$ is a homomorphism to a finite group with $\varphi(J_S)\ne1$, then
$(\varphi\circ x,\varphi(J_S))$ is a solution in $F$ by (b) and (c). Conversely, for a solution
$(X,j)$ in a finite group $H$ with $j\ne1$, the homomorphism $\varphi_{X,j}$ of (a) satisfies
$\varphi_{X,j}(J_S)=j\ne1$.

(f) $\SG S$ is generated by the images of the generators $x_v$ ($v\in V_S$) and $J$, a finite set
since $V_S$ is finite.
\end{proof}

\begin{lemma}\label{lem:normal-rows}
Let $V$ be a set and $q\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $\ell$ be a list of pairs in $V\times\Zm q$ whose first components are pairwise distinct.
For every entry $(v,a)$ of $\ell$, the sum of the second components of the entries of $\ell$
with first component $v$ is $a$.
\item If $\ell$ is as in (a) and every second component of $\ell$ is nonzero, then
$\normrow(\ell)=\ell$.
\item Let $V$, $R$ be finite sets, $\ell_r$ a list of pairs in $V\times\Zm q$ for each $r\in R$,
$c\colon R\to\Zm q$, and $r\in R$ such that the first components of $\ell_r$ are pairwise distinct
and its second components are nonzero. Then the row $r$ of $\cn{ofRaw}(V,R,\ell,c)$ is $\ell_r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Induction on $\ell$. The empty list has no entries. Let $\ell$ have first entry $y$ followed by
$\ell'$, and let $(v,a)$ be an entry of $\ell$. If the first component of $y$ is $v$, then
$y=(v,a)$, since otherwise $(v,a)$ would be an entry of $\ell'$ and $v$ would occur twice as a first
component; and no entry of $\ell'$ has first component $v$, so the sum is $a$. Otherwise $(v,a)$ is
an entry of $\ell'$, the entry $y$ does not contribute, and the induction hypothesis for $\ell'$
gives the sum $a$.

(b) Since the first components of $\ell$ are pairwise distinct, the list of distinct first
components in \cref{def:normrow} is the list of first components of $\ell$ in their order. So,
before the deletion of pairs with second component $0$, $\normrow(\ell)$ is the list obtained from
$\ell$ by replacing each entry $(v,a)$ by $(v,s_v)$, where $s_v$ is the sum of the second components
of the entries with first component $v$; by (a), $s_v=a$, so this list is $\ell$. No second
component of $\ell$ is $0$, so the deletion removes nothing.

(c) The row $r$ of $\cn{ofRaw}(V,R,\ell,c)$ is $\normrow(\ell_r)$ by \cref{def:normrow}, which is
$\ell_r$ by (b).
\end{proof}

The last lemma of this section compares $\SG S$ with the group $\IG q{\dA S}{\db S}$ of
\cref{def:intsys}, whose generators we write $x_0,\dots,x_{|V_S|-1}$ and $J$.

\begin{lemma}\label{lem:dense}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $m,k,n\in\N$, $A\in\Z^{k\times n}$ and $b\in\Z^k$. In $\IG mAb$ one has $x_j^m=1$ and
$x_j\cm J$ for every $j\in\nset n$, $J^m=1$, $x_j\cm x_l$ for all $j,l\in\nset n$ for which there
is $i\in\nset k$ with $A_{ij}\ne0$ and $A_{il}\ne0$, and
$\prod_{j=0}^{n-1}x_j^{A_{ij}}=J^{b_i}$ for every $i\in\nset k$, the product taken in increasing
order of $j$.
\item Let $S$ be a linear system over $\Zm q$. There is an isomorphism
$\SG S\to\IG q{\dA S}{\db S}$ that sends $J_S$ to $J$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Each claim says that the image in $\IG mAb$ of one of the relators (i) to (iv) of
\cref{def:intsys} is $1$, a commutator being $1$ exactly when the two elements commute.

(b) Write $A=\dA S$, $b=\db S$ and let $e_V$, $e_R$ be the bijections of \cref{def:dense}, so that
$A_{ij}=\coeff_S(e_R(i),e_V(j))$ and $b_i=\val\rhs_S(e_R(i))$.

Step 1. If $\ell$ is a list of pairs with pairwise distinct first components
and $(v,a)$ is an entry of $\ell$, then the sublist of the entries of $\ell$ with first component $v$
is $\lst{(v,a)}$; this is proved by the induction of \cref{lem:normal-rows}(a). Applied to
$\row_S(r)$, it gives, for every row $r$: if $(v,a)$ is an entry of $\row_S(r)$, then
$\coeff_S(r,v)=\val a$, and this is nonzero because $a\ne0$; if $v$ is not a first component of
$\row_S(r)$, then $\coeff_S(r,v)=0$, the sum being empty; hence, if $\coeff_S(r,v)\ne0$, then
$\row_S(r)$ has an entry with first component $v$.

Step 2. Let $H$ be a group, $X\colon V_S\to H$ and $r$ a row such that
$X(u)\cm X(v)$ for all first components $u,v$ of $\row_S(r)$. We show
\[
\prod_{j=0}^{|V_S|-1}X(e_V(j))^{\coeff_S(r,e_V(j))}=\rowprod_X(r),
\]
the product taken in increasing order of $j$. Put $f(v)=X(v)^{\coeff_S(r,v)}$ and let $\mu$ be the
list of first components of $\row_S(r)$. The left side is the product of $f$ over the list
$\lst{e_V(0),\dots,e_V(|V_S|-1)}$, which has no repetitions and contains every variable. If a list
$\nu$ and a predicate $\Phi$ are such that $f(v)=1$ for every entry $v$ of $\nu$ for which $\Phi(v)$
fails, then the product of $f$ over $\nu$ equals the product of $f$ over the sublist of the entries
satisfying $\Phi$ (induction on $\nu$). For $\Phi(v)$ the statement that $v$ is an entry of $\mu$,
the hypothesis holds by Step 1, since then $\coeff_S(r,v)=0$. The resulting sublist of
$\lst{e_V(0),\dots,e_V(|V_S|-1)}$ and the list $\mu$ have no repetitions and the same entries, so one
is a permutation of the other. The values $f(v)$ for $v$ in $\mu$ are powers of pairwise commuting
elements, hence pairwise commute, and the product over a permutation is the same. So the left side
of this identity is $\prod_{(v,a)\in\row_S(r)}X(v)^{\coeff_S(r,v)}$, which equals
$\prod_{(v,a)\in\row_S(r)}X(v)^{\val a}=\rowprod_X(r)$ by Step 1.

Step 3. We construct a solution in $\IG qAb$. Let $Y(v)=x_{e_V^{-1}(v)}\in\IG qAb$. We show that $(Y,J)$
is a solution of $S$ in $\IG qAb$. Conditions (i) and (ii) hold by (a). For (iii), let $(u,a)$
and $(v,c)$ be entries of $\row_S(r)$ and $i=e_R^{-1}(r)$; by Step 1,
$A_{i,e_V^{-1}(u)}=\coeff_S(r,u)\ne0$ and $A_{i,e_V^{-1}(v)}=\coeff_S(r,v)\ne0$, so $Y(u)\cm Y(v)$ by
(a). For (iv), by Step 2 applied to $Y$ (its hypothesis is (iii)) and by (a),
\[
\rowprod_Y(r)=\prod_{j=0}^{|V_S|-1}x_j^{\coeff_S(r,e_V(j))}=\prod_{j=0}^{|V_S|-1}x_j^{A_{ij}}
=J^{b_i}=J^{\val\rhs_S(r)}.
\]
By \cref{lem:universal}(a) there is a homomorphism $\beta\colon\SG S\to\IG qAb$ with
$\beta(x_v)=x_{e_V^{-1}(v)}$ and $\beta(J_S)=J$.

Step 4. We construct the inverse. Let $\tilde\gamma$ be the homomorphism from the free group on
$x_0,\dots,x_{|V_S|-1},J$ to $\SG S$ with $x_j\mapsto x_{e_V(j)}$ and $J\mapsto J_S$. It sends every
relator of $\IG qAb$ to $1$, by the solution $(x,J_S)$ of \cref{lem:universal}(b): the relators
$J^q$, $x_j^q$ and $[x_j,J]$ go to $J_S^q$, $x_{e_V(j)}^q$ and $[x_{e_V(j)},J_S]$, which are $1$ by
(i) and (ii). If $A_{ij}\ne0$ and $A_{il}\ne0$, then by Step 1 the variables $e_V(j)$ and $e_V(l)$ are
first components of entries of $\row_S(e_R(i))$, so $[x_{e_V(j)},x_{e_V(l)}]=1$ by (iii). The image
of $\prod_jx_j^{A_{ij}}(J^{b_i})^{-1}$ is $\rowprod_x(e_R(i))(J_S^{\val\rhs_S(e_R(i))})^{-1}$ by Step
2 applied to $x$ and the row $e_R(i)$, and this is $1$ by (iv). So $\tilde\gamma$ induces a
homomorphism $\gamma\colon\IG qAb\to\SG S$ with $\gamma(x_j)=x_{e_V(j)}$ and $\gamma(J)=J_S$.

The composites $\gamma\circ\beta$ and $\beta\circ\gamma$ fix every generator, so they are the
identities, and $\beta$ is an isomorphism with $\beta(J_S)=J$.
\end{proof}

\section{Operator solutions, finite quotients and unitary representations}\label{sec:operators}

This section connects the solution group $\SG S$ of a linear system $S$ over $\Zm q$ with its
operator solutions (\cref{def:opsol}), with its finite quotients and with its finite-dimensional
unitary representations. For prime $q$, $J_S\ne1$ if and only if $S$ has an operator solution
(\cref{prop:opsol-J,cor:J-opsol}), and $J_S$ survives in a finite quotient if and only if $S$ has a
finite-dimensional operator solution (\cref{cor:J-opsol,prop:finopsol-fin}); for every $q$, $J_S$
survives in a finite quotient if and only if some homomorphism $\SG S\to\Ud d$ does not kill $J_S$
(\cref{prop:fin-unitary}). The facts on the scalars $\omU q\Hil$ in \cref{lem:roots} are also used
in \cref{sec:threeterm,sec:intform}. All these results enter the proofs of the main theorems in
\cref{sec:proofs}.

For a complex Hilbert space $\Hil$ we identify an element of $\UB\Hil$ with its underlying
operator; in particular $\omU q\Hil$ is the operator $\xi\mapsto\omega_q\xi$. For $d\in\N$, $\Ud d$
is the group of unitary $\nset d\times\nset d$ matrices over $\C$, and $\GL_d(\C)$ is as in
\cref{sec:comm}.

\begin{lemma}\label{lem:roots}
Let $\Hil$ be a complex Hilbert space.
\begin{enumerate}[label=(\alph*)]
\item If $q>0$, then $\omega_q$ is a primitive $q$-th root of unity.
\item If $q\ge2$, then $\omega_q\ne1$.
\item For every $q\in\N$ and $n\in\N$, the operator $(\omU q\Hil)^n$ is $\xi\mapsto\omega_q^n\xi$.
\item If $\Hil\ne0$ and $q\ge2$, then $\omU q\Hil\ne1$.
\item If $m>0$, $q>0$ and $q\mid m$, then $\omega_m^{m/q}=\omega_q$ and
$(\omU m\Hil)^{m/q}=\omU q\Hil$.
\item If $m>0$, then $(\omU m\Hil)^m=1$.
\item For every $m\in\N$, $\omU m\Hil$ commutes with every element of $\UB\Hil$.
\item If $m>0$ and $\Hil\ne0$, then $\ord(\omU m\Hil)=m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $q>0$, $\omega_q=\exp(2\pi i/q)$, and $\exp(2\pi ik/q)=1$ for $k\in\N$ if and only if
$q\mid k$.

(b) A primitive $q$-th root of unity with $q\ge2$ is not $1$.

(c) Induction on $n$: $(\omU q\Hil)^0=1$, and
$(\omU q\Hil)^{n+1}=(\omU q\Hil)^n\,\omU q\Hil$ is $\xi\mapsto\omega_q^n\omega_q\xi$.

(d) Let $\xi\in\Hil$ be nonzero. If $\omU q\Hil=1$, then $\omega_q\xi=\xi$, so
$(\omega_q-1)\xi=0$ and $\omega_q=1$, contradicting (b).

(e) Write $m=qk$ with $k\in\N$; then $m/q=k$ and
$\omega_m^k=\exp(2\pi ik/(qk))=\exp(2\pi i/q)=\omega_q$. By (c),
$(\omU m\Hil)^{m/q}$ is multiplication by $\omega_m^{m/q}=\omega_q$.

(f) By (c) and (a), $(\omU m\Hil)^m$ is multiplication by $\omega_m^m=1$.

(g) For an operator $u$, $u(\omega_m\xi)=\omega_mu(\xi)$.

(h) By (f), $(\omU m\Hil)^m=1$. Let $0<k<m$. By (a), $\omega_m^k\ne1$. If $(\omU m\Hil)^k=1$, then by
(c) $\omega_m^k\xi=\xi$ for a nonzero $\xi\in\Hil$, hence $\omega_m^k=1$, a contradiction. So the
order is $m$.
\end{proof}

\begin{proposition}\label{prop:opsol-J}
Let $q\ge2$ and let $S$ be a linear system over $\Zm q$ that has an operator solution. Then
$J_S\ne1$ in $\SG S$.
\end{proposition}

\begin{proof}
Let $\Hil\ne0$ and $X$ be such that $(X,\omU q\Hil)$ is a solution of $S$ in $\UB\Hil$. The
homomorphism $\varphi\colon\SG S\to\UB\Hil$ of \cref{lem:universal}(a) satisfies
$\varphi(J_S)=\omU q\Hil$. If $J_S=1$, then $\omU q\Hil=\varphi(1)=1$, contradicting
\cref{lem:roots}(d).
\end{proof}

\subsection{The eigenspace construction}

For a set $\Omega$ let $\ell^2(\Omega)$ be the complex Hilbert space of functions
$f\colon\Omega\to\C$ with $\sum_{x\in\Omega}|f(x)|^2<\infty$, and for $y\in\Omega$ and $c\in\C$ let
$\delta^c_y\in\ell^2(\Omega)$ be the function with value $c$ at $y$ and $0$ elsewhere. For a
bijection $\pi$ of $\Omega$ and $f\in\ell^2(\Omega)$, the function $f\circ\pi$ lies in
$\ell^2(\Omega)$, since $\sum_x|f(\pi(x))|^2=\sum_y|f(y)|^2$ by reindexing; thus $f\mapsto f\circ\pi$
is a linear isometric bijection of $\ell^2(\Omega)$ with inverse $f\mapsto f\circ\pi^{-1}$. For a
group $\Omega$ and $g\in\Omega$ let $\lambda(g)$ be this map for the bijection $x\mapsto g^{-1}x$,
that is, $(\lambda(g)f)(x)=f(g^{-1}x)$. For $j\in\Omega$ and $c\in\C$ let
\[
W(j,c)=\{f\in\ell^2(\Omega):\lambda(j)f=cf\}.
\]

\begin{proposition}\label{prop:eigenspace}
Let $q$ be a prime, $S$ a linear system over $\Zm q$, $H$ a group whose underlying set lies in the
fixed universe of \cref{sec:defs}, and $(X,j)$ a solution of $S$ in $H$ with $j\ne1$. There are a
nonzero complex Hilbert space $W$ and a map $Y\colon V_S\to\UB W$ such that $(Y,\omU qW)$ is a
solution of $S$ in $\UB W$, and such that $W$ is finite-dimensional if $H$ is finite.
\end{proposition}

\begin{proof}
We use the notation above with $\Omega=H$.

Step 1. The map $\lambda$ is a homomorphism from $H$ to the
group of linear isometric bijections of $\ell^2(H)$: $\lambda(1)f=f$, and
$(\lambda(g)\lambda(h)f)(x)=f(h^{-1}g^{-1}x)=(\lambda(gh)f)(x)$. Moreover
$\lambda(g)\delta^c_y=\delta^c_{gy}$ for $g,y\in H$ and $c\in\C$, because $g^{-1}x=y$ if and only if
$x=gy$.

Step 2. For $j\in H$ and $c\in\C$, $W(j,c)$ is a linear subspace of
$\ell^2(H)$, and it is closed, being the set where the continuous maps $\lambda(j)$ and
$f\mapsto cf$ agree; hence it is a complex Hilbert space. Let $Z_H(j)=\{g\in H:gj=jg\}$ be the
centraliser of $j$; it contains $j$. For $g\in Z_H(j)$ and $f\in W(j,c)$,
\[
\lambda(j)\lambda(g)f=\lambda(jg)f=\lambda(gj)f=\lambda(g)\lambda(j)f=\lambda(g)(cf)=c\,\lambda(g)f,
\]
so $\lambda(g)$ maps $W(j,c)$ into itself, and so does $\lambda(g^{-1})=\lambda(g)^{-1}$. The
restrictions are therefore linear isometric bijections of $W(j,c)$, and they define a homomorphism
$\rho\colon Z_H(j)\to\UB{W(j,c)}$ with $\rho(g)f=\lambda(g)f$ for $f\in W(j,c)$. For $c=\omega_q$, every
$f\in W(j,\omega_q)$ satisfies $\rho(j)f=\lambda(j)f=\omega_qf$, so $\rho(j)=\omU q{W(j,\omega_q)}$.

Step 3. The eigenspace $W(j,\omega_q)$ is nonzero. Since $j^q=1$, $j\ne1$ and $q$ is prime, $j$ has order
$q$. Write $q=n+1$ and $\omega=\omega_q$, so $\omega^q=1$ by \cref{lem:roots}(a). Let
\[
f=\sum_{i=0}^{n}\delta^{\omega^{n+1-i}}_{j^i}\in\ell^2(H).
\]
By Step 1, $\lambda(j)f=\sum_{i=0}^{n}\delta^{\omega^{n+1-i}}_{j^{i+1}}$. Split off the term $i=n$,
which is $\delta^{\omega}_{j^{n+1}}=\delta^{\omega}_{j^0}$ since $j^{n+1}=j^q=1$. On the other side,
$\omega f$ has the term $\delta^{\omega\cdot\omega^{n+1}}_{j^0}=\delta^{\omega}_{j^0}$ for $i=0$,
because $\omega^{n+1}=1$, and for $i=i'+1$ with $0\le i'<n$ the term
$\delta^{\omega\cdot\omega^{n-i'}}_{j^{i'+1}}=\delta^{\omega^{n+1-i'}}_{j^{i'+1}}$, which is the term
$i'$ of $\lambda(j)f$. Hence $\lambda(j)f=\omega f$, that is, $f\in W(j,\omega_q)$. The value of $f$
at $1$ is computed term by term with the additive map $g\mapsto g(1)$: the term $i=0$ contributes
$\omega^{q}=1$, and for $0<i<q$ the term $i$ contributes $0$, because $j^i\ne1$ as $i$ is less than
the order of $j$. So $f(1)=1$ and $f\ne0$.

Step 4. Put $W=W(j,\omega_q)$, nonzero by Step 3. Every $X(v)$ lies in $Z_H(j)$,
because $X(v)\cm j$. The inclusion $Z_H(j)\to H$ is an injective homomorphism and $(X,j)$ is a solution in
$H$, so $(X,j)$, read in $Z_H(j)$, is a solution of $S$ in $Z_H(j)$ by \cref{lem:universal}(c). Applying the
homomorphism $\rho$ of Step 2 and \cref{lem:universal}(c) again, $(\rho\circ X,\rho(j))$ is a
solution of $S$ in $\UB W$, and $\rho(j)=\omU qW$ by Step 2. Put $Y=\rho\circ X$.

Step 5. If $H$ is finite, the map sending $f\in\ell^2(H)$ to the function
$f\colon H\to\C$ is linear and injective into the finite-dimensional space $\C^H$, so $\ell^2(H)$ is
finite-dimensional, and so is its subspace $W$.
\end{proof}

\begin{corollary}\label{cor:J-opsol}
Let $q$ be a prime and $S$ a linear system over $\Zm q$.
\begin{enumerate}[label=(\alph*)]
\item If $J_S\ne1$ in $\SG S$, then $S$ has an operator solution.
\item If $J_S$ survives in a finite quotient, then $S$ has a finite-dimensional operator solution.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Apply \cref{prop:eigenspace} to the solution $(x,J_S)$ of $S$ in $\SG S$ of
\cref{lem:universal}(b).

(b) Let $\varphi\colon\SG S\to F$ be a homomorphism to a finite group with $\varphi(J_S)\ne1$. By
\cref{lem:universal}(b),(c), $(\varphi\circ x,\varphi(J_S))$ is a solution of $S$ in $F$. By
\cref{prop:eigenspace} applied to it, there are a nonzero $W$ and $Y$ with $(Y,\omU qW)$ a solution,
and $W$ is finite-dimensional because $F$ is finite.
\end{proof}

\subsection{Finite quotients and finite-dimensional representations}

\begin{theorem}\label{thm:malcev}
Let $G$ be a finitely generated group and $g\in G$.
\begin{enumerate}[label=(\alph*)]
\item If $d\in\N$ and $\varphi\colon G\to\GL_d(\C)$ is a homomorphism with $\varphi(g)\ne1$, then
there are a finite group $F$ and a homomorphism $\psi\colon G\to F$ with $\psi(g)\ne1$.
\item If $d\in\N$ and $\varphi\colon G\to\Ud d$ is a homomorphism with $\varphi(g)\ne1$, then there
are a finite group $F$ and a homomorphism $\psi\colon G\to F$ with $\psi(g)\ne1$.
\end{enumerate}
\end{theorem}

Van Dobben de Bruyn and Slofstra attribute to Mal'cev \cite{Malcev1940Matrix} the statement that a finitely generated group
has a finite-dimensional unitary representation that does not kill a given element if and only if it
has a finite quotient that does not kill it, whose forward direction is statement (b)
\cite[proof of Corollary~2.13, p.~9]{vanDobbendeBruynSlofstra2026}. A commutative ring is a
\emph{Jacobson ring} if every prime ideal is the intersection of the maximal ideals containing it.
The proof uses four standard facts of commutative algebra, see \cite[Chapter~5, Exercises~24 and~25, p.~71]{AtiyahMacdonald1969} for
the first two and \cite[Proposition~5.1 and Corollary~5.8, pp.~59--61]{AtiyahMacdonald1969} for the last two: a commutative algebra of finite type over a
Jacobson ring is a Jacobson ring; a field that is an algebra of finite type over a Jacobson ring
$R$ is finitely generated as an $R$-module; a commutative $R$-algebra that is finitely generated as
an $R$-module is integral over $R$; and if $B$ is a commutative $R$-algebra integral over $R$, then
the preimage in $R$ of a maximal ideal of $B$ is a maximal ideal of $R$.

\begin{proof}
Step 1. The ring $\Z$ is a Jacobson ring. Let $\mathfrak p$ be a prime ideal of $\Z$. If $\mathfrak p\ne0$, then $\mathfrak p$ is
maximal, since $\Z$ is a principal ideal domain, and the claim holds. Let $\mathfrak p=0$ and let $x$ lie in
every maximal ideal. If $x\ne0$, choose a prime $\ell\ge|x|+1$; the ideal $\ell\Z$ is maximal, so
$\ell\mid x$ and $\ell\le|x|$, a contradiction. So the intersection of the maximal ideals is $0$.

Step 2. A field $k$ that is finitely generated as a $\Z$-module is finite. Such a $k$ is
integral over $\Z$ by the third fact. The ideal $0$ of $k$ is maximal, and its preimage under
$\Z\to k$ is therefore a maximal ideal of $\Z$, by the fourth fact. It is not $0$, because $0\subsetneq2\Z\subsetneq\Z$ shows that $0$ is not
maximal. So there is
$N\ne0$ with $N\cdot1=0$ in $k$; put $M=|N|>0$, so $M\cdot1=0$. Let $s_1,\dots,s_n$ generate $k$ as a
$\Z$-module. Every element of $k$ is $\sum_ic_is_i$ with $c_i\in\Z$, and replacing each $c_i$ by its
residue in $\{0,\dots,M-1\}$ does not change the sum, because $M\cdot1=0$. So
$\{0,\dots,M-1\}^n\to k$, $(c_i)\mapsto\sum_ic_is_i$, is surjective, and $k$ is finite.

Step 3. Let $A$ be a commutative domain that is a $\Z$-algebra of finite type, and $a\in A$
nonzero. Then there is a maximal ideal $\mathfrak m$ of $A$ with $a\notin\mathfrak m$ and
$A/\mathfrak m$ finite. By Step 1 and the first fact, $A$ is a Jacobson ring. The ideal $0$ of $A$
is prime, so it is the intersection of the maximal ideals of $A$; as $a\ne0$, some maximal ideal
$\mathfrak m$ does not contain $a$. The field $A/\mathfrak m$ is a $\Z$-algebra of finite type, so
by Step 1 and the second fact it is a finitely generated $\Z$-module, and it is finite by Step 2.

Step 4. For $d\in\N$ and a finite ring $R$, the set of $\nset d\times\nset d$ matrices over
$R$ is finite, and hence so is $\GL_d(R)$.

Step 5. We prove (a). Let $\Sigma$ be a finite generating set of $G$. Let $A\subseteq\C$ be
the subring generated by the entries of the matrices $\varphi(s)$ and $\varphi(s)^{-1}$ for
$s\in\Sigma$; it is a $\Z$-algebra of finite type, and a domain. We show by induction on the
construction of elements of the subgroup generated by $\Sigma$ that for every $y\in G$ the entries
of $\varphi(y)$ and of $\varphi(y)^{-1}$ lie in $A$: for $y\in\Sigma$ by definition of $A$; for
$y=1$ the entries are $0$ and $1$; if the claim holds for $y$ and $z$, the entries of
$\varphi(yz)=\varphi(y)\varphi(z)$ and of $\varphi(yz)^{-1}=\varphi(z)^{-1}\varphi(y)^{-1}$ are sums
of products of entries in $A$; and the claim for $y^{-1}$ is the claim for $y$ with the roles of
$\varphi(y)$ and $\varphi(y)^{-1}$ exchanged. Hence $\varphi(y)$ is the image of a matrix
$\varphi_A(y)$ with entries in $A$. Since the entrywise map from matrices over $A$ to matrices over
$\C$ is injective and multiplicative, $\varphi_A(yz)=\varphi_A(y)\varphi_A(z)$ and
$\varphi_A(1)=1$, so $\varphi_A(y)$ is invertible with inverse $\varphi_A(y^{-1})$ and
$\varphi_A\colon G\to\GL_d(A)$ is a homomorphism. As $\varphi(g)\ne1$, there are $i,i'\in\nset d$
with $\varphi(g)_{ii'}\ne\ind{i=i'}$. Then $a=\varphi_A(g)_{ii'}-\ind{i=i'}\in A$ is nonzero. Let
$\mathfrak m$ be as in Step 3, and let $\psi\colon G\to\GL_d(A/\mathfrak m)$ be $\varphi_A$ followed
by reduction of the entries modulo $\mathfrak m$. The group $F=\GL_d(A/\mathfrak m)$ is finite by
Step 4. If $\psi(g)=1$, then the entry $(i,i')$ gives $\varphi_A(g)_{ii'}\equiv\ind{i=i'}$ modulo
$\mathfrak m$, that is, $a\in\mathfrak m$, a contradiction. So $\psi(g)\ne1$.

Step 6. We prove (b). Compose $\varphi$ with the inclusion $\Ud d\to\GL_d(\C)$. This
inclusion is injective, so the image of $g$ is not $1$, and (a) applies.
\end{proof}

\begin{proposition}\label{prop:finopsol-fin}
Let $q\ge2$ and let $S$ be a linear system over $\Zm q$ that has a finite-dimensional operator
solution. Then $J_S$ survives in a finite quotient.
\end{proposition}

\begin{proof}
Let $W\ne0$ be finite-dimensional and $(Y,\omU qW)$ a solution of $S$ in $\UB W$, and let
$\varphi\colon\SG S\to\UB W$ be the homomorphism of \cref{lem:universal}(a), with
$\varphi(J_S)=\omU qW$. Let $r$ be the dimension of $W$ and fix a basis of $W$ indexed by $\nset r$.
Taking matrices in this basis is an injective multiplicative map $\Phi$ from operators on $W$ to
$\nset r\times\nset r$ matrices over $\C$; it sends invertible operators to $\GL_r(\C)$. The
composite $\Phi\circ\varphi\colon\SG S\to\GL_r(\C)$ is a homomorphism. If $\Phi(\varphi(J_S))=1$,
then $\Phi(\omU qW)=\Phi(1)$, so $\omU qW=1$ by injectivity, contradicting \cref{lem:roots}(d).
Since $\SG S$ is finitely generated by \cref{lem:universal}(f), \cref{thm:malcev}(a) gives a finite
group $F$ and $\psi\colon\SG S\to F$ with $\psi(J_S)\ne1$.
\end{proof}

\begin{proposition}\label{prop:fin-unitary}
Let $q\in\N$ and let $S$ be a linear system over $\Zm q$. Then $J_S$ survives in a finite quotient
if and only if there are $d\in\N$ and a homomorphism $\varphi\colon\SG S\to\Ud d$ with
$\varphi(J_S)\ne1$.
\end{proposition}

\begin{proof}
Let $F$ be a finite group, $n=|F|$ and $e\colon\nset n\to F$ a bijection. For $g\in F$ let
$\varrho_F(g)$ be the $\nset n\times\nset n$ matrix with $\varrho_F(g)_{a,b}=\ind{g\,e(b)=e(a)}$. Then
$\varrho_F(gh)=\varrho_F(g)\varrho_F(h)$: in $(\varrho_F(g)\varrho_F(h))_{a,b}=\sum_c\varrho_F(g)_{a,c}\varrho_F(h)_{c,b}$ only the index $c$
with $e(c)=h\,e(b)$ contributes, and it contributes $\ind{gh\,e(b)=e(a)}$. Also $\varrho_F(1)=1$, since
$e(b)=e(a)$ if and only if $a=b$. Each $\varrho_F(g)$ is unitary: in
$(\varrho_F(g)\varrho_F(g)^*)_{a,b}=\sum_c\ind{g\,e(c)=e(a)}\ind{g\,e(c)=e(b)}$ only $c$ with
$e(c)=g^{-1}e(a)$ contributes, and it contributes $\ind{e(a)=e(b)}=\ind{a=b}$. So $\varrho_F(g)\varrho_F(g)^*=1$, and since $\varrho_F(g)$ is a
square matrix also $\varrho_F(g)^*\varrho_F(g)=1$. So $\varrho_F\colon F\to\Ud n$ is a homomorphism. If $g\ne1$, then $\varrho_F(g)\ne1$: the entry at
$(e^{-1}(g),e^{-1}(1))$ is $\ind{g\cdot1=g}=1$, while the entry of the identity matrix there is $0$,
because $g\ne1$.

Now let $\psi\colon\SG S\to F$ be a homomorphism to a finite group with $\psi(J_S)\ne1$. Then
$\varrho_F\circ\psi\colon\SG S\to\Ud{|F|}$ is a homomorphism with $\varrho_F(\psi(J_S))\ne1$. Conversely, given
$\varphi\colon\SG S\to\Ud d$ with $\varphi(J_S)\ne1$, \cref{thm:malcev}(b) applies, since $\SG S$ is
finitely generated by \cref{lem:universal}(f).
\end{proof}

\section{The Steinberg group of the cube and its faithful representation}\label{sec:steinberg}

This section introduces a group $G_p$ given by generators $y_e$, one for each arrow $e\in\Arr_p$
(\cref{def:cube}), and by relators that only say that certain products of generators have order
dividing $p$ or commute. From these commutation relations we derive the Steinberg relations of the
elements $Y(a,b)$, which are nested commutators along the path of initial segments
(\cref{prop:length-two,prop:steinberg}). The section title refers to these relations; $G_p$ is
defined by the presentation of \cref{def:steinberg} and not as the Steinberg group of a ring. We
then show that $G_p$ embeds into
$\GL_{\Co_p}(\Zm p)$ by $y_e\mapsto x_{e_1e_2}(1)$ for every $p\ge3$ (\cref{thm:faithful}), by
comparing a filtration of $G_p$ by the length of the elements $Y(a,b)$ with the distance of the
entries of a matrix from the diagonal blocks. The consequence used later is \cref{cor:transfer}:
an identity among words in the matrices $x_{e_1e_2}(1)$ holds for any family of elements of any group
that satisfies the relations of $G_p$. In \cref{sec:template} this is applied to the arrow variables
of a solution of the template system.

Throughout, $p\in\N$, the matrices $x_{ab}(u)\in\GL_{\Co_p}(\Zm p)$ for $a,b\in\Co_p$ and
$u\in\Zm p$ are those of \cref{lem:elementary}, and $E_{ab}(u)$ denotes the matrix with entry $u$ at
$(a,b)$ and $0$ elsewhere. For an arrow $e=(e_1,e_2)$ we write $|e_1|$, $|e_2|$ for the sizes of its
components. Every hypothesis on $p$ is stated where it is used.

\subsection{Counting in a layer}

\begin{lemma}\label{lem:layer-count}
\begin{enumerate}[label=(\alph*)]
\item Let $a,b\in\Co_p$ with $|a|\ne|b|$. Then $a\ne b$.
\item Let $n,i\in\N$ with $1\le i$ and $i+1\le n$. Then $\binom ni\ge2$. If moreover $n\ge3$, then
$\binom ni\ge3$.
\item Let $p\ge3$, let $k\in\N$ with $1\le k$ and $k+1\le p$, and let $c,d\in\Co_p$. Then there is
$e\in\Co_p$ with $|e|=k$, $e\ne c$ and $e\ne d$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Equal sets have equal sizes.

(b) Write $n=m+1$ and $i=j+1$. Then $j\le m$ and $j+1\le m$, and by Pascal's rule
$\binom ni=\binom mj+\binom m{j+1}$, where both summands are at least $1$. Hence
$\binom ni\ge2$. Suppose now $n\ge3$. If $j=0$, then
$\binom ni=\binom m0+\binom m1=1+m\ge3$ because $m\ge2$. If $j\ge1$, then $1\le j$ and $j+1\le m$, so
$\binom mj\ge2$ by the first claim, and $\binom m{j+1}\ge1$; hence $\binom ni\ge3$.

(c) The set of subsets of $\nset p$ of size $k$ has $\binom pk\ge3$ elements by (b). Removing $c$
and then $d$ from it leaves a set with at least one element $e$, and $e$ has the three properties.
\end{proof}

\subsection{The group \texorpdfstring{$G_p$}{G\_p}}

\begin{definition}\label{def:steinberg}
Let $p\in\N$ and let $F(\Arr_p)$ be the free group on the set $\Arr_p$. The group $G_p$ is the
quotient of $F(\Arr_p)$ by the normal subgroup generated by the relators
\begin{enumerate}[label=(\roman*)]
\item $e^p$ for $e\in\Arr_p$;
\item $[e,e']$ for $e,e'\in\Arr_p$ that do not touch;
\item $[t^{ao}t^{ab},\,t^{od}(t^{bd})^{-1}]$ for $t\in\Tri_p$,
\end{enumerate}
with the arrows $t^{ao},t^{ab},t^{od},t^{bd}$ of \cref{def:cube}. For $e\in\Arr_p$ let $y_e\in G_p$
be the image of $e$. Thus $y_e^p=1$ for every arrow $e$, $y_e\cm y_{e'}$ for arrows $e,e'$ that do not
touch, and $y_{t^{ao}}y_{t^{ab}}\cm y_{t^{od}}y_{t^{bd}}^{-1}$ for every triangle $t$. For
$a,b\in\Co_p$ and $\ell\in\N$ define $Y_\ell(a,b)\in G_p$ by recursion on $\ell$: $Y_0(a,b)=1$;
$Y_1(a,b)=y_{(a,b)}$ if $|b|=|a|+1$ and $Y_1(a,b)=1$ otherwise; and
\[
Y_{\ell+2}(a,b)=\bigl[Y_1(a,\ok{|a|+1}),\,Y_{\ell+1}(\ok{|a|+1},b)\bigr].
\]
Let $Y(a,b)=Y_{\max(|b|-|a|,0)}(a,b)$. Then $Y(a,b)=y_{(a,b)}$ if $|b|=|a|+1$, and
\[
Y(a,b)=\bigl[Y(a,o),\,Y(o,b)\bigr]\qquad\text{with }o=\ok{|a|+1}\quad\text{if }|a|+2\le|b|.
\]
\end{definition}

The three properties of the generators hold because their commutator forms, or powers, are images
of relators. If $|b|=|a|+1$, then $Y(a,b)=Y_1(a,b)=y_{(a,b)}$. If $|a|+2\le|b|$, put
$o=\ok{|a|+1}$; since $|a|+1\le|b|\le p$, \cref{lem:cube-card} gives $|o|=|a|+1$, so
$\max(|o|-|a|,0)=1$ and $\max(|b|-|o|,0)=\ell+1$ where $\ell+2=|b|-|a|$, and the recursion gives
$Y(a,b)=Y_{\ell+2}(a,b)=[Y(a,o),Y(o,b)]$.

\subsection{The Steinberg relations}

\begin{proposition}\label{prop:length-two}
Let $p\ge3$ and let $a,b,d\in\Co_p$ with $|b|=|a|+1$ and $|d|=|b|+1$. Then
\[
[Y(a,b),Y(b,d)]=Y(a,d),\qquad Y(a,d)\cm Y(a,b),\qquad Y(a,d)\cm Y(b,d).
\]
\end{proposition}

\begin{proof}
Let $o=\ok{|a|+1}$. Since $|a|+1\le|d|\le p$, \cref{lem:cube-card} gives $|o|=|a|+1$, and
\cref{def:steinberg} gives $Y(a,d)=[Y(a,o),Y(o,d)]$ because $|d|=|a|+2$.

We first show the following claim: for every $b'\in\Co_p$ with $|b'|=|a|+1$ and $b'\ne o$,
\[
[Y(a,b'),Y(b',d)]=Y(a,d),
\]
and $Y(a,d)$ commutes with each of $Y(a,o)$, $Y(o,d)$, $Y(a,b')$, $Y(b',d)$. Since $|b'|=|a|+1$,
$|d|=|b'|+1$ and $b'\ne\ok{|a|+1}$, the triple $t=(a,b',d)$ is a triangle, and by
\cref{def:steinberg}
\[
Y(a,o)=y_{t^{ao}},\quad Y(a,b')=y_{t^{ab}},\quad Y(o,d)=y_{t^{od}},\quad Y(b',d)=y_{t^{bd}}.
\]
Apply \cref{lem:zero-product} to $\alpha=y_{t^{ao}}$, $\alpha'=y_{t^{ab}}$, $\beta=y_{t^{od}}$,
$\beta'=y_{t^{bd}}$. Its four commutation hypotheses hold because the corresponding arrows do not
touch, by the relators (ii) of $G_p$; the sets compared below differ because their sizes differ
(\cref{lem:layer-count}), except where $b'\ne o$ is used:
\begin{itemize}
\item $\alpha\cm\alpha'$: the arrows $(a,o)$ and $(a,b')$ do not touch, as $o\ne a$ and $a\ne b'$;
\item $\beta\cm\beta'$: the arrows $(o,d)$ and $(b',d)$ do not touch, as $d\ne b'$ and $o\ne d$;
\item $\alpha\cm\beta'$: the arrows $(a,o)$ and $(b',d)$ do not touch, as $o\ne b'$ and $a\ne d$;
\item $\alpha'\cm\beta$: the arrows $(a,b')$ and $(o,d)$ do not touch, as $b'\ne o$ and $a\ne d$.
\end{itemize}
The fifth hypothesis $\alpha\alpha'\cm\beta\beta'^{-1}$ is the triangle relation of $t$. Therefore
$[\alpha',\beta']=[\alpha,\beta]$ and $[\alpha,\beta]$ commutes with $\alpha,\beta,\alpha',\beta'$.
Since $[\alpha,\beta]=[Y(a,o),Y(o,d)]=Y(a,d)$, this is the claim.

By \cref{lem:layer-count}(c), applied with $k=|a|+1$ (so $1\le k$ and $k+1\le|d|\le p$) and
with both excluded sets equal to $o$, there is $b'$ with $|b'|=|a|+1$ and $b'\ne o$. The claim for this $b'$ shows that $Y(a,d)$
commutes with $Y(a,o)$ and $Y(o,d)$. If $b=o$, the three assertions are therefore
$[Y(a,o),Y(o,d)]=Y(a,d)$, which was shown above, and these two commutations. If $b\ne o$, they are
contained in the claim for $b'=b$.
\end{proof}

For $m\in\N$ consider the two statements
\begin{itemize}
\item $\mathrm{MC}(m)$: for all $a,b,c\in\Co_p$ with $|a|<|c|<|b|\le|a|+m$ one has
$[Y(a,c),Y(c,b)]=Y(a,b)$;
\item $\mathrm{PC}(m)$: for all $a,b,c,d\in\Co_p$ with $|a|<|b|$, $|c|<|d|$, $|b|\le|a|+m$,
$|d|\le|c|+m$, $b\ne c$ and $a\ne d$ one has $Y(a,b)\cm Y(c,d)$.
\end{itemize}

\begin{proposition}\label{prop:steinberg}
Let $p\ge3$ and $a,b,c,d\in\Co_p$.
\begin{enumerate}[label=(\alph*)]
\item If $|a|<|c|$ and $|c|<|b|$, then $[Y(a,c),Y(c,b)]=Y(a,b)$.
\item If $|a|<|b|$, $|c|<|d|$, $b\ne c$ and $a\ne d$, then $Y(a,b)\cm Y(c,d)$.
\item If $|a|<|b|$, then $Y(a,b)^p=1$.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof has three steps.

Step 1. Let $p\ge3$ and $m\in\N$. Then $\mathrm{MC}(m)$ implies $\mathrm{PC}(m)$. We show by
induction on $n\in\N$ that the conclusion of $\mathrm{PC}(m)$ holds for all $a,b,c,d$ as in
$\mathrm{PC}(m)$ with $(|b|-|a|)+(|d|-|c|)\le n$. For $n=0$ there is nothing to show, since
$|a|<|b|$. Let $n\ge0$, assume the assertion for $n$, and let $a,b,c,d$ be as in $\mathrm{PC}(m)$
with $(|b|-|a|)+(|d|-|c|)\le n+1$.
\begin{itemize}
\item If $|b|=|a|+1$ and $|d|=|c|+1$, then $Y(a,b)=y_{(a,b)}$ and $Y(c,d)=y_{(c,d)}$, and the arrows
$(a,b)$, $(c,d)$ do not touch because $b\ne c$ and $a\ne d$; so they commute by \cref{def:steinberg}.
\item If $|b|=|a|+1$ and $|d|\ne|c|+1$, then $|c|+2\le|d|$. By \cref{lem:layer-count}(c) with
$k=|c|+1$ (so $1\le k$ and $k+1\le|d|\le p$) there is $e$ with $|e|=|c|+1$, $e\ne a$ and $e\ne b$.
By $\mathrm{MC}(m)$, applied to $c<e<d$ in size with $|d|\le|c|+m$,
$Y(c,d)=[Y(c,e),Y(e,d)]$. The induction hypothesis applies to the pairs $(a,b),(c,e)$ (with $b\ne c$,
$a\ne e$) and $(a,b),(e,d)$ (with $b\ne e$, $a\ne d$), since in both cases the sum of the two
differences of sizes is smaller than $(|b|-|a|)+(|d|-|c|)$ and the size bounds of $\mathrm{PC}(m)$
hold. So $Y(a,b)$ commutes with $Y(c,e)$ and with $Y(e,d)$, hence with their commutator
$Y(c,d)$ (\cref{lem:basic}(b)).
\item If $|b|\ne|a|+1$, then $|a|+2\le|b|$. By \cref{lem:layer-count}(c) with $k=|a|+1$ there is $e$
with $|e|=|a|+1$, $e\ne c$ and $e\ne d$. By $\mathrm{MC}(m)$, $Y(a,b)=[Y(a,e),Y(e,b)]$. By the
induction hypothesis, applied to the pairs $(a,e),(c,d)$ (with $e\ne c$, $a\ne d$) and
$(e,b),(c,d)$ (with $b\ne c$, $e\ne d$), the element $Y(c,d)$ commutes with $Y(a,e)$ and $Y(e,b)$,
hence with $Y(a,b)$ by \cref{lem:basic}(b).
\end{itemize}

Step 2. Let $m\in\N$ and assume $\mathrm{MC}(m)$ and $\mathrm{PC}(m)$. If $a,b,c,e\in\Co_p$
satisfy $|a|<|c|<|e|<|b|\le|a|+m+1$, then
\[
[Y(a,c),Y(c,b)]=[Y(a,e),Y(e,b)].
\]
Put $A=Y(a,c)$, $B=Y(c,e)$ and $C=Y(e,b)$. By $\mathrm{MC}(m)$, $[A,B]=Y(a,e)$ (as
$|e|\le|a|+m$) and $[B,C]=Y(c,b)$ (as $|b|\le|c|+m$). By $\mathrm{PC}(m)$, in each case the sets
required to differ have different sizes:
$A\cm C$, that is $Y(a,c)\cm Y(e,b)$; $[A,B]\cm[B,C]$, that is $Y(a,e)\cm Y(c,b)$; and
$[B,C]\cm C$, that is $Y(c,b)\cm Y(e,b)$. \Cref{lem:rotation} gives $[A,[B,C]]=[[A,B],C]$, that is
$[Y(a,c),Y(c,b)]=[Y(a,e),Y(e,b)]$.

Step 3. Let $p\ge3$. Then $\mathrm{MC}(m)$ holds for every $m\in\N$. Induction on $m$.
$\mathrm{MC}(0)$ holds vacuously. Assume $\mathrm{MC}(m)$ and let $|a|<|c|<|b|\le|a|+m+1$. If
$|b|\le|a|+m$, apply $\mathrm{MC}(m)$. Otherwise $|b|=|a|+m+1$. If $m<2$, then $|a|+2\le|b|$ forces
$m=1$, $|c|=|a|+1$ and $|b|=|c|+1$, and \cref{prop:length-two} applied to $(a,c,b)$ gives
$[Y(a,c),Y(c,b)]=Y(a,b)$. Let $m\ge2$. By Step 1, $\mathrm{PC}(m)$ holds. Let $o_1=\ok{|a|+1}$; by
\cref{lem:cube-card}, $|o_1|=|a|+1$, and by \cref{def:steinberg}, $Y(a,b)=[Y(a,o_1),Y(o_1,b)]$. If
$|a|+1<|c|$, Step 2 applied to $a,b$ and the intermediate sets $o_1,c$ gives
$[Y(a,o_1),Y(o_1,b)]=[Y(a,c),Y(c,b)]$. If $|c|=|a|+1$, let $o_2=\ok{|a|+2}$, so that
$|o_2|=|a|+2<|b|$ because $m\ge2$. Step 2 applied to the intermediate sets $c,o_2$ and to
$o_1,o_2$ gives
\[
[Y(a,c),Y(c,b)]=[Y(a,o_2),Y(o_2,b)]=[Y(a,o_1),Y(o_1,b)]=Y(a,b).
\]

Now (a) is $\mathrm{MC}(p)$, which applies since $|b|\le p\le|a|+p$, and (b) is $\mathrm{PC}(p)$,
which holds by Steps 3 and 1 since $|b|\le|a|+p$ and $|d|\le|c|+p$. For (c), if $|b|=|a|+1$ then
$Y(a,b)=y_{(a,b)}$ and $y_{(a,b)}^p=1$. Otherwise $|a|+2\le|b|$; with $o_1=\ok{|a|+1}$ and
$|o_1|=|a|+1$ we have $Y(a,b)=[\alpha,\beta]$ for $\alpha=Y(a,o_1)=y_{(a,o_1)}$ and
$\beta=Y(o_1,b)$. By (b), applied to $Y(a,b)$ and $Y(a,o_1)$ (with $b\ne a$ and $a\ne o_1$, as the
sizes differ), $[\alpha,\beta]\cm\alpha$. Since $\alpha^p=1$, \cref{lem:basic}(e) gives
$[\alpha,\beta]^p=1$.
\end{proof}

\subsection{The filtration by length}

For $m\in\N$ let $\Phi_m\le G_p$ be the subgroup generated by the elements $Y(a,b)$ with
$a,b\in\Co_p$, $|a|<|b|$ and $|a|+m\le|b|$. Let
\[
\Delta_m=\{(a,b)\in\Co_p\times\Co_p : |a|+m=|b|\},
\]
fix an enumeration $\delta_m$ of the finite set $\Delta_m$ as a list without repetitions, and for
$\mathbf n\colon\Delta_m\to\Z$ let
\[
Z_m(\mathbf n)=\prod_{e\in\delta_m}Y(e_1,e_2)^{\mathbf n(e)}\in G_p,
\]
the product taken in the order of $\delta_m$.

\begin{lemma}\label{lem:filtration}
\begin{enumerate}[label=(\alph*)]
\item Let $Q$ be a group, $I$ a set, $f\colon I\to Q$ a map with $f(i)\cm f(j)$ for all $i,j\in I$,
$t,s\colon I\to\Z$, and $\ell$ a list of elements of $I$. Then
\[
\prod_{i\in\ell}f(i)^{t(i)}\cdot\prod_{i\in\ell}f(i)^{s(i)}=\prod_{i\in\ell}f(i)^{t(i)+s(i)}.
\]
For every map $f\colon I\to Q$ and every list $\ell$, $\prod_{i\in\ell}f(i)^0=1$. If $\ell$ has no
repetitions, $i_0\in\ell$ and $k\in\Z$, then $\prod_{i\in\ell}f(i)^{k\ind{i=i_0}}=f(i_0)^k$.
\item Let $p,m\in\N$ and $a,b\in\Co_p$ with $|a|<|b|$ and $|a|+m\le|b|$. Then $Y(a,b)\in\Phi_m$.
Moreover $\Phi_1=G_p$ and $\Phi_{p+1}=1$.
\item Let $p\ge3$ and $m\in\N$. For every arrow $e$ and all $a,b\in\Co_p$ with $|a|<|b|$ and
$|a|+m\le|b|$, $y_eY(a,b)y_e^{-1}\in\Phi_m$. For all $g\in G_p$ and $x\in\Phi_m$,
$gxg^{-1}\in\Phi_m$; thus $\Phi_m$ is a normal subgroup of $G_p$.
\item Let $p\ge3$, $m\ge1$ and $a,b,c,d\in\Co_p$ with $|a|+m\le|b|$ and $|c|+m\le|d|$. Then
$[Y(a,b),Y(c,d)]\in\Phi_{m+1}$.
\item Let $p\ge3$, $m\ge1$ and $g\in\Phi_m$. Then there is $\mathbf n\colon\Delta_m\to\Z$ with
$g\,Z_m(\mathbf n)^{-1}\in\Phi_{m+1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first identity is shown by induction on $\ell$. For $\ell=\lst{}$ both sides are $1$. For a
list $i\ell$ with first element $i$, write $q_t=\prod_{j\in\ell}f(j)^{t(j)}$ and
$q_s=\prod_{j\in\ell}f(j)^{s(j)}$. Since the values of $f$ commute pairwise, $f(i)^{s(i)}$
commutes with $q_t$, and
\[
f(i)^{t(i)}q_t\,f(i)^{s(i)}q_s=f(i)^{t(i)}f(i)^{s(i)}\,q_tq_s
=f(i)^{t(i)+s(i)}\prod_{j\in\ell}f(j)^{t(j)+s(j)}
\]
by the induction hypothesis. The second identity is clear. The third is shown by induction on
$\ell$: if the first element of $\ell$ is $i_0$, the other factors are $f(j)^0=1$ since $i_0$ does
not occur again; otherwise the first factor is $1$ and $i_0$ lies in the rest of the list, which has
no repetitions.

(b) The first assertion holds because $Y(a,b)$ is one of the generators of $\Phi_m$. The group
$G_p$ is generated by the elements $y_e$, and for an arrow $e$ we have $y_e=Y(e_1,e_2)$ with
$|e_1|<|e_2|$ and $|e_1|+1\le|e_2|$; so $\Phi_1=G_p$. A generator of $\Phi_{p+1}$ would satisfy
$|a|+p+1\le|b|\le p$, which is impossible; so the generating set is empty and $\Phi_{p+1}=1$.

(c) Let $e$ be an arrow and $|a|<|b|$, $|a|+m\le|b|$. By \cref{def:steinberg},
$y_e=Y(e_1,e_2)$, and by \cref{lem:basic}(a), $y_eY(a,b)y_e^{-1}=[y_e,Y(a,b)]\,Y(a,b)$.
\begin{itemize}
\item If $e_2=a$, then $|e_1|<|a|<|b|$ and by \cref{prop:steinberg}(a)
$[Y(e_1,a),Y(a,b)]=Y(e_1,b)$. Since $|e_1|<|b|$ and $|e_1|+m\le|a|+m\le|b|$, both
$Y(e_1,b)$ and $Y(a,b)$ lie in $\Phi_m$.
\item If $e_2\ne a$ and $e_1=b$, then $|a|<|b|<|e_2|$, and
$[Y(b,e_2),Y(a,b)]=[Y(a,b),Y(b,e_2)]^{-1}=Y(a,e_2)^{-1}$ by \cref{prop:steinberg}(a); since
$|a|<|e_2|$ and $|a|+m\le|e_2|$, both $Y(a,e_2)^{-1}$ and $Y(a,b)$ lie in $\Phi_m$, and so does
their product $y_eY(a,b)y_e^{-1}$.
\item If $e_2\ne a$ and $e_1\ne b$, then $Y(e_1,e_2)\cm Y(a,b)$ by \cref{prop:steinberg}(b), so
$y_eY(a,b)y_e^{-1}=Y(a,b)\in\Phi_m$.
\end{itemize}
Since $x\mapsto y_exy_e^{-1}$ is a homomorphism, the set of $x\in\Phi_m$ with
$y_exy_e^{-1}\in\Phi_m$ is a subgroup containing the generators of $\Phi_m$; hence
$y_e\Phi_my_e^{-1}\subseteq\Phi_m$. By induction on $n$, $y_e^n\Phi_my_e^{-n}\subseteq\Phi_m$ for
every $n\in\N$. Since $p\ge1$ and $y_e^p=1$, $y_e^{-1}=y_e^{p-1}$, so also
$y_e^{-1}\Phi_my_e\subseteq\Phi_m$. The set of $g\in G_p$ with $g\Phi_mg^{-1}\subseteq\Phi_m$
contains $1$, the generators $y_e$ and their inverses, and is closed under products, since
$(gh)x(gh)^{-1}=g(hxh^{-1})g^{-1}$; as the $y_e$ generate $G_p$, it is all of $G_p$.

(d) Note $|a|<|b|$ and $|c|<|d|$ since $m\ge1$.
\begin{itemize}
\item If $b=c$, then $|a|<|b|<|d|$ and $[Y(a,b),Y(b,d)]=Y(a,d)$ by \cref{prop:steinberg}(a); since
$|a|+m+1\le|a|+2m\le|d|$, it lies in $\Phi_{m+1}$.
\item If $b\ne c$ and $a=d$, then $|c|<|a|<|b|$ and
$[Y(a,b),Y(c,a)]=[Y(c,a),Y(a,b)]^{-1}=Y(c,b)^{-1}$, which lies in $\Phi_{m+1}$ since
$|c|+m+1\le|b|$.
\item Otherwise $Y(a,b)\cm Y(c,d)$ by \cref{prop:steinberg}(b), and the commutator is $1$.
\end{itemize}

(e) By (c) the subgroup $\Phi_{m+1}$ is normal; let $\kappa\colon G_p\to G_p/\Phi_{m+1}$ be the
quotient map and $f(e)=\kappa(Y(e_1,e_2))$ for $e\in\Delta_m$. For $e,e'\in\Delta_m$ we have
$|e_1|+m\le|e_2|$ and $|e'_1|+m\le|e'_2|$, so by (d) $\kappa([Y(e_1,e_2),Y(e'_1,e'_2)])=1$, that is
$f(e)\cm f(e')$. Moreover $\kappa(Z_m(\mathbf n))=\prod_{e\in\delta_m}f(e)^{\mathbf n(e)}$. It suffices to find $\mathbf n$
with $\kappa(g)=\prod_{e\in\delta_m}f(e)^{\mathbf n(e)}$, since then $\kappa(g\,Z_m(\mathbf n)^{-1})=1$. We show by
induction over the generation of $\Phi_m$ that every element of $\Phi_m$ has this form.
\begin{itemize}
\item Let $x=Y(a,b)$ be a generator, with $|a|<|b|$ and $|a|+m\le|b|$, and let $k\in\{1,-1\}$. If
$|a|+m=|b|$, then $(a,b)\in\Delta_m$, and the map $\mathbf n(e)=k\ind{e=(a,b)}$ gives
$\prod_{e\in\delta_m}f(e)^{\mathbf n(e)}=f(a,b)^k=\kappa(x^k)$ by the third identity of (a). If
$|a|+m\ne|b|$, then $|a|+m+1\le|b|$, so $x\in\Phi_{m+1}$, $\kappa(x^k)=1$, and $\mathbf n=0$ works by the
second identity of (a).
\item For $1$ take $\mathbf n=0$.
\item If $\kappa(x)=\prod f(e)^{\mathbf n(e)}$ and $\kappa(z)=\prod f(e)^{\mathbf n'(e)}$, then
$\kappa(xz)=\prod f(e)^{\mathbf n(e)+\mathbf n'(e)}$ by the first identity of (a).
\end{itemize}
Since $\Phi_m$ is generated by the elements $Y(a,b)$ of the first case, every element of $\Phi_m$,
in particular $g$, has the required form.
\end{proof}

\subsection{The matrix model}

For $k\in\N$ let
\[
U_k=\bigl\{g\in\GL_{\Co_p}(\Zm p) : g_{xy}=\ind{x=y}\text{ for all }x,y\in\Co_p\text{ with }
|y|\le|x|+k\bigr\}.
\]
For an arrow $e$ we write $x_e(u)=x_{e_1e_2}(u)$.

\begin{lemma}\label{lem:matrix-model}
\begin{enumerate}[label=(\alph*)]
\item Let $p\in\N$. For every arrow $e$, $e_1\ne e_2$. For every triangle $t$,
\[
x_{t^{ao}}(1)\,x_{t^{ab}}(1)\cm x_{t^{od}}(1)\,x_{t^{bd}}(1)^{-1}
\]
in $\GL_{\Co_p}(\Zm p)$. The homomorphism $F(\Arr_p)\to\GL_{\Co_p}(\Zm p)$ with
$e\mapsto x_e(1)$ sends every relator of $G_p$ to $1$; hence there is a homomorphism
$\pi\colon G_p\to\GL_{\Co_p}(\Zm p)$ with $\pi(y_e)=x_e(1)$ for every arrow $e$.
\item Let $p\ge3$, $n\in\N$ and $a,b\in\Co_p$ with $|b|=|a|+n+1$. Then $\pi(Y(a,b))=x_{ab}(1)$.
\item Let $p,k\in\N$. Then $U_k$ is a submonoid of $\GL_{\Co_p}(\Zm p)$. If $a,b\in\Co_p$ satisfy
$|a|+k<|b|$ and $u\in\Zm p$, then $x_{ab}(u)\in U_k$, and if moreover $c,d\in\Co_p$ satisfy
$|d|=|c|+k+1$, then $x_{ab}(u)_{cd}=u\ind{a=c\text{ and }b=d}$. If $g,h\in U_k$ and
$|b|=|a|+k+1$, then $(gh)_{ab}=g_{ab}+h_{ab}$. If $|b|=|a|+k+1$ and $g_0,\dots,g_{r-1}\in U_k$, then
$(g_0g_1\cdots g_{r-1})_{ab}=\sum_{i<r}(g_i)_{ab}$.
\item Let $p\ge3$ and $m\ge1$. If $g\in\Phi_m$, then $\pi(g)\in U_{m-1}$. For $\mathbf n\colon\Delta_m\to\Z$,
\[
\pi(Z_m(\mathbf n))=\prod_{e\in\delta_m}x_{e_1e_2}(\mathbf n(e)),
\]
with $\mathbf n(e)$ read in $\Zm p$, and $\pi(Z_m(\mathbf n))_{e_1e_2}=\mathbf n(e)$ in $\Zm p$ for every $e\in\Delta_m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For an arrow $e$, $|e_2|=|e_1|+1$, so $e_1\ne e_2$. Let $t=(a,b,d)$ be a triangle and
$o=\ok{|a|+1}$, so $|o|=|a|+1$ by \cref{lem:cube-card}. Comparing sizes, $a\ne o$, $a\ne b$,
$o\ne d$, $b\ne d$ and $d\ne a$; moreover $b\ne o$ by the definition of a triangle. By
\cref{lem:elementary}(a), $x_{bd}(1)^{-1}=x_{bd}(-1)$, and as matrices
\[
x_{ao}(1)x_{ab}(1)=(1+x_1)(1+x_2),\qquad x_{od}(1)x_{bd}(-1)=(1+y_1)(1+y_2)
\]
with $x_1=E_{ao}(1)$, $x_2=E_{ab}(1)$, $y_1=E_{od}(1)$, $y_2=E_{bd}(-1)$. We use
$E_{ij}(u)E_{kl}(v)=0$ for $j\ne k$ and $E_{ij}(u)E_{jl}(v)=E_{il}(uv)$. Then $x_1x_2=0$ as $o\ne a$,
$y_1y_2=0$ as $d\ne b$,
\[
(x_1+x_2)(y_1+y_2)=E_{ad}(1)+E_{ao}(1)E_{bd}(-1)+E_{ab}(1)E_{od}(1)+E_{ad}(-1)=0
\]
because $o\ne b$, and $(y_1+y_2)(x_1+x_2)=0$ because every product has the form
$E_{\cdot d}E_{a\cdot}$ with $d\ne a$. By \cref{lem:elementary}(d) (if $x_1x_2=0$, $y_1y_2=0$ and
$(x_1+x_2)(y_1+y_2)=0=(y_1+y_2)(x_1+x_2)$, then $(1+x_1)(1+x_2)$ and $(1+y_1)(1+y_2)$ commute) the
two products commute.

The relators are sent to $1$: for (i), $x_e(1)^p=x_e(p\cdot1)=x_e(0)=1$ by \cref{lem:elementary}(a), as
$p\cdot1=0$ in $\Zm p$; for (ii), if $e,e'$ do not touch then $e_2\ne e'_1$ and $e'_2\ne e_1$, and
$x_e(1)\cm x_{e'}(1)$ by \cref{lem:elementary}(b) since $e_1\ne e_2$ and $e'_1\ne e'_2$; for (iii), this
is the commutation just shown. The homomorphism $\pi$ is the induced homomorphism of the quotient.

(b) Induction on $n$. For $n=0$, $Y(a,b)=y_{(a,b)}$ and $\pi(y_{(a,b)})=x_{ab}(1)$. For $n+1$, let
$o=\ok{|a|+1}$, so $|o|=|a|+1$ and $|b|=|o|+n+1$. By \cref{def:steinberg} and the induction
hypothesis,
\[
\pi(Y(a,b))=[\pi(Y(a,o)),\pi(Y(o,b))]=[x_{ao}(1),x_{ob}(1)]=x_{ab}(1\cdot1)
\]
by \cref{lem:elementary}(c), since $a,o,b$ are pairwise distinct (their sizes differ).

(c) Clearly $1\in U_k$. Let $g,h\in U_k$ and $|y|\le|x|+k$. Then $(gh)_{xy}=\sum_zg_{xz}h_{zy}$.
For $z\ne x$ the term vanishes: if $|z|\le|x|+k$ then $g_{xz}=\ind{x=z}=0$; otherwise
$|z|>|x|+k\ge|y|$, so $|y|\le|z|+k$, $z\ne y$ and $h_{zy}=0$. Hence
$(gh)_{xy}=g_{xx}h_{xy}=h_{xy}=\ind{x=y}$, and $gh\in U_k$.

Let $|a|+k<|b|$. Then $a\ne b$ and $x_{ab}(u)=1+E_{ab}(u)$. For $|y|\le|x|+k$ the entry is
$\ind{x=y}+u\ind{a=x\text{ and }b=y}$, and $a=x$, $b=y$ is impossible since it would give
$|b|\le|a|+k$. So $x_{ab}(u)\in U_k$. If $|d|=|c|+k+1$, then $c\ne d$ and the $(c,d)$ entry is
$u\ind{a=c\text{ and }b=d}$.

Let $g,h\in U_k$ and $|b|=|a|+k+1$, so $a\ne b$. In $(gh)_{ab}=\sum_zg_{az}h_{zb}$ the terms
$z=a$ and $z=b$ give $g_{aa}h_{ab}+g_{ab}h_{bb}=h_{ab}+g_{ab}$, since $|a|\le|a|+k$ and
$|b|\le|b|+k$. For $z\notin\{a,b\}$: if $|z|\le|a|+k$ then $g_{az}=0$; otherwise
$|z|\ge|a|+k+1=|b|$, so $|b|\le|z|+k$ and $h_{zb}=\ind{z=b}=0$. The statement about products of
$r$ factors follows by induction on $r$: for $r=0$ the entry of $1$ at $(a,b)$ is $0$ because
$a\ne b$, and for $r\ge1$ apply the case of two factors to $g_0$ and $g_1\cdots g_{r-1}$, which lies
in $U_k$ because $U_k$ is a submonoid.

(d) The set of $g\in\Phi_m$ with $\pi(g)\in U_{m-1}$ contains $1$ and is closed under products, since
$U_{m-1}$ is a submonoid and $\pi$ a homomorphism. It contains every generator $Y(a,b)$ of $\Phi_m$
and its inverse: by (b), $\pi(Y(a,b))=x_{ab}(1)$ and $\pi(Y(a,b)^{-1})=x_{ab}(-1)$ by
\cref{lem:elementary}, and both lie in $U_{m-1}$ by (c) since $|a|+m-1<|b|$. Since $\Phi_m$ is
generated by these elements, $\pi(\Phi_m)\subseteq U_{m-1}$.

For $e\in\Delta_m$, $|e_2|=|e_1|+(m-1)+1$, so $\pi(Y(e_1,e_2))=x_{e_1e_2}(1)$ by (b), and by
\cref{lem:elementary}(a), $x_{e_1e_2}(1)^{\mathbf n(e)}=x_{e_1e_2}(\mathbf n(e)\cdot1)$ for the integer $\mathbf n(e)$. This gives
the formula for $\pi(Z_m(\mathbf n))$. Each factor $x_{e_1e_2}(\mathbf n(e))$ lies in $U_{m-1}$ by (c), as
$|e_1|+m-1<|e_2|$. Let $e^0\in\Delta_m$. By (c) the $(e^0_1,e^0_2)$ entry of the product is the sum
over $e\in\delta_m$ of the entries $x_{e_1e_2}(\mathbf n(e))_{e^0_1e^0_2}=\mathbf n(e)\ind{e=e^0}$, which is $\mathbf n(e^0)$
because $\delta_m$ enumerates $\Delta_m$ without repetitions.
\end{proof}

\begin{theorem}\label{thm:faithful}
Let $p\ge3$. Then the homomorphism $\pi\colon G_p\to\GL_{\Co_p}(\Zm p)$ of
\cref{lem:matrix-model} is injective.
\end{theorem}

\begin{proof}
Let $g\in G_p$ with $\pi(g)=1$. We show by induction on $m$ that $g\in\Phi_m$ for every $m$ with
$1\le m\le p+1$. For $m=1$ this holds since $\Phi_1=G_p$ (\cref{lem:filtration}(b)). Let
$1\le m$, $m+1\le p+1$ and $g\in\Phi_m$. By \cref{lem:filtration}(e) there is
$\mathbf n\colon\Delta_m\to\Z$ with $h=g\,Z_m(\mathbf n)^{-1}\in\Phi_{m+1}$. By \cref{lem:matrix-model}(d),
$\pi(h)\in U_m$. Each factor $Y(e_1,e_2)^{\mathbf n(e)}$ of $Z_m(\mathbf n)$ lies in $\Phi_m$ by
\cref{lem:filtration}(b), hence $Z_m(\mathbf n)\in\Phi_m$ and $\pi(Z_m(\mathbf n))\in U_{m-1}$. Since
$U_m\subseteq U_{m-1}$, \cref{lem:matrix-model}(c) applies to the product $\pi(h)\pi(Z_m(\mathbf n))=\pi(g)$
at every $e\in\Delta_m$, where $|e_2|=|e_1|+(m-1)+1$:
\[
\pi(g)_{e_1e_2}=\pi(h)_{e_1e_2}+\pi(Z_m(\mathbf n))_{e_1e_2}.
\]
The left side is $0$ because $\pi(g)=1$ and $e_1\ne e_2$. The first term on the right is $0$ because
$\pi(h)\in U_m$ and $|e_2|=|e_1|+m$. The second is $\mathbf n(e)$ read in $\Zm p$, by
\cref{lem:matrix-model}(d). Hence $p$ divides $\mathbf n(e)$, say $\mathbf n(e)=pc_e$, and
$Y(e_1,e_2)^{\mathbf n(e)}=(Y(e_1,e_2)^p)^{c_e}=1$ by \cref{prop:steinberg}(c), as $|e_1|<|e_2|$. Thus
$Z_m(\mathbf n)=1$ and $g=h\in\Phi_{m+1}$.

With $m=p+1$ we get $g\in\Phi_{p+1}=1$ by \cref{lem:filtration}(b).
\end{proof}

\begin{corollary}\label{cor:transfer}
Let $p\in\N$, let $H$ be a group and $\eta\colon\Arr_p\to H$ a map, and let
$\hat\eta\colon F(\Arr_p)\to H$ be the homomorphism with $\hat\eta(e)=\eta(e)$.
\begin{enumerate}[label=(\alph*)]
\item Suppose that $\eta(e)^p=1$ for every arrow $e$, that $\eta(e)\cm\eta(e')$ for all arrows $e,e'$
that do not touch, and that
$\eta(t^{ao})\eta(t^{ab})\cm\eta(t^{od})\eta(t^{bd})^{-1}$ for every triangle $t$. Then $\hat\eta$
sends every relator of $G_p$ to $1$.
\item Let $p\ge3$ and suppose that $\hat\eta$ sends every relator of $G_p$ to $1$. Let
$\hat x\colon F(\Arr_p)\to\GL_{\Co_p}(\Zm p)$ be the homomorphism with $\hat x(e)=x_e(1)$. If
$u,u'\in F(\Arr_p)$ satisfy $\hat x(u)=\hat x(u')$, then $\hat\eta(u)=\hat\eta(u')$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The images of the relators (i), (ii), (iii) of \cref{def:steinberg} under $\hat\eta$ are
$\eta(e)^p$, $[\eta(e),\eta(e')]$ and
$[\eta(t^{ao})\eta(t^{ab}),\eta(t^{od})\eta(t^{bd})^{-1}]$, which are $1$ by the hypotheses.

(b) Let $\kappa\colon F(\Arr_p)\to G_p$ be the quotient map. Since $\hat\eta$ kills the relators,
there is a homomorphism $\psi\colon G_p\to H$ with $\psi(y_e)=\eta(e)$; the homomorphisms
$\psi\circ\kappa$ and $\hat\eta$ agree on the free generators, so $\psi\circ\kappa=\hat\eta$. In the
same way $\pi\circ\kappa=\hat x$ for the homomorphism $\pi$ of \cref{lem:matrix-model}. Hence
$\pi(\kappa(u))=\hat x(u)=\hat x(u')=\pi(\kappa(u'))$, so $\kappa(u)=\kappa(u')$ by
\cref{thm:faithful}, and $\hat\eta(u)=\psi(\kappa(u))=\psi(\kappa(u'))=\hat\eta(u')$.
\end{proof}

\section{The cube identity}\label{sec:cube}

This section proves an identity between matrices indexed by $\Co_p$ over $\Zm p$: for a prime
$p\ge3$, the product $\sX^{(p+1)/2}\sY^{(p-1)/2}$ of powers of the products
$\sX=\prod_i(1+X_i)$ and $\sY=\prod_i(1+CX_iC)$ is the transvection $1+E_{\emptyset,\nset p}(1)$
(\cref{prop:top}). It rests on two facts modulo $p$: $\sX-E_{\emptyset,\nset p}(1)$ is the truncated
exponential of $\nabla=\sum_iX_i$ (\cref{lem:zeta}), and $\Theta$ is an idempotent commuting with $\nabla$
(\cref{lem:pmat}), so that $C=1-2\Theta$ fixes $\sX-E_{\emptyset,\nset p}(1)$ and negates
$E_{\emptyset,\nset p}(1)$ (\cref{lem:cmat,lem:sigma}). We also show that every factor $1+M_{f,i}$
splits, layer by layer, into a product of commuting matrices $1+E_{e_1e_2}(u)$ along arrows
(\cref{lem:layer-factor,lem:cube-ops}); these are the rows $\cn{bk}(f,i,k)$ and $\cn{cb}(f,i)$ of
the template system. \Cref{sec:template} combines these facts with \cref{cor:transfer}.

Throughout, $p\in\N$, matrices have rows and columns indexed by $\Co_p$ and entries in $\Zm p$, and
$X_i$, $\Theta$, $C$, $M_{f,i}$ are the matrices of \cref{def:cube-matrices}. For $a,b\in\Co_p$ and
$u\in\Zm p$, $E_{ab}(u)$ is the matrix with entry $u$ at $(a,b)$ and $0$ elsewhere; for natural
numbers and integers occurring as entries we mean their residues in $\Zm p$. In this section
\[
\nabla=\sum_{i\in\nset p}X_i,\qquad T=E_{\emptyset,\nset p}(1),\qquad
\sigma_\ell=\prod_{i\in\ell}(1+X_i)
\]
for a list $\ell$ of elements of $\nset p$, $\sX=\sigma_{\lst{0,1,\dots,p-1}}$ and
$\sY=\prod_{i=0}^{p-1}(1+M_{\cn{true},i})$, products taken in the order of the list. Every
hypothesis on $p$ is stated where it is used.

\subsection{Counting matrices}

\begin{lemma}\label{lem:xmat}
Let $p\in\N$, $R,S\in\Co_p$, and let $A$, $M$ be matrices.
\begin{enumerate}[label=(\alph*)]
\item Let $i,j\in\nset p$. Then $(X_i)_{R,S}=\ind{i\in S\text{ and }R=S\setminus\{i\}}$ and
$(X_iX_j)_{R,S}=\ind{j\in S,\ i\in S\setminus\{j\}\text{ and }R=(S\setminus\{j\})\setminus\{i\}}$.
Moreover $X_iX_j=X_jX_i$ and $X_i^2=0$.
\item Let $i\in\nset p$. Then $((1+X_i)M)_{R,S}=M_{R,S}+\ind{i\notin R}\,M_{R\cup\{i\},S}$, where the second term is $0$ if
$i\in R$. Moreover $(AX_i)_{R,S}=A_{R,S\setminus\{i\}}$ if $i\in S$ and $(AX_i)_{R,S}=0$ if
$i\notin S$; and $(X_iA)_{R,S}=A_{R\cup\{i\},S}$ if $i\notin R$ and $(X_iA)_{R,S}=0$ if $i\in R$.
\item If the list $\ell$ has no repetitions, then
$(\sigma_\ell)_{R,S}=\ind{R\subseteq S\text{ and }S\setminus R\subseteq\{i:i\in\ell\}}$.
\item For $k\in\N$, $(\nabla^k)_{R,S}=k!$ if $R\subseteq S$ and $|S\setminus R|=k$, and $(\nabla^k)_{R,S}=0$
otherwise.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first formula is \cref{def:cube-matrices}. In $(X_iX_j)_{R,S}=\sum_U(X_i)_{R,U}(X_j)_{U,S}$
only $U=S\setminus\{j\}$ can give a nonzero term, and only if $j\in S$; so the entry is
$\ind{j\in S}(X_i)_{R,S\setminus\{j\}}$, which is the stated value. If $i=j$, the matrices commute
trivially. If $i\ne j$, then $(S\setminus\{j\})\setminus\{i\}=(S\setminus\{i\})\setminus\{j\}$, and
$j\in S$, $i\in S\setminus\{j\}$ holds if and only if $i\in S$, $j\in S\setminus\{i\}$; so the
entries of $X_iX_j$ and $X_jX_i$ agree. Finally $i\in S\setminus\{i\}$ never holds, so $X_i^2=0$.

(b) $((1+X_i)M)_{R,S}=M_{R,S}+\sum_U(X_i)_{R,U}M_{U,S}$. By the entry formula of (a), the
summand for $U$ can contribute only when $i\in U$ and $R=U\setminus\{i\}$, and then
$(X_i)_{R,U}=1$. If $i\in R$, no $U$ satisfies this, so the sum is $0$; if $i\notin R$, the unique
such index is $U=R\cup\{i\}$, and the sum is $M_{R\cup\{i\},S}$. This gives the first formula and,
subtracting $M_{R,S}$, the formula for $X_iA$. For $AX_i$: $(AX_i)_{R,S}=\sum_UA_{R,U}(X_i)_{U,S}$,
and the summand for $U$ can contribute only when $i\in S$ and $U=S\setminus\{i\}$, with
$(X_i)_{U,S}=1$; so the sum is $A_{R,S\setminus\{i\}}$ if $i\in S$ and $0$ otherwise.

(c) Induction on $\ell$. For $\ell=\lst{}$, $\sigma_\ell=1$, and $R=S$ holds if and only if
$R\subseteq S$ and $S\setminus R=\emptyset$. Let $\ell=i\ell'$, where $i\notin\ell'$ and $\ell'$ has
no repetitions, and let $L'$ be the set of elements of $\ell'$. By (b) and the induction hypothesis,
\[
(\sigma_\ell)_{R,S}=\ind{R\subseteq S,\ S\setminus R\subseteq L'}
+\ind{i\notin R}\ind{R\cup\{i\}\subseteq S,\ S\setminus(R\cup\{i\})\subseteq L'}.
\]
We compare with $\ind{R\subseteq S,\ S\setminus R\subseteq L'\cup\{i\}}$ in four cases.
\begin{itemize}
\item $i\in S$, $i\in R$: the second term is $0$, and since $i\notin S\setminus R$,
$S\setminus R\subseteq L'\cup\{i\}$ if and only if $S\setminus R\subseteq L'$.
\item $i\in S$, $i\notin R$: the first term is $0$ because $i\in S\setminus R$ and $i\notin L'$; and
$R\cup\{i\}\subseteq S$, $S\setminus(R\cup\{i\})\subseteq L'$ holds if and only if $R\subseteq S$,
$S\setminus R\subseteq L'\cup\{i\}$.
\item $i\notin S$, $i\in R$: then $R\not\subseteq S$, and both sides are $0$.
\item $i\notin S$, $i\notin R$: the second term is $0$ because $R\cup\{i\}\not\subseteq S$, and
$S\setminus R\subseteq L'\cup\{i\}$ if and only if $S\setminus R\subseteq L'$, as $i\notin S$.
\end{itemize}

(d) Induction on $k$. For $k=0$, $\nabla^0=1$, $0!=1$, and $R=S$ holds if and only if $R\subseteq S$ and
$|S\setminus R|=0$. For $k+1$, $\nabla^{k+1}=\nabla^k\nabla=\sum_i\nabla^kX_i$, and by (b) and the induction
hypothesis the $i$-th term at $(R,S)$ is $\ind{i\in S}(\nabla^k)_{R,S\setminus\{i\}}$.
Suppose $R\subseteq S$ and $|S\setminus R|=k+1$. If $i\notin S$ the term is $0$; if $i\in R$, then
$R\not\subseteq S\setminus\{i\}$ and the term is $0$; if $i\in S\setminus R$, then
$R\subseteq S\setminus\{i\}$ and $|(S\setminus\{i\})\setminus R|=k$, so the term is $k!$. The sum is
$|S\setminus R|\cdot k!=(k+1)!$. Otherwise every term is $0$: if $i\in S$, $R\subseteq S\setminus\{i\}$
and $|(S\setminus\{i\})\setminus R|=k$, then $i\in S\setminus R$, $R\subseteq S$ and
$|S\setminus R|=k+1$.
\end{proof}

\begin{lemma}\label{lem:zeta}
\begin{enumerate}[label=(\alph*)]
\item Let $p\in\N$ and $R,S\in\Co_p$. Then $(\sX)_{R,S}=\ind{R\subseteq S}$ and
$T_{R,S}=\ind{R=\emptyset\text{ and }S=\nset p}$. Moreover $|S\setminus R|=p$ if and only if
$R=\emptyset$ and $S=\nset p$.
\item Let $p$ be prime. Then
\[
\sX-T=\sum_{j=0}^{p-1}(j!)^{-1}\nabla^j.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The list $\lst{0,\dots,p-1}$ has no repetitions and its set of elements is $\nset p$, which
contains $S\setminus R$; so the first formula is \cref{lem:xmat}(c). The second is the definition of
$T$. If $|S\setminus R|=p$, then $S\setminus R=\nset p$, so every element of $\nset p$ lies in $S$
and not in $R$; that is, $R=\emptyset$ and $S=\nset p$. The converse is clear.

(b) For $j<p$, $p$ does not divide $j!$ because $p$ is prime, so $j!$ is invertible in $\Zm p$. By
\cref{lem:xmat}(d) the $(R,S)$ entry of the right side is
$\sum_{j<p}\ind{R\subseteq S\text{ and }|S\setminus R|=j}$. If $R\not\subseteq S$, this is $0$, and so
is the left side, since $R=\emptyset$ would give $R\subseteq S$. If $R\subseteq S$, the right side is
$\ind{|S\setminus R|<p}$ and the left side is $1-\ind{R=\emptyset,\ S=\nset p}$. Since
$|S\setminus R|\le p$, with equality if and only if $R=\emptyset$ and $S=\nset p$ by (a), the two
agree.
\end{proof}

\begin{lemma}\label{lem:pmat}
\begin{enumerate}[label=(\alph*)]
\item Let $p$ be prime and $k\in\N$ with $k\le p-1$. Then $\binom{p-1}k=(-1)^k$ in $\Zm p$.
\item Let $p\in\N$, $z\in\nset p$ and $j\ge1$. Then the number of $U\in\Co_p$ with $|U|=j$ and
$z\in U$ is $\binom{p-1}{j-1}$.
\item Let $p\in\N$ with $0\in\nset p$, and $R,S\in\Co_p$. Then $\Theta_{R,S}=(-1)^{|S|-1}$ if $|R|=|S|$,
$|S|\ge1$ and $0\in S$, and $\Theta_{R,S}=0$ otherwise. If $p$ is prime, then $0\in\nset p$.
\item Let $p\in\N$ and $R,S\in\Co_p$. Then
\[
(\Theta\nabla)_{R,S}=\sum_{i\in S}\Theta_{R,S\setminus\{i\}},\qquad
(\nabla\Theta)_{R,S}=\sum_{i\in\nset p\setminus R}\Theta_{R\cup\{i\},S}.
\]
\item Let $p$ be prime. Then $\Theta^2=\Theta$ and $\Theta\nabla=\nabla\Theta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Induction on $k$. For $k=0$ both sides are $1$. Let $k+1\le p-1$. Since $p$ is prime and
$1\le k+1<p$, $p$ divides $\binom p{k+1}$, and Pascal's rule gives
$\binom p{k+1}=\binom{p-1}k+\binom{p-1}{k+1}$. In $\Zm p$ and by the induction hypothesis,
$0=(-1)^k+\binom{p-1}{k+1}$, so $\binom{p-1}{k+1}=(-1)^{k+1}$.

(b) The maps $U\mapsto U\setminus\{z\}$ and $V\mapsto V\cup\{z\}$ are inverse bijections between the
sets $U$ of size $j$ containing $z$ and the subsets $V$ of $\nset p\setminus\{z\}$ of size $j-1$,
which number $\binom{p-1}{j-1}$.

(c) By \cref{def:cube-matrices}, $\Theta_{R,S}$ is $(-1)^{|S|-1}$ if $|R|=|S|$, $|S|\ge1$ and $S$
contains an element equal to $0$, that is, $0\in S$. If $p$ is prime, then $p\ge1$.

(d) Since $\nabla=\sum_iX_i$, this is \cref{lem:xmat}(b) applied to $A=\Theta$, summed over $i\in\nset p$.

(e) By (c), $0\in\nset p$ and $\Theta$ is given by the formula of (c). Consider
$(\Theta^2)_{R,S}=\sum_U\Theta_{R,U}\Theta_{U,S}$. Suppose $|R|=|S|$, $|S|\ge1$ and $0\in S$. Then the term for $U$
is nonzero only if $|U|=|S|$ and $0\in U$, and in that case it is
$(-1)^{|U|-1}(-1)^{|S|-1}=(-1)^{2(|S|-1)}=1$. So
\[
(\Theta^2)_{R,S}=\sum_U(-1)^{|U|-1}(-1)^{|S|-1}\ind{|U|=|S|,\ 0\in U}
=\#\{U:|U|=|S|,\ 0\in U\}=\binom{p-1}{|S|-1}=(-1)^{|S|-1}=\Theta_{R,S}
\]
by (b) and (a), where $|S|-1\le p-1$. Otherwise $\Theta_{R,S}=0$, and every term vanishes: $\Theta_{U,S}\ne0$
requires $|U|=|S|$, $|S|\ge1$ and $0\in S$, and then $\Theta_{R,U}\ne0$ would require $|R|=|U|=|S|$.

For $\Theta\nabla=\nabla\Theta$ we compare the entries given by (d), using (c).

Suppose first $|S|=|R|+1$ and $0\in S$. For $i\notin R$, $|R\cup\{i\}|=|S|$, so the term
$\Theta_{R\cup\{i\},S}$ is $(-1)^{|S|-1}=(-1)^{|R|}$; there are $p-|R|$ such $i$, so
$(\nabla\Theta)_{R,S}=(p-|R|)(-1)^{|R|}=-|R|(-1)^{|R|}$ in $\Zm p$. If $|R|\ge1$, then for $i\in S$ we have
$|S\setminus\{i\}|=|R|\ge1$, and the term $\Theta_{R,S\setminus\{i\}}$ is $(-1)^{|R|-1}$ if $i\ne0$ and
$0$ if $i=0$; there are $|S|-1=|R|$ elements $i\in S\setminus\{0\}$, so
$(\Theta\nabla)_{R,S}=|R|(-1)^{|R|-1}=-|R|(-1)^{|R|}$. If $|R|=0$, then $(\nabla\Theta)_{R,S}=0$, and every term of
$(\Theta\nabla)_{R,S}$ is $0$ because $|S\setminus\{i\}|=0$.

Otherwise both sums vanish term by term: a nonzero term $\Theta_{R,S\setminus\{i\}}$ with $i\in S$
requires $|R|=|S|-1$ and $0\in S\setminus\{i\}\subseteq S$, and a nonzero term $\Theta_{R\cup\{i\},S}$
with $i\notin R$ requires $|R|+1=|S|$ and $0\in S$.
\end{proof}

\begin{lemma}\label{lem:cmat}
\begin{enumerate}[label=(\alph*)]
\item Let $p$ be prime. Then $C^2=1$, $C\nabla=\nabla C$ and $C(\sX-T)=(\sX-T)C$.
\item Let $p\in\N$ and $R,S\in\Co_p$. Then $C_{R,S}=\ind{R=S}-2\Theta_{R,S}$. If $C_{R,S}\ne0$, then
$|R|=|S|$. Moreover $C_{R,\emptyset}=\ind{R=\emptyset}$.
\item Let $p$ be a prime with $p\ge3$ and $S\in\Co_p$. Then $\Theta_{\nset p,S}=\ind{S=\nset p}$,
$C_{\nset p,S}=-\ind{S=\nset p}$, and $CTC=-T$.
\item Let $D$ be a finite set, $K$ a ring, $A,B$ matrices indexed by $D$ over $K$, $i,j,R,S\in D$
and $c\in K$. Then $(AE_{ij}(c)B)_{R,S}=A_{R,i}\,c\,B_{j,S}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(d) Only the term $U=j$ of $\sum_U(AE_{ij}(c))_{R,U}B_{U,S}$ can be nonzero, and
$(AE_{ij}(c))_{R,j}=A_{R,i}c$.

(a) $C^2=(1-2\Theta)^2=1-4\Theta+4\Theta^2=1$ by \cref{lem:pmat}(e). Since $\Theta\nabla=\nabla\Theta$, also $C\nabla=\nabla C$. By
\cref{lem:zeta}(b), $\sX-T$ is a linear combination of powers of $\nabla$, all of which commute with $C$.

(b) The formula is the definition $C=1-2\Theta$. If $|R|\ne|S|$, then $R\ne S$ and $\Theta_{R,S}=0$ by
\cref{def:cube-matrices}, so $C_{R,S}=0$. Since $|\emptyset|\ge1$ fails, $\Theta_{R,\emptyset}=0$ and
$C_{R,\emptyset}=\ind{R=\emptyset}$.

(c) By \cref{lem:pmat}(c), if $S=\nset p$ then $|\nset p|=|S|=p\ge1$ and $0\in S$, so
$\Theta_{\nset p,S}=(-1)^{p-1}=1$ because $p$ is an odd prime. If $S\ne\nset p$, then $|S|\ne p$, since
a subset of $\nset p$ of size $p$ is $\nset p$, so $\Theta_{\nset p,S}=0$. By (b),
$C_{\nset p,S}=\ind{S=\nset p}-2\ind{S=\nset p}=-\ind{S=\nset p}$. By (d) and (b),
$(CTC)_{R,S}=C_{R,\emptyset}\cdot1\cdot C_{\nset p,S}=-\ind{R=\emptyset}\ind{S=\nset p}=-T_{R,S}$.
\end{proof}

\subsection{The top identity}

\begin{lemma}\label{lem:sigma}
\begin{enumerate}[label=(\alph*)]
\item Let $p\in\N$. Then $\sX T=T$ and $T\sX=T$. If $p$ is prime, then $T^2=0$.
\item Let $p$ be prime. Then $\sY=C\sX C$. If moreover $p\ge3$, then $\sY=\sX-2T$ and
$\sY=\sX(1-2T)$.
\item Let $p\in\N$. Then $\sX^p=1$.
\item Let $p$ be prime and $n\in\N$. Then $(1-2T)^n=1-2nT$.
\item The following hold. In a monoid with an element $C'$ such that $C'C'=1$, for every map $f$ into
the monoid and every list $\ell$, $\prod_{x\in\ell}C'f(x)C'=C'\bigl(\prod_{x\in\ell}f(x)\bigr)C'$.
In a ring, if $X^2=0$ then $(1+X)^n=1+nX$ for every $n\in\N$, and if $A\cm B$ then
$(1+A)\cm(1+B)$. In a monoid, if the elements of a list $\ell$ commute pairwise, then
$\bigl(\prod_{x\in\ell}x\bigr)^n=\prod_{x\in\ell}x^n$. For every matrix $M$ over $\Zm p$, $pM=0$.
For a finite set $D$, a ring $K$, a matrix $A$ indexed by $D$, $i,j,R,S\in D$ and $c\in K$:
$(AE_{ij}(c))_{R,S}=\ind{j=S}A_{R,i}c$ and $(E_{ij}(c)A)_{R,S}=\ind{i=R}\,cA_{j,S}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(e) The first identity follows by induction on $\ell$, using
$C'f(a)C'\cdot C'qC'=C'f(a)qC'$. The second follows by induction on $n$:
$(1+nX)(1+X)=1+(n+1)X+nX^2=1+(n+1)X$. The third: $(1+A)(1+B)=1+A+B+AB$ and $AB=BA$. The fourth
follows by induction on $\ell$: the first element $a$ commutes with the product $q$ of the rest, so
$(aq)^n=a^nq^n$. The fifth holds because $p=0$ in $\Zm p$. The last two: only column $j$ of
$AE_{ij}(c)$ can be nonzero, with entries $A_{R,i}c$, and only row $i$ of $E_{ij}(c)A$ can be
nonzero, with entries $cA_{j,S}$.

(a) By (e) and \cref{lem:zeta}(a),
$(\sX T)_{R,S}=\ind{S=\nset p}(\sX)_{R,\emptyset}=\ind{S=\nset p}\ind{R\subseteq\emptyset}=T_{R,S}$
and $(T\sX)_{R,S}=\ind{R=\emptyset}(\sX)_{\nset p,S}=\ind{R=\emptyset}\ind{\nset p\subseteq S}
=T_{R,S}$. If $p$ is prime, then $p\ge1$, so $\nset p\ne\emptyset$ and
$T^2=E_{\emptyset,\nset p}(1)E_{\emptyset,\nset p}(1)=0$.

(b) Since $C^2=1$ (\cref{lem:cmat}(a)), $1+M_{\cn{true},i}=1+CX_iC=C(1+X_i)C$, and the first
identity of (e) gives $\sY=C\sX C$. If $p\ge3$, then by \cref{lem:cmat}(a),(c),
\[
\sY=C(\sX-T)C+CTC=(\sX-T)C^2-T=\sX-2T,
\]
and $\sX(1-2T)=\sX-2\sX T=\sX-2T$ by (a).

(c) The factors $1+X_i$ commute pairwise by \cref{lem:xmat}(a) and (e), so by (e),
$\sX^p=\prod_i(1+X_i)^p=\prod_i(1+pX_i)=1$, using $X_i^2=0$ and $pX_i=0$.

(d) Induction on $n$: $(1-2nT)(1-2T)=1-2T-2nT+4nT^2=1-2(n+1)T$ by (a).
\end{proof}

\begin{proposition}\label{prop:top}
Let $p$ be a prime with $p\ge3$. Then
\[
\sX^{(p+1)/2}\,\sY^{(p-1)/2}=1+T.
\]
\end{proposition}

\begin{proof}
By \cref{lem:sigma}(a), $\sX(1-2T)=\sX-2T=(1-2T)\sX$, so $\sX$ and $1-2T$ commute. Since $p$ is an
odd prime, $p=2k+1$ with $k\in\N$, and $(p+1)/2=k+1$, $(p-1)/2=k$. By \cref{lem:sigma}(b),(c),(d)
and this commutation,
\[
\sX^{k+1}\sY^k=\sX^{k+1}\bigl(\sX(1-2T)\bigr)^k=\sX^{k+1}\sX^k(1-2T)^k=\sX^p(1-2kT)=1-2kT.
\]
Finally $2k=p-1=-1$ in $\Zm p$, so $1-2kT=1+T$.
\end{proof}

\subsection{Factorisation by layers}

A matrix $M$ is \emph{one-step} if $M_{R,S}\ne0$ implies $|S|=|R|+1$. For a matrix $M$ and
$k\in\N$ let $\seg_kM$ be the matrix with $(\seg_kM)_{R,S}=M_{R,S}$ if $|R|=k$ and
$(\seg_kM)_{R,S}=0$ otherwise. For $k\in\N$ and a matrix $M$ let $\ell_k(M)$ be the list of the
arrows $e$ of $\arrList_p$ with $|e_1|=k$ and $M_{e_1e_2}\ne0$, in the order of $\arrList_p$.

\begin{lemma}\label{lem:layer-factor}
Let $p\in\N$ and let $M$ be a matrix.
\begin{enumerate}[label=(\alph*)]
\item Let $K$ be a ring, $a\in K$ and $\ell$ a list of elements of $K$. If $ab=0$ for every $b\in\ell$,
then $a\sum_{b\in\ell}b=0$. If $ab=0$ for all $a,b\in\ell$, then
$\prod_{a\in\ell}(1+a)=1+\sum_{a\in\ell}a$.
\item If $M$ is one-step and $M^2=0$, then $\seg_kM\cdot\seg_{k'}M=0$ for all $k,k'\in\N$.
\item If $M$ is one-step, then $\sum_{k=0}^{p-1}\seg_kM=M$. If moreover $M^2=0$, then
$\prod_{k=0}^{p-1}(1+\seg_kM)=1+M$, the product taken in the order $k=0,1,\dots,p-1$.
\item Every $a\in\Co_p$ lies in $\coList_p$, every arrow lies in $\arrList_p$, and $\arrList_p$ has no
repetitions.
\item If $M$ is one-step and $k\in\N$, then
\[
\prod_{e\in\ell_k(M)}\bigl(1+E_{e_1e_2}(M_{e_1e_2})\bigr)=1+\seg_kM,
\]
the product taken in the order of $\ell_k(M)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Both by induction on $\ell$. For the second, if $\ell=a\ell'$, then by the induction hypothesis
$(1+a)\prod_{b\in\ell'}(1+b)=(1+a)(1+s')$ with $s'=\sum_{b\in\ell'}b$, and $as'=0$ by the first claim,
so the product is $1+a+s'$.

(b) Consider $\sum_U(\seg_kM)_{R,U}(\seg_{k'}M)_{U,S}$. A term with $M_{R,U}=0$ vanishes. If
$M_{R,U}\ne0$, then $|U|=|R|+1$; the term vanishes if $|R|\ne k$, and if $|R|=k$ but $k'\ne k+1$
then $|U|\ne k'$ and it vanishes as well. If $|R|=k$ and $k'=k+1$, the term is $M_{R,U}M_{U,S}$.
So the entry is $\ind{|R|=k,\ k'=k+1}(M^2)_{R,S}=0$.

(c) The $(R,S)$ entry of the sum is $\sum_{k<p}\ind{|R|=k}M_{R,S}$. If $M_{R,S}=0$ it is $0$. If
$M_{R,S}\ne0$, then $|R|+1=|S|\le p$, so $|R|<p$ and exactly the term $k=|R|$ contributes, giving
$M_{R,S}$. For the product apply (a) to the list $\lst{\seg_0M,\dots,\seg_{p-1}M}$, all of whose
products vanish by (b), and use the first claim.

(d) For $a\in\Co_p$, the sublist of $\lst{0,\dots,p-1}$ formed by the elements of $a$ has the set of
elements $a$, so $a\in\coList_p$. For an arrow $(a,b)$, $a$ and $b$ lie in $\coList_p$ and
$|b|=|a|+1$, so the pair $(a,b)$ occurs in the list from which $\arrList_p$ is formed
(\cref{def:cube-lists}); keeping only the last occurrence of every element preserves membership
and yields a list without repetitions.

(e) Let $\ell$ be the list of the matrices $E_{e_1e_2}(M_{e_1e_2})$ for $e\in\ell_k(M)$. For
$e,e'\in\ell_k(M)$ we have $|e_2|=k+1$ and $|e'_1|=k$, so $e_2\ne e'_1$ and
$E_{e_1e_2}(M_{e_1e_2})E_{e'_1e'_2}(M_{e'_1e'_2})=0$. By (a) the product equals
$1+\sum_{e\in\ell_k(M)}E_{e_1e_2}(M_{e_1e_2})$. The list $\ell_k(M)$ has no repetitions, being a
sublist of $\arrList_p$ (by (d)). Consider the entry at $(R,S)$. If $|R|=k$ and $M_{R,S}\ne0$, then
$|S|=|R|+1$ because $M$ is one-step, so $(R,S)$ is an arrow; it lies in $\arrList_p$ by (d), hence in
$\ell_k(M)$, and it is the only $e\in\ell_k(M)$ contributing to the entry, which is therefore
$M_{R,S}=(\seg_kM)_{R,S}$. Otherwise no $e\in\ell_k(M)$ equals $(R,S)$, so the entry of the sum is
$0$; and $(\seg_kM)_{R,S}=0$, either because $|R|\ne k$ or because $M_{R,S}=0$.
\end{proof}

\begin{lemma}\label{lem:cube-ops}
\begin{enumerate}[label=(\alph*)]
\item Let $p\in\N$. Every $X_i$ is one-step. If $A$ is a matrix such that $A_{R,S}\ne0$ implies
$|R|=|S|$, and $M$ is one-step, then $AM$ and $MA$ are one-step. Every $M_{f,i}$ is one-step.
\item Let $p$ be prime, $f\in\{\cn{false},\cn{true}\}$ and $i,j\in\nset p$. Then $M_{f,i}^2=0$ and
$M_{f,i}M_{f,j}=M_{f,j}M_{f,i}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $(X_i)_{R,S}\ne0$, then $i\in S$ and $R=S\setminus\{i\}$, so $|S|=|R|+1$. If $(AM)_{R,S}\ne0$,
some term $A_{R,U}M_{U,S}$ is nonzero, so $|R|=|U|$ and $|S|=|U|+1=|R|+1$; similarly, if
$(MA)_{R,S}\ne0$, some $M_{R,U}A_{U,S}\ne0$, so $|U|=|R|+1$ and $|S|=|U|$. Finally
$M_{\cn{false},i}=X_i$, and $M_{\cn{true},i}=CX_iC$ is one-step by the second claim, as $C$ has the
property of $A$ by \cref{lem:cmat}(b).

(b) For $f=\cn{false}$ this is \cref{lem:xmat}(a). For $f=\cn{true}$, using $C^2=1$
(\cref{lem:cmat}(a)), $CX_iC\cdot CX_jC=CX_iX_jC$ for all $i,j$, so
$(CX_iC)^2=CX_i^2C=0$ and $CX_iC\cdot CX_jC=CX_iX_jC=CX_jX_iC=CX_jC\cdot CX_iC$ by
\cref{lem:xmat}(a).
\end{proof}

\section{The template system}\label{sec:template}

This section studies the template rows of \cref{def:template}. For a prime $p\ge3$ it constructs
an explicit solution of the template rows in $\GL_{\Co_p}(\Zm p)$, the canonical template solution
(\cref{prop:canon}), and proves that in every group the template rows force the value of the
variable $\cn z$ to be the right-nested commutator of the values of the path arrows
$\pathArr_0,\dots,\pathArr_{p-1}$ (\cref{thm:template}). The theorem is the input of the soundness
proof (\cref{sec:rows,sec:soundness}); the canonical solution and its properties are used again in
the completeness proof (\cref{sec:completeness}).

Throughout, matrices are indexed by $\Co_p$ and have entries in $\Zm p$, and an element of
$\GL_{\Co_p}(\Zm p)$ is identified with its matrix. For an arrow $e=(e_1,e_2)\in\Arr_p$ and
$u\in\Zm p$ we write $x_e(u)=x_{e_1e_2}(u)$ for the elementary matrix of \cref{lem:elementary};
since $|e_2|=|e_1|+1$, one has $e_1\ne e_2$ and $x_e(u)=1+E_{e_1e_2}(u)$. We write
$M_{f,i}(e)=(M_{f,i})_{e_1,e_2}$ for the matrices $M_{f,i}$ of \cref{def:cube-matrices}, $\sX$,
$\sY$ and $T=E_{\emptyset,\nset p}(1)$ for the matrices defined at the beginning of
\cref{sec:cube}, and $\seg_kM$ for the layer segment defined before \cref{lem:layer-factor}. For
$f\in\{\cn{false},\cn{true}\}$ and $i,k\in\nset p$, $\ell_k(M_{f,i})$ is the list defined before
\cref{lem:layer-factor}, that is, the list of the arrows $e$ of $\arrList_p$ with $|e_1|=k$ and
$M_{f,i}(e)\ne0$, in the order of $\arrList_p$; these are the arrows of the row $\cn{bk}(f,i,k)$ of
\cref{def:template}.

\subsection{The canonical template solution}

\begin{proposition}\label{prop:canon}
Let $p\in\N$. Define elements of $\GL_{\Co_p}(\Zm p)$ by
\[
U^{\cn{bk}}_{f,i,k}=\prod_{e\in\ell_k(M_{f,i})}x_e\bigl(M_{f,i}(e)\bigr),\qquad
U^{\cn{cb}}_{f,i}=\prod_{k\in\lst{0,\dots,p-1}}U^{\cn{bk}}_{f,i,k},\qquad
U^{\cn{fm}}_f=\prod_{i\in\lst{0,\dots,p-1}}U^{\cn{cb}}_{f,i}
\]
for $f\in\{\cn{false},\cn{true}\}$ and $i,k\in\nset p$, and define
$\canon\colon\TV_p\to\GL_{\Co_p}(\Zm p)$ by
\begin{gather*}
\canon(\cn{arr}(e))=x_e(1),\qquad \canon(\cn{cm}(e,e'))=x_e(1)x_{e'}(1),\qquad
\canon(\cn{rr}(t))=x_{t^{ao}}(1)x_{t^{ab}}(1),\\
\canon(\cn{ss}(t))=x_{t^{od}}(1)x_{t^{bd}}(-1),\qquad
\canon(\cn{tt}(t))=x_{t^{ao}}(1)x_{t^{ab}}(1)\bigl(x_{t^{od}}(1)x_{t^{bd}}(-1)\bigr),\\
\canon(\cn{bk}(f,i,k))=U^{\cn{bk}}_{f,i,k},\qquad \canon(\cn{cb}(f,i))=U^{\cn{cb}}_{f,i},\qquad
\canon(\cn{fm}(f))=U^{\cn{fm}}_f,\\
\canon(\cn z)=\bigl(U^{\cn{fm}}_{\cn{false}}\bigr)^{\val\eta_p}
\bigl(U^{\cn{fm}}_{\cn{true}}\bigr)^{\val(-\eta_p)}.
\end{gather*}
Let $\mathfrak U_p$ be the set of $g\in\GL_{\Co_p}(\Zm p)$ with $g_{\nset p,S}=\ind{S=\nset p}$
for all $S\in\Co_p$ and $g_{R,\emptyset}=\ind{R=\emptyset}$ for all $R\in\Co_p$. Then the
following hold.
\begin{enumerate}[label=(\alph*)]
\item If $p\ge2$, then $\val1=1$ in $\Zm p$; if $p\ge1$, then $\val(-1)=p-1$ in $\Zm p$. Let $G$ be
a group, $p\ge1$ and $a,b\in G$ with $b^p=1$. Then $b^{p-1}=\inv b$, and $ab^{p-1}=1$ implies
$a=b$.
\item Let $e,e'\in\Arr_p$ and $c,c'\in\Zm p$. Then $x_e(c)^p=1$, and $x_e(1)^{\val c}=x_e(c)$ if
$p\ge1$. If $|e_1|=|e'_1|$, or $e_1=e'_1$, or $e_2=e'_2$, then $x_e(c)\cm x_{e'}(c')$.
\item $U^{\cn{bk}}_{f,i,k}=1+\seg_kM_{f,i}$ for all $f$ and $i,k\in\nset p$.
\item If $p\ge3$, then $\val\eta_p=(p+1)/2$ (integer division).
\item Let $p$ be prime. Then $\emptyset\ne\nset p$ in $\Co_p$, and for all $f$ and
$i,j,k,k'\in\nset p$:
\[
U^{\cn{cb}}_{f,i}=1+M_{f,i},\qquad U^{\cn{fm}}_f=\prod_{i\in\lst{0,\dots,p-1}}(1+M_{f,i}),\qquad
U^{\cn{fm}}_{\cn{false}}=\sX,\qquad U^{\cn{fm}}_{\cn{true}}=\sY;
\]
$\sX(1-2T)=(1-2T)\sX$; $U^{\cn{bk}}_{f,i,k}\cm U^{\cn{bk}}_{f,i,k'}$;
$U^{\cn{cb}}_{f,i}\cm U^{\cn{cb}}_{f,j}$; and
$\bigl(U^{\cn{bk}}_{f,i,k}\bigr)^p=\bigl(U^{\cn{cb}}_{f,i}\bigr)^p=\bigl(U^{\cn{fm}}_f\bigr)^p=1$.
\item Let $p\ge3$ be prime. Then $\val(-\eta_p)=(p-1)/2$,
$U^{\cn{fm}}_{\cn{false}}\cm U^{\cn{fm}}_{\cn{true}}$ and $\canon(\cn z)=x_{\emptyset,\nset p}(1)$.
Moreover $\canon(v)^p=1$ for every $v\in\TV_p$, and for every template row $\rho\in\TR_p$ the
elements $\canon(v)$, $v$ a first component of a pair of $\row(\rho)$, pairwise commute and
\[
\prod_{(v,a)\in\row(\rho)}\canon(v)^{\val a}=1.
\]
\item $\mathfrak U_p$ is a submonoid of $\GL_{\Co_p}(\Zm p)$; it contains $x_e(c)$ for every
$e\in\Arr_p$ and $c\in\Zm p$, and $\canon(v)$ for every $v\in\TV_p$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) If $p\ge2$, then $1<p$ and $\val1=1$. If $p=n+1\ge1$, then $-1$ is the residue of $n=p-1$.
If $b^p=1$ and $p\ge1$, then $b^{p-1}b=b^p=1$, so $b^{p-1}=\inv b$; hence $ab^{p-1}=1$ means
$a\inv b=1$, that is $a=b$.

(b) By \cref{lem:elementary}(a), $x_e(c)^n=x_e(nc)$ for $n\in\N$, since $e_1\ne e_2$. With $n=p$ this
gives $x_e(c)^p=x_e(pc)=x_e(0)=1$; with $n=\val c$ it gives $x_e(1)^{\val c}=x_e(\val c\cdot1)=x_e(c)$
when $p\ge1$. If $|e_1|=|e'_1|$, then $|e_2|=|e_1|+1\ne|e'_1|$ and $|e'_2|=|e'_1|+1\ne|e_1|$, so
$e_2\ne e'_1$ and $e'_2\ne e_1$ by \cref{lem:layer-count}, and $x_e(c)\cm x_{e'}(c')$ by
\cref{lem:elementary}(b) (two elementary matrices $x_{ij}(u)$, $x_{kl}(v)$ with $i\ne j$, $k\ne l$,
$j\ne k$, $l\ne i$ commute). The case $e_1=e'_1$ is a special case. If $e_2=e'_2$, then
$|e_1|=|e_2|-1=|e'_1|$, and the first case applies.

(c) The map $\GL_{\Co_p}(\Zm p)\to\mathrm{Mat}_{\Co_p}(\Zm p)$ is multiplicative, so the matrix of a
product over a list is the product of the matrices. Since $x_e(u)=1+E_{e_1e_2}(u)$, the matrix of
$U^{\cn{bk}}_{f,i,k}$ is $\prod_{e\in\ell_k(M_{f,i})}\bigl(1+E_{e_1e_2}(M_{f,i}(e))\bigr)$. The matrix
$M_{f,i}$ is one-step (\cref{lem:cube-ops}(a)), and for a one-step matrix $M$ the product of
$1+E_{e_1e_2}(M_{e_1e_2})$ over the list $\ell_k(M)$ equals $1+\seg_kM$ (\cref{lem:layer-factor}(e)).

(d) $\eta_p$ is the residue of $(p+1)/2$, and $(p+1)/2<p$ for $p\ge3$, so $\val\eta_p=(p+1)/2$.

(e) Since $p$ is prime, $p\ge1$, so $\nset p$ has the element $0$ and is not empty. By
\cref{lem:cube-ops}(a),(b), $M=M_{f,i}$ is one-step and $M^2=0$, so
$\prod_{k\in\lst{0,\dots,p-1}}(1+\seg_kM)=1+M$ (\cref{lem:layer-factor}(c)); with (c) this is
$U^{\cn{cb}}_{f,i}=1+M_{f,i}$. Multiplying over $i$ gives
$U^{\cn{fm}}_f=\prod_i(1+M_{f,i})$, which is $\sX=\prod_i(1+X_i)$ for $f=\cn{false}$ and
$\sY=\prod_i(1+M_{\cn{true},i})$ for $f=\cn{true}$ by the definitions at the beginning of
\cref{sec:cube}.
Since $\sX T=T=T\sX$ (\cref{lem:sigma}(a)),
$\sX(1-2T)=\sX-2T=(1-2T)\sX$. Next, $\seg_kM\cdot\seg_{k'}M=0$ for all $k,k'$ by
\cref{lem:layer-factor}(b) ($M$ one-step, $M^2=0$), and in a ring $XY=YX=0$ implies
$(1+X)(1+Y)=(1+Y)(1+X)$ (\cref{lem:elementary}(d)); with (c) this gives
$U^{\cn{bk}}_{f,i,k}\cm U^{\cn{bk}}_{f,i,k'}$. Since $M_{f,i}M_{f,j}=M_{f,j}M_{f,i}$
(\cref{lem:cube-ops}(b)), also $1+M_{f,i}$ and $1+M_{f,j}$ commute (\cref{lem:sigma}(e)), which is
$U^{\cn{cb}}_{f,i}\cm U^{\cn{cb}}_{f,j}$.

For the powers we use the following fact. In a monoid, if the elements of a list $\ell$ pairwise
commute and $g^n=1$ for every element $g$ of $\ell$, then $\bigl(\prod_{g\in\ell}g\bigr)^n=1$: indeed
$\bigl(\prod_{g\in\ell}g\bigr)^n=\prod_{g\in\ell}g^n$ for a list of pairwise commuting elements
(\cref{lem:sigma}(e)). A list of the form $\lst{\phi(a_0),\dots,\phi(a_{r-1})}$ consists of pairwise
commuting elements as soon as $\phi(a_s)\cm\phi(a_{s'})$ for all $s,s'$. The factors
$x_e(M_{f,i}(e))$, $e\in\ell_k(M_{f,i})$, have $|e_1|=k$, so they pairwise commute by (b), and each has
$p$-th power $1$ by (b); hence $(U^{\cn{bk}}_{f,i,k})^p=1$. The factors $U^{\cn{bk}}_{f,i,k}$ of
$U^{\cn{cb}}_{f,i}$ pairwise commute and have $p$-th power $1$, hence $(U^{\cn{cb}}_{f,i})^p=1$;
in the same way $(U^{\cn{fm}}_f)^p=1$.

(f) Let $p=2k+1$ with $k\ge1$. By (d), $\val\eta_p=k+1\ne0$, so $\eta_p\ne0$ and
$\val(-\eta_p)=p-\val\eta_p=k=(p-1)/2$. By (e) and \cref{lem:sigma}(b), $\sY=\sX(1-2T)$, so
$\sX\sY=\sX\sX(1-2T)=\sX(1-2T)\sX=\sY\sX$, that is
$U^{\cn{fm}}_{\cn{false}}\cm U^{\cn{fm}}_{\cn{true}}$. The matrix of $\canon(\cn z)$ is
\[
\sX^{(p+1)/2}\sY^{(p-1)/2}=1+T=1+E_{\emptyset,\nset p}(1)
\]
by (e), the values of $\val(\pm\eta_p)$ and \cref{prop:top}; since $\emptyset\ne\nset p$, this is the
matrix of $x_{\emptyset,\nset p}(1)$.

We next prove $\canon(v)^p=1$. In a monoid, if $a\cm b$ and $a^p=b^p=1$, then $(ab)^p=a^pb^p=1$ and,
for all $m,n\in\N$, $(a^mb^n)^p=(a^p)^m(b^p)^n=1$. For $v=\cn{arr}(e)$ use (b). For
$v=\cn{cm}(e,e')$, the arrows $e$, $e'$ do not touch, so $e_2\ne e'_1$ and $e'_2\ne e_1$, the
factors $x_e(1)$, $x_{e'}(1)$ commute by \cref{lem:elementary}(b), and each has $p$-th power $1$. For
$\cn{rr}(t)$ the two arrows have the same source $t^{ao}_1=t^{ab}_1$, for $\cn{ss}(t)$ the same
target $t^{od}_2=t^{bd}_2$, so the two factors commute by (b). For $\cn{tt}(t)$, the elements
$x_{t^{ao}}(1)x_{t^{ab}}(1)$ and $x_{t^{od}}(1)\inv{x_{t^{bd}}(1)}=x_{t^{od}}(1)x_{t^{bd}}(-1)$
commute by \cref{lem:matrix-model}(a), and each has $p$-th power $1$ by the cases $\cn{rr}(t)$,
$\cn{ss}(t)$. The cases $\cn{bk}$, $\cn{cb}$, $\cn{fm}$ are (e), and the case $\cn z$ follows from
$U^{\cn{fm}}_{\cn{false}}\cm U^{\cn{fm}}_{\cn{true}}$ and (e).

For the rows we use two facts about a group $G$, $p\ge1$, a set $V$ and $\tau\colon V\to G$.
\begin{enumerate}[label=(R\arabic*)]
\item Let $x,y,z\in V$ and $a,b\in\Zm p$ with $\tau(x)\cm\tau(y)$,
$\tau(z)=\tau(x)^{\val a}\tau(y)^{\val b}$ and $\tau(x)^p=\tau(y)^p=1$. Then the values of $\tau$
at the first components of $\lst{(x,a),(y,b),(z,-1)}$ pairwise commute, and
$\tau(x)^{\val a}\tau(y)^{\val b}\tau(z)^{\val(-1)}=1$.
\item Let $\ell$ be a list of pairs in $V\times\Zm p$ and $z\in V$ such that $\tau(u)\cm\tau(u')$ for
all first components $u,u'$ of pairs of $\ell$, $(\tau(u)^{\val a})^p=1$ for every $(u,a)$ in
$\ell$, and $\tau(z)=\prod_{(u,a)\in\ell}\tau(u)^{\val a}$. Then the values of $\tau$ at the first
components of $\ell\lst{(z,-1)}$ pairwise commute, and
$\prod_{(u,a)\in\ell\lst{(z,-1)}}\tau(u)^{\val a}=1$.
\end{enumerate}
For (R1): $\tau(z)$ commutes with $\tau(x)$ and with $\tau(y)$, being a product of powers of these
commuting elements, and $\tau(z)^p=\tau(x)^{p\val a}\tau(y)^{p\val b}=1$. Since $\val(-1)=p-1$ by
(a), $\tau(z)^{\val(-1)}=\inv{\tau(z)}$ by (a), and the product is
$\tau(z)\inv{\tau(z)}=1$. For (R2): $\tau(z)$ commutes with every $\tau(u)$ as a product of elements
commuting with $\tau(u)$; the factors $\tau(u)^{\val a}$ pairwise commute and have $p$-th power
$1$, so $\tau(z)^p=1$ by the fact used in (e); the product is
$\tau(z)\tau(z)^{\val(-1)}=\tau(z)\inv{\tau(z)}=1$.

Now let $\rho\in\TR_p$; we apply (R1) or (R2) to $\tau=\canon$ with the $p$-th powers just proved,
using $\val1=1$ (as $p\ge2$).
\begin{itemize}
\item $\rho=\cn{cm}(e,e')$: (R1), with $x_e(1)\cm x_{e'}(1)$ as above and
$\canon(\cn{cm}(e,e'))=x_e(1)^{\val1}x_{e'}(1)^{\val1}$.
\item $\rho=\cn{rr}(t)$: (R1), with $x_{t^{ao}}(1)\cm x_{t^{ab}}(1)$ (same source, (b)).
\item $\rho=\cn{ss}(t)$: (R1) with $a=1$, $b=-1$; here $x_{t^{od}}(1)\cm x_{t^{bd}}(1)$ (same target,
(b)) and $x_{t^{bd}}(1)^{\val(-1)}=x_{t^{bd}}(-1)$ by (b), so
$\canon(\cn{ss}(t))=x_{t^{od}}(1)^{\val1}x_{t^{bd}}(1)^{\val(-1)}$.
\item $\rho=\cn{tt}(t)$: (R1), with $\canon(\cn{rr}(t))\cm\canon(\cn{ss}(t))$ by
\cref{lem:matrix-model}(a) as above and $\canon(\cn{tt}(t))=\canon(\cn{rr}(t))\canon(\cn{ss}(t))$.
\item $\rho=\cn{bk}(f,i,k)$: (R2) with $\ell=\lst{(\cn{arr}(e),M_{f,i}(e))}_{e\in\ell_k(M_{f,i})}$; the
values $x_e(1)$, $e\in\ell_k(M_{f,i})$, pairwise commute since all these arrows have $|e_1|=k$, the
$p$-th powers equal the identity as $(x_e(1)^{\val a})^p=(x_e(1)^p)^{\val a}=1$, and
$\canon(\cn{bk}(f,i,k))=\prod_{e}x_e(M_{f,i}(e))=\prod_ex_e(1)^{\val M_{f,i}(e)}$ by (b).
\item $\rho=\cn{cb}(f,i)$: (R2) with $\ell=\lst{(\cn{bk}(f,i,k),1)}_{k}$, using
$U^{\cn{bk}}_{f,i,k}\cm U^{\cn{bk}}_{f,i,k'}$ from (e) and
$\canon(\cn{cb}(f,i))=\prod_k(U^{\cn{bk}}_{f,i,k})^{\val1}$.
\item $\rho=\cn{fm}(f)$: (R2) in the same way, with (e).
\item $\rho=\cn z$: (R1), with $U^{\cn{fm}}_{\cn{false}}\cm U^{\cn{fm}}_{\cn{true}}$; the identity
$\canon(\cn z)=\canon(\cn{fm}(\cn{false}))^{\val\eta_p}\canon(\cn{fm}(\cn{true}))^{\val(-\eta_p)}$
is the definition.
\end{itemize}

(g) The identity lies in $\mathfrak U_p$. Let $g,h\in\mathfrak U_p$. Then
$(gh)_{\nset p,S}=\sum_Bg_{\nset p,B}h_{B,S}=h_{\nset p,S}=\ind{S=\nset p}$, since
$g_{\nset p,B}=\ind{B=\nset p}$, and
$(gh)_{R,\emptyset}=\sum_Bg_{R,B}h_{B,\emptyset}=g_{R,\emptyset}=\ind{R=\emptyset}$; so
$gh\in\mathfrak U_p$. Let $e\in\Arr_p$. Then $e_1\ne\nset p$, since otherwise
$|e_2|=p+1>p$, contradicting \cref{lem:cube-card}; and $e_2\ne\emptyset$, since $|e_2|\ge1$. Hence
the matrix unit $E_{e_1e_2}(c)$ vanishes in row $\nset p$ and in column $\emptyset$, and
$x_e(c)=1+E_{e_1e_2}(c)$ lies in $\mathfrak U_p$. Every $\canon(v)$ is a product of elements
$x_e(c)$ and of powers of such products, so $\canon(v)\in\mathfrak U_p$.
\end{proof}

\subsection{Path commutators in the matrix model}

\begin{lemma}\label{lem:path-model}
Let $p\in\N$. Then $\ok0=\emptyset$ and $\ok p=\nset p$. If $a,b\le p$ and $\ok a=\ok b$, then
$a=b$; hence $\ok a\ne\ok b$ for $a,b\le p$ with $a\ne b$. For every $m\in\N$ with $m+1\le p$,
\[
\rn\lst{x_{\ok0\ok1}(1),x_{\ok1\ok2}(1),\dots,x_{\ok m\ok{m+1}}(1)}=x_{\ok0\ok{m+1}}(1)
\]
in $\GL_{\Co_p}(\Zm p)$. If $p$ is prime, then
\[
\rn\lst{x_{\ok0\ok1}(1),\dots,x_{\ok{p-1}\ok p}(1)}=x_{\emptyset,\nset p}(1).
\]
If $p\ge3$ is prime, then for every list $\ell$ of elements of $\GL_{\Co_p}(\Zm p)$ and every
$a\in\GL_{\Co_p}(\Zm p)$ with
$\lst{x_{\ok0\ok1}(1),\dots,x_{\ok{p-1}\ok p}(1)}=\ell\lst a$ one has
$[\rn\ell,a]=x_{\emptyset,\nset p}(1)$.
\end{lemma}

\begin{proof}
By definition, $x_{\pathArr_j}(1)=x_{\ok j\ok{j+1}}(1)$ for $j\in\nset p$. We have $\ok0=\{i\in\nset p:i<0\}=\emptyset$ and $\ok p=\nset p$. If $a,b\le p$ then $|\ok a|=a$ and
$|\ok b|=b$ by \cref{lem:cube-card}, so $\ok a=\ok b$ implies $a=b$.

Let $m+1\le p$ and $\kappa(s)=\ok s$ for $s\in\nset{m+2}$. Since $s\le m+1\le p$, the map $\kappa$ is
injective by what was just shown. By \cref{lem:path} applied to $\kappa$ and the constant family
$u_0=\dots=u_m=1$,
\[
\rn\lst{x_{\ok0\ok1}(1),\dots,x_{\ok m\ok{m+1}}(1)}=x_{\ok0\ok{m+1}}(1\cdots1)
=x_{\ok0\ok{m+1}}(1).
\]
If $p$ is prime, write $p=m+1$; the previous identity with $\ok0=\emptyset$ and $\ok p=\nset p$ is
the second claim.

Let $p\ge3$ be prime and write $p=m+2$. The list $\lst{x_{\ok j\ok{j+1}}(1)}_{j\in\nset p}$ is the list
$\ell_0=\lst{x_{\ok j\ok{j+1}}(1)}_{j\in\nset{m+1}}$ followed by the single element
$x_{\ok{m+1}\ok{m+2}}(1)$. If it equals $\ell\lst a$, comparing the last elements and the remaining
initial parts gives $\ell=\ell_0$ and $a=x_{\ok{m+1}\ok{m+2}}(1)$. By the first identity with
$m+1\le p$, $\rn\ell=x_{\ok0\ok{m+1}}(1)$. The sets $\ok0$, $\ok{m+1}$, $\ok{m+2}$ are pairwise
distinct, as $0$, $m+1$, $m+2\le p$ are pairwise distinct, so \cref{lem:elementary} gives
\[
[\rn\ell,a]=[x_{\ok0\ok{m+1}}(1),x_{\ok{m+1}\ok{m+2}}(1)]=x_{\ok0\ok{m+2}}(1\cdot1)
=x_{\emptyset,\nset p}(1).\qedhere
\]
\end{proof}

\subsection{Template soundness}

Let $F(\Arr_p)$ be the free group on $\Arr_p$ of \cref{def:steinberg}; to keep basis elements apart
from arrows we write $\gamma_e$ for the basis element $e$. For a group $H$ and a map
$g\colon\Arr_p\to H$ let $\hat g\colon F(\Arr_p)\to H$ be the homomorphism with
$\hat g(\gamma_e)=g(e)$, as in \cref{cor:transfer}.

\begin{theorem}\label{thm:template}
Let $p\ge3$ be prime, $H$ a group and $\tau\colon\TV_p\to H$ a map such that
\begin{enumerate}[label=(\roman*)]
\item $\tau(v)^p=1$ for every $v\in\TV_p$;
\item for every template row $\rho\in\TR_p$ and all first components $v,v'$ of pairs of
$\row(\rho)$, $\tau(v)\cm\tau(v')$;
\item for every template row $\rho\in\TR_p$, $\prod_{(v,a)\in\row(\rho)}\tau(v)^{\val a}=1$.
\end{enumerate}
Then
\[
\tau(\cn z)=\rn\lst{\tau(\cn{arr}(\pathArr_0)),\tau(\cn{arr}(\pathArr_1)),\dots,
\tau(\cn{arr}(\pathArr_{p-1}))},
\]
and for every list $\ell$ of elements of $H$ and every $a\in H$ with
$\lst{\tau(\cn{arr}(\pathArr_0)),\dots,\tau(\cn{arr}(\pathArr_{p-1}))}=\ell\lst a$ one has
$\tau(\cn z)=[\rn\ell,a]$.
\end{theorem}

\begin{proof}
For a group $H'$, a map $g\colon\Arr_p\to H'$, a list $\ell$ of arrows and $n\colon\Arr_p\to\N$ one
has $\hat g\bigl(\prod_{e\in\ell}\gamma_e^{n(e)}\bigr)=\prod_{e\in\ell}g(e)^{n(e)}$, and for a list
$\ell$ of indices and words $W_s\in F(\Arr_p)$ one has
$\hat g\bigl(\prod_{s\in\ell}W_s\bigr)=\prod_{s\in\ell}\hat g(W_s)$, because $\hat g$ is a
homomorphism. Define the elements of $F(\Arr_p)$
\begin{gather*}
W^{\cn{bk}}_{f,i,k}=\prod_{e\in\ell_k(M_{f,i})}\gamma_e^{\val M_{f,i}(e)},\quad
W^{\cn{cb}}_{f,i}=\prod_{k\in\lst{0,\dots,p-1}}W^{\cn{bk}}_{f,i,k},\quad
W^{\cn{fm}}_f=\prod_{i\in\lst{0,\dots,p-1}}W^{\cn{cb}}_{f,i},\\
W^{\cn z}=\bigl(W^{\cn{fm}}_{\cn{false}}\bigr)^{\val\eta_p}\bigl(W^{\cn{fm}}_{\cn{true}}\bigr)^{\val(-\eta_p)}.
\end{gather*}
Let $\mu(e)=\tau(\cn{arr}(e))$ for $e\in\Arr_p$, and let $\xi(e)=x_e(1)\in\GL_{\Co_p}(\Zm p)$. We use
$\val1=1$ and $\val(-1)=p-1$ (\cref{prop:canon}(a)) without mention.

Step 1. We show that $\hat\mu$ kills the relators of the group $G_p$ of \cref{def:steinberg}. By
\cref{cor:transfer} it suffices that $\mu(e)^p=1$ for every arrow $e$, that $\mu(e)\cm\mu(e')$
for arrows $e,e'$ that do not touch, and that
$\mu(t^{ao})\mu(t^{ab})\cm\mu(t^{od})\inv{\mu(t^{bd})}$ for every triangle $t$. The first is
(i). Let $e,e'$ not touch. If $e=e'$ there is nothing to show; otherwise $(e,e')\in\CmIdx_p$, and
$\cn{arr}(e)$, $\cn{arr}(e')$ are first components in $\row(\cn{cm}(e,e'))$, so (ii) applies. Let
$t$ be a triangle. Row $\cn{rr}(t)$ and (iii) give
$\bigl(\mu(t^{ao})\mu(t^{ab})\bigr)\tau(\cn{rr}(t))^{p-1}=1$, hence
$\tau(\cn{rr}(t))=\mu(t^{ao})\mu(t^{ab})$ by \cref{prop:canon}(a) and (i). Row $\cn{ss}(t)$ gives
$\mu(t^{od})\mu(t^{bd})^{p-1}\tau(\cn{ss}(t))^{p-1}=1$; since $\mu(t^{bd})^{p-1}=\inv{\mu(t^{bd})}$
by \cref{prop:canon}(a), this yields $\tau(\cn{ss}(t))=\mu(t^{od})\inv{\mu(t^{bd})}$. The variables
$\cn{rr}(t)$ and $\cn{ss}(t)$ are first components in $\row(\cn{tt}(t))$, so their values commute by
(ii), which is the required commutation.

Step 2. We compute the images of the words under $\hat\mu$. Row $\cn{bk}(f,i,k)$ and (iii) give
$\bigl(\prod_{e\in\ell_k(M_{f,i})}\mu(e)^{\val M_{f,i}(e)}\bigr)\tau(\cn{bk}(f,i,k))^{p-1}=1$; the first
factor is $\hat\mu(W^{\cn{bk}}_{f,i,k})$, so $\hat\mu(W^{\cn{bk}}_{f,i,k})=\tau(\cn{bk}(f,i,k))$ by
\cref{prop:canon}(a). Row $\cn{cb}(f,i)$ gives
$\bigl(\prod_k\tau(\cn{bk}(f,i,k))\bigr)\tau(\cn{cb}(f,i))^{p-1}=1$, and
$\hat\mu(W^{\cn{cb}}_{f,i})=\prod_k\hat\mu(W^{\cn{bk}}_{f,i,k})=\prod_k\tau(\cn{bk}(f,i,k))$, so
$\hat\mu(W^{\cn{cb}}_{f,i})=\tau(\cn{cb}(f,i))$. In the same way row $\cn{fm}(f)$ gives
$\hat\mu(W^{\cn{fm}}_f)=\tau(\cn{fm}(f))$, and row $\cn z$, which reads
$\tau(\cn{fm}(\cn{false}))^{\val\eta_p}\tau(\cn{fm}(\cn{true}))^{\val(-\eta_p)}\tau(\cn z)^{p-1}=1$,
gives $\hat\mu(W^{\cn z})=\tau(\cn z)$.

Step 3. We compute the images of the words under $\hat\xi$. Since
$x_e(1)^{\val M_{f,i}(e)}=x_e(M_{f,i}(e))$ (\cref{prop:canon}(b)),
$\hat\xi(W^{\cn{bk}}_{f,i,k})=U^{\cn{bk}}_{f,i,k}$; taking products,
$\hat\xi(W^{\cn{cb}}_{f,i})=U^{\cn{cb}}_{f,i}$ and $\hat\xi(W^{\cn{fm}}_f)=U^{\cn{fm}}_f$, and
therefore $\hat\xi(W^{\cn z})=\canon(\cn z)=x_{\emptyset,\nset p}(1)$ by \cref{prop:canon}(f).

Step 4. We compare the path word with $W^{\cn z}$. Let $\Lambda=\lst{\gamma_{\pathArr_0},\dots,\gamma_{\pathArr_{p-1}}}$, a
list of elements of $F(\Arr_p)$. Applying $\hat\mu$ to its entries gives
$\lst{\tau(\cn{arr}(\pathArr_j))}_{j\in\nset p}$, and applying $\hat\xi$ gives
$\lst{x_{\ok j\ok{j+1}}(1)}_{j\in\nset p}$. A homomorphism maps the right-nested commutator of a list
to the right-nested commutator of the image list (\cref{lem:basic}(d)), so
$\hat\xi(\rn\Lambda)=\rn\lst{x_{\ok j\ok{j+1}}(1)}_j=x_{\emptyset,\nset p}(1)$ by
\cref{lem:path-model}. Thus $\hat\xi(W^{\cn z})=\hat\xi(\rn\Lambda)$, and \cref{cor:transfer}, with
Step 1 and $p\ge3$, gives $\hat\mu(W^{\cn z})=\hat\mu(\rn\Lambda)$. By Step 2 and \cref{lem:basic}(d),
\[
\tau(\cn z)=\hat\mu(\rn\Lambda)=\rn\lst{\tau(\cn{arr}(\pathArr_j))}_{j\in\nset p},
\]
which is the first claim.

For the second claim let $\lst{\tau(\cn{arr}(\pathArr_j))}_{j}=\ell\lst a$. Since $p\ge1$, $\Lambda$ is
not empty; write $\Lambda=\Lambda'\lst{\gamma}$ with its last element $\gamma$. Applying $\hat\mu$
gives $\ell\lst a=\hat\mu(\Lambda')\lst{\hat\mu(\gamma)}$, so $\hat\mu(\Lambda')=\ell$ and
$\hat\mu(\gamma)=a$, where $\hat\mu(\Lambda')$ is the list of images. Applying $\hat\xi$ gives
$\lst{x_{\ok j\ok{j+1}}(1)}_j=\hat\xi(\Lambda')\lst{\hat\xi(\gamma)}$, so by \cref{lem:path-model}
and \cref{lem:basic}
\[
\hat\xi([\rn\Lambda',\gamma])=[\rn\hat\xi(\Lambda'),\hat\xi(\gamma)]=x_{\emptyset,\nset p}(1)
=\hat\xi(W^{\cn z}).
\]
By \cref{cor:transfer} and Step 1, $\hat\mu(W^{\cn z})=\hat\mu([\rn\Lambda',\gamma])
=[\rn\hat\mu(\Lambda'),\hat\mu(\gamma)]=[\rn\ell,a]$, and $\hat\mu(W^{\cn z})=\tau(\cn z)$ by
Step 2.
\end{proof}

\section{Rows and glueing of the reduction}\label{sec:rows}

This section collects the properties of the system $\Red pPw$ of \cref{def:reduce} that do not
depend on a choice of solution, and their first consequence for solutions. The glueing maps
$\glue\iota$ are injective and send the path arrows to the letters of the instance
(\cref{lem:glue}); for a prime $p\ge3$, every row of the reduction is already in normal form, so
that $\Red pPw$ has exactly the rows written in \cref{def:grow} (\cref{lem:rows-normal}); and, again
for a prime $p\ge3$, in every solution each instance of the template computes the right-nested
commutator of the values of its letters (\cref{prop:templates-in-sol}). The last statement is the
input of the soundness proof in \cref{sec:soundness}.

Throughout, $P$ is a finite presentation with $n$ generators and $w$ is a word over $n$ letters. The
formulas of \cref{def:letters} define $\letters\iota\colon\nset p\to\GVar$ and
$\glue\iota\colon\TV_p\to\GVar$ for every $p\in\N$ (for $p=0$, $\nset0$ is empty). We call an arrow $e\in\Arr_p$ \emph{path-shaped} if $e_1=\ok{|e_1|}$ and $e_2=\ok{|e_2|}$;
this is the condition in the definition of $\glue\iota(\cn{arr}(e))$.

\begin{lemma}\label{lem:glue}
Let $p\in\N$ and $\iota\in\Inst$.
\begin{enumerate}[label=(\alph*)]
\item Every path arrow $\pathArr_j$, $j\in\nset p$, is path-shaped. If $e\in\Arr_p$ is path-shaped
and $|e_1|<p$, then $e=\pathArr_{|e_1|}$.
\item $\glue\iota(\cn{arr}(\pathArr_j))=\letters\iota(j)$ for every $j\in\nset p$.
\item For every $v\in\TV_p$, either there is $j\in\nset p$ with $v=\cn{arr}(\pathArr_j)$ and
$\glue\iota(v)=\letters\iota(j)$, or $\glue\iota(v)=\cn{priv}(\iota,v)$.
\item $\glue\iota(\cn z)=\cn{priv}(\iota,\cn z)$.
\item $\letters\iota(j)\ne\cn{priv}(\iota',v)$ for all $j\in\nset p$, $\iota'\in\Inst$ and
$v\in\TV_p$.
\item The map $\letters\iota\colon\nset p\to\GVar$ is injective.
\item The map $\glue\iota\colon\TV_p\to\GVar$ is injective.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $j\in\nset p$, $|\ok j|=j$ and $|\ok{j+1}|=j+1$ by \cref{lem:cube-card}, so
$\ok{|\ok j|}=\ok j$ and $\ok{|\ok{j+1}|}=\ok{j+1}$. If $e$ is path-shaped, then $e_1=\ok{|e_1|}$ and
$e_2=\ok{|e_2|}=\ok{|e_1|+1}$, so $e=(\ok{|e_1|},\ok{|e_1|+1})=\pathArr_{|e_1|}$.

(b) By (a), $\pathArr_j$ is path-shaped, so
$\glue\iota(\cn{arr}(\pathArr_j))=\letters\iota(|\ok j|)=\letters\iota(j)$.

(c) Let $v=\cn{arr}(e)$. If $e$ is path-shaped, then $|e_1|<p$, since $|e_1|+1=|e_2|\le p$ by
\cref{lem:cube-card}; by (a), $e=\pathArr_{|e_1|}$, and $\glue\iota(v)=\letters\iota(|e_1|)$ by
definition. If $e$ is not path-shaped, $\glue\iota(v)=\cn{priv}(\iota,v)$ by definition. For the
other $v$, $\glue\iota(v)=\cn{priv}(\iota,v)$ by definition.

(d) This is the definition.

(e) By \cref{def:letters}, every value of $\letters\iota$ is a variable $\cn{ctl}(s,c)$, a variable
$\cn{lamp}(x)$ or a variable $\cn{end}(i)$, and none of these is a variable $\cn{priv}(\iota',v)$.

(f) Let $\letters\iota(t)=\letters\iota(t')$. If $\iota=\cn{ctl}(\iota_0)$ with
$\side\iota_0=\cn L$, the values at $t<p-1$ are the variables $\cn{ctl}(\cn L,(l,k,t))$, which are
pairwise distinct and distinct from the value $\cn{lamp}(\incoming\iota_0)$ at $t=p-1$; so $t=t'$. If
$\side\iota_0=\cn R$, the value at $0$ is a lamp variable and the values at $t\ge1$ are the pairwise
distinct variables $\cn{ctl}(\cn R,(l,k,t-1))$; so $t=t'$. If $\iota=\cn{out}(\beta)$ and $p\le1$, then $\nset p$ has at most one element and
$t=t'$. If $\iota=\cn{out}(\beta)$ and $p\ge2$, the value at $1$ is a lamp variable, the value at $0$ is $\cn{end}(0)$ and the value at $t\ge2$ is
$\cn{end}(t-1)$ with $t-1\ge1$; these are pairwise distinct, so $t=t'$.

(g) Let $\glue\iota(v)=\glue\iota(v')$ and apply (c) to $v$ and to $v'$. If
$v=\cn{arr}(\pathArr_j)$ and $v'=\cn{arr}(\pathArr_{j'})$ with values $\letters\iota(j)$ and
$\letters\iota(j')$, then $j=j'$ by (f), so $v=v'$. If one value is a letter of $\iota$ and the other
is $\cn{priv}(\iota,\cdot)$, the equality contradicts (e). If $\glue\iota(v)=\cn{priv}(\iota,v)$ and
$\glue\iota(v')=\cn{priv}(\iota,v')$, then $v=v'$.
\end{proof}

\begin{lemma}\label{lem:rows-normal}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item If $p$ is prime, then $1\ne0$ and $-1\ne0$ in $\Zm p$. If $p\ge3$ is prime, then
$\eta_p\ne0$.
\item For every $p\in\N$ and every triangle $t\in\Tri_p$, $t^{ao}\ne t^{ab}$ and
$t^{od}\ne t^{bd}$.
\item For every $p\in\N$ and every control instance $\iota\in\CInst$, $\sgn\iota=1$ or
$\sgn\iota=-1$.
\item Let $p\ge3$ be prime. For every template row $\rho\in\TR_p$, the first components of the pairs
of $\row(\rho)$ are pairwise distinct and the second components are nonzero. For every row
$\varrho\in\GRow$, the first components of the pairs of the list $\ell_\varrho$ of
\cref{def:grow} are pairwise distinct and the second components are nonzero.
\item Let $p\ge3$ be prime. Then $\row_{\Red pPw}(\varrho)=\ell_\varrho$ for every
$\varrho\in\GRow$.
\item For every $p\in\N$, $\rhs_{\Red pPw}(\varrho)$ is the right-hand side of $\varrho$ given in
\cref{def:grow}, for every $\varrho\in\GRow$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For prime $p$, $\Zm p$ is a field, so $1\ne0$ and $-1\ne0$. If $p\ge3$, then
$\val\eta_p=(p+1)/2\ge2$ by \cref{prop:canon}(d), so $\eta_p\ne0$.

(b) Let $t=(a,b,d)$ and $o=\ok{|a|+1}$. If $t^{ao}=t^{ab}$, the second components give $o=b$,
contradicting $b\ne o$. If $t^{od}=t^{bd}$, the first components give $o=b$, the same contradiction.

(c) By the table of \cref{def:cinst}, $\sign\iota\in\{1,-1\}$, and $\sgn\iota=\pm\sign\iota$.

(d) We use (a) throughout. Template rows:
\begin{itemize}
\item $\cn{cm}(e,e')$: the variables $\cn{arr}(e)$, $\cn{arr}(e')$, $\cn{cm}(e,e')$ are distinct
since $e\ne e'$ for $(e,e')\in\CmIdx_p$; the coefficients are $1,1,-1$.
\item $\cn{rr}(t)$ and $\cn{ss}(t)$: distinct by (b); the coefficients are $\pm1$.
\item $\cn{tt}(t)$: $\cn{rr}(t)$, $\cn{ss}(t)$, $\cn{tt}(t)$ are distinct; the coefficients are
$\pm1$.
\item $\cn{bk}(f,i,k)$: the list $\arrList_p$ has no repeated entries (\cref{lem:layer-factor}(d)), so
neither has its sublist $\ell_k(M_{f,i})$ (defined before \cref{lem:layer-factor}) of arrows with $|e_1|=k$ and $M_{f,i}(e)\ne0$, nor the list of
variables $\cn{arr}(e)$, $e\in\ell_k(M_{f,i})$; the last variable $\cn{bk}(f,i,k)$ is not of the form
$\cn{arr}(e)$. The coefficients are $M_{f,i}(e)\ne0$ (by the choice of $\ell_k(M_{f,i})$) and $-1$.
\item $\cn{cb}(f,i)$ and $\cn{fm}(f)$: the variables $\cn{bk}(f,i,k)$, $k\in\nset p$, are pairwise
distinct, and so are the variables $\cn{cb}(f,i)$, $i\in\nset p$; the last variable is of another
kind. The coefficients are $1$ and $-1$.
\item $\cn z$: $\cn{fm}(\cn{false})\ne\cn{fm}(\cn{true})$, and both differ from $\cn z$. The
coefficients are $\eta_p\ne0$, $-\eta_p\ne0$ and $-1$.
\end{itemize}
Rows of the reduction:
\begin{itemize}
\item $\cn{lc}(x,y)$: $\cn{lamp}(x)\ne\cn{lamp}(y)$ since $x\ne y$ for $(x,y)\in\LampPair$, and
$\cn{lc}(x,y)$ is of another kind; coefficients $1,1,-1$.
\item $\cn{rel}(r)$: $\cn{lamp}(0,0,r)\ne\cn{lamp}(0,0,\lst{})$ since $r\ne\lst{}$ for
$r\in\RelIdx_P(w)$; coefficients $1,-1$.
\item $\cn{fx}(\iota,i)$ and $\cn{lr}(c,c')$: the three variables are of different kinds, except
$\cn{ctl}(\cn L,c)\ne\cn{ctl}(\cn R,c')$ in $\cn{lr}(c,c')$, which differ in the side; coefficients
$1,1,-1$.
\item $\cn{tpl}(\iota,\rho)$: the list is $\row(\rho)$ with every variable $v$ replaced by
$\glue\iota(v)$. Since the variables of $\row(\rho)$ are pairwise distinct and $\glue\iota$ is
injective (\cref{lem:glue}(g)), the variables are pairwise distinct; the coefficients are those of
$\row(\rho)$.
\item $\cn{output}(\cn{ctl}(\iota))$: the variables $\cn{priv}(\cn{ctl}(\iota),\cn z)$ and
$\cn{lamp}(\fixed\iota)$ are of different kinds; the coefficients are $1$ and $-\sgn\iota$, which is
$-1$ or $1$ by (c).
\item $\cn{output}(\cn{out}(\beta))$: the two variables are of different kinds; $\cn{readout}$:
$\cn{out}(\cn{true})\ne\cn{out}(\cn{false})$; in both rows the coefficients are $1,-1$.
\end{itemize}

(e) By (d) and \cref{lem:normal-rows}, $\normrow(\ell_\varrho)=\ell_\varrho$, and
$\row_{\Red pPw}(\varrho)=\normrow(\ell_\varrho)$ by \cref{def:reduce,def:normrow}.

(f) This is \cref{def:reduce,def:normrow}.
\end{proof}

\begin{proposition}\label{prop:templates-in-sol}
Let $p\ge3$ be prime, $H$ a group and $(X,j)$ a solution of $\Red pPw$ in $H$.
\begin{enumerate}[label=(\alph*)]
\item For every row $\varrho\in\GRow$ and all first components $u,v$ of pairs of $\ell_\varrho$,
$X(u)\cm X(v)$.
\item For every row $\varrho\in\GRow$ with right-hand side $c$ in \cref{def:grow},
$\prod_{(v,a)\in\ell_\varrho}X(v)^{\val a}=j^{\val c}$.
\item For every instance $\iota\in\Inst$,
\[
X(\glue\iota(\cn z))=\rn\lst{X(\letters\iota(0)),X(\letters\iota(1)),\dots,X(\letters\iota(p-1))},
\]
and for every list $\ell$ of elements of $H$ and every $a\in H$ with
$\lst{X(\letters\iota(0)),\dots,X(\letters\iota(p-1))}=\ell\lst a$ one has
$X(\glue\iota(\cn z))=[\rn\ell,a]$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a), (b) By \cref{lem:rows-normal}(e),(f), $\row_{\Red pPw}(\varrho)=\ell_\varrho$ and
$\rhs_{\Red pPw}(\varrho)=c$; now apply conditions (iii) and (iv) of \cref{def:solution}.

(c) Let $\tau=X\circ\glue\iota\colon\TV_p\to H$. Then $\tau(v)^p=1$ for all $v$ by condition (i) of
\cref{def:solution}. Let $\rho\in\TR_p$. The list of the row $\cn{tpl}(\iota,\rho)$ consists of the
pairs $(\glue\iota(v),a)$ for $(v,a)\in\row(\rho)$, and its right-hand side is $0$. By (a), the values
$\tau(v)$, $v$ a first component of $\row(\rho)$, pairwise commute; by (b),
\[
\prod_{(v,a)\in\row(\rho)}\tau(v)^{\val a}=\prod_{(u,a)\in\ell_{\cn{tpl}(\iota,\rho)}}X(u)^{\val a}
=j^{\val0}=1.
\]
So $\tau$ satisfies the hypotheses of \cref{thm:template}. By \cref{lem:glue}(b),
$\tau(\cn{arr}(\pathArr_t))=X(\letters\iota(t))$ for $t\in\nset p$, so the list
$\lst{\tau(\cn{arr}(\pathArr_t))}_{t\in\nset p}$ is $\lst{X(\letters\iota(t))}_{t\in\nset p}$, and
\cref{thm:template} gives both claims for $\tau(\cn z)=X(\glue\iota(\cn z))$.
\end{proof}

\section{Soundness}\label{sec:soundness}

This section proves that, for a prime $p\ge3$, every solution $(X,j)$ of $\Red pPw$ in a group $H$
gives an action of
$\Grp(P)$ by permutations of a subset of $H$ under which $\wrd w$ acts nontrivially unless $j=1$
(\cref{thm:soundness}). The action is by conjugation with products of letter operators, which are
built from the values of the control variables. Applied to the solution $(x,J_S)$ of
\cref{lem:universal}(b) and to its images in finite quotients, the theorem gives the implications from $\wrd w=1$ to
$J=1$ and from survival of $J$ to survival of $\wrd w$ (\cref{cor:soundness}), which are used in
\cref{sec:proofs}.

Throughout, $P$ is a finite presentation with $n$ generators and $w$ is a word over $n$ letters.
For a group $H$, a map $X\colon\GVar\to H$, a side $s$, a letter $l\in\Letter_P$ and $k\in\nset4$ we
write
\[
\ctlNest_X(s,l,k)=\rn\lst{X(\cn{ctl}(s,(l,k,0))),X(\cn{ctl}(s,(l,k,1))),\dots,
X(\cn{ctl}(s,(l,k,p-2)))},
\]
the right-nested commutator of the values of the $p-1$ control variables with side $s$, letter $l$
and index $k$, and
\[
\letterOp_X(s,l)=g_2g_3g_2g_0g_1g_0\qquad\text{with }g_k=\ctlNest_X(s,l,k).
\]
For a word $b=\lst{l_0,\dots,l_{|b|-1}}$ over $n$ letters let
\[
\leftWord_X(b)=\letterOp_X(\cn L,l_0)\cdots\letterOp_X(\cn L,l_{|b|-1}),\qquad
\rightWord_X(b)=\letterOp_X(\cn R,l_{|b|-1})\cdots\letterOp_X(\cn R,l_0),
\]
so that $\leftWord_X(\lst{})=\rightWord_X(\lst{})=1$. For $b\in\Pref_P(w)$ we write
$h_b=X(\cn{lamp}(0,0,b))$.

\subsection{A conjugation identity}

\begin{lemma}\label{lem:six-fold}
Let $H$ be a group.
\begin{enumerate}[label=(\alph*)]
\item For all $g,h,x,y\in H$: $\cj_{gh}(x)=\cj_g(\cj_h(x))$, $\cj_1(x)=x$,
$\cj_g(x)=[g,x]x$ and $\cj_g(xy)=\cj_g(x)\cj_g(y)$; if $g\cm h$, then
$\cj_g(\cj_h(x))=\cj_h(\cj_g(x))$; if $g\cm x$, then $\cj_g(x)=x$.
\item Let $u,v,u',g_0,g_1,g_2,g_3\in H$ with
\begin{gather*}
u\cm v,\quad v\cm u',\quad g_0\cm u,\quad [g_0,v]=\inv u,\quad [g_1,u]=v,\\
g_2\cm u',\quad [g_2,v]=u',\quad g_3\cm v,\quad [g_3,u']=\inv v.
\end{gather*}
Then $\cj_{g_2g_3g_2g_0g_1g_0}(u)=u'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first, second and fourth identities hold by expanding. The third is \cref{lem:basic}
($gx\inv g=[g,x]x$). If $g\cm h$, then
$\cj_g(\cj_h(x))=\cj_{gh}(x)=\cj_{hg}(x)=\cj_h(\cj_g(x))$; if $g\cm x$, then $gx\inv g=x$.

(b) By (a), $\cj_{g_2g_3g_2g_0g_1g_0}(u)=\cj_{g_2}\cj_{g_3}\cj_{g_2}\cj_{g_0}\cj_{g_1}\cj_{g_0}(u)$, and
we compute from the inside, using (a) at each step:
\begin{align*}
\cj_{g_0}(u)&=u&&(g_0\cm u),\\
\cj_{g_1}(u)&=[g_1,u]u=vu,\\
\cj_{g_0}(vu)&=\cj_{g_0}(v)\cj_{g_0}(u)=[g_0,v]vu=\inv u\,vu=v&&(uv=vu),\\
\cj_{g_2}(v)&=[g_2,v]v=u'v,\\
\cj_{g_3}(u'v)&=\cj_{g_3}(u')\cj_{g_3}(v)=[g_3,u']u'v=\inv v\,u'v=u'&&(g_3\cm v,\ vu'=u'v),\\
\cj_{g_2}(u')&=u'&&(g_2\cm u').\qedhere
\end{align*}
\end{proof}

\subsection{One control instance}

\begin{lemma}\label{lem:one-instance}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $p\ge3$, $H$ a group, $a,b\in H$ with $a^p=1$, and $s\in\Z$ with $s=1$ or $s=-1$. If
$ba^{\val(-s)}=1$, where $-s$ is read in $\Zm p$, then $b=a^s$.
\item Let $p\ge2$, $H$ a set and $X\colon\GVar\to H$ a map. For $l\in\Letter_P$ and $k\in\nset4$,
\[
\lst{X(\letters{\cn{left}(l,k)}(t))}_{t\in\nset p}
=\lst{X(\cn{ctl}(\cn L,(l,k,i)))}_{i\in\nset{p-1}}\lst{X(\cn{lamp}(\incoming\cn{left}(l,k)))},
\]
and for $d\in\NPref_P(w)$ and $k\in\nset4$, with $\iota=\cn{right}(d,k)$,
\[
\lst{X(\letters\iota(t))}_{t\in\nset p}
=\lst{X(\cn{lamp}(\incoming\iota))}\lst{X(\cn{ctl}(\cn R,(\letter\iota,k,i)))}_{i\in\nset{p-1}}.
\]
\item Let $p\ge3$ be prime, $H$ a group and $(X,j)$ a solution of $\Red pPw$ in $H$. For every control
instance $\iota\in\CInst$, with $g=\ctlNest_X(\side\iota,\letter\iota,\idx\iota)$,
\[
g\cm X(\cn{lamp}(\fixed\iota))\qquad\text{and}\qquad
[g,X(\cn{lamp}(\incoming\iota))]=X(\cn{lamp}(\fixed\iota))^{\sign\iota}.
\]
Moreover $X(\cn{lamp}(x))\cm X(\cn{lamp}(y))$ for all lamps $x,y\in\Lamp$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $s=1$, then $\val(-1)=p-1$ (\cref{prop:canon}(a)), so $ba^{p-1}=1$ and $b=a=a^1$ by
\cref{prop:canon}(a). If $s=-1$, then $\val1=1$, so $ba=1$ and $b=\inv a=a^{-1}$.

(b) Both sides have length $p$. For $\cn{left}(l,k)$, the side is $\cn L$, and by
\cref{def:letters} the entry at $t<p-1$ is $X(\cn{ctl}(\cn L,(l,k,t)))$ and the entry at $t=p-1$ is
$X(\cn{lamp}(\incoming\cn{left}(l,k)))$. For $\iota=\cn{right}(d,k)$, the side is $\cn R$, the entry
at $0$ is $X(\cn{lamp}(\incoming\iota))$ and the entry at $t=i+1$ is
$X(\cn{ctl}(\cn R,(\letter\iota,k,i)))$.

(c) Write $F=X(\cn{lamp}(\fixed\iota))$, $I=X(\cn{lamp}(\incoming\iota))$ and
$c_i=X(\cn{ctl}(\side\iota,(\letter\iota,\idx\iota,i)))$ for $i\in\nset{p-1}$, so that
$g=\rn\lst{c_0,\dots,c_{p-2}}$. For each $i$, $c_i$ and $F$ are values of variables of the row
$\cn{fx}(\iota,i)$, so $F\cm c_i$ by \cref{prop:templates-in-sol}(a); hence $F\cm g$ by
\cref{lem:basic}(c). The row $\cn{output}(\cn{ctl}(\iota))$ has right-hand side $0$, so
\cref{prop:templates-in-sol}(b) and $\val1=1$ give
\[
X(\cn{priv}(\cn{ctl}(\iota),\cn z))\,F^{\val(-\sgn\iota)}=1.
\]
Since $F^p=1$ by condition (i) of \cref{def:solution} and $\sgn\iota\in\{1,-1\}$ (\cref{lem:rows-normal}(c)), part (a) gives
$X(\cn{priv}(\cn{ctl}(\iota),\cn z))=F^{\sgn\iota}$. By \cref{lem:glue}(d),
$\glue{\cn{ctl}(\iota)}(\cn z)=\cn{priv}(\cn{ctl}(\iota),\cn z)$, and by
\cref{prop:templates-in-sol}(c) for the instance $\cn{ctl}(\iota)$, whose letters are those of
$\iota$,
\[
F^{\sgn\iota}=\rn\lst{X(\letters\iota(t))}_{t\in\nset p},\qquad\text{and}\qquad
F^{\sgn\iota}=[\rn\ell,a]\ \text{ whenever }\ \lst{X(\letters\iota(t))}_{t\in\nset p}=\ell\lst a.
\]
Since $p-1\ge1$, the list $\lst{c_0,\dots,c_{p-2}}$ is not empty.

If $\iota=\cn{left}(l,k)$, then by (b) the list of letter values is $\lst{c_0,\dots,c_{p-2}}\lst I$, and
the second identity gives $[g,I]=F^{\sgn\iota}=F^{\sign\iota}$, as $\sgn\iota=\sign\iota$ on the
side $\cn L$.

If $\iota=\cn{right}(d,k)$, then by (b) the list of letter values is
$\lst I\lst{c_0,\dots,c_{p-2}}$, and since $\lst{c_0,\dots,c_{p-2}}$ is not empty, its right-nested
commutator is $[I,g]$ (\cref{lem:basic}(g)). The first identity gives $[I,g]=F^{\sgn\iota}=F^{-\sign\iota}$,
as $\sgn\iota=-\sign\iota$ on the side $\cn R$. Hence
$[g,I]=\inv{[I,g]}=\inv{(F^{-\sign\iota})}=F^{\sign\iota}$.

Finally let $x,y\in\Lamp$. If $x=y$ there is nothing to prove. Otherwise $(x,y)\in\LampPair$, and
$\cn{lamp}(x)$, $\cn{lamp}(y)$ are variables of the row $\cn{lc}(x,y)$, so their values commute by
\cref{prop:templates-in-sol}(a).
\end{proof}

\subsection{Letter operators and words}

\begin{lemma}\label{lem:letter-ops}
Let $p\ge3$ be prime, $H$ a group and $(X,j)$ a solution of $\Red pPw$ in $H$.
\begin{enumerate}[label=(\alph*)]
\item For every letter $l\in\Letter_P$, $\cj_{\letterOp_X(\cn L,l)}(h_{\lst{}})=h_{\lst l}$.
\item For every $d\in\NPref_P(w)$, $\cj_{\letterOp_X(\cn R,\lastl d)}(h_{\dropl d})=h_d$.
\item For all letters $l,l'\in\Letter_P$, $\letterOp_X(\cn L,l)\cm\letterOp_X(\cn R,l')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a), (b) Let $\iota_k=\cn{left}(l,k)$, respectively $\iota_k=\cn{right}(d,k)$, for $k\in\nset4$. These
four control instances have the same side $s$, the same letter ($l$, respectively $\lastl d$), the
same source $a$ ($\lst{}$, respectively $\dropl d$) and the same target $b$ ($\lst l$, respectively
$d$). Put
\[
u=X(\cn{lamp}(0,0,a))=h_a,\qquad v=X(\cn{lamp}(\vLamp(s,a))),\qquad u'=X(\cn{lamp}(0,0,b))=h_b,
\]
and $g_k=\ctlNest_X(s,\letter\iota_k,k)$, so that the letter operator in question is
$g_2g_3g_2g_0g_1g_0$. By the table of \cref{def:cinst}, the fixed lamps of $\iota_0,\iota_1,\iota_2,\iota_3$ are
$(0,0,a)$, $\vLamp(s,a)$, $(0,0,b)$, $\vLamp(s,a)$, the incoming lamps are $\vLamp(s,a)$, $(0,0,a)$,
$\vLamp(s,a)$, $(0,0,b)$, and the signs are $-1,1,1,-1$. Hence \cref{lem:one-instance}(c) for
$\iota_0$, $\iota_1$, $\iota_2$, $\iota_3$ gives
\[
g_0\cm u,\ [g_0,v]=\inv u;\qquad [g_1,u]=v;\qquad g_2\cm u',\ [g_2,v]=u';\qquad
g_3\cm v,\ [g_3,u']=\inv v,
\]
and $u\cm v$, $v\cm u'$ by the last statement of \cref{lem:one-instance}(c). By
\cref{lem:six-fold}(b), $\cj_{g_2g_3g_2g_0g_1g_0}(u)=u'$, which is (a), respectively (b).

(c) For $k,k'\in\nset4$ and $i,i'\in\nset{p-1}$, the variables $\cn{ctl}(\cn L,(l,k,i))$ and
$\cn{ctl}(\cn R,(l',k',i'))$ occur in the row $\cn{lr}((l,k,i),(l',k',i'))$, so their values commute
by \cref{prop:templates-in-sol}(a). By \cref{lem:basic}(c), applied twice, every value
$X(\cn{ctl}(\cn R,(l',k',i')))$ commutes with $\ctlNest_X(\cn L,l,k)$, and then
$\ctlNest_X(\cn L,l,k)\cm\ctlNest_X(\cn R,l',k')$. Hence each $\ctlNest_X(\cn L,l,k)$ commutes with
the product $\letterOp_X(\cn R,l')$ of such elements, and so does the product $\letterOp_X(\cn L,l)$.
\end{proof}

\begin{lemma}\label{lem:words}
Let $p\in\N$ and $H$ a group.
\begin{enumerate}[label=(\alph*)]
\item For every map $X\colon\GVar\to H$, every letter $l$ and every word $b$ over $n$ letters,
$\rightWord_X(\lst lb)=\rightWord_X(b)\letterOp_X(\cn R,l)$ and
$\rightWord_X(b\lst l)=\letterOp_X(\cn R,l)\rightWord_X(b)$.
\end{enumerate}
Let moreover $p\ge3$ be prime and $(X,j)$ a solution of $\Red pPw$ in $H$.
\begin{enumerate}[label=(\alph*),resume]
\item For every letter $l$ and every word $b$, $\letterOp_X(\cn L,l)\cm\rightWord_X(b)$; for all
words $a,b$, $\leftWord_X(a)\cm\rightWord_X(b)$.
\item For every letter $l$,
$\cj_{\letterOp_X(\cn L,l)}(h_{\lst{}})=\cj_{\letterOp_X(\cn R,l)}(h_{\lst{}})$.
\item For every word $b$, $\cj_{\leftWord_X(b)}(h_{\lst{}})=\cj_{\rightWord_X(b)}(h_{\lst{}})$.
\item For every $b\in\Pref_P(w)$, $\cj_{\rightWord_X(b)}(h_{\lst{}})=h_b$.
\item For every word $r$ of the list $\relWords_P$ and every word $b$,
$\cj_{\leftWord_X(r)}\bigl(\cj_{\rightWord_X(b)}(h_{\lst{}})\bigr)=\cj_{\rightWord_X(b)}(h_{\lst{}})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The reversal of $\lst lb$ is the reversal of $b$ followed by $l$, and the reversal of $b\lst l$
is $l$ followed by the reversal of $b$.

(b) $\letterOp_X(\cn L,l)$ commutes with every factor $\letterOp_X(\cn R,l')$ of $\rightWord_X(b)$ by
\cref{lem:letter-ops}(c), hence with the product. Then every factor $\letterOp_X(\cn L,l)$ of
$\leftWord_X(a)$ commutes with $\rightWord_X(b)$, hence so does the product.

(c) By \cref{lem:letter-ops}(a), the left side is $h_{\lst l}$. The word $d=\lst l$ lies in
$\Pref_P(w)$ (\cref{lem:prefixes}) and is not empty, $\lastl d=l$ and $\dropl d=\lst{}$; so
\cref{lem:letter-ops}(b) gives $\cj_{\letterOp_X(\cn R,l)}(h_{\lst{}})=h_{\lst l}$.

(d) Induction on $b$. For $b=\lst{}$ both sides are $h_{\lst{}}$. For $\lst lb$, using
$\leftWord_X(\lst lb)=\letterOp_X(\cn L,l)\leftWord_X(b)$, (a) and \cref{lem:six-fold}(a),
\begin{align*}
\cj_{\leftWord_X(\lst lb)}(h_{\lst{}})
&=\cj_{\letterOp_X(\cn L,l)}\bigl(\cj_{\leftWord_X(b)}(h_{\lst{}})\bigr)
=\cj_{\letterOp_X(\cn L,l)}\bigl(\cj_{\rightWord_X(b)}(h_{\lst{}})\bigr)\\
&=\cj_{\rightWord_X(b)}\bigl(\cj_{\letterOp_X(\cn L,l)}(h_{\lst{}})\bigr)
=\cj_{\rightWord_X(b)}\bigl(\cj_{\letterOp_X(\cn R,l)}(h_{\lst{}})\bigr)
=\cj_{\rightWord_X(\lst lb)}(h_{\lst{}}),
\end{align*}
by the induction hypothesis, (b), (c) and (a).

(e) Induction on the length of $b$, removing the last letter. For $b=\lst{}$, $\rightWord_X(b)=1$.
Let $b\lst l\in\Pref_P(w)$. Then $b=\dropl(b\lst l)\in\Pref_P(w)$ (\cref{lem:prefixes}), and with
$d=b\lst l\in\NPref_P(w)$, $\lastl d=l$, $\dropl d=b$, by (a), the induction hypothesis and
\cref{lem:letter-ops}(b),
\[
\cj_{\rightWord_X(b\lst l)}(h_{\lst{}})
=\cj_{\letterOp_X(\cn R,l)}\bigl(\cj_{\rightWord_X(b)}(h_{\lst{}})\bigr)
=\cj_{\letterOp_X(\cn R,l)}(h_b)=h_{b\lst l}.
\]

(f) By (b), \cref{lem:six-fold}(a), (d) and (e), the last since $r\in\Pref_P(w)$
(\cref{lem:prefixes}),
\[
\cj_{\leftWord_X(r)}\bigl(\cj_{\rightWord_X(b)}(h_{\lst{}})\bigr)
=\cj_{\rightWord_X(b)}\bigl(\cj_{\leftWord_X(r)}(h_{\lst{}})\bigr)
=\cj_{\rightWord_X(b)}\bigl(\cj_{\rightWord_X(r)}(h_{\lst{}})\bigr)
=\cj_{\rightWord_X(b)}(h_r).
\]
It remains to show $h_r=h_{\lst{}}$. This is trivial if $r=\lst{}$. Otherwise
$r\in\RelIdx_P(w)$, and the row $\cn{rel}(r)$ with right-hand side $0$ gives
$h_r^{\val1}h_{\lst{}}^{\val(-1)}=1$ by \cref{prop:templates-in-sol}(b), that is
$h_rh_{\lst{}}^{p-1}=1$; since $h_{\lst{}}^p=1$, \cref{prop:canon}(a) gives
$h_r=h_{\lst{}}$.
\end{proof}

\subsection{The action of the presented group}

\begin{theorem}\label{thm:soundness}
Let $p\ge3$ be prime, $H$ a group and $(X,j)$ a solution of $\Red pPw$ in $H$. Then there are a
subset $O\subseteq H$ and a homomorphism $\psi\colon\Grp(P)\to\Sym(O)$ such that $\psi(\wrd w)=1$
implies $j=1$.
\end{theorem}

\begin{proof}
Let $O=\{\cj_{\rightWord_X(b)}(h_{\lst{}}):b\text{ a word over }n\text{ letters}\}$.

Step 1. For every letter $l$ and every word $b$,
$\cj_{\letterOp_X(\cn L,l)}\bigl(\cj_{\rightWord_X(b)}(h_{\lst{}})\bigr)=\cj_{\rightWord_X(\lst lb)}(h_{\lst{}})$.
Indeed, by \cref{lem:words}(d) applied to $b$ and to $\lst lb$ and by \cref{lem:six-fold}(a), both
sides equal $\cj_{\letterOp_X(\cn L,l)\leftWord_X(b)}(h_{\lst{}})=\cj_{\leftWord_X(\lst lb)}(h_{\lst{}})$.
Hence $\cj_{\letterOp_X(\cn L,l)}$ maps $O$ into $O$.

Step 2. For $i\in\nset n$, $\varepsilon\in\{\cn{true},\cn{false}\}$, with $\bar\varepsilon$ the other
value, and $x\in O$, $\cj_{\letterOp_X(\cn L,(i,\varepsilon))}\bigl(\cj_{\letterOp_X(\cn L,(i,\bar\varepsilon))}(x)\bigr)=x$.
Indeed, the word $\lst{(i,\varepsilon),(i,\bar\varepsilon)}$ belongs to the list $\relWords_P$,
its left word is $\letterOp_X(\cn L,(i,\varepsilon))\letterOp_X(\cn L,(i,\bar\varepsilon))$, and
\cref{lem:words}(f) together with \cref{lem:six-fold}(a) gives the claim for
$x=\cj_{\rightWord_X(b)}(h_{\lst{}})$.

Step 3. By Steps 1 and 2, for $i\in\nset n$ the map
$\pi_i\colon O\to O$, $x\mapsto\cj_{\letterOp_X(\cn L,(i,\cn{true}))}(x)$, is a permutation of $O$ with
inverse $x\mapsto\cj_{\letterOp_X(\cn L,(i,\cn{false}))}(x)$. Let $\Psi\colon F_n\to\Sym(O)$ be the
homomorphism with $\Psi(x_i)=\pi_i$. For every word $b$ over $n$ letters and every $x\in O$,
\[
\Psi([b])(x)=\cj_{\leftWord_X(b)}(x),
\]
by induction on $b$: for $b=\lst{}$ both sides are $x$; for $\lst{(i,\varepsilon)}b$,
$\Psi([\lst{(i,\varepsilon)}b])(x)=\Psi(x_i^{\pm1})\bigl(\Psi([b])(x)\bigr)$, where
$\Psi(x_i)=\pi_i$ and $\Psi(\inv{x_i})=\inv{\pi_i}$ is conjugation by
$\letterOp_X(\cn L,(i,\cn{false}))$; in both cases this is
$\cj_{\letterOp_X(\cn L,(i,\varepsilon))}\bigl(\cj_{\leftWord_X(b)}(x)\bigr)=\cj_{\leftWord_X(\lst{(i,\varepsilon)}b)}(x)$
by \cref{lem:six-fold}(a).

Step 4. For every relator $u\in\cn{rels}_P$, $\Psi([u])=1$: every $x\in O$ is
$\cj_{\rightWord_X(b)}(h_{\lst{}})$ for a word $b$, $u$ is a word of $\relWords_P$, and Step 3 and
\cref{lem:words}(f) give $\Psi([u])(x)=\cj_{\leftWord_X(u)}(x)=x$. Hence $\Psi$ induces a homomorphism
$\psi\colon\Grp(P)\to\Sym(O)$ with $\psi(\wrd b)=\Psi([b])$ for every word $b$.

Step 5. Assume $\psi(\wrd w)=1$. The element $h_{\lst{}}=\cj_{\rightWord_X(\lst{})}(h_{\lst{}})$
lies in $O$, so by Step 3, \cref{lem:words}(d) and \cref{lem:words}(e) for $w\in\Pref_P(w)$,
\[
h_{\lst{}}=\psi(\wrd w)(h_{\lst{}})=\cj_{\leftWord_X(w)}(h_{\lst{}})
=\cj_{\rightWord_X(w)}(h_{\lst{}})=h_w.
\]

Step 6. For $\beta\in\{\cn{true},\cn{false}\}$, the row $\cn{output}(\cn{out}(\beta))$ has right-hand
side $0$, so \cref{prop:templates-in-sol}(b) gives
$X(\cn{priv}(\cn{out}(\beta),\cn z))\,X(\cn{out}(\beta))^{p-1}=1$, hence
$X(\cn{priv}(\cn{out}(\beta),\cn z))=X(\cn{out}(\beta))$ by \cref{prop:canon}(a), since
$X(\cn{out}(\beta))^p=1$. With \cref{lem:glue}(d) and \cref{prop:templates-in-sol}(c),
\[
X(\cn{out}(\beta))=\rn\lst{X(\letters{\cn{out}(\beta)}(t))}_{t\in\nset p}.
\]
The letters of $\cn{out}(\cn{true})$ and $\cn{out}(\cn{false})$ agree at every $t\ne1$, and at $t=1$
they are $\cn{lamp}(0,0,w)$ and $\cn{lamp}(0,0,\lst{})$, whose values $h_w$ and $h_{\lst{}}$
are equal by Step 5. Hence the two lists agree and $X(\cn{out}(\cn{true}))=X(\cn{out}(\cn{false}))$.

Step 7. The row $\cn{readout}$ has right-hand side $1$, so \cref{prop:templates-in-sol}(b) gives
$X(\cn{out}(\cn{true}))\,X(\cn{out}(\cn{false}))^{p-1}=j$. By Step 6 the left side is
$X(\cn{out}(\cn{true}))^{p}$, which is $1$ by condition (i) of \cref{def:solution}. Hence $j=1$.
\end{proof}

\begin{corollary}\label{cor:soundness}
Let $p\ge3$ be prime and $S=\Red pPw$. If $\wrd w=1$ in $\Grp(P)$, then $J_S=1$ in $\SG S$. If $J_S$
survives in a finite quotient, then $\wrd w$ survives in a finite quotient.
\end{corollary}

\begin{proof}
The pair $(v\mapsto x_v,J_S)$ is a solution of $S$ in $\SG S$ (\cref{lem:universal}(b)). Let $O$ and
$\psi$ be given by \cref{thm:soundness} for it. If $\wrd w=1$, then $\psi(\wrd w)=\psi(1)=1$, so
$J_S=1$.

Let $F$ be a finite group and $\varphi\colon\SG S\to F$ a homomorphism with $\varphi(J_S)\ne1$. Then
$(v\mapsto\varphi(x_v),\varphi(J_S))$ is a solution of $S$ in $F$ (\cref{lem:universal}(b),(c)). Let
$O\subseteq F$ and $\psi\colon\Grp(P)\to\Sym(O)$ be given by \cref{thm:soundness} for it. The set $O$ is
finite, so $\Sym(O)$ is finite: a permutation is determined by its underlying map $O\to O$, and there
are finitely many such maps. If $\psi(\wrd w)=1$, then $\varphi(J_S)=1$, a contradiction; so
$\psi(\wrd w)\ne1$, and $\wrd w$ survives in a finite quotient, since $\psi$ is a homomorphism into the finite group
$\Sym(O)$ (\cref{def:survives}).
\end{proof}

\section{Completeness}\label{sec:completeness}

This section proves the converse of \cref{thm:soundness}. From a homomorphism $\chi$ of $\Grp(P)$ to a
group $Q$ we build, for every prime $p\ge3$, a solution of $\Red pPw$ in a group of invertible
matrices over the group ring $(\Zm p)[Q]$ whose element $j$ is a transvection with entry
$[\chi(\wrd w)]-1$ (\cref{thm:completeness}); this element is nontrivial whenever $\chi(\wrd w)\ne1$. Taking
for $\chi$ the identity of $\Grp(P)$, respectively a homomorphism to a finite group, gives
\cref{cor:completeness}: if $\wrd w\ne1$ then $J\ne1$, and if $\wrd w$ survives in a finite quotient
then so does $J$. Together with \cref{cor:soundness} this gives items (1) and (3) of
\cref{thm:modp} in \cref{sec:proofs}.

The matrices are indexed by a finite set of coordinates. The letters of every instance are sent to
elementary matrices along a path of coordinates (\cref{lem:coords}), and the canonical solution
$\canon$ of the template system (\cref{prop:canon}) is transported to these coordinates by a corner
homomorphism (\cref{lem:corner}), which sends the elementary matrices of the path arrows $\pathArr_j$ to
the elementary matrices along the path. Scalars from the group ring are attached to the coordinates
so that the products of the scalars telescope (\cref{def:assign,lem:letters-outputs}).

\subsection{The group ring}

\begin{lemma}\label{lem:group-ring}
Let $p\in\N$, let $P$ be a finite presentation with $n$ generators, $Q$ a group and
$\chi\colon\Grp(P)\to Q$ a homomorphism. Let $K=(\Zm p)[Q]$ be the group ring of $Q$ over $\Zm p$, and
for $g\in Q$ let $[g]\in K$ be the basis element of $g$; the map $g\mapsto[g]$ is a homomorphism from
$Q$ to the group of units $K^\times$. For a word $b$ over $n$ letters let
$T_b=[\chi(\wrd b)]\in K^\times$. Then:
\begin{enumerate}[label=(\alph*)]
\item $\wrd{bb'}=\wrd b\,\wrd{b'}$ and $\wrd{\lst{}}=1$ for all words $b,b'$ over $n$ letters;
hence $T_{bb'}=T_bT_{b'}$ and $T_{\lst{}}=1$;
\item $\wrd r=1$ and $T_r=1$ for every word $r$ of the list $\relWords_P$;
\item $p\cdot u=0$ for every $u\in K$, and $x_{ij}(u)^p=1$ in $\GL_D(K)$ for every finite set $D$,
all $i,j\in D$ and every $u\in K$;
\item if $p\ge1$, then $(p-1)\cdot1=-1$ in $K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The element $\wrd b$ is the image of the product of the letters of $b$ under the quotient map
$F_n\to\Grp(P)$ (\cref{def:presentation}). The product of the letters of $bb'$ is the product of
those of $b$ followed by those of $b'$, and the product of the letters of $\lst{}$ is $1$; the
quotient map is a homomorphism. The claims on $T$ follow by applying the homomorphisms $\chi$ and
$g\mapsto[g]$.

(b) By \cref{def:prefixes} a word $r$ of $\relWords_P$ is either a relator of $P$ or one of
$\lst{(i,\cn{true}),(i,\cn{false})}$, $\lst{(i,\cn{false}),(i,\cn{true})}$ with $i\in\nset n$. In
the first case $\wrd r=1$ by the definition of $\Grp(P)$. In the second case (a) gives
$\wrd r=\wrd{x_i}\,\inv{\wrd{x_i}}=1$, respectively $\wrd r=\inv{\wrd{x_i}}\,\wrd{x_i}=1$. Then
$T_r=[\chi(1)]=[1]=1$.

(c) We have $p\cdot u=(p\cdot1_{\Zm p})u$ and $p\cdot1_{\Zm p}=0$. If $i=j$ then $x_{ij}(u)=1$ by
convention. If $i\ne j$ then $x_{ij}(u)^p=x_{ij}(p\cdot u)=x_{ij}(0)=1$ by \cref{lem:elementary}.

(d) By (c), $(p-1)\cdot1+1=p\cdot1=0$, so $(p-1)\cdot1=-1$.
\end{proof}

\subsection{Coordinates and paths}

\begin{lemma}\label{lem:coords}
Let $p\in\N$, let $P$ be a finite presentation and $w$ a word over $n_P$ letters. Let
$\Coord=\Coord_p(P,w)$ be the finite set of the symbols
\[
\cn r_0,\ \cn r_1,\ \cn c_0,\ \cn c_1,\ \cn s,\ \cn t,\ \cn{ci}(s,l,k,i),\ \cn{ri}_{i'},\
\cn{pv}(\iota,S)
\]
for sides $s$, $l\in\Letter_P$, $k\in\nset4$, $i\in\nset{p-2}$, $i'\in\nset{p-3}$,
$\iota\in\Inst$ and $S\in\Co_p$ (here $p-2$ and $p-3$ are $0$ if $p\le2$, respectively $p\le3$).
For $k\in\nset4$ let $\mathrm{si}(k)=0$ if $k$ is even, $\mathrm{si}(k)=1$ if $k$ is odd, and
$\mathrm{ei}(k)=1-\mathrm{si}(k)$; let
\[
\mathrm{st}(\cn L,k)=\cn r_{\mathrm{si}(k)},\quad \mathrm{en}(\cn L,k)=\cn r_{\mathrm{ei}(k)},\quad
\mathrm{st}(\cn R,k)=\cn c_{\mathrm{ei}(k)},\quad \mathrm{en}(\cn R,k)=\cn c_{\mathrm{si}(k)}.
\]
For a side $s$, $l\in\Letter_P$, $k\in\nset4$ and $i\in\N$ let
\[
\kappa_{s,l,k}(i)=\begin{cases}\mathrm{st}(s,k)&\text{if }i=0,\\
\cn{ci}(s,l,k,i-1)&\text{if }1\le i\le p-2,\\ \mathrm{en}(s,k)&\text{otherwise,}\end{cases}
\qquad
\upsilon(i)=\begin{cases}\cn c_0&\text{if }i=0,\\ \cn{ri}_{i-1}&\text{if }1\le i\le p-3,\\
\cn t&\text{otherwise.}\end{cases}
\]
For an instance $\iota$ and $j\in\N$ the \emph{path} $\kpath_\iota(j)\in\Coord$ is
\begin{align*}
\kpath_{\cn{ctl}(\cn{left}(l,k))}(j)&=\kappa_{\cn L,l,k}(j)\ \text{ if }j<p,&
\kpath_{\cn{ctl}(\cn{left}(l,k))}(j)&=\cn c_0\ \text{ if }j\ge p,\\
\kpath_{\cn{ctl}(\cn{right}(d,k))}(0)&=\cn r_0,&
\kpath_{\cn{ctl}(\cn{right}(d,k))}(j)&=\kappa_{\cn R,\lastl d,k}(j-1)\ \text{ if }j\ge1,\\
\kpath_{\cn{out}(\beta)}(0)&=\cn s,\quad \kpath_{\cn{out}(\beta)}(1)=\cn r_0,&
\kpath_{\cn{out}(\beta)}(j)&=\upsilon(j-2)\ \text{ if }j\ge2.
\end{align*}
The \emph{level} $\mathrm{lv}_\iota(x)\in\N$ of $x\in\Coord$ is given as follows, where
$y=(s',l',k',i)$ stands for an arbitrary index of a symbol $\cn{ci}(y)$, independently of the side,
the letter and the index of the instance, and $\mathrm{lv}_\iota(x)=p+1$ for all pairs
$(\iota,x)$ not listed:
\begin{align*}
\iota=\cn{ctl}(\cn{left}(l,k)):&\quad \mathrm{lv}_\iota(\cn r_i)=0\text{ if }i=\mathrm{si}(k),\
p-1\text{ otherwise};\quad \mathrm{lv}_\iota(\cn{ci}(y))=i+1;\quad \mathrm{lv}_\iota(\cn c_i)=p;\\
\iota=\cn{ctl}(\cn{right}(d,k)):&\quad \mathrm{lv}_\iota(\cn r_i)=0;\quad
\mathrm{lv}_\iota(\cn c_i)=1\text{ if }i=\mathrm{ei}(k),\ p\text{ otherwise};\quad
\mathrm{lv}_\iota(\cn{ci}(y))=i+2;\\
\iota=\cn{out}(\beta):&\quad \mathrm{lv}_\iota(\cn s)=0,\ \mathrm{lv}_\iota(\cn r_i)=1,\
\mathrm{lv}_\iota(\cn c_i)=2,\ \mathrm{lv}_\iota(\cn{ri}_i)=i+3,\ \mathrm{lv}_\iota(\cn t)=p.
\end{align*}
The \emph{corner map} $\cmap_\iota\colon\Co_p\to\Coord$ is $\cmap_\iota(S)=\kpath_\iota(|S|)$ if
$S=\ok{|S|}$, and $\cmap_\iota(S)=\cn{pv}(\iota,S)$ otherwise. Then the following hold.
\begin{enumerate}[label=(\alph*)]
\item $\mathrm{si}(k)\ne\mathrm{ei}(k)$ for every $k\in\nset4$.
\item If $p\ge3$, then $\mathrm{lv}_\iota(\kpath_\iota(j))=j$ for every instance $\iota$ and every
$j\le p$. Hence, if $p\ge3$, $j,j'\le p$ and $\kpath_\iota(j)=\kpath_\iota(j')$, then $j=j'$.
\item No $\kappa_{s,l,k}(i)$ is $\cn s$, $\cn t$ or of the form $\cn{pv}(\iota',S)$; no $\upsilon(i)$
is $\cn s$ or of the form $\cn{pv}(\iota',S)$; no $\kpath_\iota(j)$ is of the form
$\cn{pv}(\iota',S)$; and $\kpath_{\cn{ctl}(\iota')}(j)\notin\{\cn s,\cn t\}$ for every control
instance $\iota'$ and every $j$.
\item If $p\ge3$, then $\cmap_\iota$ is injective for every instance $\iota$. For every $\iota$ and
$j\le p$, $\cmap_\iota(\ok j)=\kpath_\iota(j)$. If $\cmap_\iota(S)=x$ for some $x\in\Coord$ that is
not of the form $\cn{pv}(\iota',S')$, then $S=\ok{|S|}$ and $\kpath_\iota(|S|)=x$.
\item $\kappa_{s,l,k}(0)=\mathrm{st}(s,k)$, and $\kappa_{s,l,k}(i)=\mathrm{en}(s,k)$
if $p\ge3$ and $i=p-1$. For all $s,l,k$ and $i$, $\kappa_{s,l,k}(i+1)\ne\mathrm{st}(s,k)$,
and $\kappa_{s,l,k}(i)\ne\mathrm{en}(s,k)$ if $i\le\max(p-2,0)$. For all arguments,
$\kappa_{\cn L,l,k}(i)\ne\kappa_{\cn R,l',k'}(i')$, $\kappa_{\cn L,l,k}(i)\ne\cn c_j$ and
$\kappa_{\cn R,l,k}(i)\ne\cn r_j$.
\item $\upsilon(0)=\cn c_0$; $\upsilon(i)=\cn t$ if $i\ne0$ and $i>p-3$; and $\upsilon(i)=\cn t$ implies
$\upsilon(i+1)=\cn t$.
\item For $l\in\Letter_P$, $d\in\NPref_P(w)$ and $k\in\nset4$, the first two components of the lamps
$\fixed\cn{left}(l,k)$, $\incoming\cn{left}(l,k)$, $\fixed\cn{right}(d,k)$ and
$\incoming\cn{right}(d,k)$ are $(\mathrm{si}(k),0)$, $(\mathrm{ei}(k),0)$, $(0,\mathrm{si}(k))$ and
$(0,\mathrm{ei}(k))$, respectively.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) holds by the definition of $\mathrm{ei}$.

(b) Let $p\ge3$ and $j\le p$; we evaluate $\kpath_\iota(j)$ and its level.
For $\iota=\cn{ctl}(\cn{left}(l,k))$: if $j=0$, then $\kpath_\iota(0)=\cn r_{\mathrm{si}(k)}$ has
level $0$; if $1\le j\le p-2$, then $\kpath_\iota(j)=\cn{ci}(\cn L,l,k,j-1)$ has level $j$; if
$j=p-1$, then $j\ne0$, $j>p-2$, and $\kpath_\iota(j)=\cn r_{\mathrm{ei}(k)}$ has level $p-1$ by (a);
if $j=p$, then $\kpath_\iota(j)=\cn c_0$ has level $p$.
For $\iota=\cn{ctl}(\cn{right}(d,k))$: $\kpath_\iota(0)=\cn r_0$ has level $0$;
$\kpath_\iota(1)=\kappa_{\cn R,\lastl d,k}(0)=\cn c_{\mathrm{ei}(k)}$ has level $1$; for
$2\le j\le p-1$, $\kpath_\iota(j)=\cn{ci}(\cn R,\lastl d,k,j-2)$ has level $j$; and
$\kpath_\iota(p)=\kappa_{\cn R,\lastl d,k}(p-1)=\cn c_{\mathrm{si}(k)}$, as $p-1\ne0$ and $p-1>p-2$,
has level $p$ by (a).
For $\iota=\cn{out}(\beta)$: $\cn s$, $\cn r_0$ and $\upsilon(0)=\cn c_0$ have levels $0$, $1$, $2$; for
$3\le j\le p-1$, $\kpath_\iota(j)=\upsilon(j-2)=\cn{ri}_{j-3}$ has level $j$; and
$\kpath_\iota(p)=\upsilon(p-2)=\cn t$, since $p-2\ne0$ and $p-2>p-3$, has level $p$.
The second claim follows by applying $\mathrm{lv}_\iota$ to both sides.

(c) Call a coordinate \emph{$\cn{pv}$-free} if it is not of the form $\cn{pv}(\iota',S)$, and
\emph{inner} if moreover it is neither $\cn s$ nor $\cn t$; inner coordinates are
$\cn{pv}$-free. The values of $\kappa_{s,l,k}$ are among $\cn r_i$, $\cn c_i$,
$\cn{ci}(s,l,k,i)$, so they are inner. The values of $\upsilon$ are $\cn c_0$, $\cn{ri}_i$
and $\cn t$, which are $\cn{pv}$-free and different from $\cn s$. The values of $\kpath_\iota$ are
values of $\kappa$, $\cn c_0$ and $\cn r_0$ for control instances, hence inner, and $\cn s$,
$\cn r_0$ and values of $\upsilon$ for $\iota=\cn{out}(\beta)$, hence $\cn{pv}$-free.

(d) Let $p\ge3$ and $\cmap_\iota(S)=\cmap_\iota(S')$. If $S=\ok{|S|}$ and $S'=\ok{|S'|}$, then
$\kpath_\iota(|S|)=\kpath_\iota(|S'|)$ with $|S|,|S'|\le p$ (\cref{lem:cube-card}), so $|S|=|S'|$ by
(b) and $S=\ok{|S|}=\ok{|S'|}=S'$. If exactly one of the two equalities holds, one side is a value of
$\kpath_\iota$ and the other is of the form $\cn{pv}(\iota,\cdot)$, which is impossible by (c). If
neither holds, $\cn{pv}(\iota,S)=\cn{pv}(\iota,S')$ gives $S=S'$. For $j\le p$ we have $|\ok j|=j$
(\cref{lem:cube-card}), so $\cmap_\iota(\ok j)=\kpath_\iota(j)$. For the last claim, if
$S\ne\ok{|S|}$ then $\cmap_\iota(S)=\cn{pv}(\iota,S)$, which is not $x$; so $S=\ok{|S|}$ and
$x=\cmap_\iota(S)=\kpath_\iota(|S|)$.

(e) The first two equalities hold by definition; for the second, $p-1\ne0$ and $p-1>p-2$ when
$p\ge3$. The value $\kappa_{s,l,k}(i+1)$ is either a symbol $\cn{ci}(\cdot)$ or
$\mathrm{en}(s,k)$, and $\mathrm{en}(s,k)\ne\mathrm{st}(s,k)$ by (a). For $i\le\max(p-2,0)$
the value $\kappa_{s,l,k}(i)$ is either $\mathrm{st}(s,k)\ne\mathrm{en}(s,k)$ or a
symbol $\cn{ci}(\cdot)$. The values of $\kappa_{\cn L,l,k}$ are among $\cn r_0,\cn r_1$ and
$\cn{ci}(\cn L,\cdot)$, those of $\kappa_{\cn R,l,k}$ among $\cn c_0,\cn c_1$ and
$\cn{ci}(\cn R,\cdot)$; this gives the three inequalities.

(f) The first two claims hold by definition. If $\upsilon(i)=\cn t$, then $i\ne0$ (as $\upsilon(0)=\cn c_0$)
and $i>p-3$ (as otherwise $\upsilon(i)=\cn{ri}_{i-1}$), so $i+1\ne0$, $i+1>p-3$ and $\upsilon(i+1)=\cn t$.

(g) For each $k\in\nset4$ this is read off the table of \cref{def:cinst}, with
$\vLamp(\cn L,x)=(1,0,x)$ and $\vLamp(\cn R,x)=(0,1,x)$.
\end{proof}

\subsection{The corner homomorphism}

\begin{lemma}\label{lem:corner}
Let $C_0$ and $D_0$ be finite sets, $A$ a commutative ring, $K$ a ring and $\phi\colon A\to K$ a ring
homomorphism, applied entrywise to matrices. Let $c\colon C_0\to D_0$ and $\gamma\colon C_0\to K^\times$ be
maps, and let $\mathcal E\in K^{D_0\times C_0}$ and $\mathcal E'\in K^{C_0\times D_0}$ be the matrices
\[
\mathcal E_{x,S}=\gamma_S\,\ind{x=c(S)},\qquad \mathcal E'_{S,y}=\gamma_S^{-1}\,\ind{y=c(S)}.
\]
For $g\in A^{C_0\times C_0}$ let $\emb_{c,\gamma}(g)=1+\mathcal E\,\phi(g-1)\,\mathcal E'\in K^{D_0\times D_0}$. Then:
\begin{enumerate}[label=(\alph*)]
\item if $c$ is injective, then $\mathcal E'\mathcal E=1$;
\item $\emb_{c,\gamma}(1)=1$, and if $c$ is injective, then
$\emb_{c,\gamma}(gh)=\emb_{c,\gamma}(g)\emb_{c,\gamma}(h)$ for all $g,h\in A^{C_0\times C_0}$; hence, for
injective $c$, $\emb_{c,\gamma}$ restricts to a group homomorphism $\GL_{C_0}(A)\to\GL_{D_0}(K)$, also written
$\emb_{c,\gamma}$;
\item for $S,S'\in C_0$ and $b\in K$,
$\mathcal E\,E_{SS'}(b)\,\mathcal E'=E_{c(S)c(S')}(\gamma_S\,b\,\gamma_{S'}^{-1})$; for $a\in A$,
$\emb_{c,\gamma}(1+E_{SS'}(a))=1+E_{c(S)c(S')}(\gamma_S\,\phi(a)\,\gamma_{S'}^{-1})$; and if $c$ is
injective and $S\ne S'$, then
$\emb_{c,\gamma}(x_{SS'}(a))=x_{c(S)c(S')}(\gamma_S\,\phi(a)\,\gamma_{S'}^{-1})$ in $\GL_{D_0}(K)$;
\item let $g\in A^{C_0\times C_0}$ and $x\in D_0$; if $g_{S,z}=\ind{S=z}$ for every $S\in C_0$ with
$c(S)=x$ and every $z\in C_0$, then $\emb_{c,\gamma}(g)_{x,y}=\ind{x=y}$ for every $y\in D_0$; dually,
for $y\in D_0$, if $g_{z,S}=\ind{z=S}$ for every $S\in C_0$ with $c(S)=y$ and every $z\in C_0$, then
$\emb_{c,\gamma}(g)_{x,y}=\ind{x=y}$ for every $x\in D_0$;
\item let $M\in K^{D_0\times D_0}$, $s,t\in D_0$ and $a\in K$; if $M_{t,y}=\ind{t=y}$ for every $y\in D_0$
and $M_{x,s}=\ind{x=s}$ for every $x\in D_0$, then $M(1+E_{st}(a))=(1+E_{st}(a))M$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The $(S,S')$ entry of $\mathcal E'\mathcal E$ is $\sum_{x\in D_0}\mathcal E'_{S,x}\mathcal E_{x,S'}$; only $x=c(S)$ contributes, and the
entry is $\gamma_S^{-1}\gamma_{S'}\ind{c(S)=c(S')}$. For $S=S'$ this is $1$; for $S\ne S'$ we have
$c(S)\ne c(S')$ by injectivity, and the entry is $0$.

(b) $\emb_{c,\gamma}(1)=1+\mathcal E\,\phi(0)\,\mathcal E'=1$. Let $c$ be injective and put $B_1=\phi(g-1)$,
$B_2=\phi(h-1)$. Since $gh-1=(g-1)+(h-1)+(g-1)(h-1)$ and entrywise application of $\phi$ is a ring
homomorphism of matrix rings, $\phi(gh-1)=B_1+B_2+B_1B_2$. By (a),
$\mathcal E B_1\mathcal E'\,\mathcal E B_2\mathcal E'=\mathcal E B_1(\mathcal E'\mathcal E)B_2\mathcal E'=\mathcal E\,B_1B_2\,\mathcal E'$, hence
\begin{align*}
(1+\mathcal E B_1\mathcal E')(1+\mathcal E B_2\mathcal E')
&=1+\mathcal E B_1\mathcal E'+\mathcal E B_2\mathcal E'+\mathcal E B_1B_2\mathcal E'\\
&=1+\mathcal E(B_1+B_2+B_1B_2)\mathcal E'=\emb_{c,\gamma}(gh).
\end{align*}
So $\emb_{c,\gamma}$ is a monoid homomorphism of the multiplicative monoids, and it maps units to
units.

(c) The $(x,y)$ entry of $\mathcal E\,E_{SS'}(b)\,\mathcal E'$ is $\mathcal E_{x,S}\,b\,\mathcal E'_{S',y}=
\ind{x=c(S)}\ind{y=c(S')}\,\gamma_S\,b\,\gamma_{S'}^{-1}$, which is the $(x,y)$ entry of
$E_{c(S)c(S')}(\gamma_Sb\gamma_{S'}^{-1})$. Since $(1+E_{SS'}(a))-1=E_{SS'}(a)$ and
$\phi(E_{SS'}(a))=E_{SS'}(\phi(a))$, the second claim follows. For $S\ne S'$ the matrix of
$x_{SS'}(a)$ is $1+E_{SS'}(a)$, and for injective $c$ also $c(S)\ne c(S')$, so for every $u\in K$ the matrix
of $x_{c(S)c(S')}(u)$ is $1+E_{c(S)c(S')}(u)$; this gives the third claim.

(d) Under the first hypothesis, the row $x$ of $\mathcal E\,\phi(g-1)$ is zero: its entry at $z\in C_0$ is
$\sum_{S}\mathcal E_{x,S}\,\phi(g_{S,z}-\ind{S=z})$, and every term vanishes, either because $x\ne c(S)$ or
because $g_{S,z}=\ind{S=z}$. Hence the row $x$ of $\emb_{c,\gamma}(g)$ equals the row $x$ of the
identity. The dual claim follows in the same way from the column $y$ of $\phi(g-1)\,\mathcal E'$, whose entry
at $S\in C_0$ is $\sum_{T}\phi(g_{S,T}-\ind{S=T})\mathcal E'_{T,y}$ and vanishes term by term.

(e) The $(x,y)$ entry of $M\,E_{st}(a)$ is $M_{x,s}\,a\,\ind{t=y}=\ind{x=s}\ind{t=y}\,a$, so
$M\,E_{st}(a)=E_{st}(a)$. The $(x,y)$ entry of $E_{st}(a)\,M$ is $\ind{x=s}\,a\,M_{t,y}=
\ind{x=s}\ind{t=y}\,a$, so $E_{st}(a)\,M=E_{st}(a)$. Hence
$M(1+E_{st}(a))=M+E_{st}(a)=(1+E_{st}(a))M$.
\end{proof}

\subsection{The assignment}

\begin{definition}\label{def:assign}
Let $p\in\N$, $P$ a finite presentation, $w$ a word over $n_P$ letters, $Q$ a group,
$\chi\colon\Grp(P)\to Q$ a homomorphism, and let $K=(\Zm p)[Q]$ and $T_b$ be as in
\cref{lem:group-ring}. For a lamp $x=(i,j,b)$ we write $T_x=T_b$; for a letter $l$, $T_l$ is
$T_b$ for the word $b$ of length one formed by $l$. Matrices are indexed by the set $\Coord$ of
\cref{lem:coords}, and we use its notation.
\begin{enumerate}[label=(\roman*)]
\item The \emph{control coefficients} $\ctlCoef(s,l,k)\in K^\times$ are
\[
\begin{array}{c|cccc}
k&0&1&2&3\\\hline
\ctlCoef(\cn L,l,k)&-1&1&T_l&-T_l^{-1}\\
\ctlCoef(\cn R,l,k)&1&-1&-T_l&T_l^{-1}
\end{array}
\]
\item In $\GL_\Coord(K)$ let, for a lamp $x=(i,j,b)$, a side $s$, $c=(l,k,i')\in\CtlIdx$,
$i''\in\nset p$ and $\beta\in\{\cn{true},\cn{false}\}$,
\begin{gather*}
\Lambda(x)=x_{\cn r_i\cn c_j}(T_x),\qquad
\Xi(s,c)=x_{\kappa(i')\,\kappa(i'+1)}(a)\ \text{ with }\kappa=\kappa_{s,l,k},\
a=\begin{cases}\ctlCoef(s,l,k)&\text{if }i'=0,\\1&\text{otherwise,}\end{cases}\\
\Delta(i'')=\begin{cases}x_{\cn s\cn r_0}(1)&\text{if }i''=0,\\
x_{\upsilon(i''-1)\,\upsilon(i'')}(1)&\text{otherwise,}\end{cases}\qquad
\Omega(\beta)=x_{\cn s\cn t}(T_{\outPref(\beta)}),\qquad
j_\chi=x_{\cn s\cn t}(T_w-1).
\end{gather*}
\item For an instance $\iota$ and $j\in\N$ let $\gamma_\iota(j)\in K^\times$ be as follows, where
$\mathrm{inc}=\incoming\iota'$ for $\iota=\cn{ctl}(\iota')$:
\begin{align*}
\gamma_{\cn{ctl}(\cn{left}(l,k))}(j)&=\begin{cases}1&\text{if }j=0,\\
\ctlCoef(\cn L,l,k)^{-1}&\text{if }0<j<p,\\
T_{\mathrm{inc}}^{-1}\,\ctlCoef(\cn L,l,k)^{-1}&\text{if }j\ne0,\ j\ge p,\end{cases}\\
\gamma_{\cn{ctl}(\cn{right}(d,k))}(j)&=\begin{cases}1&\text{if }j=0,\\
T_{\mathrm{inc}}^{-1}&\text{if }j=1,\\
\ctlCoef(\cn R,\lastl d,k)^{-1}\,T_{\mathrm{inc}}^{-1}&\text{if }j\ge2,\end{cases}\\
\gamma_{\cn{out}(\beta)}(j)&=\begin{cases}1&\text{if }j\le1,\\
T_{\outPref(\beta)}^{-1}&\text{if }j\ge2,\end{cases}
\end{align*}
and for $S\in\Co_p$ let $g_\iota(S)=\gamma_\iota(|S|)$ if $S=\ok{|S|}$ and $g_\iota(S)=1$ otherwise.
\item If $p$ is prime and $p\ge3$, then $\cmap_\iota$ is injective (\cref{lem:coords}(d)), and
$\emb_\iota\colon\GL_{\Co_p}(\Zm p)\to\GL_\Coord(K)$ is the homomorphism
$\emb_{\cmap_\iota,g_\iota}$ of \cref{lem:corner} for $A=\Zm p$, $\phi(u)=u\cdot1_K$, $C_0=\Co_p$,
$D_0=\Coord$. The \emph{assignment} $\assign\colon\GVar\to\GL_\Coord(K)$ is
\begin{gather*}
\assign(\cn{lamp}(x))=\Lambda(x),\quad \assign(\cn{lc}(x,y))=\Lambda(x)\Lambda(y),\quad
\assign(\cn{ctl}(s,c))=\Xi(s,c),\\
\assign(\cn{fx}(\iota,i))=\Xi(\side\iota,(\letter\iota,\idx\iota,i))\,\Lambda(\fixed\iota),\quad
\assign(\cn{lr}(c,c'))=\Xi(\cn L,c)\,\Xi(\cn R,c'),\\
\assign(\cn{end}(i))=\Delta(i),\quad \assign(\cn{out}(\beta))=\Omega(\beta),\quad
\assign(\cn{priv}(\iota,v))=\emb_\iota(\canon(v)),
\end{gather*}
with $\canon$ the canonical template solution of \cref{prop:canon}.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:assign-basic}
Let $p\in\N$, $P$, $w$, $Q$, $\chi$ and the notation be as in \cref{def:assign}. For every instance
$\iota$ and $j\le p$ one has $g_\iota(\ok j)=\gamma_\iota(j)$. If $p$ is prime and $p\ge3$, then for
every instance $\iota$, all $a,b\le p$ with $a\ne b$ and $u\in\Zm p$,
\[
\emb_\iota(x_{\ok a\ok b}(u))=x_{\kpath_\iota(a)\,\kpath_\iota(b)}
\bigl(\gamma_\iota(a)\,u\,\gamma_\iota(b)^{-1}\bigr),
\]
and for every $g\in\GL_{\Co_p}(\Zm p)$ the matrix of $\emb_\iota(g)$ is $\emb_{\cmap_\iota,g_\iota}$ of the
matrix of $g$.
\end{lemma}

\begin{proof}
The identity $g_\iota(\ok j)=\gamma_\iota(j)$ holds because $|\ok j|=j$ for $j\le p$
(\cref{lem:cube-card}). The displayed identity follows from \cref{lem:corner}(c), since
$\ok a\ne\ok b$ (\cref{lem:path-model}), $\cmap_\iota(\ok a)=\kpath_\iota(a)$ and
$\cmap_\iota(\ok b)=\kpath_\iota(b)$ (\cref{lem:coords}(d)), and $g_\iota(\ok a)=\gamma_\iota(a)$,
$g_\iota(\ok b)=\gamma_\iota(b)$. The last statement is the definition of $\emb_{c,\gamma}$ on
$\GL_{C_0}(A)$.
\end{proof}

\begin{lemma}\label{lem:letters-outputs}
Let $p\in\N$, $P$, $w$, $Q$, $\chi$ and the notation be as in \cref{def:assign}.
\begin{enumerate}[label=(\alph*)]
\item For $i,j\in\{0,1\}$ and $v\in K$, $x_{\cn r_i\cn c_j}(v)^{-1}=x_{\cn r_i\cn c_j}(-v)$. For a
lamp $x=(i,j,b)$ and $s\in\{1,-1\}$, $\Lambda(x)^s=x_{\cn r_i\cn c_j}(s\,T_x)$.
\item For $l\in\Letter_P$, $d\in\NPref_P(w)$ and $k\in\nset4$, with $\iota=\cn{left}(l,k)$ and
$\iota'=\cn{right}(d,k)$,
\[
\ctlCoef(\cn L,l,k)\,T_{\incoming\iota}=\sgn\iota\cdot T_{\fixed\iota},\qquad
T_{\incoming\iota'}\,\ctlCoef(\cn R,\lastl d,k)=\sgn\iota'\cdot T_{\fixed\iota'}.
\]
\end{enumerate}
If moreover $p$ is prime and $p\ge3$, then for every instance $\iota$:
\begin{enumerate}[label=(\alph*),resume]
\item for every $j\in\nset p$,
$\assign(\letters\iota(j))=x_{\kpath_\iota(j)\,\kpath_\iota(j+1)}
\bigl(\gamma_\iota(j)\,\gamma_\iota(j+1)^{-1}\bigr)$;
\item $\assign(\glue\iota(v))=\emb_\iota(\canon(v))$ for every $v\in\TV_p$;
\item $\emb_\iota(\canon(\cn z))=x_{\kpath_\iota(0)\,\kpath_\iota(p)}
\bigl(\gamma_\iota(0)\,\gamma_\iota(p)^{-1}\bigr)$;
\item if $\iota=\cn{ctl}(\iota')$ with $\iota'\in\CInst$, then
$\assign(\cn{priv}(\iota,\cn z))=\assign(\cn{lamp}(\fixed\iota'))^{\sgn\iota'}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\cn r_i\ne\cn c_j$, the first claim is \cref{lem:elementary}(a). For $s=1$ the second claim
is the definition of $\Lambda(x)$, and for $s=-1$ it is the first claim with $v=T_x$.

(b) Write $T=T_l$ and recall $T_{\lst{}}=1$ (\cref{lem:group-ring}). For $\iota=\cn{left}(l,k)$ we
have $\src\iota=\lst{}$ and $\tgt\iota=l$, and the table of \cref{def:cinst} gives, for
$k=0,1,2,3$ in turn, $T_{\incoming\iota}=1,1,1,T$, $T_{\fixed\iota}=1,1,T,1$ and
$\sgn\iota=\sign\iota=-1,1,1,-1$. The left-hand side is $-1\cdot1$, $1\cdot1$, $T\cdot1$,
$-T^{-1}T$, and the right-hand side is $-1$, $1$, $T$, $-1$.
For $\iota'=\cn{right}(d,k)$ write $l=\lastl d$, $a=\dropl d$, $T=T_l$; since $d=a\,l$,
\cref{lem:group-ring}(a) gives $T_d=T_aT$. The table gives, for $k=0,1,2,3$,
$T_{\incoming\iota'}=T_a,T_a,T_a,T_d$, $T_{\fixed\iota'}=T_a,T_a,T_d,T_a$ and
$\sgn\iota'=-\sign\iota'=1,-1,-1,1$. The left-hand side is $T_a\cdot1$, $T_a\cdot(-1)$,
$T_a\cdot(-T)=-T_d$ and $T_dT^{-1}=T_a$, which is the right-hand side.

(c) We use the evaluations of \cref{lem:coords} and the definition of $\gamma_\iota$.
Let $\iota=\cn{ctl}(\iota')$ with $\iota'=\cn{left}(l,k)$. If $j<p-1$, then
$\letters\iota(j)=\cn{ctl}(\cn L,(l,k,j))$, $\kpath_\iota(j)=\kappa_{\cn L,l,k}(j)$ and
$\kpath_\iota(j+1)=\kappa_{\cn L,l,k}(j+1)$, and $\assign(\letters\iota(j))=
x_{\kpath_\iota(j)\kpath_\iota(j+1)}(a)$ with $a=\ctlCoef(\cn L,l,k)$ if $j=0$ and $a=1$ otherwise;
for $j=0$, $\gamma_\iota(0)\gamma_\iota(1)^{-1}=1\cdot\ctlCoef(\cn L,l,k)$, and for $j>0$,
$\gamma_\iota(j)\gamma_\iota(j+1)^{-1}=\ctlCoef(\cn L,l,k)^{-1}\ctlCoef(\cn L,l,k)=1$. If $j=p-1$,
then $\letters\iota(j)=\cn{lamp}(\incoming\iota')$, whose first two components are
$(\mathrm{ei}(k),0)$, so $\assign(\letters\iota(j))=x_{\cn r_{\mathrm{ei}(k)}\cn c_0}(T_{\mathrm{inc}})$;
here $\kpath_\iota(p-1)=\kappa_{\cn L,l,k}(p-1)=\cn r_{\mathrm{ei}(k)}$, $\kpath_\iota(p)=\cn c_0$ and
$\gamma_\iota(p-1)\gamma_\iota(p)^{-1}=\ctlCoef(\cn L,l,k)^{-1}\,\ctlCoef(\cn L,l,k)\,T_{\mathrm{inc}}
=T_{\mathrm{inc}}$.
Let $\iota=\cn{ctl}(\iota')$ with $\iota'=\cn{right}(d,k)$, and $\kappa=\kappa_{\cn R,\lastl d,k}$. If
$j=0$, then $\letters\iota(0)=\cn{lamp}(\incoming\iota')$ with first two components $(0,\mathrm{ei}(k))$,
$\kpath_\iota(0)=\cn r_0$, $\kpath_\iota(1)=\kappa(0)=\cn c_{\mathrm{ei}(k)}$ and
$\gamma_\iota(0)\gamma_\iota(1)^{-1}=T_{\mathrm{inc}}$. If $j\ge1$, then
$\letters\iota(j)=\cn{ctl}(\cn R,(\lastl d,k,j-1))$, $\kpath_\iota(j)=\kappa(j-1)$,
$\kpath_\iota(j+1)=\kappa(j)$, and the coefficient of $\assign(\letters\iota(j))$ is
$\ctlCoef(\cn R,\lastl d,k)$ if $j=1$ and $1$ otherwise; for $j=1$,
$\gamma_\iota(1)\gamma_\iota(2)^{-1}=T_{\mathrm{inc}}^{-1}\,T_{\mathrm{inc}}\,
\ctlCoef(\cn R,\lastl d,k)=\ctlCoef(\cn R,\lastl d,k)$, and for $j\ge2$ the two scalars agree.
Let $\iota=\cn{out}(\beta)$. If $j=0$, then $\letters\iota(0)=\cn{end}(0)$,
$\assign(\cn{end}(0))=x_{\cn s\cn r_0}(1)$, $\kpath_\iota(0)=\cn s$, $\kpath_\iota(1)=\cn r_0$ and
$\gamma_\iota(0)=\gamma_\iota(1)=1$. If $j=1$, then $\letters\iota(1)=\cn{lamp}(0,0,\outPref(\beta))$,
$\assign(\letters\iota(1))=x_{\cn r_0\cn c_0}(T_{\outPref(\beta)})$, $\kpath_\iota(1)=\cn r_0$,
$\kpath_\iota(2)=\upsilon(0)=\cn c_0$ and $\gamma_\iota(1)\gamma_\iota(2)^{-1}=T_{\outPref(\beta)}$. If
$j\ge2$, then $\letters\iota(j)=\cn{end}(j-1)$ with $j-1\ne0$, so
$\assign(\letters\iota(j))=x_{\upsilon(j-2)\,\upsilon(j-1)}(1)$, while $\kpath_\iota(j)=\upsilon(j-2)$,
$\kpath_\iota(j+1)=\upsilon(j-1)$ and $\gamma_\iota(j)=\gamma_\iota(j+1)=T_{\outPref(\beta)}^{-1}$.

(d) By \cref{lem:glue}(c), either $v=\cn{arr}(\pathArr_j)$ and $\glue\iota(v)=\letters\iota(j)$ for some
$j\in\nset p$, or $\glue\iota(v)=\cn{priv}(\iota,v)$. In the second case the claim is the definition
of $\assign$. In the first case $\canon(v)=x_{\ok j\ok{j+1}}(1)$ (\cref{prop:canon}), and the identity
of \cref{lem:assign-basic} with $a=j$, $b=j+1$, $u=1$ gives
$\emb_\iota(\canon(v))=x_{\kpath_\iota(j)\kpath_\iota(j+1)}(\gamma_\iota(j)\gamma_\iota(j+1)^{-1})$,
which is $\assign(\letters\iota(j))$ by (c).

(e) By \cref{prop:canon}, $\canon(\cn z)=x_{\emptyset,\nset p}(1)$, and $\ok0=\emptyset$,
$\ok p=\nset p$ (\cref{lem:path-model}). The identity of \cref{lem:assign-basic} with $a=0$, $b=p$, $u=1$
gives the claim.

(f) By (e) and (a), using $\sgn\iota'\in\{1,-1\}$ (\cref{lem:rows-normal}(c)), both sides are elementary
matrices, and we compare indices and coefficients. For $\iota'=\cn{left}(l,k)$:
$\kpath_\iota(0)=\kappa_{\cn L,l,k}(0)=\cn r_{\mathrm{si}(k)}$, $\kpath_\iota(p)=\cn c_0$,
$\gamma_\iota(0)=1$ and $\gamma_\iota(p)^{-1}=\ctlCoef(\cn L,l,k)\,T_{\incoming\iota'}$, which is
$\sgn\iota'\cdot T_{\fixed\iota'}$ by (b); and $\fixed\iota'$ has first two components
$(\mathrm{si}(k),0)$, so
$\assign(\cn{lamp}(\fixed\iota'))^{\sgn\iota'}=x_{\cn r_{\mathrm{si}(k)}\cn c_0}
(\sgn\iota'\cdot T_{\fixed\iota'})$. For $\iota'=\cn{right}(d,k)$: $\kpath_\iota(0)=\cn r_0$,
$\kpath_\iota(p)=\kappa_{\cn R,\lastl d,k}(p-1)=\cn c_{\mathrm{si}(k)}$, $\gamma_\iota(0)=1$ and,
as $p\ne0,1$, $\gamma_\iota(p)^{-1}=T_{\incoming\iota'}\,\ctlCoef(\cn R,\lastl d,k)$, which is
$\sgn\iota'\cdot T_{\fixed\iota'}$ by (b); and $\fixed\iota'$ has first two components
$(0,\mathrm{si}(k))$.
\end{proof}

\begin{lemma}\label{lem:orders}
Let $p\in\N$, $P$, $w$, $Q$, $\chi$ and the notation be as in \cref{def:assign}. Then:
\begin{enumerate}[label=(\alph*)]
\item $\Lambda(x)^p=\Xi(s,c)^p=\Delta(i)^p=\Omega(\beta)^p=j_\chi^p=1$ for all lamps $x$, sides
$s$, $c\in\CtlIdx$, $i\in\nset p$ and $\beta$; and in every group, if $a\cm b$ and
$a^p=b^p=1$, then $(ab)^p=1$;
\item $\Lambda(x)\cm\Lambda(y)$ for all lamps $x,y$;
\item $\Xi(\side\iota,(\letter\iota,\idx\iota,i))\cm\Lambda(\fixed\iota)$ for every $\iota\in\CInst$
and $i\in\nset{p-1}$;
\item $\Xi(\cn L,c)\cm\Xi(\cn R,c')$ for all $c,c'\in\CtlIdx$, and
$\Omega(\beta)\cm\Omega(\beta')$ for all $\beta,\beta'$;
\item each of $\Lambda(x)$, $\Xi(s,c)$, $\Omega(\beta)$ and $\Delta(i)$ commutes with $j_\chi$.
\end{enumerate}
If moreover $p$ is prime and $p\ge3$, then:
\begin{enumerate}[label=(\alph*),resume]
\item $\emb_\iota(g)\cm j_\chi$ for every instance $\iota$ and every $g\in\GL_{\Co_p}(\Zm p)$ whose row
$\nset p$ and column $\emptyset$ are those of the identity matrix;
\item $\assign(v)^p=1$ and $\assign(v)\cm j_\chi$ for every $v\in\GVar$.
\end{enumerate}
\end{lemma}

\begin{proof}
All five elements in (a) are of the form $x_{ij}(u)$, so their $p$-th powers are $1$ by
\cref{lem:group-ring}(c). If $a\cm b$, then $(ab)^p=a^pb^p=1$.

For (b) to (e) we use the criterion of \cref{lem:elementary}(b): $x_{ij}(u)\cm x_{kl}(v)$ whenever
$j\ne k$ and $l\ne i$ (if $i=j$ or $k=l$ a factor is $1$). (b) $\Lambda(x)=x_{\cn r_i\cn c_j}(\cdot)$
and $\Lambda(y)=x_{\cn r_{i'}\cn c_{j'}}(\cdot)$, and $\cn c_j\ne\cn r_{i'}$, $\cn c_{j'}\ne\cn r_i$.

(c) Let $\iota=\cn{left}(l,k)$, $\kappa=\kappa_{\cn L,l,k}$. Then
$\Xi(\cn L,(l,k,i))=x_{\kappa(i)\kappa(i+1)}(\cdot)$ and, by \cref{lem:coords}(g),
$\Lambda(\fixed\iota)=x_{\cn r_{\mathrm{si}(k)}\cn c_0}(\cdot)$; by \cref{lem:coords}(e),
$\kappa(i+1)\ne\mathrm{st}(\cn L,k)=\cn r_{\mathrm{si}(k)}$ and $\cn c_0\ne\kappa(i)$. Let
$\iota=\cn{right}(d,k)$, $\kappa=\kappa_{\cn R,\lastl d,k}$. Then
$\Lambda(\fixed\iota)=x_{\cn r_0\cn c_{\mathrm{si}(k)}}(\cdot)$, $\kappa(i+1)\ne\cn r_0$, and, as
$i\le p-2$, $\cn c_{\mathrm{si}(k)}=\mathrm{en}(\cn R,k)\ne\kappa(i)$ (\cref{lem:coords}(e)).

(d) For $c=(l,k,i)$ and $c'=(l',k',i')$, the indices of $\Xi(\cn L,c)$ are values of
$\kappa_{\cn L,l,k}$ and those of $\Xi(\cn R,c')$ are values of $\kappa_{\cn R,l',k'}$; these are
always different (\cref{lem:coords}(e)). The elements $\Omega(\beta)$, $\Omega(\beta')$ are
$x_{\cn s\cn t}(\cdot)$, and $\cn t\ne\cn s$.

(e) $j_\chi=x_{\cn s\cn t}(\cdot)$. For $\Lambda(x)=x_{\cn r_i\cn c_j}(\cdot)$: $\cn c_j\ne\cn s$ and
$\cn t\ne\cn r_i$. For $\Xi(s,c)=x_{\kappa(i)\kappa(i+1)}(\cdot)$: $\kappa(i+1)\ne\cn s$ and
$\cn t\ne\kappa(i)$ (\cref{lem:coords}(c)). For $\Omega(\beta)$: $\cn t\ne\cn s$. For
$\Delta(0)=x_{\cn s\cn r_0}(1)$: $\cn r_0\ne\cn s$ and $\cn t\ne\cn s$. For $i\ne0$,
$\Delta(i)=x_{\upsilon(i-1)\upsilon(i)}(1)$: if $\upsilon(i-1)=\cn t$, then $\upsilon(i)=\cn t$ by
\cref{lem:coords}(f), so $\Delta(i)=x_{\cn t\cn t}(1)=1$; otherwise $\upsilon(i)\ne\cn s$
(\cref{lem:coords}(c)) and $\cn t\ne\upsilon(i-1)$.

(f) Let $M$ be the matrix of $\emb_\iota(g)$, which is $\emb_{\cmap_\iota,g_\iota}$ of the matrix of
$g$ (\cref{lem:assign-basic}). We check the hypotheses of \cref{lem:corner}(d) for the row $\cn t$. Let
$\cmap_\iota(S)=\cn t$. As $\cn t$ is not of the form $\cn{pv}(\cdot)$, \cref{lem:coords}(d) gives
$S=\ok{|S|}$ and $\kpath_\iota(|S|)=\cn t$. By \cref{lem:coords}(c), $\iota$ is not of the form
$\cn{ctl}(\iota')$, so $\iota=\cn{out}(\beta)$, and by \cref{lem:coords}(b),
$|S|=\mathrm{lv}_\iota(\kpath_\iota(|S|))=\mathrm{lv}_\iota(\cn t)=p$, as $|S|\le p$
(\cref{lem:cube-card}). So $S=\ok p=\nset p$ (\cref{lem:path-model}), whose row in $g$ is that of the
identity by hypothesis. Hence the row $\cn t$ of $M$ is that of the identity. In the same way, if
$\cmap_\iota(S)=\cn s$, then $\iota=\cn{out}(\beta)$ and $|S|=\mathrm{lv}_\iota(\cn s)=0$, so
$S=\ok0=\emptyset$, and the dual part of \cref{lem:corner}(d) shows that the column $\cn s$ of $M$ is
that of the identity. Since $\cn s\ne\cn t$, the matrix of $j_\chi$ is $1+E_{\cn s\cn t}(T_w-1)$, and
\cref{lem:corner}(e) gives $M(1+E_{\cn s\cn t}(T_w-1))=(1+E_{\cn s\cn t}(T_w-1))M$.

(g) For the variables $\cn{lamp}$, $\cn{ctl}$, $\cn{end}$, $\cn{out}$ this is (a) and (e). For
$\cn{lc}(x,y)$, $\cn{fx}(\iota,i)$ and $\cn{lr}(c,c')$ the value is a product of two commuting
elements (by (b), (c), (d)) whose $p$-th powers are $1$ and which commute with $j_\chi$; so the
$p$-th power of the product is $1$ by (a), and the product commutes with $j_\chi$. For
$\cn{priv}(\iota,v)$, $\assign(\cn{priv}(\iota,v))^p=\emb_\iota(\canon(v)^p)=\emb_\iota(1)=1$, since
$\canon(v)^p=1$ (\cref{prop:canon}(f)); and the row $\nset p$ and the column $\emptyset$ of
$\canon(v)$ are those of the identity (\cref{prop:canon}(g)), so (f) applies.
\end{proof}

\subsection{The solution and its consequences}

\begin{theorem}\label{thm:completeness}
Let $p$ be a prime with $p\ge3$, let $P$ be a finite presentation, $w$ a word over $n_P$ letters,
$Q$ a group and $\chi\colon\Grp(P)\to Q$ a homomorphism. With the notation of \cref{def:assign},
$(\assign,j_\chi)$ is a solution of $\Red pPw$ in $\GL_\Coord((\Zm p)[Q])$.
\end{theorem}

\begin{proof}
We first reduce the claim to the rows of \cref{def:grow}. Let $G$ be a group, $X\colon\GVar\to G$
and $j\in G$ with $X(v)^p=1$, $j^p=1$ and $X(v)\cm j$ for every $v$, and suppose that for every
$\varrho\in\GRow$ the values $X(u)$ of the variables $u$ of the list $\ell_\varrho$ of $\varrho$
pairwise commute and $\prod_{(u,a)\in\ell_\varrho}X(u)^{\val a}=j^{\val c(\varrho)}$, where
$c(\varrho)$ is the right-hand side of $\varrho$. Since $\row(\varrho)=\ell_\varrho$ and
$\rhs(\varrho)=c(\varrho)$ in $\Red pPw$ (\cref{lem:rows-normal}(e),(f)), $(X,j)$ is a solution of
$\Red pPw$ (\cref{def:solution}). For $X=\assign$ and $j=j_\chi$ the conditions on powers and on commuting with $j$ hold by
\cref{lem:orders}(a), (g). It remains to check the rows; all right-hand sides are $0$ except that of
$\cn{readout}$, so the required product is $j_\chi^0=1$ except for $\cn{readout}$.

We use three observations on a map $\vartheta$ from a set into a group. First, if $\vartheta(x)\cm \vartheta(y)$,
$\vartheta(x)^p=\vartheta(y)^p=1$ and $\vartheta(z)=\vartheta(x)\vartheta(y)$, then $\vartheta(x),\vartheta(y),\vartheta(z)$ pairwise commute and
$\vartheta(x)^{\val1}\vartheta(y)^{\val1}\vartheta(z)^{\val(-1)}=1$, since $\val1=1$, $\val(-1)=p-1$ and $\vartheta(z)^p=1$
(\cref{lem:orders}(a)), so $\vartheta(z)^{p-1}=\vartheta(z)^{-1}$; here $\vartheta(z)=\vartheta(x)\vartheta(y)$ commutes with $\vartheta(x)$ and with $\vartheta(y)$. Second, if $\vartheta(x)=\vartheta(y)$ and $\vartheta(y)^p=1$, then
$\vartheta(x)\cm \vartheta(y)$ and $\vartheta(x)^{\val1}\vartheta(y)^{\val(-1)}=\vartheta(y)^p=1$. Third, if $s\in\{1,-1\}$, $\vartheta(x)=\vartheta(y)^s$
and $\vartheta(y)^p=1$, then $\vartheta(x)$ and $\vartheta(y)$ commute, being powers of $\vartheta(y)$, and
$\vartheta(x)^{\val1}\vartheta(y)^{\val(-s)}=1$: for $s=1$ the product is $\vartheta(y)\,\vartheta(y)^{p-1}=1$, and for $s=-1$ it is
$\vartheta(y)^{-1}\vartheta(y)=1$.

The rows $\cn{lc}(x,y)$, $\cn{fx}(\iota,i)$ and $\cn{lr}(c,c')$ have lists
$\lst{(u_1,1),(u_2,1),(u_3,-1)}$ where $\assign(u_3)=\assign(u_1)\assign(u_2)$ by \cref{def:assign},
and $\assign(u_1)\cm\assign(u_2)$ by \cref{lem:orders}(b), (c), (d). The first observation applies.

For the row $\cn{rel}(r)$: since $r\in\relWords_P$, $T_r=1=T_{\lst{}}$ (\cref{lem:group-ring}(b)), so
$\assign(\cn{lamp}(0,0,r))=x_{\cn r_0\cn c_0}(1)=\assign(\cn{lamp}(0,0,\lst{}))$, and the second
observation applies.

The row $\cn{tpl}(\iota,\rho)$ has the list $\lst{(\glue\iota(v),a):(v,a)\in\row(\rho)}$, and
$\assign(\glue\iota(v))=\emb_\iota(\canon(v))$ by \cref{lem:letters-outputs}(d). By
\cref{prop:canon}(f), the elements $\canon(v)$ for $(v,a)\in\row(\rho)$ pairwise commute and
$\prod_{(v,a)\in\row(\rho)}\canon(v)^{\val a}=1$. Applying the homomorphism $\emb_\iota$, the values
pairwise commute and
\[
\prod_{(v,a)\in\row(\rho)}\assign(\glue\iota(v))^{\val a}
=\emb_\iota\Bigl(\prod_{(v,a)\in\row(\rho)}\canon(v)^{\val a}\Bigr)=\emb_\iota(1)=1.
\]

The row $\cn{output}(\cn{ctl}(\iota))$ has the list
$\lst{(\cn{priv}(\cn{ctl}(\iota),\cn z),1),(\cn{lamp}(\fixed\iota),-\sgn\iota)}$. By
\cref{lem:letters-outputs}(f), $\assign(\cn{priv}(\cn{ctl}(\iota),\cn z))=
\assign(\cn{lamp}(\fixed\iota))^{\sgn\iota}$ with $\sgn\iota\in\{1,-1\}$, and the third observation
applies with $s=\sgn\iota$.

For the row $\cn{output}(\cn{out}(\beta))$, let $\iota=\cn{out}(\beta)$. By
\cref{lem:letters-outputs}(e), $\assign(\cn{priv}(\iota,\cn z))=
x_{\kpath_\iota(0)\kpath_\iota(p)}(\gamma_\iota(0)\gamma_\iota(p)^{-1})$. Here $\kpath_\iota(0)=\cn s$,
$\kpath_\iota(p)=\upsilon(p-2)=\cn t$ because $p-2\ne0$ and $p-2>p-3$ (\cref{lem:coords}(f)),
$\gamma_\iota(0)=1$ and $\gamma_\iota(p)^{-1}=T_{\outPref(\beta)}$ as $p>1$. So
$\assign(\cn{priv}(\iota,\cn z))=x_{\cn s\cn t}(T_{\outPref(\beta)})=\assign(\cn{out}(\beta))$, and
the second observation applies.

The row $\cn{readout}$ has the list $\lst{(\cn{out}(\cn{true}),1),(\cn{out}(\cn{false}),-1)}$ with
right-hand side $1$. The two values commute by \cref{lem:orders}(d). Since
$\outPref(\cn{true})=w$, $\outPref(\cn{false})=\lst{}$, $T_{\lst{}}=1$, $\val1=1$, $\val(-1)=p-1$ and
$\cn s\ne\cn t$, \cref{lem:elementary}(a) and \cref{lem:group-ring}(d) give
\[
\Omega(\cn{true})^{\val1}\,\Omega(\cn{false})^{\val(-1)}
=x_{\cn s\cn t}(T_w)\,x_{\cn s\cn t}\bigl((p-1)\cdot1\bigr)
=x_{\cn s\cn t}(T_w-1)=j_\chi=j_\chi^{\val1}.
\]
All rows are checked, and $(\assign,j_\chi)$ is a solution.
\end{proof}

\begin{corollary}\label{cor:completeness}
Let $p$ be a prime, $P$ a finite presentation and $w$ a word over $n_P$ letters.
\begin{enumerate}[label=(\alph*)]
\item If $Q$ is a group and $\chi\colon\Grp(P)\to Q$ a homomorphism with $\chi(\wrd w)\ne1$, then
$j_\chi\ne1$.
\item If $F$ is a finite group, then the group ring $(\Zm p)[F]$ is finite.
\item If $p\ge3$ and $\wrd w\ne1$, then $J\ne1$ in $\SG{\Red pPw}$.
\item If $p\ge3$ and $\wrd w$ survives in a finite quotient, then $J$ survives in a finite
quotient of $\SG{\Red pPw}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Since $\cn s\ne\cn t$, the $(\cn s,\cn t)$ entry of the matrix of $j_\chi=x_{\cn s\cn t}(T_w-1)$ is
$T_w-1$. If $j_\chi=1$, this entry is $0$, so $[\chi(\wrd w)]=T_w=1=[1]$ in $(\Zm p)[Q]$. As $p$ is prime,
$\Zm p$ is not the zero ring, and the map $g\mapsto[g]$ is injective; hence $\chi(\wrd w)=1$.

(b) An element of $(\Zm p)[F]$ is determined by its coefficient function $F\to\Zm p$, and there are
finitely many such functions.

(c) Apply \cref{thm:completeness} to $Q=\Grp(P)$ and the identity $\chi$. Then $(\assign,j_\chi)$ is a
solution of $\Red pPw$ in a group, and $j_\chi\ne1$ by (a). By \cref{lem:universal}(d), $J\ne1$.

(d) Let $\varphi\colon\Grp(P)\to F$ be a homomorphism to a finite group with $\varphi(\wrd w)\ne1$.
By (b), $(\Zm p)[F]$ is finite; since $\Coord$ is finite, there are finitely many matrices in
$((\Zm p)[F])^{\Coord\times\Coord}$, and $\GL_\Coord((\Zm p)[F])$ is finite, an element being
determined by its matrix. By \cref{thm:completeness} for $Q=F$ and $\chi=\varphi$, $(\assign,j_\varphi)$
is a solution of $\Red pPw$ in this finite group, and $j_\varphi\ne1$ by (a). By
\cref{lem:universal}(e), $J$ survives in a finite quotient.
\end{proof}

\begin{corollary}\label{cor:corner-injective}
Let $C_0$, $D_0$, $A$, $K$, $\phi$, $c$, $\gamma$, $\mathcal E$, $\mathcal E'$ and $\emb_{c,\gamma}$ be as in
\cref{lem:corner}, and let $c$ and $\phi$ be injective. Then:
\begin{enumerate}[label=(\alph*)]
\item $\mathcal E'\bigl(\emb_{c,\gamma}(g)-1\bigr)\mathcal E=\phi(g-1)$ for every $g\in A^{C_0\times C_0}$;
\item the map $\emb_{c,\gamma}\colon A^{C_0\times C_0}\to K^{D_0\times D_0}$ is injective;
\item the group homomorphism $\emb_{c,\gamma}\colon\GL_{C_0}(A)\to\GL_{D_0}(K)$ of \cref{lem:corner}(b) is
injective.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) By definition $\emb_{c,\gamma}(g)-1=\mathcal E\,\phi(g-1)\,\mathcal E'$, and $\mathcal E'\mathcal E=1$ by
\cref{lem:corner}(a). Hence
$\mathcal E'(\emb_{c,\gamma}(g)-1)\mathcal E=(\mathcal E'\mathcal E)\,\phi(g-1)\,(\mathcal E'\mathcal E)=\phi(g-1)$.

(b) If $\emb_{c,\gamma}(g)=\emb_{c,\gamma}(h)$, then (a) gives $\phi(g-1)=\phi(h-1)$. Entrywise
application of the injective map $\phi$ is injective, so $g-1=h-1$ and $g=h$.

(c) An element of $\GL_{C_0}(A)$ is determined by its matrix, so (c) follows from (b).
\end{proof}

\section{The size of the reduction}\label{sec:size}

This section bounds the number of variables and the number of rows of $\Red pPw$ in terms of
$\size_P(w)$ (\cref{prop:size}), which gives items (6) and (7) of \cref{thm:modp}, and the lengths of
the rows (\cref{lem:row-length}), which are used in \cref{prop:linof-size} to bound the size of
$\Lin mPw$. Neither statement needs $p$ to be prime. Throughout, $P$ is a finite presentation with
$n$ generators, $w$ a word over $n$ letters and $N=\size_P(w)$; we write $x=2^p$.

\begin{proposition}\label{prop:size}
Let $p\in\N$ with $p\ge3$, let $P$ be a finite presentation, $w$ a word over $n_P$ letters and
$N=\size_P(w)$. Then $|V_{\Red pPw}|\le2^{4p+6}N^2$ and $|R_{\Red pPw}|\le2^{4p+6}N^2$.
\end{proposition}

\begin{proof}
By \cref{def:reduce,def:normrow}, $V_{\Red pPw}=\GVar$ and $R_{\Red pPw}=\GRow$. We bound the sizes
of the index sets of \cref{sec:construction} and then inject $\GVar$ and $\GRow$ into disjoint unions
of them.

Step 1. The set $\Pref_P(w)$ is the set of entries of the list of all prefixes of
the words of the list $\relWords_P$ followed by $w$, so $|\Pref_P(w)|$ is at most the length of that
list. A word $u$ has $|u|+1$ prefixes. For the list $\cn{rels}_P$ the sum of $|u|+1$ is
$\sum_{u\in\cn{rels}_P}|u|+|\cn{rels}_P|$. The remaining words of $\relWords_P$ are, for each
$i\in\nset n$, two words of length $2$, contributing $3+3=6$ per $i$, hence $6n$ in total. The word
$w$ contributes $|w|+1$. Therefore
\[
|\Pref_P(w)|\le\sum_{u\in\cn{rels}_P}|u|+|\cn{rels}_P|+6n+|w|+1\le6N,
\]
since $N=1+n+|\cn{rels}_P|+\sum_{u\in\cn{rels}_P}|u|+|w|$. We also have $1\le N$ and $n\le N$.

Step 2. As $p\ge3$, $x=2^p\ge2^3=8$; also $p\le2^p=x$, and
$2^{4p+6}=64\cdot(2^p)^4=64x^4$. The set $\Co_p$ of subsets of $\nset p$ has $x$ elements, and there
are $2$ sides.

Step 3. A lamp is determined by its three components, so
$|\Lamp|\le2\cdot2\cdot|\Pref_P(w)|\le24N$, and $|\LampPair|\le|\Lamp|^2\le576N^2$. A control index is
a triple in $\Letter_P\times\nset4\times\nset{p-1}$, so
$|\CtlIdx|\le2n\cdot4(p-1)=8n(p-1)\le8Np$. The map $\cn{left}(l,k)\mapsto(l,k)$,
$\cn{right}(d,k)\mapsto(d,k)$ injects $\CInst$ into the disjoint union of
$\Letter_P\times\nset4$ and $\NPref_P(w)\times\nset4$, and $\NPref_P(w)\subseteq\Pref_P(w)$, so
$|\CInst|\le8n+4|\Pref_P(w)|\le8N+24N=32N$. The map $\cn{ctl}(\iota)\mapsto\iota$,
$\cn{out}(\beta)\mapsto\beta$ injects $\Inst$ into the disjoint union of $\CInst$ and
$\{\cn{true},\cn{false}\}$, so $|\Inst|\le|\CInst|+2\le34N$, using $N\ge1$. Arrows are pairs in
$\Co_p^2$, so $|\Arr_p|\le x^2$; elements of $\CmIdx_p$ are pairs of arrows, so $|\CmIdx_p|\le x^4$;
triangles are triples in $\Co_p^3$, so $|\Tri_p|\le x^3$. The map sending each template variable to
its index injects $\TV_p$ into the disjoint union of $\Arr_p$ (for $\cn{arr}$), $\CmIdx_p$ (for
$\cn{cm}$), three copies of $\Tri_p$ (for $\cn{rr},\cn{ss},\cn{tt}$),
$\{\cn{true},\cn{false}\}\times\nset p\times\nset p$ (for $\cn{bk}$),
$\{\cn{true},\cn{false}\}\times\nset p$ (for $\cn{cb}$), $\{\cn{true},\cn{false}\}$ (for $\cn{fm}$)
and a one-element set (for $\cn z$); the same map without the first summand injects $\TR_p$.
Hence
\[
|\TV_p|\le x^2+x^4+3x^3+2p^2+2p+3,\qquad |\TR_p|\le x^2+x^4+3x^3+2p^2+2p+3.
\]

Step 4. If $x\ge8$ and $p\le x$ are natural numbers, then
\[
704+117p+132p^2+34x^2+102x^3+34x^4\le64x^4.
\]
Indeed $x^4\ge8x^3\ge64x^2\ge512x\ge4096$ and $p^2\le x^2$, so $704\le x^4$, $117p\le117x\le x^4$,
$132p^2\le132x^2\le3x^4$, $34x^2\le x^4$ and $102x^3\le13x^4$; the left-hand side is at most
$(1+1+3+1+13+34)x^4=53x^4$.

Step 5. Sending each variable of \cref{def:gvar} to its index injects $\GVar$ into
the disjoint union of $\Lamp$, $\LampPair$, $\{\cn L,\cn R\}\times\CtlIdx$, $\CInst\times\nset{p-1}$,
$\CtlIdx\times\CtlIdx$, $\nset p$, $\{\cn{true},\cn{false}\}$ and $\Inst\times\TV_p$. By Step 3,
\begin{align*}
|\GVar|&\le|\Lamp|+|\LampPair|+2|\CtlIdx|+|\CInst|(p-1)+|\CtlIdx|^2+p+2+|\Inst|\,|\TV_p|\\
&\le24N+576N^2+16Np+32Np+64N^2p^2+p+2+34N|\TV_p|\\
&=N(24+48p+34|\TV_p|)+576N^2+64N^2p^2+(p+2)\\
&\le N^2(602+49p+64p^2+34|\TV_p|),
\end{align*}
using $N\le N^2$ and $p+2\le N^2(p+2)$. With the bound on $|\TV_p|$ of Step 3, the bracket is at most
$704+117p+132p^2+34x^2+102x^3+34x^4$, which is at most $64x^4$ by Step 4. Hence
$|\GVar|\le64x^4N^2=2^{4p+6}N^2$.

Step 6. Sending each row of \cref{def:grow} to its index injects $\GRow$ into the
disjoint union of $\LampPair$, $\RelIdx_P(w)$, $\CInst\times\nset{p-1}$, $\CtlIdx\times\CtlIdx$,
$\Inst\times\TR_p$, $\Inst$ and a one-element set. Since $\RelIdx_P(w)\subseteq\Pref_P(w)$,
$|\RelIdx_P(w)|\le6N$, and Step 3 gives
\begin{align*}
|\GRow|&\le|\LampPair|+|\RelIdx_P(w)|+|\CInst|(p-1)+|\CtlIdx|^2+|\Inst|\,|\TR_p|+|\Inst|+1\\
&\le576N^2+6N+32Np+64N^2p^2+34N|\TR_p|+34N+1\\
&=N(40+32p+34|\TR_p|)+576N^2+64N^2p^2+1\\
&\le N^2(617+32p+64p^2+34|\TR_p|),
\end{align*}
using $N\le N^2$ and $1\le N^2$. With the bound on $|\TR_p|$ of Step 3, the bracket is at most
$719+100p+132p^2+34x^2+102x^3+34x^4$, which is at most
$704+117p+132p^2+34x^2+102x^3+34x^4$ since $15\le17p$, and hence at most $64x^4$ by
Step 4. So $|\GRow|\le2^{4p+6}N^2$.
\end{proof}

\begin{lemma}\label{lem:row-length}
Let $p\in\N$ with $p\ge3$. Every template row $\rho\in\TR_p$ satisfies
$|\row(\rho)|\le2^p\cdot2^p+1$. For every finite presentation $P$, every word $w$ over $n_P$ letters
and every row $\varrho\in\GRow_p(P,w)$, the list of $\varrho$ in \cref{def:grow} has length at most
$2^p\cdot2^p+1$.
\end{lemma}

\begin{proof}
Let $x=2^p$. Then $x\ge8$, so $x^2\ge64$, and $p\le x\le x^2$. In \cref{def:template} the rows
$\cn{cm}(e,e')$, $\cn{rr}(t)$, $\cn{ss}(t)$, $\cn{tt}(t)$ and $\cn z$ have length $3$, and the rows
$\cn{cb}(f,i)$ and $\cn{fm}(f)$ have length $p+1$; both are at most $x^2+1$. The list
$\arrList_p$ has no repeated entries and all its entries are arrows, so its length is at most
$|\Arr_p|\le x^2$; the row $\cn{bk}(f,i,k)$ consists of the pairs for a sublist of $\arrList_p$
followed by one more pair, so its length is at most $x^2+1$.

In \cref{def:grow} the rows of the forms $\cn{lc}$, $\cn{fx}$ and $\cn{lr}$ have length $3$,
the rows of the forms $\cn{rel}$, $\cn{output}$ and the row $\cn{readout}$ have length $2$, and the row
$\cn{tpl}(\iota,\rho)$ has the length of $\row(\rho)$, which is at most $x^2+1$ by the first part.
\end{proof}

\section{Constraints with three terms}\label{sec:threeterm}

This section relates a linear system $S$ over $\Zm q$ to the list of constraints $\LinOf mS$ modulo
a multiple $m$ of $q$ (\cref{def:expand,def:rowcons,def:linof}). \Cref{lem:restrict} reads a solution
of $S$ off every family of group elements satisfying the constraints of $\LinOf mS$, with the central
element raised to the power $m/q$, and \cref{lem:extend} goes back. On a Hilbert space the two
lemmas meet in \cref{prop:linof}, since $\omU m\Hil$ raised to the power $m/q$ is $\omU q\Hil$; for
$\Lin mPw=\LinOf m{\Red{\minfac m}Pw}$ this reduces operator solutions of $\Lin mPw$ to operator
solutions of the system $\Red{\minfac m}Pw$ over the prime modulus $\minfac m$.
\Cref{prop:linof-size} bounds the size of $\LinOf mS$ and of $\Lin mPw$. The results of this section
are used in \cref{sec:intform} and in the proofs of \cref{thm:linm,thm:separating}.

Throughout, the notation of \cref{def:expand} is used: for a row $r$ of $S$,
$\row_S(r)=\lst{(v_{r,0},a_{r,0}),\dots,(v_{r,k_r-1},a_{r,k_r-1})}$ with $k_r=|\row_S(r)|$, and
$\expand_S(r)=\lst{e_{r,0},\dots,e_{r,L_r-1}}$. Two elementary facts are used repeatedly. First,
for a monoid $G$, a map $Z\colon V_S\to G$ and a row $r$,
\[
Z(e_{r,0})Z(e_{r,1})\cdots Z(e_{r,L_r-1})=\prod_{(v,a)\in\row_S(r)}Z(v)^{\val a},
\tag{E1}
\]
since $\expand_S(r)$ is the concatenation, over the pairs $(v,a)$ of $\row_S(r)$ in their order, of
the lists consisting of $\val a$ copies of $v$ (induction on the length of the row); in particular
every $e_{r,t}$ is the first component of a pair of $\row_S(r)$. Second, if $0<m$, $0<q$ and
$q\mid m$, then for every row $r$ the residue $c_r$ of \cref{def:rowcons} satisfies
\[
\val c_r=(m/q)\cdot\val\rhs_S(r),
\tag{E2}
\]
because, writing $m=qk'$, we have $m/q=k'$ and $k'\val\rhs_S(r)<k'q=m$ as $\val\rhs_S(r)<q$ and
$k'>0$.

\subsection{Restriction and extension}

\begin{lemma}\label{lem:restrict}
Let $m,q\in\N$ with $0<m$, $0<q$ and $q\mid m$, and let $S$ be a linear system over $\Zm q$. Let $G$
be a group, $Y\colon\LVar S\to G$ a map and $j\in G$ such that every constraint of
$\cn{cons}_{\LinOf mS}$ holds for $(Y,j)$, $j^m=1$, and $Y(u)\cm j$ for every $u\in\LVar S$. Then
$\bigl(v\mapsto Y(\cn{base}(v)),\,j^{m/q}\bigr)$ is a solution of $S$ in $G$.
\end{lemma}

\begin{proof}
Write $\bar Y(v)=Y(\cn{base}(v))$ for $v\in V_S$. By \cref{def:linof} the list
$\cn{cons}_{\LinOf mS}$ contains $\czero{\cn o}$, every constraint of $\cn{rowCons}_m(r)$ for every
row $r$, and every constraint of $\cn{varCons}_m(v)$ for every $v\in V_S$. A constraint
$\ctri xyzc$ that holds for $(Y,j)$ gives the three commutations $Y(x)\cm Y(y)$, $Y(y)\cm Y(z)$,
$Y(x)\cm Y(z)$ and the equation $Y(x)Y(y)Y(z)=j^{\val c}$; for $c=0$ the right-hand side is $1$.
Since $\czero{\cn o}$ holds, $Y(\cn o)=1$.

Step 1. For every row $r$ and every $i\le L_r$,
\[
Y(\sig ri)=\bar Y(e_{r,0})\bar Y(e_{r,1})\cdots\bar Y(e_{r,i-1}).
\]
We argue by induction on $i$. For $i=0$ we have $\sig r0=\cn o$, and both sides are $1$. Let
$i+1\le L_r$. The constraints $\ctri{\sig ri}{\cn{base}(e_{r,i})}{\cn{ng}(r,i)}0$ and
$\ctri{\cn{ng}(r,i)}{\cn{sm}(r,i)}{\cn o}0$ belong to $\cn{rowCons}_m(r)$, so
\[
Y(\sig ri)\,\bar Y(e_{r,i})\,Y(\cn{ng}(r,i))=1,\qquad Y(\cn{ng}(r,i))\,Y(\cn{sm}(r,i))\,Y(\cn o)=1.
\]
With $Y(\cn o)=1$ the second equation gives $Y(\cn{sm}(r,i))=Y(\cn{ng}(r,i))^{-1}$, and the first
gives $Y(\cn{ng}(r,i))^{-1}=Y(\sig ri)\bar Y(e_{r,i})$. Since $0<i+1\le L_r$, the definition of
$\sig r{i+1}$ gives $\sig r{i+1}=\cn{sm}(r,i)$, hence
$Y(\sig r{i+1})=Y(\sig ri)\bar Y(e_{r,i})$, and the induction hypothesis gives the claim for $i+1$.

Step 2. For every $v\in V_S$ and every $i\le q$, $Y(\sigv vi)=\bar Y(v)^i$. The proof is the same
as in Step 1: $\sigv v0=\cn o$, and for $i+1\le q$ the constraints
$\ctri{\sigv vi}{\cn{base}(v)}{\cn{ng}'(v,i)}0$ and $\ctri{\cn{ng}'(v,i)}{\cn{sm}'(v,i)}{\cn o}0$ of
$\cn{varCons}_m(v)$ give $Y(\cn{sm}'(v,i))=Y(\sigv vi)\bar Y(v)$, while $\sigv v{i+1}=\cn{sm}'(v,i)$.

Step 3. We verify the conditions of \cref{def:solution} for $(\bar Y,j^{m/q})$.

(i) The last constraint $\ctri{\sigv vq}{\cn o}{\cn o}0$ of $\cn{varCons}_m(v)$ gives
$Y(\sigv vq)Y(\cn o)Y(\cn o)=1$, hence $\bar Y(v)^q=1$ by Step 2 and $Y(\cn o)=1$. Further
$(j^{m/q})^q=j^{(m/q)q}=j^m=1$, since $q\mid m$.

(ii) For every $v$, $\bar Y(v)\cm j$ by hypothesis, hence $\bar Y(v)\cm j^{m/q}$.

(iii) Let $(u,a)$ and $(u',a')$ be pairs of $\row_S(r)$, at the positions $i$ and $i'$. If $i=i'$,
then $u=u'$ and $\bar Y(u)\cm\bar Y(u')$ trivially. If $i\ne i'$, the constraint
$\ctri{\cn{base}(v_{r,i})}{\cn{base}(v_{r,i'})}{\cn{pr}(r,i,i')}0$ of $\cn{rowCons}_m(r)$ gives
$\bar Y(u)\cm\bar Y(u')$.

(iv) The last constraint $\ctri{\sig r{L_r}}{\cn o}{\cn o}{c_r}$ of $\cn{rowCons}_m(r)$ gives
$Y(\sig r{L_r})=j^{\val c_r}$. By (E2),
$j^{\val c_r}=j^{(m/q)\val\rhs_S(r)}=(j^{m/q})^{\val\rhs_S(r)}$. By Step 1 with $i=L_r$ and by
(E1) for $Z=\bar Y$,
\[
\rowprod_{\bar Y}(r)=\bar Y(e_{r,0})\cdots\bar Y(e_{r,L_r-1})=Y(\sig r{L_r})
=(j^{m/q})^{\val\rhs_S(r)}.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:extend}
Let $m,q\in\N$ with $0<m$, $0<q$ and $q\mid m$, and let $S$ be a linear system over $\Zm q$. Let $G$
be a group, $X\colon V_S\to G$ a map and $j\in G$ such that $(X,j^{m/q})$ is a solution of $S$ in
$G$. Define $Z\colon\LVar S\to G$ by
\begin{gather*}
Z(\cn{base}(v))=X(v),\qquad Z(\cn o)=1,\qquad
Z(\cn{pr}(r,i,i'))=\bigl(X(v_{r,i})X(v_{r,i'})\bigr)^{-1},\\
Z(\cn{sm}(r,i))=X(e_{r,0})X(e_{r,1})\cdots X(e_{r,i}),\qquad
Z(\cn{ng}(r,i))=\bigl(X(e_{r,0})X(e_{r,1})\cdots X(e_{r,i})\bigr)^{-1},\\
Z(\cn{sm}'(v,i))=X(v)^{i+1},\qquad Z(\cn{ng}'(v,i))=\bigl(X(v)^{i+1}\bigr)^{-1}.
\end{gather*}
Then $Z(u)^m=1$ for every $u\in\LVar S$, and every constraint of $\cn{cons}_{\LinOf mS}$ holds for
$(Z,j)$.
\end{lemma}

\begin{proof}
Write $j'=j^{m/q}$. For a row $r$ and $i\le L_r$ let
$P_{r,i}=X(e_{r,0})X(e_{r,1})\cdots X(e_{r,i-1})$, so that $Z(\cn{sm}(r,i))=P_{r,i+1}$ and
$Z(\cn{ng}(r,i))=P_{r,i+1}^{-1}$ for $i<L_r$.

Step 1. For every row $r$ and $i\le L_r$, $Z(\sig ri)=P_{r,i}$; for every $v\in V_S$ and $i\le q$,
$Z(\sigv vi)=X(v)^i$. Indeed, for $i=0$ both $\sig r0$ and $\sigv v0$ are $\cn o$ and
$Z(\cn o)=1=P_{r,0}=X(v)^0$; for $i>0$ we have $\sig ri=\cn{sm}(r,i-1)$ and
$\sigv vi=\cn{sm}'(v,i-1)$, and the claim is the definition of $Z$.

Step 2. Let $r$ be a row and let $\ell,\ell'$ be lists of variables each of which is the first
component of a pair of $\row_S(r)$. Then $\prod_{u\in\ell}X(u)\cm\prod_{u\in\ell'}X(u)$, since every
factor of the first product commutes with every factor of the second by condition (iii) of
\cref{def:solution}. Every entry $e_{r,t}$ of $\expand_S(r)$ is the first component of a pair of
$\row_S(r)$, so this applies to the initial segments $\lst{e_{r,0},\dots,e_{r,i-1}}$ of
$\expand_S(r)$ and to the one-element lists $\lst{e_{r,i}}$. In particular all $P_{r,i}$ and
$X(e_{r,i})$ for a fixed $r$ pairwise commute.

Step 3. By \cref{def:linof,def:rowcons}, every constraint of $\cn{cons}_{\LinOf mS}$ is
$\czero{\cn o}$, or one of the constraints (i), (ii), (iii) of $\cn{rowCons}_m(r)$ for a row $r$, or
one of the constraints of $\cn{varCons}_m(v)$ for some $v\in V_S$. We check each kind.
\begin{itemize}
\item $\czero{\cn o}$ holds since $Z(\cn o)=1$.
\item $\ctri{\cn{base}(v_{r,i})}{\cn{base}(v_{r,i'})}{\cn{pr}(r,i,i')}0$ with $i\ne i'$: let
$a=X(v_{r,i})$ and $b=X(v_{r,i'})$. Then $a\cm b$ by condition (iii) of \cref{def:solution}, hence
$a$ and $b$ commute with $ab$ and with $(ab)^{-1}=Z(\cn{pr}(r,i,i'))$, and
$ab(ab)^{-1}=1=j^{\val 0}$.
\item $\ctri{\sig ri}{\cn{base}(e_{r,i})}{\cn{ng}(r,i)}0$ with $i<L_r$: the values are $P_{r,i}$,
$X(e_{r,i})$ and $P_{r,i+1}^{-1}$ by Step 1; they pairwise commute by Step 2, and
$P_{r,i}X(e_{r,i})P_{r,i+1}^{-1}=1$ since $P_{r,i+1}=P_{r,i}X(e_{r,i})$.
\item $\ctri{\cn{ng}(r,i)}{\cn{sm}(r,i)}{\cn o}0$: the values $P_{r,i+1}^{-1}$, $P_{r,i+1}$, $1$
pairwise commute, and their product is $1$.
\item $\ctri{\sig r{L_r}}{\cn o}{\cn o}{c_r}$: the values $P_{r,L_r}$, $1$, $1$ pairwise commute,
and by Step 1, (E1), condition (iv) of \cref{def:solution} and
(E2),
\[
P_{r,L_r}\cdot1\cdot1=\rowprod_X(r)=j'^{\,\val\rhs_S(r)}=j^{(m/q)\val\rhs_S(r)}=j^{\val c_r}.
\]
\item $\ctri{\sigv vi}{\cn{base}(v)}{\cn{ng}'(v,i)}0$ with $i<q$: the values are $X(v)^i$, $X(v)$
and $(X(v)^{i+1})^{-1}$ by Step 1; they are powers of $X(v)$ and inverses of such, hence pairwise
commute, and $X(v)^iX(v)(X(v)^{i+1})^{-1}=1$.
\item $\ctri{\cn{ng}'(v,i)}{\cn{sm}'(v,i)}{\cn o}0$: the values $(X(v)^{i+1})^{-1}$,
$X(v)^{i+1}$, $1$ pairwise commute, and their product is $1$.
\item $\ctri{\sigv vq}{\cn o}{\cn o}0$: the values $X(v)^q$, $1$, $1$ pairwise commute, and
$X(v)^q=1$ by condition (i) of \cref{def:solution}.
\end{itemize}

Step 4. It remains to show $Z(u)^m=1$. Since $q\mid m$, it suffices to show $Z(u)^q=1$, for then
$Z(u)^m=(Z(u)^q)^{m/q}=1$. For $u=\cn{base}(v)$ this is condition (i) of \cref{def:solution}, and for
$u=\cn o$ it is clear. For $u=\cn{pr}(r,i,i')$, with $a=X(v_{r,i})$ and $b=X(v_{r,i'})$ commuting,
$((ab)^{-1})^q=(a^qb^q)^{-1}=1$. For $u=\cn{sm}(r,i)$ and $u=\cn{ng}(r,i)$, the element $P_{r,i+1}$
is a product of a list of pairwise commuting elements (Step 2) whose $q$-th powers are $1$; the
$q$-th power of such a product is the product of the $q$-th powers of its factors, hence $1$, and
then also $(P_{r,i+1}^{-1})^q=1$. For $u=\cn{sm}'(v,i)$ and $u=\cn{ng}'(v,i)$,
$(X(v)^{i+1})^q=(X(v)^q)^{i+1}=1$ and its inverse is $1$ as well.
\end{proof}

\subsection{Operator solutions}

\begin{proposition}\label{prop:linof}
Let $m,q\in\N$ with $0<m$, $0<q$ and $q\mid m$, and let $S$ be a linear system over $\Zm q$.
\begin{enumerate}[label=(\alph*)]
\item For every complex Hilbert space $\Hil$, the list $\LinOf mS$ has an operator solution on
$\Hil$ if and only if there is a map $X\colon V_S\to\UB\Hil$ such that $(X,\omU q\Hil)$ is a
solution of $S$ in $\UB\Hil$.
\item $\LinOf mS$ has an operator solution if and only if $S$ has an operator solution.
\item $\LinOf mS$ has a finite-dimensional operator solution if and only if $S$ has a
finite-dimensional operator solution.
\end{enumerate}
Moreover, for every $m\in\N$ with $m\ge3$, every finite presentation $P$ and every word $w$ over
$n_P$ letters, $\Lin mPw$ has an operator solution if and only if $\Red{\minfac m}Pw$ has an operator
solution, and $\Lin mPw$ has a finite-dimensional operator solution if and only if
$\Red{\minfac m}Pw$ has a finite-dimensional operator solution.
\end{proposition}

\begin{proof}
(a) By \cref{lem:roots}(e),(f),(g), $(\omU m\Hil)^m=1$, the element $\omU m\Hil$ commutes with every element
of $\UB\Hil$, and $(\omU m\Hil)^{m/q}=\omU q\Hil$, since $0<m$, $0<q$ and $q\mid m$. Let $Y$ be an
operator solution of $\LinOf mS$ on $\Hil$ (\cref{def:linlist}): every constraint of
$\cn{cons}_{\LinOf mS}$ holds for $(Y,\omU m\Hil)$. \Cref{lem:restrict} with $G=\UB\Hil$ and
$j=\omU m\Hil$ shows that $\bigl(v\mapsto Y(\cn{base}(v)),(\omU m\Hil)^{m/q}\bigr)$ is a solution of
$S$, and $(\omU m\Hil)^{m/q}=\omU q\Hil$. Conversely, let $(X,\omU q\Hil)$ be a solution of $S$.
Since $\omU q\Hil=(\omU m\Hil)^{m/q}$, \cref{lem:extend} with $j=\omU m\Hil$ gives a map
$Z\colon\LVar S\to\UB\Hil$ with $Z(u)^m=1$ for every $u$ such that every constraint of
$\cn{cons}_{\LinOf mS}$ holds for $(Z,\omU m\Hil)$, that is, an operator solution of $\LinOf mS$ on
$\Hil$.

(b) and (c) By \cref{def:opsol,def:linlist}, each side asserts the existence of a nonzero complex
Hilbert space, finite-dimensional in (c), carrying the respective kind of solution; by (a) the two
kinds exist on the same Hilbert spaces.

For the last statement, let $m\ge3$ and $q=\minfac m$. Then $0<m$, $0<q$ and $q\mid m$, and
$\Lin mPw=\LinOf m{\Red qPw}$ by \cref{def:linof}; apply (b) and (c) to $S=\Red qPw$.
\end{proof}

\subsection{Size}

\begin{proposition}\label{prop:linof-size}
\begin{enumerate}[label=(\alph*)]
\item Let $q,m,k\in\N$ with $0<q$, and let $S$ be a linear system over $\Zm q$ such that
$|\row_S(r)|\le k$ for every row $r$. Then
\begin{gather*}
|\LVar S|\le|V_S|(2q+1)+1+|R_S|\,(k^2+2kq),\\
|\cn{cons}_{\LinOf mS}|\le1+|R_S|\,(k^2+2kq+1)+|V_S|(2q+1).
\end{gather*}
\item If $m\in\N$ is odd and $m\ge3$, then $\minfac m\ge3$.
\item Let $m\in\N$ be odd with $m\ge3$, let $P$ be a finite presentation, $w$ a word over $n_P$
letters, $N=\size_P(w)$ and $L=\Lin mPw$. Then $|V_L|\le2^{8m+8}N^2$ and
$|\cn{cons}_L|\le2^{8m+8}N^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) For a row $r$ let $D_r$ be the set of ordered pairs $(i,i')$ of distinct positions of
$\row_S(r)$. Then $|D_r|\le k_r^2\le k^2$. Further $L_r=\sum_{(v,a)\in\row_S(r)}\val a\le k_rq\le kq$,
since $\val a<q$ for each of the $k_r$ pairs. The map sending $\cn{base}(v)$ to $v$, $\cn o$ to a
single point, $\cn{pr}(r,i,i')$ to $(r,(i,i'))$, $\cn{sm}(r,i)$ and $\cn{ng}(r,i)$ to $(r,i)$ in two
separate copies, and $\cn{sm}'(v,i)$ and $\cn{ng}'(v,i)$ to $(v,i)$ in two separate copies is an
injection of $\LVar S$ into the disjoint union
\[
V_S\sqcup\{\ast\}\sqcup\textstyle\bigsqcup_rD_r\sqcup\bigsqcup_r\nset{L_r}\sqcup\bigsqcup_r\nset{L_r}
\sqcup(V_S\times\nset q)\sqcup(V_S\times\nset q).
\]
Hence
\[
|\LVar S|\le|V_S|+1+\sum_r|D_r|+2\sum_rL_r+2q|V_S|\le|V_S|(2q+1)+1+|R_S|(k^2+2kq),
\]
using that a sum over $R_S$ of terms bounded by $b$ is at most $|R_S|\,b$. By
\cref{def:linof,def:rowcons} the length of $\cn{cons}_{\LinOf mS}$ is
$1+\sum_r|\cn{rowCons}_m(r)|+\sum_v|\cn{varCons}_m(v)|$ with
$|\cn{rowCons}_m(r)|=|D_r|+2L_r+1\le k^2+2kq+1$ and $|\cn{varCons}_m(v)|=2q+1$, which gives the
second bound.

(b) Since $m\ne1$, $q=\minfac m$ is prime. If $q=2$, then $2\mid m$, contradicting that $m$ is odd.
Hence $q$ is an odd prime, so $q\ge3$.

(c) Let $q=\minfac m$; it is prime since $m\ne1$, and $q\ge3$ by (b). Let $x=2^q$ and $k=x^2+1$.
By \cref{lem:rows-normal}(e), every row $\varrho$ of $\Red qPw$ satisfies $\row(\varrho)=\ell_\varrho$,
the list of \cref{def:grow}, and by \cref{lem:row-length} this list has length at most $2^q2^q+1=k$.
Part (a) for $S=\Red qPw$ gives, with $\nu=|V_S|$ and $\mu=|R_S|$,
\[
|V_L|\le\nu(2q+1)+1+\mu(k^2+2kq)\le\nu(2q+1)+1+\mu(k^2+2kq+1),
\]
and $|\cn{cons}_L|\le1+\mu(k^2+2kq+1)+\nu(2q+1)$, the same bound. It remains to show that every
natural number $z\le\nu(2q+1)+1+\mu(k^2+2kq+1)$ satisfies $z\le2^{8m+8}N^2$.

Let $B=2^{4q+6}N^2$. Since $q\ge3$, \cref{prop:size} gives $\nu\le B$ and $\mu\le B$, and
$2^{4q+6}=64x^4$, so $B=64x^4N^2$. Moreover $x\ge8$ and $q\le x$. We claim that for all natural
numbers $x\ge8$, $q\le x$ and $\nu,\mu\le B$,
\[
\nu(2q+1)+1+\mu\bigl((x^2+1)^2+2(x^2+1)q+1\bigr)\le2Bx^4+1.
\tag{E3}
\]
Indeed, $x\ge8$ gives $8x\le x^2$, $8x^2\le x^3$ and $8x^3\le x^4$, and $q\le x$ gives
$(x^2+1)q\le(x^2+1)x$. With $k'=(x^2+1)^2+2(x^2+1)q+1$ we obtain
\[
k'+2q+1\le x^4+2x^3+2x^2+4x+3\le2x^4,
\]
since $2x^3\le x^4/4$, $2x^2\le x^4/32$, $4x\le x^4/128$ and $3\le x^4/2$. Hence
$\nu(2q+1)+\mu k'\le B(2q+1)+Bk'=B(k'+2q+1)\le2Bx^4$, which is (E3). With
$B=64x^4N^2$ the right-hand side of (E3) is $128x^8N^2+1\le256x^8N^2$, as
$N\ge1$ by \cref{def:presentation} and $x\ge1$. Finally $256x^8=2^{8q+8}$, and $2^{8q+8}\le2^{8m+8}$ since $q\le m$. Hence
$z\le2^{8q+8}N^2\le2^{8m+8}N^2$.
\end{proof}

\begin{corollary}\label{cor:linm-size}
Let $m\in\N$ be odd with $m\ge3$, let $q=\minfac m$, let $P$ be a finite presentation, $w$ a word
over $n_P$ letters, $N=\size_P(w)$ and $L=\Lin mPw$. Then $|V_L|\le2^{8q+8}N^2$ and
$|\cn{cons}_L|\le2^{8q+8}N^2$.
\end{corollary}

\begin{proof}
The proof of \cref{prop:linof-size}(c) shows that $|V_L|$ and $|\cn{cons}_L|$ are natural numbers
$z\le\nu(2q+1)+1+\mu(k^2+2kq+1)$ and that every such $z$ satisfies $z\le2^{8q+8}N^2$; its last step,
which uses $q\le m$, is not needed.
\end{proof}

\section{The integer form of a list of constraints}\label{sec:intform}

A list of constraints $L$ modulo $m$ has the dense form $(\dA L,\db L)$ of \cref{def:linlist}, and
hence the group $\IG m{\dA L}{\db L}$ of \cref{def:intsys}. This section relates this group to the
constraints of $L$. \Cref{lem:intform} shows that a family of elements whose $m$-th powers are $1$ and which satisfies
the constraints of $L$ for an element $u$ with $u^m=1$ commuting with all of them gives a
homomorphism from $\IG m{\dA L}{\db L}$ sending $J$ to $u$, and that the generators of
$\IG m{\dA L}{\db L}$ satisfy the constraints. Two consequences are used in the proof of
\cref{thm:separating}: if $0<m$ and $L$ has an operator solution, then $J$ has order exactly $m$ in
$\IG m{\dA L}{\db L}$ (\cref{prop:order-J}); and for a system $S$ over $\Zm q$ with $q\mid m$ there
is a homomorphism $\SG S\to\IG m{\dA{\LinOf mS}}{\db{\LinOf mS}}$ sending $J_S$ to $J^{m/q}$
(\cref{prop:lin-hom}).

Throughout, $V$ is a finite set with its fixed bijection $e_V\colon\nset{|V|}\to V$
(\cref{def:dense,def:linlist}). For a group $G$, a map $Y\colon V\to G$ and a constraint $c$ over
$V$ modulo $m$ we write
\[
\pi_c(Y)=\prod_{j=0}^{|V|-1}Y(e_V(j))^{\coeff(c)(e_V(j))},
\]
the product taken in the order $j=0,1,\dots,|V|-1$, with integer exponents. Let $L$ be a list of
constraints with $V=V_L$ and $\cn{cons}_L=\lst{c_0,\dots,c_{k-1}}$, and let $x_0,\dots,x_{|V|-1}$ and
$J$ be the generators of $\IG m{\dA L}{\db L}$. For $v\in V_L$ we write $g_v=x_{e_V^{-1}(v)}$ for
the generator belonging to the variable $v$. Since $g_{e_V(j)}=x_j$ and
$\coeff(c_i)(e_V(j))=(\dA L)_{ij}$, the product $\pi_{c_i}(v\mapsto g_v)$ is the product
$x_0^{(\dA L)_{i0}}\cdots x_{|V|-1}^{(\dA L)_{i,|V|-1}}$ of relator (iv) of row $i$ in
\cref{def:intsys}.

\begin{lemma}\label{lem:intform}
Let $m\in\N$, let $V$ be a finite set, $G$ a group and $Y\colon V\to G$.
\begin{enumerate}[label=(\alph*)]
\item For $x\in V$, $\pi_{\czero x}(Y)=Y(x)$. For $x,y,z\in V$ and $c'\in\Zm m$, the coefficients
$\coeff(\ctri xyz{c'})(x)$, $\coeff(\ctri xyz{c'})(y)$ and $\coeff(\ctri xyz{c'})(z)$ are nonzero, and if
$Y(x)\cm Y(y)$, $Y(y)\cm Y(z)$ and $Y(x)\cm Y(z)$, then $\pi_{\ctri xyz{c'}}(Y)=Y(x)Y(y)Y(z)$.
\end{enumerate}
Let further $L$ be a list of constraints modulo $m$, $V=V_L$, and $c$ a constraint over $V_L$ modulo
$m$.
\begin{enumerate}[label=(\alph*),resume]
\item If $\coeff(c)(v)\ne0$, then $v=x$ if $c=\czero x$, and $v\in\{x,y,z\}$ if
$c=\ctri xyz{c'}$. If $c$ holds for $(Y,j)$ with $j\in G$, then $Y(a)\cm Y(b)$ for all $a,b\in V_L$
with $\coeff(c)(a)\ne0$ and $\coeff(c)(b)\ne0$, and $\pi_c(Y)=j^{\rhs(c)}$.
\item Let $H$ be a group, $Y\colon V_L\to H$ and $u\in H$ such that $Y(v)^m=1$ and $Y(v)\cm u$ for
every $v\in V_L$, $u^m=1$, and every constraint of $\cn{cons}_L$ holds for $(Y,u)$. Then the
homomorphism from the free group on $x_0,\dots,x_{|V_L|-1},J$ to $H$ with $x_j\mapsto Y(e_V(j))$ and
$J\mapsto u$ sends every relator of $\IG m{\dA L}{\db L}$ to $1$. Consequently there is a
homomorphism $\IG m{\dA L}{\db L}\to H$ with $x_j\mapsto Y(e_V(j))$ and $J\mapsto u$.
\item Every constraint of $\cn{cons}_L$ holds for $(v\mapsto g_v,\,J)$ in $\IG m{\dA L}{\db L}$.
\end{enumerate}
\end{lemma}

\begin{proof}
The list $E=\lst{e_V(0),\dots,e_V(|V|-1)}$ has no repeated entries, since $e_V$ is injective, and
contains every $v\in V$, namely at position $e_V^{-1}(v)$. By definition,
$\pi_c(Y)=\prod_{v\in E}Y(v)^{\coeff(c)(v)}$. Two facts on such products are used (\cref{lem:filtration}):
for a list $E$ without repeated entries, an element $v_0$ of $E$, a map $f$ into a group and $k\in\Z$,
\[
\prod_{v\in E}f(v)^{\ind{v=v_0}k}=f(v_0)^k,
\]
since all factors other than the one at $v_0$ are $1$; and if the values of $f$ pairwise commute,
then $\prod_{v\in E}f(v)^{t(v)}\cdot\prod_{v\in E}f(v)^{s(v)}=\prod_{v\in E}f(v)^{t(v)+s(v)}$ for all
$t,s\colon V\to\Z$.

(a) We have $\coeff(\czero x)(v)=\ind{x=v}=\ind{v=x}$, so the first fact with $k=1$ gives
$\pi_{\czero x}(Y)=Y(x)$. The coefficient $\coeff(\ctri xyz{c'})(x)=\ind{x=x}+\ind{y=x}+\ind{z=x}$ is
a sum of three numbers in $\{0,1\}$ whose first is $1$, hence nonzero; likewise for $y$ and $z$. For
the product, let $f(v)=Y(v)$ if $v\in\{x,y,z\}$ and $f(v)=1$ otherwise. The values of $f$ pairwise
commute by the hypothesis. For every $v$,
\[
Y(v)^{\coeff(\ctri xyz{c'})(v)}=f(v)^{\ind{v=x}+\ind{v=y}+\ind{v=z}}:
\]
for $v\in\{x,y,z\}$ the two sides agree by definition, and for $v\notin\{x,y,z\}$ both sides are $1$
since the exponents are $0$. Applying the second fact twice,
\[
\pi_{\ctri xyz{c'}}(Y)=\prod_{v\in E}f(v)^{\ind{v=x}}\cdot\prod_{v\in E}f(v)^{\ind{v=y}}\cdot
\prod_{v\in E}f(v)^{\ind{v=z}},
\]
and by the first fact the three products are $f(x)=Y(x)$, $f(y)=Y(y)$ and $f(z)=Y(z)$.

(b) If $v$ is not $x$ in the case $c=\czero x$, or not in $\{x,y,z\}$ in the case
$c=\ctri xyz{c'}$, then every Iverson bracket in $\coeff(c)(v)$ is $0$. Let $c$ hold for $(Y,j)$ and
let $\coeff(c)(a)\ne0\ne\coeff(c)(b)$. If $c=\czero x$, then $a=b=x$. If $c=\ctri xyz{c'}$, then
$a,b\in\{x,y,z\}$, and $Y(a)\cm Y(b)$ is one of the three commutations of \cref{def:lincons}, their
reverses, or trivial when $a=b$. For the product: if $c=\czero x$, then $\pi_c(Y)=Y(x)=1=j^0$ by (a);
if $c=\ctri xyz{c'}$, the commutations hold and (a) gives
$\pi_c(Y)=Y(x)Y(y)Y(z)=j^{\val c'}=j^{\rhs(c)}$.

(c) Let $\psi$ be the homomorphism from the free group to $H$ in the statement. We check the relators of
\cref{def:intsys} for $A=\dA L$, $b=\db L$. $\psi(J^m)=u^m=1$; $\psi(x_j^m)=Y(e_V(j))^m=1$;
$\psi([x_j,J])=[Y(e_V(j)),u]=1$. If $(\dA L)_{ij}\ne0$ and $(\dA L)_{il}\ne0$, then
$\coeff(c_i)(e_V(j))\ne0$ and $\coeff(c_i)(e_V(l))\ne0$, and since $c_i$ holds for $(Y,u)$, (b) gives
$Y(e_V(j))\cm Y(e_V(l))$, that is $\psi([x_j,x_l])=1$. For relator (iv) of row $i$,
\[
\psi\Bigl(x_0^{(\dA L)_{i0}}\cdots x_{|V_L|-1}^{(\dA L)_{i,|V_L|-1}}\bigl(J^{(\db L)_i}\bigr)^{-1}\Bigr)
=\pi_{c_i}(Y)\bigl(u^{\rhs(c_i)}\bigr)^{-1}=1
\]
by (b). The homomorphism $\IG m{\dA L}{\db L}\to H$ is the one induced by $\psi$ on the quotient
by the normal subgroup generated by the relators.

(d) Let $c=c_i$ be the $i$-th constraint of $L$, and let $\gamma(v)=g_v$, so that
$\gamma(e_V(j))=x_j$. In $\IG m{\dA L}{\db L}$ relator (iv) of row $i$ gives
$\pi_{c}(\gamma)=J^{(\db L)_i}=J^{\rhs(c)}$, and relator (iii) gives $g_a\cm g_b$ whenever
$\coeff(c)(a)\ne0$ and $\coeff(c)(b)\ne0$ (\cref{lem:dense}(a)). If $c=\czero x$, then by (a)
$g_x=\pi_c(\gamma)=J^0=1$, so $c$ holds. If $c=\ctri xyz{c'}$, then the coefficients of $x$, $y$ and
$z$ are nonzero by (a), so $g_x$, $g_y$, $g_z$ pairwise commute, and by (a)
$g_xg_yg_z=\pi_c(\gamma)=J^{\val c'}$; so $c$ holds for $(\gamma,J)$.
\end{proof}

\begin{proposition}\label{prop:order-J}
Let $m\in\N$ with $0<m$, and let $L$ be a list of constraints modulo $m$ that has an operator
solution. Then $\ord J=m$ in $\IG m{\dA L}{\db L}$.
\end{proposition}

\begin{proof}
Let $Y$ be an operator solution of $L$ on a nonzero complex Hilbert space $\Hil$, and let
$u=\omU m\Hil$. By \cref{lem:roots}(f),(g), $u^m=1$ and $u$ commutes with every element of $\UB\Hil$; by
\cref{def:linlist}, $Y(v)^m=1$ for every $v$ and every constraint of $\cn{cons}_L$ holds for $(Y,u)$.
\Cref{lem:intform}(c) gives a homomorphism $\psi\colon\IG m{\dA L}{\db L}\to\UB\Hil$ with
$\psi(J)=u$. Since $J^m=1$ in $\IG m{\dA L}{\db L}$ (relator (i) of \cref{def:intsys}), $\ord J$
divides $m$. The order of $\psi(J)$ divides the order of $J$, and $\ord\psi(J)=\ord\omU m\Hil=m$ by
\cref{lem:roots}(h), since $0<m$ and $\Hil\ne0$. Hence $m$ divides $\ord J$, and $\ord J=m$.
\end{proof}

\begin{proposition}\label{prop:lin-hom}
Let $m,q\in\N$ with $0<m$, $0<q$ and $q\mid m$, and let $S$ be a linear system over $\Zm q$. There is
a homomorphism $f\colon\SG S\to\IG m{\dA{\LinOf mS}}{\db{\LinOf mS}}$ with $f(J_S)=J^{m/q}$.
\end{proposition}

\begin{proof}
Let $L=\LinOf mS$ and $\Gamma_m=\IG m{\dA L}{\db L}$, and define $Y\colon\LVar S\to\Gamma_m$ by
$Y(u)=g_u$. By \cref{lem:intform}(d) every constraint of $\cn{cons}_L$ holds for $(Y,J)$. In
$\Gamma_m$ we have $J^m=1$ and $g_u\cm J$ for every $u$, by relators (i) and (ii) of
\cref{def:intsys} (\cref{lem:dense}(a)). \Cref{lem:restrict} therefore shows that
$\bigl(v\mapsto g_{\cn{base}(v)},\,J^{m/q}\bigr)$ is a solution of $S$ in $\Gamma_m$, and
\cref{lem:universal}(a) gives a homomorphism $f\colon\SG S\to\Gamma_m$ with $f(J_S)=J^{m/q}$.
\end{proof}

\section{The Baumslag--Solitar witness}\label{sec:bs}

This section proves the two properties of the presentation $\bs$ and the word $\bsw$ of
\cref{def:bs} that enter the proof of \cref{thm:separating}: the element $\wrd{\bsw}=[tat^{-1},a]$ is
nontrivial in $\Grp(\bs)=\bs(2,3)$ (\cref{prop:bs-nontrivial}), and it is trivial in every finite
quotient of $\Grp(\bs)$ (\cref{prop:bs-finite}). Recall that $a=x_0$ and $t=x_1$.

For an integer $x$ and $k\in\{2,3\}$ we write $x=k\lfloor x/k\rfloor+(x\bmod k)$ with
$0\le x\bmod k<k$.

\begin{proposition}\label{prop:bs-nontrivial}
$\wrd{\bsw}\ne1$ in $\Grp(\bs)$.
\end{proposition}

\begin{proof}
Define maps $\tau,\tau',\alpha\colon\Z^2\to\Z^2$ by $\alpha(x,y)=(x+1,y)$ and
\begin{align*}
\tau(x,y)&=\Bigl(3\lfloor x/2\rfloor+\bigl((2y+(x\bmod2))\bmod3\bigr),\
\bigl\lfloor(2y+(x\bmod2))/3\bigr\rfloor\Bigr),\\
\tau'(x,y)&=\Bigl(2\lfloor x/3\rfloor+\bigl((3y+(x\bmod3))\bmod2\bigr),\
\bigl\lfloor(3y+(x\bmod3))/2\bigr\rfloor\Bigr).
\end{align*}
In words: write $x=2h+r$ with $r\in\{0,1\}$ and $2y+r=3g+s$ with $s\in\{0,1,2\}$; then
$\tau(x,y)=(3h+s,g)$. Symmetrically, write $x=3h'+s'$ with $s'\in\{0,1,2\}$ and
$3y+s'=2g'+r'$ with $r'\in\{0,1\}$; then $\tau'(x,y)=(2h'+r',g')$.

The maps $\tau$ and $\tau'$ are mutually inverse. Indeed, with $\tau(x,y)=(3h+s,g)$ as above,
$\tau'$ computes $\lfloor(3h+s)/3\rfloor=h$ and $(3h+s)\bmod3=s$, then
$3g+s=2y+r$, whose quotient and remainder by $2$ are $y$ and $r$; so
$\tau'(\tau(x,y))=(2h+r,y)=(x,y)$. In the same way, with $\tau'(x,y)=(2h'+r',g')$, $\tau$
computes $h'$ and $r'$, then $2g'+r'=3y+s'$ with quotient $y$ and remainder $s'$, so
$\tau(\tau'(x,y))=(3h'+s',y)=(x,y)$. Hence $\tau$ is a permutation of $\Z^2$ with inverse $\tau'$,
and $\alpha$ is a permutation with inverse $(x,y)\mapsto(x-1,y)$.

Next, $\tau\alpha^2=\alpha^3\tau$: replacing $x$ by $x+2$ replaces $h$ by $h+1$ and leaves $r$,
hence $s$ and $g$, unchanged, so $\tau(x+2,y)=(3h+3+s,g)=\alpha^3\tau(x,y)$.

Let $\beta$ be the homomorphism from the free group on $x_0,x_1$ to $\Sym(\Z^2)$ with
$\beta(x_0)=\alpha$ and $\beta(x_1)=\tau$. The relator $taat^{-1}a^{-1}a^{-1}a^{-1}$ of $\bs$ is sent
to $\tau\alpha^2\tau^{-1}\alpha^{-3}=\alpha^3\tau\tau^{-1}\alpha^{-3}=1$. Hence $\beta$ induces a
homomorphism $\bar\beta\colon\Grp(\bs)\to\Sym(\Z^2)$, and
$\bar\beta(\wrd{\bsw})=\tau\alpha\tau^{-1}\alpha\tau\alpha^{-1}\tau^{-1}\alpha^{-1}$. We apply this
permutation to $(0,0)$, starting with the rightmost factor:
\begin{align*}
\alpha^{-1}(0,0)&=(-1,0), & \tau^{-1}(-1,0)&=(-2,1), & \alpha^{-1}(-2,1)&=(-3,1),\\
\tau(-3,1)&=(-6,1), & \alpha(-6,1)&=(-5,1), & \tau^{-1}(-5,1)&=(-4,2),\\
\alpha(-4,2)&=(-3,2), & \tau(-3,2)&=(-4,1).
\end{align*}
The values of $\tau$ and $\tau^{-1}=\tau'$ used here are computed as follows. For $\tau'(-1,0)$:
$-1=3\cdot(-1)+2$ and $3\cdot0+2=2\cdot1+0$, giving $(2\cdot(-1)+0,1)=(-2,1)$. For $\tau(-3,1)$:
$-3=2\cdot(-2)+1$ and $2\cdot1+1=3\cdot1+0$, giving $(3\cdot(-2)+0,1)=(-6,1)$. For $\tau'(-5,1)$:
$-5=3\cdot(-2)+1$ and $3\cdot1+1=2\cdot2+0$, giving $(2\cdot(-2)+0,2)=(-4,2)$. For $\tau(-3,2)$:
$-3=2\cdot(-2)+1$ and $2\cdot2+1=3\cdot1+2$, giving $(3\cdot(-2)+2,1)=(-4,1)$. Thus
$\bar\beta(\wrd{\bsw})(0,0)=(-4,1)\ne(0,0)$, so $\bar\beta(\wrd{\bsw})\ne1$ and $\wrd{\bsw}\ne1$.
\end{proof}

\begin{proposition}\label{prop:bs-finite}
\begin{enumerate}[label=(\alph*)]
\item Let $F$ be a finite group and $A,T\in F$ with $TAAT^{-1}A^{-1}A^{-1}A^{-1}=1$. Then
$TAT^{-1}ATA^{-1}T^{-1}A^{-1}=1$.
\item For every finite group $F$ and every homomorphism $\psi\colon\Grp(\bs)\to F$,
$\psi(\wrd{\bsw})=1$.
\item $\wrd{\bsw}$ does not survive in a finite quotient.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The hypothesis gives $TA^2T^{-1}=A^3$. Let $o=\ord A$; it is positive since $F$ is finite.
Conjugation by $T$ is an injective homomorphism, hence preserves orders, so
$\ord(A^2)=\ord(TA^2T^{-1})=\ord(A^3)$. For $k\ge1$, $\ord(A^k)=o/\gcd(o,k)$, hence
\[
o/\gcd(o,2)=o/\gcd(o,3).
\]
Suppose that $2\mid o$. Then the left-hand side is $o/2$. The divisor $\gcd(o,3)$ of the prime $3$
is $1$ or $3$. If it is $1$, then $o/2=o$, impossible for $o>0$. If it is $3$, then $2\mid o$ and
$3\mid o$, so $o=6c$ for some $c\ge1$ and $o/2=3c\ne2c=o/3$, a contradiction. Hence $o$ is odd,
$o=2k+1$ for some $k\in\N$, and $A^{2(k+1)}=A^{o+1}=A$. Therefore
\[
TAT^{-1}=TA^{2(k+1)}T^{-1}=(TA^2T^{-1})^{k+1}=(A^3)^{k+1},
\]
which commutes with $A$. Writing $B=TAT^{-1}$,
\[
TAT^{-1}ATA^{-1}T^{-1}A^{-1}=BAB^{-1}A^{-1}=1.
\]

(b) Let $A$ and $T$ be the images under $\psi$ of the images of the generators $x_0$ and $x_1$ in
$\Grp(\bs)$. The relator of $\bs$ is trivial in
$\Grp(\bs)$, and $\psi$ of its image is the product of the images of its letters, so
$TAAT^{-1}A^{-1}A^{-1}A^{-1}=1$. In the same way $\psi(\wrd{\bsw})=TAT^{-1}ATA^{-1}T^{-1}A^{-1}$,
which is $1$ by (a).

(c) If $\varphi\colon\Grp(\bs)\to F$ is a homomorphism to a finite group, then
$\varphi(\wrd{\bsw})=1$ by (b), so no such $\varphi$ has $\varphi(\wrd{\bsw})\ne1$
(\cref{def:survives}).
\end{proof}

\section{Proofs of the main theorems}\label{sec:proofs}

This section assembles the proofs of \cref{thm:modp,thm:linm,thm:separating} from the results of
\cref{sec:solgroups,sec:operators,sec:soundness,sec:completeness,sec:size,sec:threeterm,sec:intform,sec:bs}. One
elementary fact on orders is needed for \cref{thm:separating}.

\begin{lemma}\label{lem:pow-div}
Let $G$ be a group, $g\in G$ and $m,d\in\N$ with $0<m$, $d\mid m$, $1<d$ and $\ord g=m$. Then
$g^{m/d}\ne1$.
\end{lemma}

\begin{proof}
Suppose $g^{m/d}=1$. Then $\ord g=m$ divides $m/d$. Since $d\mid m$ and $0<m$ we have $0<d\le m$,
so $m/d>0$, and divisibility gives $m\le m/d$. On the other hand $m/d<m$ since $d>1$ and $m>0$, a
contradiction.
\end{proof}

\begin{proof}[Proof of \cref{thm:modp}]
Let $p$ be a prime with $p\ge3$, $P$ a finite presentation, $w$ a word over $n_P$ letters and
$S=\Red pPw$.

(1) If $\wrd w\ne1$, then $J_S\ne1$ by \cref{cor:completeness}. If $J_S\ne1$ and $\wrd w=1$, then
$J_S=1$ by \cref{cor:soundness}, a contradiction; hence $J_S\ne1$ implies $\wrd w\ne1$.

(2) If $J_S\ne1$, then $S$ has an operator solution by \cref{cor:J-opsol}, since $p$ is prime.
Conversely, if $S$ has an operator solution, then $J_S\ne1$ by \cref{prop:opsol-J}, since $p\ge2$.

(3) If $\wrd w$ survives in a finite quotient, then so does $J_S$ by \cref{cor:completeness}; the
converse is \cref{cor:soundness}.

(4) This is \cref{prop:fin-unitary} for $S$.

(5) If $J_S$ survives in a finite quotient, then $S$ has a finite-dimensional operator solution by
\cref{cor:J-opsol}, since $p$ is prime. Conversely, if $S$ has a finite-dimensional operator
solution, then $J_S$ survives in a finite quotient by \cref{prop:finopsol-fin}, since $p\ge2$.

(6) and (7) are the two bounds of \cref{prop:size}, which apply since $p\ge3$.
\end{proof}

\begin{proof}[Proof of \cref{thm:linm}]
Let $m$ be odd with $m\ge3$, $P$ a finite presentation, $w$ a word over $n_P$ letters, $L=\Lin mPw$
and $q=\minfac m$. Since $m\ne1$, $q$ is prime, and $q\ge3$ by \cref{prop:linof-size}(b). Let
$S=\Red qPw$, so that $L=\LinOf mS$.

(1) By \cref{prop:linof}, $L$ has an operator solution if and only if $S$ has one. By
\cref{thm:modp}(2) at the prime $q$, this holds if and only if $J_S\ne1$, and by
\cref{thm:modp}(1) if and only if $\wrd w\ne1$.

(2) By \cref{prop:linof}, $L$ has a finite-dimensional operator solution if and only if $S$ has one.
By \cref{thm:modp}(5) at $q$, this holds if and only if $J_S$ survives in a finite quotient, and by
\cref{thm:modp}(3) if and only if $\wrd w$ survives in a finite quotient.

(3) and (4) are \cref{prop:linof-size}(c).
\end{proof}

\begin{proof}[Proof of \cref{thm:separating}]
We first prove (2). Let $m$ be odd with $m\ge3$, $L=\Lin m{\bs}{\bsw}$ and
$\Gamma_m=\IG m{\dA L}{\db L}$. By \cref{prop:bs-nontrivial}, $\wrd{\bsw}\ne1$, so $L$ has an
operator solution by \cref{thm:linm}(1), and $\ord J=m$ in $\Gamma_m$ by \cref{prop:order-J},
since $0<m$.

Let $d\in\N$ and let $\varphi\colon\Gamma_m\to\Ud d$ be a homomorphism, and suppose that
$\ord\varphi(J)=m$. Let $q=\minfac m$; it is prime since $m\ne1$, so $q>1$, and $q\ge3$ by
\cref{prop:linof-size}(b). Let $S=\Red q{\bs}{\bsw}$, so that $L=\LinOf mS$. Since $0<m$, $0<q$ and
$q\mid m$, \cref{prop:lin-hom} gives a homomorphism $f\colon\SG S\to\Gamma_m$ with
$f(J_S)=J^{m/q}$. Then $\varphi\circ f\colon\SG S\to\Ud d$ is a homomorphism with
\[
(\varphi\circ f)(J_S)=\varphi(J)^{m/q}\ne1
\]
by \cref{lem:pow-div} applied to $g=\varphi(J)$ and the divisor $q$ of $m$. By
\cref{prop:fin-unitary}, $J_S$ survives in a finite quotient, and by \cref{cor:soundness}, applied
at the prime $q\ge3$, $\wrd{\bsw}$ survives in a finite quotient. This contradicts
\cref{prop:bs-finite}(c). Hence $\ord\varphi(J)\ne m$, which proves (2).

(1) Let $m$ be odd with $m\ge3$ and $L=\Lin m{\bs}{\bsw}$. Then $k=|\cn{cons}_L|$, $n=|V_L|$,
$A=\dA L\in\Z^{k\times n}$ and $b=\db L\in\Z^k$ have the two properties by (2).

(3) Let $p$ be a prime with $p\ge3$ and $S=\Red p{\bs}{\bsw}$. By \cref{prop:bs-nontrivial} and
\cref{cor:completeness}, $J_S\ne1$. By \cref{lem:universal}(b), $(v\mapsto x_v,\,J_S)$ is a solution of $S$
in $\SG S$, so $J_S^p=1$ by condition (i) of \cref{def:solution}. Hence $\ord J_S$ divides the prime
$p$, and $\ord J_S\ne1$ since $J_S\ne1$; so $\ord J_S=p$.

Let $d\in\N$ and let $\varphi\colon\SG S\to\Ud d$ be a homomorphism. If $\varphi(J_S)\ne1$, then
$J_S$ survives in a finite quotient by \cref{prop:fin-unitary}, so $\wrd{\bsw}$ survives in a finite
quotient by \cref{cor:soundness}, contradicting \cref{prop:bs-finite}(c). Hence $\varphi(J_S)=1$.

By \cref{lem:dense}(b) there is an isomorphism $e\colon\SG S\to\IG p{\dA S}{\db S}$ with $e(J_S)=J$.
Isomorphisms preserve orders, so $\ord J=\ord J_S=p$ in $\IG p{\dA S}{\db S}$. Finally, for $d\in\N$
and a homomorphism $\varphi\colon\IG p{\dA S}{\db S}\to\Ud d$, the composite $\varphi\circ e$ is a
homomorphism $\SG S\to\Ud d$, so $\varphi(J)=(\varphi\circ e)(J_S)=1$ by the previous paragraph.
\end{proof}

\begin{corollary}\label{cor:separating-composite}
Let $m\in\N$ be odd with $m\ge3$ and let $q=\minfac m$.
\begin{enumerate}[label=(\alph*)]
\item Let $L=\Lin m{\bs}{\bsw}$ and $\Gamma=\IG m{\dA L}{\db L}$. Then $\varphi(J)^{m/q}=1$ for every
$d\in\N$ and every homomorphism $\varphi\colon\Gamma\to\Ud d$.
\item For every finite presentation $P$ and every word $w$ over $n_P$ letters, with $L=\Lin mPw$,
there is a homomorphism $\varphi\colon\IG m{\dA L}{\db L}\to\Ud1$ with $\ord\varphi(J)=m/q$.
\item With $L$ and $\Gamma$ as in (a), $m/q$ is the largest $k\in\N$ for which there are $d\in\N$ and
a homomorphism $\varphi\colon\Gamma\to\Ud d$ with $\ord\varphi(J)=k$.
\item If $m$ is not prime, then $m/q\ge2$, and, with $\Gamma$ as in (a), there is a homomorphism $\varphi\colon\Gamma\to\Ud1$ with $\varphi(J)\ne1$.
\end{enumerate}
\end{corollary}

\begin{proof}
Since $m\ne1$, $q$ is prime, $q\ge3$ by \cref{prop:linof-size}(b), and $t=m/q$ satisfies $0<t$ and
$t\mid m$.

(a) Let $S=\Red q{\bs}{\bsw}$, so that $L=\LinOf mS$. Since $0<m$, $0<q$ and $q\mid m$,
\cref{prop:lin-hom} gives a homomorphism $f\colon\SG S\to\Gamma$ with $f(J_S)=J^{t}$. By
\cref{thm:separating}(3) at the prime $q$, applied to $\varphi\circ f$,
$\varphi(J)^{t}=(\varphi\circ f)(J_S)=1$.

(b) Let $S=\Red qPw$, so that $L=\LinOf mS$, and let $u\in\Ud1$ be the $1\times1$ matrix with entry $\omega_t$. By
\cref{lem:roots}(a), $\omega_t$ is a primitive $t$-th root of unity, so $\ord u=t$, and $u^m=1$ since
$t\mid m$. Let $Y\colon\LVar S\to\Ud1$ be constant with value $1$. By \cref{def:linof,def:rowcons} every
constraint of $\cn{cons}_L$ is $\czero{\cn o}$, a constraint $\ctri xyz0$, or the last constraint
$\ctri{\sig r{L_r}}{\cn o}{\cn o}{c_r}$ of $\cn{rowCons}_m(r)$ for a row $r$ of $S$. All values of $Y$
are $1$ and commute with $u$, so the first two kinds hold for $(Y,u)$, and the third holds since
$\val c_r=t\cdot\val\rhs_S(r)$ by (E2) of \cref{sec:threeterm}, so that
$u^{\val c_r}=(u^t)^{\val\rhs_S(r)}=1$. Moreover $Y(v)^m=1$ for every $v$. By
\cref{lem:intform}(c) there is a homomorphism $\varphi\colon\IG m{\dA L}{\db L}\to\Ud1$ with
$\varphi(J)=u$, and $\ord\varphi(J)=t$.

(c) By (b) for $P=\bs$ and $w=\bsw$, the value $k=t$ is attained with $d=1$. If $d\in\N$ and
$\varphi\colon\Gamma\to\Ud d$ is a homomorphism with $\ord\varphi(J)=k$, then $k$ divides $t$ by (a),
and $k\le t$ since $0<t$.

(d) Since $m$ is not prime, $q<m$; with $m=qt$ this gives $t\ge2$. By (b) for $P=\bs$ and $w=\bsw$
there is $\varphi$ with $\ord\varphi(J)=t\ne1$.
\end{proof}

\section{Linear systems over \texorpdfstring{$\Zm2$}{Z/2}}\label{sec:binary}

This section constructs, for a finite presentation $P$ and a word $w$, a linear system $\Bin Pw$
over $\Zm2$ and proves for it the four implications that \cref{cor:soundness,cor:completeness}
give for $\Red pPw$ at primes $p\ge3$: if $\wrd w=1$ then $J=1$, if $J$ survives in a finite
quotient then so does $\wrd w$ (\cref{cor:binary-soundness}), and conversely
(\cref{cor:binary-completeness}). The lamps and the control instances are those of \cref{def:indices},
and the data of the control instances are those of \cref{def:cinst}. The control variables are the control variables
$\cn{ctl}(s,c)$ of \cref{def:gvar} at $p=2$ with the coordinate in $\nset{p-1}=\nset1$ omitted, so
that there is one control variable for each side, letter and index. Each
instance of a commutator is enforced by a gadget of seven rows on eight private variables, which
forces its third letter to be the commutator of the first two in every solution
(\cref{prop:gadget-sound}) and can be satisfied by elementary matrices with one private coordinate
(\cref{prop:gadget-complete,prop:gadget-matrix}). The soundness proof passes through an abstract
form of the orbit argument of \cref{sec:soundness} (\cref{lem:prefix-action}). The system $\Bin Pw$
is used in \cref{sec:everymod} as the prime system at the modulus $2$.

Throughout, $P$ is a finite presentation with $n$ generators and $w$ is a word over $n$ letters,
and the notation of \cref{def:prefixes,def:indices,def:cinst} is used.

\subsection{The binary system}

\begin{definition}\label{def:binary}
For $\iota\in\CInst$ let $\ci(\iota)=(\letter\iota,\idx\iota)\in\Letter_P\times\nset4$.
\begin{enumerate}[label=(\roman*)]
\item The set $\Gad$ of \emph{gadgets} consists of the symbols $\cn{ctlg}(\iota)$ for
$\iota\in\CInst$ and $\cn{outg}(\beta,k)$ for $\beta\in\{\cn{true},\cn{false}\}$ and $k\in\nset2$.
\item The set $\BVar$ of variables of the binary system consists of the symbols
\[
\cn{lamp}(x),\ \cn{lc}(x,y),\ \cn{ctl}(s,c),\ \cn{fx}(\iota),\ \cn{lr}(c,c'),\ \cn{end}(i),\
\cn{mid}(\beta),\ \cn{out}(\beta),\ \cn{gad}(g,i')
\]
for $x\in\Lamp$, $(x,y)\in\LampPair$, sides $s$, $c,c'\in\Letter_P\times\nset4$, $\iota\in\CInst$,
$i\in\nset2$, $\beta\in\{\cn{true},\cn{false}\}$, $g\in\Gad$ and $i'\in\nset8$.
\item The \emph{letters} $\mu_g\colon\nset3\to\BVar$ of a gadget $g$ are
\begin{align*}
\mu_{\cn{ctlg}(\iota)}&=\bigl(\cn{ctl}(\cn L,\ci\iota),\ \cn{lamp}(\incoming\iota),\
\cn{lamp}(\fixed\iota)\bigr)&&\text{if }\side\iota=\cn L,\\
\mu_{\cn{ctlg}(\iota)}&=\bigl(\cn{lamp}(\incoming\iota),\ \cn{ctl}(\cn R,\ci\iota),\
\cn{lamp}(\fixed\iota)\bigr)&&\text{if }\side\iota=\cn R,\\
\mu_{\cn{outg}(\beta,0)}&=\bigl(\cn{end}(0),\ \cn{lamp}(0,0,\outPref(\beta)),\
\cn{mid}(\beta)\bigr),\\
\mu_{\cn{outg}(\beta,1)}&=\bigl(\cn{mid}(\beta),\ \cn{end}(1),\ \cn{out}(\beta)\bigr),
\end{align*}
where $\mu_g=(\mu_g(0),\mu_g(1),\mu_g(2))$.
\item The \emph{gadget lists} $\ell_{g,0},\dots,\ell_{g,6}$ of a gadget $g$ are, with
$a_i=\cn{gad}(g,i)$,
\begin{gather*}
\ell_{g,0}=\lst{\mu_g(0),a_0,a_2},\quad \ell_{g,1}=\lst{\mu_g(1),a_1,a_3},\quad
\ell_{g,2}=\lst{\mu_g(0),a_1,a_4},\quad \ell_{g,3}=\lst{a_0,\mu_g(1),a_5},\\
\ell_{g,4}=\lst{a_2,a_3,a_6},\quad \ell_{g,5}=\lst{a_4,a_5,a_7},\quad
\ell_{g,6}=\lst{a_7,a_6,\mu_g(2)}.
\end{gather*}
\item The set $\BRow$ of rows of the binary system consists of the symbols
\[
\cn{lc}(x,y),\ \cn{rel}(r),\ \cn{fx}(\iota),\ \cn{lr}(c,c'),\ \cn{gad}(g,t),\ \cn{readout}
\]
for $(x,y)\in\LampPair$, $r\in\RelIdx_P(w)$, $\iota\in\CInst$, $c,c'\in\Letter_P\times\nset4$,
$g\in\Gad$ and $t\in\nset7$. Their lists $\row^{\mathrm b}(\varrho)$ of pairs in $\BVar\times\Zm2$ are
\begin{align*}
\cn{lc}(x,y)&:\ \lst{(\cn{lamp}(x),1),(\cn{lamp}(y),1),(\cn{lc}(x,y),1)},\\
\cn{rel}(r)&:\ \lst{(\cn{lamp}(0,0,r),1),(\cn{lamp}(0,0,\lst{}),1)},\\
\cn{fx}(\iota)&:\ \lst{(\cn{ctl}(\side\iota,\ci\iota),1),(\cn{lamp}(\fixed\iota),1),
(\cn{fx}(\iota),1)},\\
\cn{lr}(c,c')&:\ \lst{(\cn{ctl}(\cn L,c),1),(\cn{ctl}(\cn R,c'),1),(\cn{lr}(c,c'),1)},\\
\cn{gad}(g,t)&:\ \text{the list }\ell_{g,t}\text{ with every variable }v\text{ replaced by }(v,1),\\
\cn{readout}&:\ \lst{(\cn{out}(\cn{true}),1),(\cn{out}(\cn{false}),1)},
\end{align*}
and their right-hand sides are $\rhs^{\mathrm b}(\cn{readout})=1$ and $\rhs^{\mathrm b}(\varrho)=0$ for
every other row $\varrho$.
\item The \emph{binary system} is the linear system
$\Bin Pw=\cn{ofRaw}(\BVar,\BRow,\row^{\mathrm b},\rhs^{\mathrm b})$ over $\Zm2$ of \cref{def:normrow}.
\end{enumerate}
\end{definition}

For a conjugacy relation $x_ix_jx_i=x_k$, Slofstra adds variables $y_{I1},\dots,y_{I7}$ and the
equations $x_i+y_{I1}+y_{I2}=0$, $x_j+y_{I2}+y_{I3}=0$, $y_{I3}+y_{I4}+y_{I5}=0$,
$x_i+y_{I5}+y_{I6}=0$, $x_k+y_{I6}+y_{I7}=0$ and $y_{I1}+y_{I4}+y_{I7}=0$ \cite[proof of
Proposition~4.2 and equation~(4.1), p.~18]{Slofstra2019}.

\subsection{The gadget}

\begin{lemma}\label{lem:involutions}
Let $H$ be a group.
\begin{enumerate}[label=(\alph*)]
\item Let $M$ be a monoid, $\alpha$ a set, $f\colon\alpha\to M$ a map and $\ell$ a list of elements of
$\alpha$ such that $f(a)\cm f(b)$ whenever $a$ occurs in $\ell$ at an earlier position than $b$. Then
$f(a)\cm f(b)$ for all entries $a,b$ of $\ell$.
\item For $x,y,z\in H$, the entries of $\lst{x,y,z}$ pairwise commute and have product $1$ if and
only if $x\cm y$, $y\cm z$, $x\cm z$ and $xyz=1$.
\item If $x\in H$ and $x^2=1$, then $\inv x=x$.
\item If $x,y,z\in H$, $x^2=1$, $y^2=1$, $x\cm y$, $y\cm z$, $x\cm z$ and $xyz=1$, then $z=xy$.
\item If $x,y\in H$, $x^2=1$, $y^2=1$ and $x\cm y$, then $x\cm y$, $y\cm xy$, $x\cm xy$,
$xy\cdot xy=1$ and $(xy)^2=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Induction on the hypothesis along $\ell$. For the empty list there is nothing to prove. Let
$\ell$ consist of $a$ followed by $\ell'$, where $f(a)\cm f(b)$ for every entry $b$ of $\ell'$ and the
claim holds for $\ell'$. Let $x,y$ be entries of $\ell$. If $x=a$ and $y=a$, then $f(x)=f(y)$. If
$x=a$ and $y$ is an entry of $\ell'$, the hypothesis gives $f(x)\cm f(y)$, and if $x$ is an entry of
$\ell'$ and $y=a$, it gives $f(y)\cm f(x)$. If both are entries of $\ell'$, the induction hypothesis
applies.

(b) If the entries pairwise commute, then in particular $x\cm y$, $y\cm z$ and $x\cm z$, and the
product of the list is $xyz$. Conversely, the three commutations say that $\mathrm{id}(a)\cm\mathrm{id}(b)$
whenever $a$ precedes $b$ in $\lst{x,y,z}$, so (a) gives that all entries pairwise commute, and the
product is $xyz=1$.

(c) $x\cdot x=x^2=1$.

(d) From $xyz=1$, $z=(xy)^{-1}=\inv y\inv x=yx$ by (c), and $yx=xy$.

(e) The first claim is the hypothesis. From $x\cm y$ we get $y\cm xy$ and $x\cm xy$. Further
$xy\cdot xy=x(yx)y=x(xy)y=x^2y^2=1$, and $(xy)^2=xy\cdot xy$.
\end{proof}

For elements $A,B,Z$ of a group and $a=(a_0,\dots,a_7)$ we write $\nu_0,\dots,\nu_6$ for the lists
\begin{gather*}
\nu_0=\lst{A,a_0,a_2},\quad \nu_1=\lst{B,a_1,a_3},\quad \nu_2=\lst{A,a_1,a_4},\quad
\nu_3=\lst{a_0,B,a_5},\\
\nu_4=\lst{a_2,a_3,a_6},\quad \nu_5=\lst{a_4,a_5,a_7},\quad \nu_6=\lst{a_7,a_6,Z},
\end{gather*}
and $\nu_t(A,B,Z;a)$ when the arguments are to be named.

\begin{proposition}\label{prop:gadget-sound}
Let $H$ be a group and $A,B,Z,a_0,\dots,a_7\in H$ with $A^2=1$, $B^2=1$ and $a_i^2=1$ for every
$i\in\nset8$. Suppose that for every $t\in\nset7$ the entries of $\nu_t(A,B,Z;a)$ pairwise commute
and have product $1$. Then $Z=[A,B]$.
\end{proposition}

\begin{proof}
By \cref{lem:involutions}(b), the hypothesis for $\nu_t$ gives the three commutations of its
entries and the product $1$. Then \cref{lem:involutions}(d) applied to $\nu_0,\dots,\nu_6$ gives
\[
a_2=Aa_0,\quad a_3=Ba_1,\quad a_4=Aa_1,\quad a_5=a_0B,\quad a_6=a_2a_3,\quad a_7=a_4a_5,\quad
Z=a_7a_6.
\]
Using $a_2\cm a_3$ (from $\nu_4$) and $A\cm a_1$ (from $\nu_2$),
\[
a_6=a_2a_3=a_3a_2=Ba_1Aa_0=BAa_1a_0.
\]
Using $a_0\cm B$ (from $\nu_3$) and $B\cm a_1$ (from $\nu_1$),
\[
a_7=a_4a_5=Aa_1a_0B=Aa_1Ba_0=ABa_1a_0.
\]
Since $a_6^2=1$, $a_6=\inv{a_6}$ by \cref{lem:involutions}(c), and
\[
Z=a_7a_6=a_7\inv{a_6}=ABa_1a_0(BAa_1a_0)^{-1}=AB\inv A\inv B=[A,B].\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:gadget-complete}
Let $H$ be a group and $A,A',B,B'\in H$ with $A^2=A'^2=B^2=B'^2=1$, $A\cm A'$, $B\cm B'$, $A\cm B'$,
$A'\cm B$ and $[A',B']=[A,B]$, and such that $c=[A,B]$ satisfies $c\cm A$, $c\cm A'$, $c\cm B$,
$c\cm B'$ and $c^2=1$. Let
\[
\gadA(A,A',B,B')=\bigl(A',\ B',\ AA',\ BB',\ AB',\ A'B,\ AA'\cdot BB',\ AB'\cdot A'B\bigr),
\]
indexed by $\nset8$. Then every entry of $\gadA(A,A',B,B')$ has square $1$, and for every
$t\in\nset7$ the entries of $\nu_t(A,B,c;\gadA(A,A',B,B'))$ pairwise commute and have product $1$.
\end{proposition}

\begin{proof}
Write $a=\gadA(A,A',B,B')$. By \cref{lem:involutions}(c), $\inv c=c$. From
$c=AB\inv A\inv B$ we get $BA=\inv c AB=cAB$, and from $c=[A',B']=A'B'\inv{A'}\inv{B'}$ we get
$B'A'=cA'B'$. Also $cc=c^2=1$.

\Cref{lem:involutions}(e) applied to the commuting pairs $(A,A')$, $(B,B')$, $(A,B')$, $(A',B)$ gives
the three commutations and the product $1$ for $\lst{A,A',AA'}$, $\lst{B,B',BB'}$,
$\lst{A,B',AB'}$ and $\lst{A',B,A'B}$, and $(AA')^2=(BB')^2=(AB')^2=(A'B)^2=1$. These lists are
$\nu_0,\nu_1,\nu_2,\nu_3$, since $a_0=A'$, $a_1=B'$, $a_2=AA'$, $a_3=BB'$, $a_4=AB'$, $a_5=A'B$, and by
\cref{lem:involutions}(b) the three commutations and the product $1$ are the claims for each of them;
the same applies to $\nu_4$ and $\nu_5$ below.

Next, $AA'\cm BB'$. Indeed, using $A'B=BA'$, $A'B'=\inv c B'A'$, the centrality of $\inv c$ with
respect to $A$ and $B$, $AB=\inv c BA$, $\inv c\inv c=(cc)^{-1}=1$ and $AB'=B'A$,
\begin{align*}
AA'BB'&=ABA'B'=AB\inv c B'A'=\inv c ABB'A'=\inv c\inv c BAB'A'\\
&=BAB'A'=BB'AA'.
\end{align*}
\Cref{lem:involutions}(e) for $(AA',BB')$ gives the claims for $\nu_4=\lst{AA',BB',AA'BB'}$ and
$(AA'BB')^2=1$. Further, with $S=AA'BB'$, which commutes with $c$ since $c$ commutes with $A,A',B,B'$,
\begin{align*}
AB'\cdot A'B&=A(B'A')B=AcA'B'B=cAA'BB'=cS,\\
A'B\cdot AB'&=A'(BA)B'=A'cABB'=cA'ABB'=cS,
\end{align*}
using $B'A'=cA'B'$, $cA=Ac$, $B'B=BB'$, respectively $BA=cAB$, $cA'=A'c$, $A'A=AA'$. Hence
$AB'\cm A'B$, and \cref{lem:involutions}(e) for $(AB',A'B)$ gives the claims for
$\nu_5=\lst{AB',A'B,AB'A'B}$ and $(AB'A'B)^2=1$. So all eight entries of $a$ have square $1$.

Finally $\nu_6=\lst{a_7,a_6,c}$ with $a_7=cS$ and $a_6=S$. We have $a_7a_6=cS^2=c$, since $S^2=1$;
$a_7\cm a_6$ since $cS\cdot S=S\cdot cS$; $a_6\cm c$; $a_7\cm c$; and $a_7a_6c=c^2=1$. By
\cref{lem:involutions}(b) this gives the claims for $\nu_6$.
\end{proof}

\subsection{Soundness at the modulus two}

\begin{lemma}\label{lem:binary-rows}
\begin{enumerate}[label=(\alph*)]
\item For all $g,g'\in\Gad$, $i\in\nset3$ and $k\in\nset8$, $\mu_g(i)\ne\cn{gad}(g',k)$.
\item For every row $\varrho\in\BRow$, the first components of $\row^{\mathrm b}(\varrho)$ are pairwise
distinct and its second components are nonzero.
\item For every row $\varrho\in\BRow$, $\row_{\Bin Pw}(\varrho)=\row^{\mathrm b}(\varrho)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{def:binary}(iii), every letter $\mu_g(i)$ is of the form $\cn{ctl}(\cdot)$,
$\cn{lamp}(\cdot)$, $\cn{end}(\cdot)$, $\cn{mid}(\cdot)$ or $\cn{out}(\cdot)$, never $\cn{gad}(\cdot)$.

(b) Every second component is $1\ne0$ in $\Zm2$. For $\cn{lc}(x,y)$ the first components are
distinct since $x\ne y$ and the third has another constructor. For $\cn{rel}(r)$, $r\ne\lst{}$ since
$r\in\RelIdx_P(w)$, so $\cn{lamp}(0,0,r)\ne\cn{lamp}(0,0,\lst{})$. For $\cn{fx}(\iota)$
the first components have distinct constructors. For $\cn{lr}(c,c')$ the third has another
constructor than the first two, and $\cn{ctl}(\cn L,c)\ne\cn{ctl}(\cn R,c')$ since $\cn L\ne\cn R$. For
$\cn{readout}$, $\cn{out}(\cn{true})\ne\cn{out}(\cn{false})$. For $\cn{gad}(g,t)$ with $t\in\{0,1,2,3,6\}$, the list
$\ell_{g,t}$ consists of one letter of $g$ and two variables $\cn{gad}(g,i)$ with distinct indices
$i$, and the letter is not a variable $\cn{gad}(\cdot)$ by (a); for $t\in\{4,5\}$ it consists of
three variables $\cn{gad}(g,i)$ with distinct indices.

(c) By (b) and \cref{lem:normal-rows}(c).
\end{proof}

\begin{lemma}\label{lem:binary-sol}
Let $H$ be a group and $(X,j)$ a solution of $\Bin Pw$ in $H$.
\begin{enumerate}[label=(\alph*)]
\item For every row $\varrho\in\BRow$ and all entries $(u,a)$, $(v,b)$ of $\row^{\mathrm b}(\varrho)$,
$X(u)\cm X(v)$.
\item For every row $\varrho\in\BRow$,
$\prod_{(v,a)\in\row^{\mathrm b}(\varrho)}X(v)^{\val a}=j^{\val\rhs^{\mathrm b}(\varrho)}$.
\item If $\varrho\in\BRow$ and $x,y,z\in\BVar$ satisfy
$\row^{\mathrm b}(\varrho)=\lst{(x,1),(y,1),(z,1)}$, then $X(x)\cm X(y)$.
\item For every gadget $g$ and every $t\in\nset7$, the entries of the list
$\nu_t\bigl(X(\mu_g(0)),X(\mu_g(1)),X(\mu_g(2));(X(\cn{gad}(g,i)))_{i\in\nset8}\bigr)$ pairwise commute and
have product $1$.
\item For every gadget $g$, $X(\mu_g(2))=[X(\mu_g(0)),X(\mu_g(1))]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (b) are conditions (iii) and (iv) of \cref{def:solution} for the row $\varrho$, since
$\row_{\Bin Pw}(\varrho)=\row^{\mathrm b}(\varrho)$ by \cref{lem:binary-rows}(c) and
$\rhs_{\Bin Pw}(\varrho)=\rhs^{\mathrm b}(\varrho)$.

(c) By (a) for the entries $(x,1)$ and $(y,1)$.

(d) The list of values $\lst{X(v)}_{v\in\ell_{g,t}}$ is the list
$\nu_t\bigl(X(\mu_g(0)),X(\mu_g(1)),X(\mu_g(2));(X(\cn{gad}(g,i)))_i\bigr)$, by comparing
\cref{def:binary}(iv) with the definition of $\nu_t$. The row $\cn{gad}(g,t)$ has the list $\ell_{g,t}$
with coefficients $1$ and right-hand side $0$. By (a) its values pairwise commute, and by (b), with
$\val1=1$ (\cref{prop:canon}(a)), their product is $j^{\val0}=1$.

(e) The values of all variables have square $1$ by condition (i) of \cref{def:solution} at $q=2$.
\Cref{prop:gadget-sound} with $A=X(\mu_g(0))$, $B=X(\mu_g(1))$, $Z=X(\mu_g(2))$ and
$a_i=X(\cn{gad}(g,i))$ applies by (d).
\end{proof}

\begin{lemma}\label{lem:binary-instance}
Let $H$ be a group and $(X,j)$ a solution of $\Bin Pw$ in $H$.
\begin{enumerate}[label=(\alph*)]
\item $X(v)^{-1}=X(v)$ for every $v\in\BVar$.
\item For every $\iota\in\CInst$, with $g=X(\cn{ctl}(\side\iota,\ci\iota))$,
$F=X(\cn{lamp}(\fixed\iota))$ and $I=X(\cn{lamp}(\incoming\iota))$, one has $g\cm F$ and $[g,I]=F$.
\item $X(\cn{lamp}(x))\cm X(\cn{lamp}(y))$ for all $x,y\in\Lamp$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $X(v)^2=1$ by condition (i) of \cref{def:solution}, and \cref{lem:involutions}(c).

(b) The list of the row $\cn{fx}(\iota)$ is
$\lst{(\cn{ctl}(\side\iota,\ci\iota),1),(\cn{lamp}(\fixed\iota),1),(\cn{fx}(\iota),1)}$, so $g\cm F$ by
\cref{lem:binary-sol}(c). \Cref{lem:binary-sol}(e) for the gadget $\cn{ctlg}(\iota)$ gives
$X(\mu(2))=[X(\mu(0)),X(\mu(1))]$ with $\mu=\mu_{\cn{ctlg}(\iota)}$. If $\iota=\cn{left}(l,k)$, the side is
$\cn L$ and this reads $F=[g,I]$. If $\iota=\cn{right}(d,k)$, the side is $\cn R$ and this reads
$F=[I,g]$; then $[g,I]=[I,g]^{-1}=\inv F=F$ by (a).

(c) If $x=y$ there is nothing to prove. Otherwise $(x,y)\in\LampPair$, and the row $\cn{lc}(x,y)$ has
the list $\lst{(\cn{lamp}(x),1),(\cn{lamp}(y),1),(\cn{lc}(x,y),1)}$, so \cref{lem:binary-sol}(c)
applies.
\end{proof}

\begin{definition}\label{def:binary-letterop}
Let $H$ be a group and $X\colon\BVar\to H$. For a side $s$, $l\in\Letter_P$ and $k\in\nset4$ let
$g^X_{s,l,k}=X(\cn{ctl}(s,(l,k)))$, and let
\[
\letterOp^{(2)}_X(s,l)=g^X_{s,l,2}\,g^X_{s,l,3}\,g^X_{s,l,2}\,g^X_{s,l,0}\,g^X_{s,l,1}\,g^X_{s,l,0}.
\]
For $b\in\Pref_P(w)$ we write $h_b=X(\cn{lamp}(0,0,b))$.
\end{definition}

\begin{lemma}\label{lem:binary-letter-ops}
Let $H$ be a group and $(X,j)$ a solution of $\Bin Pw$ in $H$.
\begin{enumerate}[label=(\alph*)]
\item For every $l\in\Letter_P$, $\cj_{\letterOp^{(2)}_X(\cn L,l)}(h_{\lst{}})=h_{\lst l}$.
\item For every $d\in\NPref_P(w)$, $\cj_{\letterOp^{(2)}_X(\cn R,\lastl d)}(h_{\dropl d})=h_d$.
\item For all $l,l'\in\Letter_P$, $\letterOp^{(2)}_X(\cn L,l)\cm\letterOp^{(2)}_X(\cn R,l')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a), (b) Let $\iota_k=\cn{left}(l,k)$, respectively $\iota_k=\cn{right}(d,k)$, for $k\in\nset4$. These
control instances have the same side $s$ ($\cn L$, respectively $\cn R$), the same letter ($l$,
respectively $\lastl d$), the same source $a$ ($\lst{}$, respectively $\dropl d$) and the same target
$b$ ($\lst l$, respectively $d$), and $\ci\iota_k=(\letter\iota_k,k)$. Put $u=h_a$,
$v=X(\cn{lamp}(\vLamp(s,a)))$, $u'=h_b$ and $g_k=X(\cn{ctl}(s,\ci\iota_k))$, so that the letter
operator in question is $g_2g_3g_2g_0g_1g_0$. By the table of \cref{def:cinst}, the fixed lamps of
$\iota_0,\iota_1,\iota_2,\iota_3$ are $(0,0,a)$, $\vLamp(s,a)$, $(0,0,b)$, $\vLamp(s,a)$ and the
incoming lamps are $\vLamp(s,a)$, $(0,0,a)$, $\vLamp(s,a)$, $(0,0,b)$. Hence
\cref{lem:binary-instance}(b) for $\iota_0,\dots,\iota_3$ gives
\[
g_0\cm u,\ [g_0,v]=u;\qquad [g_1,u]=v;\qquad g_2\cm u',\ [g_2,v]=u';\qquad g_3\cm v,\ [g_3,u']=v,
\]
and $u=\inv u$, $v=\inv v$ by \cref{lem:binary-instance}(a), so $[g_0,v]=\inv u$ and $[g_3,u']=\inv v$.
Further $u\cm v$ and $v\cm u'$ by \cref{lem:binary-instance}(c). By \cref{lem:six-fold}(b),
$\cj_{g_2g_3g_2g_0g_1g_0}(u)=u'$, which is (a), respectively (b).

(c) For $k,k'\in\nset4$ the row $\cn{lr}((l,k),(l',k'))$ has the list
$\lst{(\cn{ctl}(\cn L,(l,k)),1),(\cn{ctl}(\cn R,(l',k')),1),(\cn{lr}((l,k),(l',k')),1)}$, so
$g^X_{\cn L,l,k}\cm g^X_{\cn R,l',k'}$ by \cref{lem:binary-sol}(c). Hence each $g^X_{\cn L,l,k}$
commutes with the product $\letterOp^{(2)}_X(\cn R,l')$ of such elements, and then so does the product
$\letterOp^{(2)}_X(\cn L,l)$.
\end{proof}

The next lemma carries out the orbit argument of \cref{lem:words,thm:soundness} for arbitrary maps
$\mathsf L$, $\mathsf R$ and $\mathsf x$ with the properties (i) to (iv) below. For
maps $\mathsf L,\mathsf R\colon\Letter_P\to H$ and a word $b=\lst{l_0,\dots,l_{k-1}}$ over $n$
letters we write
\[
\leftWord(b)=\mathsf L(l_0)\cdots\mathsf L(l_{k-1}),\qquad
\rightWord(b)=\mathsf R(l_{k-1})\cdots\mathsf R(l_0),
\]
so that $\leftWord(\lst{})=\rightWord(\lst{})=1$, $\leftWord(\lst lb)=\mathsf L(l)\leftWord(b)$,
$\rightWord(\lst lb)=\rightWord(b)\mathsf R(l)$ and $\rightWord(b\lst l)=\mathsf R(l)\rightWord(b)$.

\begin{lemma}\label{lem:prefix-action}
Let $H$ be a group, $\mathsf L,\mathsf R\colon\Letter_P\to H$ and $\mathsf x\colon\Pref_P(w)\to H$
such that
\begin{enumerate}[label=(\roman*)]
\item $\mathsf L(l)\cm\mathsf R(l')$ for all $l,l'\in\Letter_P$;
\item $\cj_{\mathsf L(l)}(\mathsf x_{\lst{}})=\mathsf x_{\lst l}$ for every $l\in\Letter_P$;
\item $\cj_{\mathsf R(\lastl d)}(\mathsf x_{\dropl d})=\mathsf x_d$ for every $d\in\NPref_P(w)$;
\item $\mathsf x_r=\mathsf x_{\lst{}}$ for every word $r$ of the list $\relWords_P$ with $r\ne\lst{}$.
\end{enumerate}
Then there are a subset $O\subseteq H$ and a homomorphism $\psi\colon\Grp(P)\to\Sym(O)$ such that
$\psi(\wrd w)=1$ implies $\mathsf x_w=\mathsf x_{\lst{}}$.
\end{lemma}

\begin{proof}
All words $\lst l$, $\dropl d$, $r$ and $w$ occurring in the hypotheses and the conclusion lie in
$\Pref_P(w)$ by \cref{lem:prefixes}. We use the identities of \cref{lem:six-fold}(a) throughout.

Step 1. For every letter $l$ and every word $b$, $\mathsf L(l)\cm\rightWord(b)$, since
$\mathsf L(l)$ commutes with every factor of $\rightWord(b)$ by (i); and for all words $a,b$,
$\leftWord(a)\cm\rightWord(b)$, since every factor of $\leftWord(a)$ commutes with $\rightWord(b)$.

Step 2. For every letter $l$,
$\cj_{\mathsf L(l)}(\mathsf x_{\lst{}})=\cj_{\mathsf R(l)}(\mathsf x_{\lst{}})$. Indeed, the left side is
$\mathsf x_{\lst l}$ by (ii); and $d=\lst l\in\NPref_P(w)$ has $\lastl d=l$ and $\dropl d=\lst{}$,
so (iii) gives $\cj_{\mathsf R(l)}(\mathsf x_{\lst{}})=\mathsf x_{\lst l}$.

Step 3. For every word $b$,
$\cj_{\leftWord(b)}(\mathsf x_{\lst{}})=\cj_{\rightWord(b)}(\mathsf x_{\lst{}})$, by induction on $b$. For
$b=\lst{}$ both sides are $\mathsf x_{\lst{}}$. For $\lst lb$, using the induction hypothesis,
Step 1 and Step 2,
\begin{align*}
\cj_{\leftWord(\lst lb)}(\mathsf x_{\lst{}})
&=\cj_{\mathsf L(l)}\bigl(\cj_{\leftWord(b)}(\mathsf x_{\lst{}})\bigr)
=\cj_{\mathsf L(l)}\bigl(\cj_{\rightWord(b)}(\mathsf x_{\lst{}})\bigr)
=\cj_{\rightWord(b)}\bigl(\cj_{\mathsf L(l)}(\mathsf x_{\lst{}})\bigr)\\
&=\cj_{\rightWord(b)}\bigl(\cj_{\mathsf R(l)}(\mathsf x_{\lst{}})\bigr)
=\cj_{\rightWord(b)\mathsf R(l)}(\mathsf x_{\lst{}})=\cj_{\rightWord(\lst lb)}(\mathsf x_{\lst{}}).
\end{align*}

Step 4. For every $b\in\Pref_P(w)$, $\cj_{\rightWord(b)}(\mathsf x_{\lst{}})=\mathsf x_b$, by induction on
the length of $b$, removing the last letter. For $b=\lst{}$, $\rightWord(b)=1$. Let
$b\lst l\in\Pref_P(w)$. Then $b=\dropl(b\lst l)\in\Pref_P(w)$ by \cref{lem:prefixes}, and
$d=b\lst l\in\NPref_P(w)$ has $\lastl d=l$ and $\dropl d=b$, so by the induction hypothesis and (iii)
\[
\cj_{\rightWord(b\lst l)}(\mathsf x_{\lst{}})=\cj_{\mathsf R(l)}\bigl(\cj_{\rightWord(b)}(\mathsf x_{\lst{}})\bigr)
=\cj_{\mathsf R(l)}(\mathsf x_b)=\mathsf x_{b\lst l}.
\]

Step 5. For every word $r$ of $\relWords_P$ and every word $b$,
$\cj_{\leftWord(r)}\bigl(\cj_{\rightWord(b)}(\mathsf x_{\lst{}})\bigr)=\cj_{\rightWord(b)}(\mathsf x_{\lst{}})$.
By Step 1, Step 3 and Step 4 (as $r\in\Pref_P(w)$), the left side is
\[
\cj_{\rightWord(b)}\bigl(\cj_{\leftWord(r)}(\mathsf x_{\lst{}})\bigr)
=\cj_{\rightWord(b)}\bigl(\cj_{\rightWord(r)}(\mathsf x_{\lst{}})\bigr)=\cj_{\rightWord(b)}(\mathsf x_r),
\]
and $\mathsf x_r=\mathsf x_{\lst{}}$: trivially if $r=\lst{}$, and by (iv) otherwise.

Step 6. Let $O=\{\cj_{\rightWord(b)}(\mathsf x_{\lst{}}):b\text{ a word over }n\text{ letters}\}$. For a
letter $l$ and a word $b$, Step 3 for $b$ and for $\lst lb$ gives
\[
\cj_{\mathsf L(l)}\bigl(\cj_{\rightWord(b)}(\mathsf x_{\lst{}})\bigr)
=\cj_{\mathsf L(l)\leftWord(b)}(\mathsf x_{\lst{}})=\cj_{\leftWord(\lst lb)}(\mathsf x_{\lst{}})
=\cj_{\rightWord(\lst lb)}(\mathsf x_{\lst{}}),
\]
so $\cj_{\mathsf L(l)}$ maps $O$ into $O$. For $i\in\nset n$ and $\varepsilon\in\{\cn{true},\cn{false}\}$,
with $\bar\varepsilon$ the other value, the word $\lst{(i,\varepsilon),(i,\bar\varepsilon)}$ belongs to
$\relWords_P$ and its left word is $\mathsf L(i,\varepsilon)\mathsf L(i,\bar\varepsilon)$; so Step 5
gives $\cj_{\mathsf L(i,\varepsilon)}(\cj_{\mathsf L(i,\bar\varepsilon)}(y))=y$ for every $y\in O$.
Hence for $i\in\nset n$ the map $\pi_i\colon O\to O$, $y\mapsto\cj_{\mathsf L(i,\cn{true})}(y)$, is a
bijection with inverse $y\mapsto\cj_{\mathsf L(i,\cn{false})}(y)$.

Step 7. Let $\Psi\colon F_n\to\Sym(O)$ be the homomorphism with $\Psi(x_i)=\pi_i$. For every word $b$
over $n$ letters and every $y\in O$, $\Psi([b])(y)=\cj_{\leftWord(b)}(y)$, by induction on $b$: for
$b=\lst{}$ both sides are $y$; for $\lst{(i,\varepsilon)}b$, $\Psi([\lst{(i,\varepsilon)}b])(y)$ is
$\Psi(x_i)$, respectively $\Psi(x_i)^{-1}=\inv{\pi_i}$, applied to $\Psi([b])(y)$, that is
$\cj_{\mathsf L(i,\varepsilon)}(\cj_{\leftWord(b)}(y))=\cj_{\leftWord(\lst{(i,\varepsilon)}b)}(y)$.

Step 8. For every relator $u\in\cn{rels}_P$, $\Psi([u])=1$: every $y\in O$ is
$\cj_{\rightWord(b)}(\mathsf x_{\lst{}})$ for a word $b$, $u$ is a word of $\relWords_P$, and Steps 7 and 5
give $\Psi([u])(y)=\cj_{\leftWord(u)}(y)=y$. Hence $\Psi$ induces a homomorphism
$\psi\colon\Grp(P)\to\Sym(O)$ with $\psi(\wrd b)=\Psi([b])$ for every word $b$.

Step 9. Assume $\psi(\wrd w)=1$. The element $\mathsf x_{\lst{}}=\cj_{\rightWord(\lst{})}(\mathsf x_{\lst{}})$
lies in $O$, so by Step 7, Step 3 and Step 4 for $w\in\Pref_P(w)$,
\[
\mathsf x_{\lst{}}=\psi(\wrd w)(\mathsf x_{\lst{}})=\cj_{\leftWord(w)}(\mathsf x_{\lst{}})
=\cj_{\rightWord(w)}(\mathsf x_{\lst{}})=\mathsf x_w.\qedhere
\]
\end{proof}

\begin{theorem}\label{thm:binary-soundness}
Let $H$ be a group and $(X,j)$ a solution of $\Bin Pw$ in $H$.
\begin{enumerate}[label=(\alph*)]
\item The maps $\mathsf L=\letterOp^{(2)}_X(\cn L,\cdot)$, $\mathsf R=\letterOp^{(2)}_X(\cn R,\cdot)$
and $\mathsf x\colon b\mapsto h_b$ satisfy the hypotheses (i) to (iv) of \cref{lem:prefix-action}.
\item There are a subset $O\subseteq H$ and a homomorphism $\psi\colon\Grp(P)\to\Sym(O)$ such that
$\psi(\wrd w)=1$ implies $j=1$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Hypotheses (i), (ii) and (iii) are \cref{lem:binary-letter-ops}(c), (a) and (b). For (iv), let
$r$ be a word of $\relWords_P$ with $r\ne\lst{}$. Then $r\in\Pref_P(w)$ by \cref{lem:prefixes}, so
$r\in\RelIdx_P(w)$, and the row $\cn{rel}(r)$ with right-hand side $0$ gives, by
\cref{lem:binary-sol}(b) and $\val1=1$, $h_rh_{\lst{}}=1$. Hence $h_r=h_{\lst{}}^{-1}=h_{\lst{}}$ by
\cref{lem:binary-instance}(a).

(b) Let $O$ and $\psi$ be given by \cref{lem:prefix-action} for the data of (a), and assume
$\psi(\wrd w)=1$, so that $h_w=h_{\lst{}}$. For $\beta\in\{\cn{true},\cn{false}\}$,
\cref{lem:binary-sol}(e) for the gadgets $\cn{outg}(\beta,0)$ and $\cn{outg}(\beta,1)$ gives
\[
X(\cn{mid}(\beta))=[X(\cn{end}(0)),h_{\outPref(\beta)}],\qquad
X(\cn{out}(\beta))=[X(\cn{mid}(\beta)),X(\cn{end}(1))].
\]
Since $\outPref(\cn{true})=w$ and $\outPref(\cn{false})=\lst{}$, the first identity and $h_w=h_{\lst{}}$
give $X(\cn{mid}(\cn{true}))=X(\cn{mid}(\cn{false}))$, and then the second gives
$X(\cn{out}(\cn{true}))=X(\cn{out}(\cn{false}))$. The row $\cn{readout}$ has right-hand side $1$, so
\cref{lem:binary-sol}(b) and $\val1=1$ give $X(\cn{out}(\cn{true}))X(\cn{out}(\cn{false}))=j$. Hence
$j=X(\cn{out}(\cn{false}))^2=1$ by condition (i) of \cref{def:solution}.
\end{proof}

\begin{corollary}\label{cor:binary-soundness}
Let $S=\Bin Pw$. If $\wrd w=1$ in $\Grp(P)$, then $J_S=1$ in $\SG S$. If $J_S$ survives in a finite
quotient, then $\wrd w$ survives in a finite quotient.
\end{corollary}

\begin{proof}
The pair $(v\mapsto x_v,J_S)$ is a solution of $S$ in $\SG S$ (\cref{lem:universal}(b)). Let $O$ and
$\psi$ be given by \cref{thm:binary-soundness}(b) for it. If $\wrd w=1$, then $\psi(\wrd w)=\psi(1)=1$,
so $J_S=1$.

Let $F$ be a finite group and $\varphi\colon\SG S\to F$ a homomorphism with $\varphi(J_S)\ne1$. Then
$(v\mapsto\varphi(x_v),\varphi(J_S))$ is a solution of $S$ in $F$ (\cref{lem:universal}(b),(c)). Let
$O\subseteq F$ and $\psi\colon\Grp(P)\to\Sym(O)$ be given by \cref{thm:binary-soundness}(b) for it. The
set $O$ is finite, so $\Sym(O)$ is finite: a permutation is determined by its underlying map
$O\to O$, and there are finitely many such maps. If $\psi(\wrd w)=1$, then $\varphi(J_S)=1$, a
contradiction; so $\psi(\wrd w)\ne1$, and $\wrd w$ survives in a finite quotient, since $\psi$ is a
homomorphism into the finite group $\Sym(O)$ (\cref{def:survives}).
\end{proof}

\subsection{Completeness at the modulus two}

\begin{definition}\label{def:binary-assign}
Let $Q$ be a group, $\chi\colon\Grp(P)\to Q$ a homomorphism, $K=(\Zm2)[Q]$ and $T_b\in K^\times$ as in
\cref{lem:group-ring} at $p=2$; we write $T_b$ also for its underlying element of $K$, $T_x=T_b$ for a
lamp $x=(i,j,b)$ and $T_l=T_{\lst l}$ for a letter $l$. Let $\mathrm{si}$ and $\mathrm{ei}$ be as in
\cref{lem:coords}.
\begin{enumerate}[label=(\roman*)]
\item The finite set $\Coord^{\mathrm b}$ of \emph{binary coordinates} consists of the symbols
$\cn r_0,\cn r_1,\cn c_0,\cn c_1,\cn s,\cn t$ and $\cn h_g$ for $g\in\Gad$. For $k\in\nset4$ let
\[
\stc(\cn L,k)=\cn r_{\mathrm{si}(k)},\quad \enc(\cn L,k)=\cn r_{\mathrm{ei}(k)},\quad
\stc(\cn R,k)=\cn c_{\mathrm{ei}(k)},\quad \enc(\cn R,k)=\cn c_{\mathrm{si}(k)}.
\]
\item For $l\in\Letter_P$ and $k\in\nset4$ the \emph{binary control coefficient} $\bc(l,k)\in K$ is
$1$ if $k\in\{0,1\}$, $T_l$ if $k=2$, and the underlying element of the inverse $T_l^{-1}$ in
$K^\times$ if $k=3$.
\item For a gadget $g$ the coordinates $d^0_g,d^1_g,d^2_g\in\Coord^{\mathrm b}$ and the elements
$U_g,V_g\in K$ are
\begin{center}
\begin{tabular}{cccccc}
\toprule
$g$ & $d^0_g$ & $d^1_g$ & $d^2_g$ & $U_g$ & $V_g$\\
\midrule
$\cn{ctlg}(\cn{left}(l,k))$ & $\stc(\cn L,k)$ & $\enc(\cn L,k)$ & $\cn c_0$ & $\bc(l,k)$ &
$T_{\incoming\cn{left}(l,k)}$\\
$\cn{ctlg}(\cn{right}(d,k))$ & $\cn r_0$ & $\stc(\cn R,k)$ & $\enc(\cn R,k)$ &
$T_{\incoming\cn{right}(d,k)}$ & $\bc(\lastl d,k)$\\
$\cn{outg}(\beta,0)$ & $\cn s$ & $\cn r_0$ & $\cn c_0$ & $1$ & $T_{\outPref(\beta)}$\\
$\cn{outg}(\beta,1)$ & $\cn s$ & $\cn c_0$ & $\cn t$ & $T_{\outPref(\beta)}$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
\item In $\GL_{\Coord^{\mathrm b}}(K)$ let, for $x=(i,j,b)\in\Lamp$, a side $s$ and
$c=(l,k)\in\Letter_P\times\nset4$,
\[
\Lambda^{\mathrm b}(x)=x_{\cn r_i\cn c_j}(T_b),\qquad
\Xi^{\mathrm b}(s,c)=x_{\stc(s,k)\,\enc(s,k)}(\bc(l,k)),
\]
and the \emph{binary assignment} $\assign^{\mathrm b}_\chi\colon\BVar\to\GL_{\Coord^{\mathrm b}}(K)$ is
\begin{gather*}
\assign^{\mathrm b}_\chi(\cn{lamp}(x))=\Lambda^{\mathrm b}(x),\quad
\assign^{\mathrm b}_\chi(\cn{lc}(x,y))=\Lambda^{\mathrm b}(x)\Lambda^{\mathrm b}(y),\quad
\assign^{\mathrm b}_\chi(\cn{ctl}(s,c))=\Xi^{\mathrm b}(s,c),\\
\assign^{\mathrm b}_\chi(\cn{fx}(\iota))=\Xi^{\mathrm b}(\side\iota,\ci\iota)\,\Lambda^{\mathrm b}(\fixed\iota),\quad
\assign^{\mathrm b}_\chi(\cn{lr}(c,c'))=\Xi^{\mathrm b}(\cn L,c)\,\Xi^{\mathrm b}(\cn R,c'),\\
\assign^{\mathrm b}_\chi(\cn{end}(0))=x_{\cn s\cn r_0}(1),\quad \assign^{\mathrm b}_\chi(\cn{end}(1))=x_{\cn c_0\cn t}(1),\\
\assign^{\mathrm b}_\chi(\cn{mid}(\beta))=x_{\cn s\cn c_0}(T_{\outPref(\beta)}),\quad
\assign^{\mathrm b}_\chi(\cn{out}(\beta))=x_{\cn s\cn t}(T_{\outPref(\beta)}),\\
\assign^{\mathrm b}_\chi(\cn{gad}(g,i))=\gadA\bigl(x_{d^0_gd^1_g}(U_g),\ x_{d^0_g\cn h_g}(U_g),\
x_{d^1_gd^2_g}(V_g),\ x_{\cn h_gd^2_g}(V_g)\bigr)_i,
\end{gather*}
with $\gadA$ as in \cref{prop:gadget-complete}. Finally
$j^{\mathrm b}_\chi=x_{\cn s\cn t}(T_w+1)$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:binary-tw}
Let $Q$, $\chi$, $K$ and $T$ be as in \cref{def:binary-assign}. Then $T_{\lst{}}=1$ in $K$,
$T_r=1$ in $K$ for every word $r$ of the list $\relWords_P$, and $1+1=0$ in $K$.
\end{lemma}

\begin{proof}
The first two claims are \cref{lem:group-ring}(a),(b) at $p=2$, read on underlying elements. The
third is $2\cdot1=0$, \cref{lem:group-ring}(c) at $p=2$.
\end{proof}

\begin{lemma}\label{lem:gadget-letters}
Let $Q$, $\chi$ and the notation be as in \cref{def:binary-assign}. For every gadget $g$,
\[
\assign^{\mathrm b}_\chi(\mu_g(0))=x_{d^0_gd^1_g}(U_g),\qquad \assign^{\mathrm b}_\chi(\mu_g(1))=x_{d^1_gd^2_g}(V_g),\qquad
\assign^{\mathrm b}_\chi(\mu_g(2))=x_{d^0_gd^2_g}(U_gV_g).
\]
\end{lemma}

\begin{proof}
We use the table of \cref{def:cinst}, $\vLamp(\cn L,a)=(1,0,a)$, $\vLamp(\cn R,a)=(0,1,a)$,
$\mathrm{si}(k)=0$ for even $k$, $\mathrm{si}(k)=1$ for odd $k$ and $\mathrm{ei}(k)=1-\mathrm{si}(k)$,
and $\assign^{\mathrm b}_\chi(\cn{lamp}(i,j,b))=x_{\cn r_i\cn c_j}(T_b)$.

Let $g=\cn{ctlg}(\cn{left}(l,k))$, so that $s=\cn L$, $a=\lst{}$, $b=\lst l$ and
$\mu_g=(\cn{ctl}(\cn L,(l,k)),\cn{lamp}(\incoming),\cn{lamp}(\fixed))$. The first letter has the value
$x_{\stc(\cn L,k)\enc(\cn L,k)}(\bc(l,k))=x_{d^0_gd^1_g}(U_g)$. For $k=0,1,2,3$ the incoming lamp is
$(1,0,\lst{})$, $(0,0,\lst{})$, $(1,0,\lst{})$, $(0,0,\lst l)$, whose first two components are
$(\mathrm{ei}(k),0)$; so the second letter has the value $x_{\cn r_{\mathrm{ei}(k)}\cn c_0}(T_{\incoming})
=x_{d^1_gd^2_g}(V_g)$. The fixed lamp is $(0,0,\lst{})$, $(1,0,\lst{})$, $(0,0,\lst l)$,
$(1,0,\lst{})$, whose first two components are $(\mathrm{si}(k),0)$; so the third letter has the value
$x_{\cn r_{\mathrm{si}(k)}\cn c_0}(T_{\fixed})=x_{d^0_gd^2_g}(T_{\fixed})$, and it remains to show
$T_{\fixed}=U_gV_g=\bc(l,k)T_{\incoming}$. For $k=0$ and $k=1$ both sides are $T_{\lst{}}=1$
(\cref{lem:binary-tw}); for $k=2$, $T_l=T_l\cdot T_{\lst{}}$; for $k=3$, $T_{\lst{}}=1=T_l^{-1}T_l$.

Let $g=\cn{ctlg}(\cn{right}(d,k))$, so that $s=\cn R$, $a=\dropl d$, $b=d$ and
$\mu_g=(\cn{lamp}(\incoming),\cn{ctl}(\cn R,(\lastl d,k)),\cn{lamp}(\fixed))$. For $k=0,1,2,3$ the
incoming lamp is $(0,1,a)$, $(0,0,a)$, $(0,1,a)$, $(0,0,d)$, with first two components
$(0,\mathrm{ei}(k))$; so the first letter has the value $x_{\cn r_0\cn c_{\mathrm{ei}(k)}}(T_{\incoming})
=x_{d^0_gd^1_g}(U_g)$. The second letter has the value
$x_{\stc(\cn R,k)\enc(\cn R,k)}(\bc(\lastl d,k))=x_{d^1_gd^2_g}(V_g)$. The fixed lamp is $(0,0,a)$,
$(0,1,a)$, $(0,0,d)$, $(0,1,a)$, with first two components $(0,\mathrm{si}(k))$; so the third letter
has the value $x_{\cn r_0\cn c_{\mathrm{si}(k)}}(T_{\fixed})=x_{d^0_gd^2_g}(T_{\fixed})$, and it remains
to show $T_{\fixed}=T_{\incoming}\bc(\lastl d,k)$. For $k=0$ and $k=1$ this is $T_a=T_a\cdot1$. Since
$d=(\dropl d)\lst{\lastl d}$, \cref{lem:group-ring}(a) gives $T_d=T_aT_{\lastl d}$, which is the case
$k=2$; for $k=3$, $T_a=T_aT_{\lastl d}T_{\lastl d}^{-1}=T_dT_{\lastl d}^{-1}$.

Let $g=\cn{outg}(\beta,0)$. The values of $\cn{end}(0)$, $\cn{lamp}(0,0,\outPref(\beta))$ and
$\cn{mid}(\beta)$ are $x_{\cn s\cn r_0}(1)$, $x_{\cn r_0\cn c_0}(T_{\outPref(\beta)})$ and
$x_{\cn s\cn c_0}(T_{\outPref(\beta)})=x_{\cn s\cn c_0}(1\cdot T_{\outPref(\beta)})$. Let
$g=\cn{outg}(\beta,1)$. The values of $\cn{mid}(\beta)$, $\cn{end}(1)$ and $\cn{out}(\beta)$ are
$x_{\cn s\cn c_0}(T_{\outPref(\beta)})$, $x_{\cn c_0\cn t}(1)$ and
$x_{\cn s\cn t}(T_{\outPref(\beta)}\cdot1)$.
\end{proof}

\begin{lemma}\label{lem:gadget-coords}
For every gadget $g$ the coordinates of \cref{def:binary-assign} satisfy
\[
d^0_g\ne d^1_g,\ d^1_g\ne d^2_g,\ d^0_g\ne d^2_g,\ d^0_g\ne\cn h_g,\ d^1_g\ne\cn h_g,\
d^2_g\ne\cn h_g,\ d^1_g\ne\cn s,\ d^2_g\ne\cn s,\ \cn t\ne d^0_g,\ \cn t\ne d^1_g.
\]
For every side $s$ and $k\in\nset4$, $\stc(s,k)\ne\cn s$, $\enc(s,k)\ne\cn s$, $\cn t\ne\stc(s,k)$ and
$\cn t\ne\enc(s,k)$.
\end{lemma}

\begin{proof}
The coordinates $\stc(s,k)$ and $\enc(s,k)$ are of the form $\cn r_i$ or $\cn c_j$, which gives the
second claim. For the first, the coordinate $\cn h_g$ differs from all coordinates of the other
forms. For $\cn{ctlg}(\cn{left}(l,k))$ the coordinates are $\cn r_{\mathrm{si}(k)}$,
$\cn r_{\mathrm{ei}(k)}$, $\cn c_0$, pairwise distinct by \cref{lem:coords}(a); for
$\cn{ctlg}(\cn{right}(d,k))$ they are $\cn r_0$, $\cn c_{\mathrm{ei}(k)}$, $\cn c_{\mathrm{si}(k)}$,
pairwise distinct likewise; in both cases none is $\cn s$ or $\cn t$. For $\cn{outg}(\beta,0)$ they
are $\cn s,\cn r_0,\cn c_0$, and for $\cn{outg}(\beta,1)$ they are $\cn s,\cn c_0,\cn t$; in both cases
they are pairwise distinct, $d^1_g,d^2_g\ne\cn s$ and $d^0_g,d^1_g\ne\cn t$.
\end{proof}

\begin{proposition}\label{prop:gadget-matrix}
Let $Q$ be a group, $K=(\Zm2)[Q]$, $D$ a finite set, $a,b,c,h\in D$ with $a\ne b$, $b\ne c$, $a\ne c$,
$a\ne h$, $b\ne h$, $c\ne h$, and $u,v\in K$. Let $A=x_{ab}(u)$, $A'=x_{ah}(u)$, $B=x_{bc}(v)$ and
$B'=x_{hc}(v)$ in $\GL_D(K)$. Then every entry of $\gadA(A,A',B,B')$ has square $1$, and for every
$t\in\nset7$ the entries of $\nu_t\bigl(A,B,x_{ac}(uv);\gadA(A,A',B,B')\bigr)$ pairwise commute and
have product $1$.
\end{proposition}

\begin{proof}
By \cref{lem:elementary}(c), $[A,B]=x_{ac}(uv)$, since $a,b,c$ are pairwise distinct, and
$[A',B']=x_{ac}(uv)$, since $a,h,c$ are pairwise distinct. We verify the hypotheses of
\cref{prop:gadget-complete}, whose conclusion is then the claim, since $[A,B]=x_{ac}(uv)$. The squares
$A^2,A'^2,B^2,B'^2$ and $x_{ac}(uv)^2$ are $1$ by \cref{lem:group-ring}(c) at $p=2$, and
$[A',B']=[A,B]$. The commutations follow from \cref{lem:elementary}(b), which gives
$x_{ij}(\cdot)\cm x_{kl}(\cdot)$ whenever $j\ne k$ and $l\ne i$: $A\cm A'$ as $b\ne a$ and $h\ne a$;
$B\cm B'$ as $c\ne h$ and $c\ne b$; $A\cm B'$ as $b\ne h$ and $c\ne a$; $A'\cm B$ as $h\ne b$ and
$c\ne a$; $x_{ac}(uv)$ commutes with $A$ and $A'$ as $c\ne a$, $b\ne a$ and $h\ne a$, and with $B$
and $B'$ as $c\ne b$, $c\ne h$ and $c\ne a$.
\end{proof}

\begin{theorem}\label{thm:binary-completeness}
Let $Q$ be a group, $\chi\colon\Grp(P)\to Q$ a homomorphism and the notation as in
\cref{def:binary-assign}.
\begin{enumerate}[label=(\alph*)]
\item For every $\iota\in\CInst$,
$\Xi^{\mathrm b}(\side\iota,\ci\iota)\cm\Lambda^{\mathrm b}(\fixed\iota)$.
\item $\assign^{\mathrm b}_\chi(v)^2=1$ for every $v\in\BVar$.
\item $\assign^{\mathrm b}_\chi(v)\cm j^{\mathrm b}_\chi$ for every $v\in\BVar$.
\item Let $G$ be a group, $Y\colon\BVar\to G$, $J'\in G$ and $\ell$ a list of variables such that the
entries of $\lst{Y(v)}_{v\in\ell}$ pairwise commute and have product $1$, and let $\ell^1$ be the
list $\ell$ with every variable $v$ replaced by $(v,1)$. Then $Y(u)\cm Y(v)$ for all entries $(u,1)$,
$(v,1)$ of $\ell^1$, and $\prod_{(v,a)\in\ell^1}Y(v)^{\val a}=J'^{\val0}$.
\item For every row $\varrho\in\BRow$, $\assign^{\mathrm b}_\chi(u)\cm\assign^{\mathrm b}_\chi(v)$ for all entries $(u,a)$, $(v,b)$
of $\row^{\mathrm b}(\varrho)$, and
$\prod_{(v,a)\in\row^{\mathrm b}(\varrho)}\assign^{\mathrm b}_\chi(v)^{\val a}=(j^{\mathrm b}_\chi)^{\val\rhs^{\mathrm b}(\varrho)}$.
\item $(\assign^{\mathrm b}_\chi,j^{\mathrm b}_\chi)$ is a solution of $\Bin Pw$ in $\GL_{\Coord^{\mathrm b}}(K)$.
\end{enumerate}
\end{theorem}

\begin{proof}
We use \cref{lem:elementary}(b) in the form: $x_{ij}(\cdot)\cm x_{kl}(\cdot)$ whenever $j\ne k$ and
$l\ne i$; and squares of elementary matrices are $1$ by \cref{lem:group-ring}(c) at $p=2$.

(a) Let $\iota=\cn{left}(l,k)$. Then
$\Xi^{\mathrm b}(\cn L,(l,k))=x_{\cn r_{\mathrm{si}(k)}\cn r_{\mathrm{ei}(k)}}(\cdot)$ and, as in the
proof of \cref{lem:gadget-letters}, $\Lambda^{\mathrm b}(\fixed\iota)=x_{\cn r_{\mathrm{si}(k)}\cn c_0}(\cdot)$;
they commute since $\cn r_{\mathrm{ei}(k)}\ne\cn r_{\mathrm{si}(k)}$ (\cref{lem:coords}(a)) and
$\cn c_0\ne\cn r_{\mathrm{si}(k)}$. Let $\iota=\cn{right}(d,k)$. Then
$\Xi^{\mathrm b}(\cn R,(\lastl d,k))=x_{\cn c_{\mathrm{ei}(k)}\cn c_{\mathrm{si}(k)}}(\cdot)$ and
$\Lambda^{\mathrm b}(\fixed\iota)=x_{\cn r_0\cn c_{\mathrm{si}(k)}}(\cdot)$; they commute since
$\cn c_{\mathrm{si}(k)}\ne\cn r_0$ and $\cn c_{\mathrm{si}(k)}\ne\cn c_{\mathrm{ei}(k)}$.

(b) The values of $\cn{lamp}(x)$, $\cn{ctl}(s,c)$, $\cn{end}(i)$, $\cn{mid}(\beta)$ and
$\cn{out}(\beta)$ are elementary matrices. The value of $\cn{lc}(x,y)$ is a product of two elementary
matrices $x_{\cn r_i\cn c_j}(\cdot)$ and $x_{\cn r_{i'}\cn c_{j'}}(\cdot)$, which commute since
$\cn c_j\ne\cn r_{i'}$ and $\cn c_{j'}\ne\cn r_i$; that of $\cn{fx}(\iota)$ is a product of two
elementary matrices that commute by (a); that of $\cn{lr}(c,c')$ is a product of
$x_{\stc(\cn L,k)\enc(\cn L,k)}(\cdot)$ and $x_{\stc(\cn R,k')\enc(\cn R,k')}(\cdot)$, which commute since
the coordinates of the first are of the form $\cn r_i$ and those of the second of the form $\cn c_j$.
In these three cases \cref{lem:involutions}(e) gives square $1$. For $\cn{gad}(g,i)$,
\cref{prop:gadget-matrix} applies with $a=d^0_g$, $b=d^1_g$, $c=d^2_g$, $h=\cn h_g$ by
\cref{lem:gadget-coords}.

(c) The element $j^{\mathrm b}_\chi$ is $x_{\cn s\cn t}(\cdot)$, so it commutes with $x_{ij}(\cdot)$
whenever $j\ne\cn s$ and $\cn t\ne i$, and then with products of such matrices. The lamp values
$x_{\cn r_i\cn c_j}(\cdot)$ and the control values $x_{\stc(s,k)\enc(s,k)}(\cdot)$ are of this kind,
the latter by \cref{lem:gadget-coords}; hence so are the values of $\cn{lc}$, $\cn{fx}$ and $\cn{lr}$.
Further $x_{\cn s\cn r_0}(1)$, $x_{\cn c_0\cn t}(1)$, $x_{\cn s\cn c_0}(\cdot)$ and $x_{\cn s\cn t}(\cdot)$
are of this kind, since $\cn r_0,\cn c_0,\cn t\ne\cn s$ and $\cn t\ne\cn s,\cn c_0$. For a gadget $g$, the
four matrices $x_{d^0_gd^1_g}$, $x_{d^0_g\cn h_g}$, $x_{d^1_gd^2_g}$, $x_{\cn h_gd^2_g}$ are of this kind,
since $d^1_g,d^2_g\ne\cn s$ and $\cn t\ne d^0_g,d^1_g$ by \cref{lem:gadget-coords} and $\cn h_g$ differs
from $\cn s$ and $\cn t$, and every entry of $\gadA$ is a product of them.

(d) The entries of $\ell^1$ are $(v,1)$ with $v$ in $\ell$, so the commutations are the hypothesis.
Since $\val1=1$ (\cref{prop:canon}(a)), the product is $\prod_{v\in\ell}Y(v)=1=J'^{\val0}$.

(e) Row by row, using \cref{prop:canon}(a) for $\val1=1$. For $\cn{lc}(x,y)$, $\cn{fx}(\iota)$ and
$\cn{lr}(c,c')$ the list is $\lst{(u,1),(v,1),(z,1)}$ with $\assign^{\mathrm b}_\chi(z)=\assign^{\mathrm b}_\chi(u)\assign^{\mathrm b}_\chi(v)$,
where $\assign^{\mathrm b}_\chi(u)$ and $\assign^{\mathrm b}_\chi(v)$ are commuting elements of square $1$ (proof of (b)); by
\cref{lem:involutions}(e),(b) the entries of $\lst{\assign^{\mathrm b}_\chi(u),\assign^{\mathrm b}_\chi(v),\assign^{\mathrm b}_\chi(z)}$
pairwise commute and have product $1$, and (d) gives the claim, the right-hand side being $0$. For
$\cn{rel}(r)$, $r$ is a word of $\relWords_P$, and \cref{lem:binary-tw} gives
$\assign^{\mathrm b}_\chi(\cn{lamp}(0,0,r))=x_{\cn r_0\cn c_0}(1)=\assign^{\mathrm b}_\chi(\cn{lamp}(0,0,\lst{}))$; the two values
are equal, hence commute, and their product is
$x_{\cn r_0\cn c_0}(1+1)=x_{\cn r_0\cn c_0}(0)=1=(j^{\mathrm b}_\chi)^{\val0}$ by
\cref{lem:elementary}(a) and \cref{lem:binary-tw}. For $\cn{gad}(g,t)$, \cref{lem:gadget-letters}
gives $\assign^{\mathrm b}_\chi(\mu_g(0))=x_{d^0_gd^1_g}(U_g)$, $\assign^{\mathrm b}_\chi(\mu_g(1))=x_{d^1_gd^2_g}(V_g)$ and
$\assign^{\mathrm b}_\chi(\mu_g(2))=x_{d^0_gd^2_g}(U_gV_g)$, and the list of values of $\ell_{g,t}$ is $\nu_t$ of these
three elements and of $(\assign^{\mathrm b}_\chi(\cn{gad}(g,i)))_i$; \cref{prop:gadget-matrix} with
\cref{lem:gadget-coords} shows that its entries pairwise commute and have product $1$, and (d) gives
the claim. For $\cn{readout}$, $\assign^{\mathrm b}_\chi(\cn{out}(\cn{false}))=x_{\cn s\cn t}(T_{\lst{}})=x_{\cn s\cn t}(1)$
by \cref{lem:binary-tw}, and $\assign^{\mathrm b}_\chi(\cn{out}(\cn{true}))=x_{\cn s\cn t}(T_w)$; any two matrices
$x_{\cn s\cn t}(\cdot)$ commute since $\cn t\ne\cn s$, and
$x_{\cn s\cn t}(T_w)x_{\cn s\cn t}(1)=x_{\cn s\cn t}(T_w+1)=(j^{\mathrm b}_\chi)^{\val1}$ by
\cref{lem:elementary}(a).

(f) Condition (i) of \cref{def:solution} at $q=2$ is (b) and $(j^{\mathrm b}_\chi)^2=1$
(\cref{lem:group-ring}(c)); condition (ii) is (c); conditions (iii) and (iv) are (e), since
$\row_{\Bin Pw}(\varrho)=\row^{\mathrm b}(\varrho)$ by \cref{lem:binary-rows}(c).
\end{proof}

\begin{corollary}\label{cor:binary-completeness}
\begin{enumerate}[label=(\alph*)]
\item If $Q$ is a group and $\chi\colon\Grp(P)\to Q$ a homomorphism with $\chi(\wrd w)\ne1$, then
$j^{\mathrm b}_\chi\ne1$.
\item If $\wrd w\ne1$, then $J\ne1$ in $\SG{\Bin Pw}$.
\item If $\wrd w$ survives in a finite quotient, then $J$ survives in a finite quotient of
$\SG{\Bin Pw}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Since $\cn s\ne\cn t$, the $(\cn s,\cn t)$ entry of the matrix of $j^{\mathrm b}_\chi$ is $T_w+1$
(\cref{lem:elementary}(a)). If $j^{\mathrm b}_\chi=1$, this entry is $0$, so $T_w=-1=1$ by
\cref{lem:binary-tw}, that is $[\chi(\wrd w)]=[1]$ in $(\Zm2)[Q]$. As $\Zm2$ is not the zero ring, the
map $g\mapsto[g]$ is injective, and $\chi(\wrd w)=1$.

(b) By \cref{thm:binary-completeness}(f) for $Q=\Grp(P)$ and the identity $\chi$, and by (a),
$(\assign^{\mathrm b}_\chi,j^{\mathrm b}_\chi)$ is a solution of $\Bin Pw$ with $j^{\mathrm b}_\chi\ne1$. By
\cref{lem:universal}(d), $J\ne1$.

(c) Let $\varphi\colon\Grp(P)\to F$ be a homomorphism to a finite group with $\varphi(\wrd w)\ne1$. By
\cref{cor:completeness}(b) at the prime $2$, $(\Zm2)[F]$ is finite; since $\Coord^{\mathrm b}$ is
finite, there are finitely many $\Coord^{\mathrm b}\times\Coord^{\mathrm b}$ matrices over it, and
$\GL_{\Coord^{\mathrm b}}((\Zm2)[F])$ is finite, an element being determined by its matrix. By
\cref{thm:binary-completeness}(f) for $Q=F$ and $\chi=\varphi$, $(\assign^{\mathrm b}_\varphi,j^{\mathrm b}_\varphi)$
is a solution of $\Bin Pw$ in this finite group, and $j^{\mathrm b}_\varphi\ne1$ by (a). By \cref{lem:universal}(e), $J$
survives in a finite quotient.
\end{proof}

\section{The reduction at every modulus}\label{sec:everymod}

This section defines, for every $m\in\N$, a list of constraints $\RL mPw$ modulo $m$
(\cref{def:reducelin}) and proves, for every $m\ge2$, that its solutions detect the word $w$
(\cref{thm:detects-reducelin}): every solution $(X,j)$ in a group has $j=1$ when $\wrd w=1$, and
every solution $(X,j)$ in a finite group has $j=1$ when $\wrd w$ does not survive in a finite
quotient, while solutions in the unit groups of nontrivial, respectively nontrivial
finite-dimensional, algebras over $\C$ with second component $\omega_m\cdot1$ exist when $\wrd w\ne1$, respectively when $\wrd w$ survives
in a finite quotient (\cref{def:detects}). The list is built by recursion on $m$, splitting off the
least prime factor $p$ of $m$: for $m=pr$ with $r\ge2$, the constraints of the list modulo $r$ are imposed modulo $m$ up
to error terms, and each error term is the second component of a solution of a private copy of the prime system
$\PrS pPw$ (\cref{def:primesys,def:lift}), in every solution of the lift (\cref{prop:lift-copies}).
In the two negative cases (T) and (F) of the detection property of \cref{def:detects}, the
corresponding condition for the prime system forces every error term to be trivial, and
\cref{prop:lift-sound} then recovers a solution of the list modulo $r$ (\cref{prop:detects-lift});
completeness is proved with spectral roots and block
elements in algebras over $\C$ (\cref{lem:spectral-roots,lem:blocks,thm:lift-complete}). The results
are used in \cref{sec:everymod-proofs}.

Throughout, $P$ is a finite presentation with $n$ generators and $w$ is a word over $n$ letters. A
\emph{$\C$-algebra} is a ring $A$ together with a structure of algebra over $\C$; for $c\in\C$ we write
$c\cdot1_A$ for the image of $c$ in $A$, which commutes with every element of $A$, and $A^\times$ for the
group of units of $A$. A $\C$-algebra is \emph{nontrivial} if $0\ne1$ in it. As in \cref{sec:defs}, the
groups, $\C$-algebras and Hilbert spaces that occur in the statements of this section and of
\cref{sec:everymod-proofs}, as parameters or in existential statements, have underlying sets in the
fixed universe.

\subsection{Solutions of lists of constraints}

\begin{definition}\label{def:listsol}
Let $m\in\N$, let $L$ be a list of constraints modulo $m$ and $H$ a group. A \emph{solution} of $L$ in
$H$ is a pair $(X,j)$ of a map $X\colon V_L\to H$ and an element $j\in H$ such that
\begin{enumerate}[label=(\roman*)]
\item $X(v)^m=1$ for every $v\in V_L$;
\item $j^m=1$;
\item $X(v)\cm j$ for every $v\in V_L$;
\item every constraint of $\cn{cons}_L$ holds for $(X,j)$ (\cref{def:lincons}).
\end{enumerate}
\end{definition}

\begin{definition}\label{def:scalar-unit}
Let $A$ be a $\C$-algebra and $q\in\N$. Since $\omega_q\ne0$, $\omega_q$ is a unit of $\C$, and
$\omU qA\in A^\times$ is its image under the homomorphism $\C^\times\to A^\times$ induced by
$c\mapsto c\cdot1_A$. Its underlying element is $\omega_q\cdot1_A$, and for $n\in\N$ the underlying
element of $(\omU qA)^n$ is $\omega_q^n\cdot1_A$.
\end{definition}

\begin{lemma}\label{lem:holds-map}
Let $V$ be a set, $m\in\N$, $f\colon H\to K$ a homomorphism of groups, $X\colon V\to H$, $j\in H$ and
$c$ a constraint over $V$ modulo $m$. If $c$ holds for $(X,j)$, then $c$ holds for $(f\circ X,f(j))$.
\end{lemma}

\begin{proof}
If $c=\czero x$, then $f(X(x))=f(1)=1$. If $c=\ctri xyz{c'}$, homomorphisms preserve the three
commutations, and $f(X(x))f(X(y))f(X(z))=f(X(x)X(y)X(z))=f(j^{\val c'})=f(j)^{\val c'}$.
\end{proof}

\begin{lemma}\label{lem:listsol-map}
Let $m\in\N$, $L$ a list of constraints modulo $m$, $(X,j)$ a solution of $L$ in a group $H$ and
$f\colon H\to K$ a homomorphism of groups. Then $(f\circ X,f(j))$ is a solution of $L$ in $K$.
\end{lemma}

\begin{proof}
$f(X(v))^m=f(X(v)^m)=1$, $f(j)^m=f(j^m)=1$, homomorphisms preserve commuting pairs, and the
constraints hold by \cref{lem:holds-map}.
\end{proof}

For a list of constraints $L$ modulo $m$ we write $g_v=x_{e_V^{-1}(v)}\in\IG m{\dA L}{\db L}$ for
$v\in V_L$, as in \cref{sec:intform}.

\begin{lemma}\label{lem:listsol-universal}
Let $m\in\N$ and let $L$ be a list of constraints modulo $m$.
\begin{enumerate}[label=(\alph*)]
\item The pair $(v\mapsto g_v,J)$ is a solution of $L$ in $\IG m{\dA L}{\db L}$.
\item Let $(X,j)$ be a solution of $L$ in a group $H$. The homomorphism
$\varphi_{X,j}\colon\IG m{\dA L}{\db L}\to H$ of \cref{lem:intform}(c) for $(X,j)$, with
$x_i\mapsto X(e_V(i))$ and $J\mapsto j$, exists, and $\varphi_{X,j}(J)=j$.
\item For all $m,k,n\in\N$, $A\in\Z^{k\times n}$ and $b\in\Z^k$, the group $\IG mAb$ is finitely
generated.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Conditions (i), (ii) and (iii) of \cref{def:listsol} hold by \cref{lem:dense}(a), and condition
(iv) is \cref{lem:intform}(d).

(b) The hypotheses of \cref{lem:intform}(c) for $Y=X$ and $u=j$ are the conditions (i) to (iv) of
\cref{def:listsol}.

(c) $\IG mAb$ is generated by the images of the finitely many generators $x_0,\dots,x_{n-1},J$.
\end{proof}

\begin{lemma}\label{lem:listsol-linof}
Let $q\in\N$, $S$ a linear system over $\Zm q$ and $H$ a group.
\begin{enumerate}[label=(\alph*)]
\item If $0<q$ and $(Y,j)$ is a solution of the list $\LinOf qS$ in $H$, then
$\bigl(v\mapsto Y(\cn{base}(v)),j\bigr)$ is a solution of $S$ in $H$.
\item Let $(X,j)$ be a solution of $S$ in $H$ and $Z\colon\LVar S\to H$ the map given by the displayed
formulas of \cref{lem:extend}, which define a map for every $q\in\N$. Then $Z(u)\cm j$ for every $u\in\LVar S$, and if $0<q$, then $(Z,j)$ is a solution of
the list $\LinOf qS$ in $H$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{def:listsol}(iv),(ii),(iii), the hypotheses of \cref{lem:restrict} hold for $m=q$, which
gives the solution $(v\mapsto Y(\cn{base}(v)),j^{q/q})$, and $j^{q/q}=j^1=j$.

(b) By condition (ii) of \cref{def:solution}, $X(v)\cm j$ for every $v\in V_S$. By the definition of $Z$
in \cref{lem:extend}, every value of $Z$ is $X(v)$, $1$, the inverse of a product of two values of
$X$, a product of a list of values of $X$, the inverse of such a product, a power of a value of $X$
or the inverse of such a power; each of these commutes with $j$. Now let $0<q$. Since $j^{q/q}=j$,
$(X,j^{q/q})$ is a solution of $S$, and \cref{lem:extend} for $m=q$ gives $Z(u)^q=1$ for every $u$ and
that every constraint of $\cn{cons}_{\LinOf qS}$ holds for $(Z,j)$. Further $j^q=1$ by condition (i)
of \cref{def:solution}, and $Z(u)\cm j$ was shown.
\end{proof}

\begin{lemma}\label{lem:scalar-order}
Let $A$ be a $\C$-algebra and $q>0$. Then $(\omU qA)^q=1$. If $A$ is nontrivial, then
$\ord(\omU qA)=q$ in $A^\times$.
\end{lemma}

\begin{proof}
By \cref{def:scalar-unit}, $(\omU qA)^q$ has the underlying element $\omega_q^q\cdot1_A=1\cdot1_A=1$,
by \cref{lem:roots}(a). Let $A$ be nontrivial and $0<k<q$ with $(\omU qA)^k=1$. Then
$\omega_q^k\cdot1_A=1\cdot1_A$. The ring homomorphism $c\mapsto c\cdot1_A$ from the field $\C$ to the
nontrivial ring $A$ is injective, so $\omega_q^k=1$, contradicting \cref{lem:roots}(a). Hence the
order is $q$.
\end{proof}

\begin{lemma}\label{lem:residues}
Let $m\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $a\in\N$ and $0<a<m$, then the residue $\bar a$ of $a$ in $\Zm m$ is nonzero and
$\val(-\bar a)=m-a$.
\item If $m\ge2$, then $1\ne0$ in $\Zm m$ and $\val1=1$.
\item If $m\ge1$, then $\val(-1)=m-1$ in $\Zm m$.
\item If $G$ is a group, $m\ge1$, $a,b\in G$, $b^m=1$ and $ab^{m-1}=1$, then $a=b$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $a<m$, $\val\bar a=a$. If $\bar a=0$, then $a=\val0=0$, a contradiction. As $m>0$ and
$\bar a\ne0$, $\val(-\bar a)=m-\val\bar a=m-a$.

(b) The first claim is (a) for $a=1$, and $\val1=1$ since $1<m$.

(c) Write $m=k+1$; then $-1$ is the residue of $k$, and $\val(-1)=k=m-1$.

(d) $b^{m-1}b=b^m=1$, so $b^{m-1}=\inv b$, and $a\inv b=1$ gives $a=b$.
\end{proof}

\begin{lemma}\label{lem:units-sol}
Let $m>0$, $T$ a linear system over $\Zm m$, $R$ a ring, $x\colon V_T\to R$ and $z\in R$ such that
$x(v)^m=1$ and $x(v)\cm z$ for every $v\in V_T$, $z^m=1$, $x(a)\cm x(b)$ whenever $a$ and $b$ are
first components of pairs in a common row $\row_T(\rho)$, and
$\prod_{(v,a)\in\row_T(\rho)}x(v)^{\val a}=z^{\val\rhs_T(\rho)}$ for every row $\rho$. For $y\in R$ with
$y^m=1$ let $\hat y\in R^\times$ be the unit with underlying element $y$ (its inverse is $y^{m-1}$).
Then $(v\mapsto\widehat{x(v)},\hat z)$ is a solution of $T$ in $R^\times$.
\end{lemma}

\begin{proof}
Each condition of \cref{def:solution} for $(v\mapsto\widehat{x(v)},\hat z)$ is an equation between
elements of $R^\times$. Two units are equal if their underlying elements are equal, and the map
$R^\times\to R$ is multiplicative, so it sends powers and products over lists to powers and products
over lists. The underlying equations are $x(v)^m=1$, $z^m=1$, $x(v)z=zx(v)$, $x(a)x(b)=x(b)x(a)$ and
$\prod_{(v,a)\in\row_T(\rho)}x(v)^{\val a}=z^{\val\rhs_T(\rho)}$, which are the hypotheses.
\end{proof}

\begin{lemma}\label{lem:pow-pred-mul}
Let $R$ be a monoid, $m\ge1$ and $X,Y\in R$ with $(YX^{m-1})^m=1$. Then
$Y\bigl(X^{m-1}(YX^{m-1})^{m-1}\bigr)=1$.
\end{lemma}

\begin{proof}
$Y\bigl(X^{m-1}(YX^{m-1})^{m-1}\bigr)=(YX^{m-1})(YX^{m-1})^{m-1}=(YX^{m-1})^m=1$.
\end{proof}

\subsection{The lift and the reduction}

\begin{definition}\label{def:primesys}
For $p\in\N$ the \emph{prime system} $\PrS pPw$ is the linear system over $\Zm p$ given by
$\PrS2Pw=\Bin Pw$ (\cref{def:binary}) and $\PrS pPw=\Red pPw$ (\cref{def:reduce}) for $p\ne2$.
\end{definition}

\begin{definition}\label{def:lift}
Let $r,p,m\in\N$, let $L$ be a list of constraints modulo $r$ with
$\cn{cons}_L=\lst{c_0,\dots,c_{N-1}}$, and let $S$ be a linear system over $\Zm p$. For $a\in\N$ we
write $\bar a$ for the residue of $a$ in $\Zm m$.
\begin{enumerate}[label=(\roman*)]
\item For a set $V$, $k'\in\N$, a constraint $c$ over $V$ modulo $k'$ and $k\in\nset3$ let $\cv(\czero x,k)=x$, and let
$\cv(\ctri xyz{c'},k)$ be $x$, $y$, $z$ for $k=0,1,2$. Let $\pos(\czero x)=\lst0$ and
$\pos(\ctri xyz{c'})=\lst{0,1,2}$.
\item The set $\AuxS L$ of \emph{error indices} consists of the symbols $\cn{occ}(i,k)$ for
$i\in\nset N$ and $k\in\nset3$, $\cn{var}(v)$ for $v\in V_L$, and $\cn{root}$.
\item The set of variables of the lift consists of the symbols $\cn{var}(v)$, $\cn{occ}(i,k)$,
$\cn{aux}(d)$, $\cn{copy}(d,u)$ and $\cn{link}(d,u)$ for $v\in V_L$, $i\in\nset N$, $k\in\nset3$,
$d\in\AuxS L$ and $u\in V_S$.
\item The set of rows of the lift consists of the symbols
$\cn{cons}(i)$, $\cn{occ}(i,k)$, $\cn{var}(v)$, $\cn{root}$, $\cn{copyPow}(d,u)$, $\cn{auxPow}(d)$,
$\cn{link}(d,u)$ and $\cn{copyRow}(d,\rho)$ for $i\in\nset N$, $k\in\nset3$, $v\in V_L$, $d\in\AuxS L$,
$u\in V_S$ and $\rho\in R_S$. Their lists $\row^{\uparrow}(\varrho)$ of pairs of variables and elements of
$\Zm m$, and their right-hand sides $\rhs^{\uparrow}(\varrho)\in\Zm m$, are
\begin{align*}
\row^{\uparrow}(\cn{cons}(i))&=\lst{(\cn{occ}(i,k),1):k\in\pos(c_i)},\\
\row^{\uparrow}(\cn{occ}(i,k))&=\lst{(\cn{occ}(i,k),1),(\cn{var}(\cv(c_i,k)),-1),
(\cn{aux}(\cn{occ}(i,k)),-1)},\\
\row^{\uparrow}(\cn{var}(v))&=\lst{(\cn{var}(v),\bar r),(\cn{aux}(\cn{var}(v)),-1)},\\
\row^{\uparrow}(\cn{root})&=\lst{(\cn{aux}(\cn{root}),1)},\\
\row^{\uparrow}(\cn{copyPow}(d,u))&=\lst{(\cn{copy}(d,u),\bar p)},\\
\row^{\uparrow}(\cn{auxPow}(d))&=\lst{(\cn{aux}(d),\bar p)},\\
\row^{\uparrow}(\cn{link}(d,u))&=\lst{(\cn{copy}(d,u),1),(\cn{aux}(d),1),(\cn{link}(d,u),-1)},
\end{align*}
the right-hand side $\rhs^{\uparrow}(\cn{cons}(i))$ is the residue of the integer $\rhs(c_i)$,
$\rhs^{\uparrow}(\cn{root})=\bar r$,
$\rhs^{\uparrow}(\cn{occ}(i,k))=\rhs^{\uparrow}(\cn{var}(v))=\rhs^{\uparrow}(\cn{copyPow}(d,u))
=\rhs^{\uparrow}(\cn{auxPow}(d))=\rhs^{\uparrow}(\cn{link}(d,u))=0$
and $\rhs^{\uparrow}(\cn{copyRow}(d,\rho))=0$, where $\row^{\uparrow}(\cn{copyRow}(d,\rho))$ is the list
$\lst{(\cn{copy}(d,u),\overline{\val a}):(u,a)\in\row_S(\rho)}$, followed by the pair
$\bigl(\cn{aux}(d),-\overline{\val\rhs_S(\rho)}\bigr)$ if $\rhs_S(\rho)\ne0$.
\item The \emph{lift} $\Lift mLS$ is the linear system $\cn{ofRaw}(\mathrm{Vars},\mathrm{Rows},\row^{\uparrow},
\rhs^{\uparrow})$ over $\Zm m$ of \cref{def:normrow}, with the variables of (iii) and the rows of (iv).
\end{enumerate}
\end{definition}

\begin{definition}\label{def:reducelin}
For $m\in\N$, a finite presentation $P$ and a word $w$ over $n_P$ letters, let $p=\minfac m$
(\cref{def:linof}) and let $m/p$ be the integer quotient. The list of constraints $\RL mPw$ modulo $m$
is defined by
\[
\RL mPw=\begin{cases}\LinOf m{\Lift m{\RL{m/p}Pw}{\PrS pPw}}&\text{if }m/p\ge2,\\[2pt]
\LinOf m{\PrS mPw}&\text{otherwise.}\end{cases}
\]
The recursion is well founded: if $m/p\ge2$, then $m\ne0$ (as $0/2=0$) and $m\ne1$ (as $1/1=1$), so
$p$ is prime and $m/p<m$.
\end{definition}

\begin{corollary}\label{cor:reducelin-odd-prime}
Let $p$ be a prime with $p\ne2$, let $P$ be a finite presentation and let $w$ be a word over $n_P$
letters. Then $\RL pPw=\LinOf p{\Red{\minfac p}Pw}$, that is, $\RL pPw=\Lin pPw$.
\end{corollary}

\begin{proof}
Since $p$ is prime, $\minfac p=p$ and $p/\minfac p=p/p=1<2$, so the second case of
\cref{def:reducelin} applies: $\RL pPw=\LinOf p{\PrS pPw}$. Since $p\ne2$, $\PrS pPw=\Red pPw$ by
\cref{def:primesys}, and $\Red pPw=\Red{\minfac p}Pw$. The last equality is the definition of
$\Lin pPw$ in \cref{def:linof}.
\end{proof}

\subsection{Detection at prime moduli}

\begin{definition}\label{def:detects}
Let $q\in\N$ and $V$ a set, and let $\mathrm{Sol}$ assign to every group $H$ a set $\mathrm{Sol}_H$ of
pairs $(X,j)$ with $X\colon V\to H$ and $j\in H$. We say that $\mathrm{Sol}$ \emph{detects $w$ at $q$},
and write $\Det_q(P,w;\mathrm{Sol})$, if the following four conditions hold.
\begin{enumerate}
\item[(T)] If $\wrd w=1$ in $\Grp(P)$, then $j=1$ for every group $H$ and every
$(X,j)\in\mathrm{Sol}_H$.
\item[(F)] If $\wrd w$ does not survive in a finite quotient, then $j=1$ for every finite group $H$ and
every $(X,j)\in\mathrm{Sol}_H$.
\item[(A)] If $\wrd w\ne1$, then there are a nontrivial $\C$-algebra $A$ and a map $X\colon V\to A^\times$
with $(X,\omU qA)\in\mathrm{Sol}_{A^\times}$.
\item[(FA)] If $\wrd w$ survives in a finite quotient, then there are a nontrivial $\C$-algebra $A$ that is
finite-dimensional over $\C$ and a map $X\colon V\to A^\times$ with $(X,\omU qA)\in\mathrm{Sol}_{A^\times}$.
\end{enumerate}
For a linear system $S$ over $\Zm q$, $\mathrm{Sol}(S)$ assigns to $H$ the set of solutions of $S$ in $H$
(\cref{def:solution}); for a list of constraints $L$ modulo $q$, $\mathrm{Sol}(L)$ assigns to $H$ the set
of solutions of $L$ in $H$ (\cref{def:listsol}).
\end{definition}

For a complex Hilbert space $\Hil$ the bounded operators form a $\C$-algebra $\Bop\Hil$, and
$\omU q{\Bop\Hil}$ denotes its unit of \cref{def:scalar-unit}; let
$\iota_\Hil\colon\UB\Hil\to\Bop\Hil^\times$ be the inclusion of the unitary operators into the units.

\begin{lemma}\label{lem:algebra-opsol}
Let $\Hil$ be a complex Hilbert space and $q\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $\iota_\Hil(\omU q\Hil)=\omU q{\Bop\Hil}$.
\item Let $S$ be a linear system over $\Zm q$ and $X\colon V_S\to\UB\Hil$ such that $(X,\omU q\Hil)$ is
a solution of $S$ in $\UB\Hil$. Then $(\iota_\Hil\circ X,\omU q{\Bop\Hil})$ is a solution of $S$ in
$\Bop\Hil^\times$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Both units have the underlying operator $\xi\mapsto\omega_q\xi$, which is $\omega_q\cdot1_{\Bop\Hil}$
(\cref{def:opsol,def:scalar-unit}).

(b) By \cref{lem:universal}(c) applied to the homomorphism $\iota_\Hil$, the pair
$(\iota_\Hil\circ X,\iota_\Hil(\omU q\Hil))$ is a solution, and (a) applies.
\end{proof}

\begin{proposition}\label{prop:detects-of-J}
Let $q$ be a prime and $S$ a linear system over $\Zm q$ such that
\begin{enumerate}[label=(h\arabic*)]
\item $\wrd w=1$ implies $J_S=1$;
\item if $J_S$ survives in a finite quotient, then $\wrd w$ survives in a finite quotient;
\item $\wrd w\ne1$ implies $J_S\ne1$;
\item if $\wrd w$ survives in a finite quotient, then $J_S$ survives in a finite quotient.
\end{enumerate}
Then $\Det_q(P,w;\mathrm{Sol}(S))$.
\end{proposition}

\begin{proof}
(T) Let $\wrd w=1$ and let $(X,j)$ be a solution of $S$ in a group $H$. With $\varphi_{X,j}$ of
\cref{lem:universal}(a) and (h1), $j=\varphi_{X,j}(J_S)=\varphi_{X,j}(1)=1$.

(F) Let $\wrd w$ not survive in a finite quotient and let $(X,j)$ be a solution of $S$ in a finite group
$H$. If $j\ne1$, then $J_S$ survives in a finite quotient by \cref{lem:universal}(e), and $\wrd w$
survives by (h2), a contradiction. So $j=1$.

(A) Let $\wrd w\ne1$. By (h3), $J_S\ne1$, and by \cref{cor:J-opsol}(a) there are a nonzero complex
Hilbert space $\Hil$ and $X$ with $(X,\omU q\Hil)$ a solution of $S$ in $\UB\Hil$. The $\C$-algebra
$A=\Bop\Hil$ is nontrivial, since the identity operator of a nonzero space is not $0$, and
\cref{lem:algebra-opsol}(b) gives the solution $(\iota_\Hil\circ X,\omU qA)$ in $A^\times$.

(FA) Let $\wrd w$ survive in a finite quotient. By (h4) and \cref{cor:J-opsol}(b), the same holds with a
finite-dimensional $\Hil$, and then $\Bop\Hil$ is finite-dimensional over $\C$.
\end{proof}

\begin{theorem}\label{thm:prime-detects}
For every prime $p$, $\Det_p(P,w;\mathrm{Sol}(\PrS pPw))$.
\end{theorem}

\begin{proof}
If $p=2$, then $\PrS2Pw=\Bin Pw$, and the hypotheses (h1), (h2) of \cref{prop:detects-of-J} are
\cref{cor:binary-soundness}, and (h3), (h4) are \cref{cor:binary-completeness}(b),(c). If $p\ne2$, then
$p\ge3$ and $\PrS pPw=\Red pPw$, and (h1), (h2) are \cref{cor:soundness}, and (h3), (h4) are
\cref{cor:completeness}(c),(d). In both cases \cref{prop:detects-of-J} applies at the prime $p$.
\end{proof}

\subsection{Spectral calculus in a \texorpdfstring{$\C$}{C}-algebra}

Maps $\N\to\C$ and $\N\to B$, for a ring $B$, are multiplied and raised to powers pointwise:
$(cc')(k)=c(k)c'(k)$, $c^N(k)=c(k)^N$, and $1$ is the constant map $k\mapsto1$.

\begin{definition}\label{def:spectral}
Let $A$ and $B$ be $\C$-algebras. Inverses in $\C$ are taken with the convention $0^{-1}=0$.
\begin{enumerate}[label=(\roman*)]
\item For $n\in\N$, $\xi\in\C$, $u\in A$ and $k\in\N$, the \emph{spectral idempotent} is
\[
e^{n,\xi}_k(u)=n^{-1}\sum_{i=0}^{n-1}(\xi^{-1})^{ki}\,u^i\in A.
\]
The name refers to \cref{lem:spectral-idempotents}(b): if $n>0$, $\xi$ is a primitive $n$-th root of
unity and $u^n=1$, then the elements $e^{n,\xi}_k(u)$ with $k<n$ are pairwise orthogonal idempotents.
\item For $c\colon\N\to\C$, the \emph{spectral sum} is $s^{n,\xi}_u(c)=\sum_{k=0}^{n-1}c(k)\,e^{n,\xi}_k(u)$.
\item For $m,r\in\N$, the \emph{spectral root} is $\rt_{m,r}(u)=s^{r,\omega_r}_u(k\mapsto\omega_m^k)$.
The name refers to \cref{lem:spectral-roots}(b): if $m=pr$ with $p,r>0$ and $u^r=1$, then
$\rt_{m,r}(u)^p=u$ and $\rt_{m,r}(u)^m=1$.
\item Let $A\otimes_\C B$ be the tensor product of $A$ and $B$ over $\C$ with the $\C$-algebra structure
given by $(a\otimes b)(a'\otimes b')=aa'\otimes bb'$, and $a\mapsto a\otimes1$ the homomorphism of
$\C$-algebras $A\to A\otimes_\C B$. For $p\in\N$, $D\in A$ and $\beta\colon\N\to B$, the \emph{block
element} is
\[
\blk_{p,D}(\beta)=\sum_{k=0}^{p-1}e^{p,\omega_p}_k(D)\otimes\beta(k)\in A\otimes_\C B.
\]
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:geom-sum}
Let $n\in\N$ and $x\in\C$ with $x^n=1$. Then $\sum_{i=0}^{n-1}x^i=n$ if $x=1$, and
$\sum_{i=0}^{n-1}x^i=0$ if $x\ne1$.
\end{lemma}

\begin{proof}
If $x=1$, every term is $1$. If $x\ne1$, the sum is $(x^n-1)/(x-1)=0$.
\end{proof}

\begin{lemma}\label{lem:spectral-idempotents}
Let $A$ be a $\C$-algebra, $n\in\N$, $\xi\in\C$, $u\in A$, and write $e_k=e^{n,\xi}_k(u)$.
\begin{enumerate}[label=(\alph*)]
\item If $n>0$, $\xi$ is a primitive $n$-th root of unity and $u^n=1$, then $ue_k=\xi^ke_k$ and
$u^ie_k=\xi^{ki}e_k$ for all $k,i\in\N$.
\item If $n>0$, $\xi$ is a primitive $n$-th root of unity, $u^n=1$ and $k,l<n$, then $e_ke_l=e_k$ if
$k=l$ and $e_ke_l=0$ if $k\ne l$.
\item If $n>0$ and $\xi$ is a primitive $n$-th root of unity, then $\sum_{k=0}^{n-1}e_k=1$.
\item If $a\in A$ and $a\cm u$, then $a\cm e_k$ for every $k\in\N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $n>0$, $\xi\ne0$. Let $f(i)=(\xi^{-1})^{ki}u^i$. Then $f(n)=((\xi^n)^{-1})^ku^n=1=f(0)$, so
$\sum_{i=0}^{n-1}f(i+1)=\sum_{i=0}^{n}f(i)-f(0)=\sum_{i=0}^{n}f(i)-f(n)=\sum_{i=0}^{n-1}f(i)$. For every
$i$, $uf(i)=(\xi^{-1})^{ki}u^{i+1}=\xi^k(\xi^{-1})^{k(i+1)}u^{i+1}=\xi^kf(i+1)$, since
$\xi^k(\xi^{-1})^k=1$. Hence $u\sum_{i<n}f(i)=\xi^k\sum_{i<n}f(i+1)=\xi^k\sum_{i<n}f(i)$, and
multiplying by $n^{-1}$ gives $ue_k=\xi^ke_k$. The second claim follows by induction on $i$:
$u^0e_k=e_k$, and $u^{i+1}e_k=u(\xi^{ki}e_k)=\xi^{ki}\xi^ke_k=\xi^{k(i+1)}e_k$.

(b) Let $x=(\xi^{-1})^k\xi^l$. By (a) applied to $e_l$,
\[
e_ke_l=n^{-1}\sum_{i=0}^{n-1}(\xi^{-1})^{ki}u^ie_l=n^{-1}\sum_{i=0}^{n-1}(\xi^{-1})^{ki}\xi^{li}e_l
=\Bigl(n^{-1}\sum_{i=0}^{n-1}x^i\Bigr)e_l.
\]
Here $x^n=((\xi^n)^{-1})^k(\xi^n)^l=1$, and $x=1$ if and only if $\xi^k=\xi^l$, which holds if and only
if $k=l$, since $\xi$ is primitive and $k,l<n$. By \cref{lem:geom-sum}, the coefficient is
$n^{-1}n=1$ if $k=l$ and $0$ otherwise.

(c) Exchanging the sums,
\[
\sum_{k=0}^{n-1}e_k=n^{-1}\sum_{i=0}^{n-1}\Bigl(\sum_{k=0}^{n-1}\bigl((\xi^{-1})^i\bigr)^k\Bigr)u^i.
\]
The element $\xi^{-1}$ is a primitive $n$-th root of unity, so $((\xi^{-1})^i)^n=1$, and for $0<i<n$,
$(\xi^{-1})^i\ne1$ since $n\nmid i$. By \cref{lem:geom-sum} the inner sum is $n$ for $i=0$ and $0$ for
$0<i<n$. Hence the right side is $n^{-1}n\,u^0=1$.

(d) $a$ commutes with every $u^i$, hence with their linear combinations.
\end{proof}

\begin{lemma}\label{lem:spectral-sums}
Let $A$ be a $\C$-algebra, $n\in\N$, $\xi\in\C$, $u\in A$, and write $s(c)=s^{n,\xi}_u(c)$ for
$c\colon\N\to\C$.
\begin{enumerate}[label=(\alph*)]
\item If $n>0$, $\xi$ is a primitive $n$-th root of unity and $u^n=1$, then $s(c)s(c')=s(cc')$ for all
$c,c'\colon\N\to\C$.
\item Under the hypotheses of (a), $s(c)^N=s(c^N)$ for every $c$ and every $N\in\N$.
\item Under the hypotheses of (a), $s(k\mapsto\xi^{kN})=u^N$ for every $N\in\N$.
\item If $a\in A$ and $a\cm u$, then $a\cm s(c)$ for every $c$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $e_k=e^{n,\xi}_k(u)$.

(a) $s(c)s(c')=\sum_{k<n}\sum_{l<n}c(k)c'(l)e_ke_l=\sum_{k<n}c(k)c'(k)e_k=s(cc')$ by
\cref{lem:spectral-idempotents}(b).

(b) Induction on $N$. For $N=0$, $s(1)=\sum_{k<n}e_k=1$ by \cref{lem:spectral-idempotents}(c). The
step is (a): $s(c)^{N+1}=s(c^N)s(c)=s(c^Nc)=s(c^{N+1})$.

(c) By \cref{lem:spectral-idempotents}(a),(c),
$s(k\mapsto\xi^k)=\sum_{k<n}\xi^ke_k=\sum_{k<n}ue_k=u\sum_{k<n}e_k=u$. By (b),
$s(k\mapsto\xi^{kN})=s\bigl((k\mapsto\xi^k)^N\bigr)=s(k\mapsto\xi^k)^N=u^N$.

(d) By \cref{lem:spectral-idempotents}(d), $a$ commutes with every $e_k$.
\end{proof}

\begin{lemma}\label{lem:spectral-roots}
Let $A$ be a $\C$-algebra, $m,p,r\in\N$ and $u\in A$.
\begin{enumerate}[label=(\alph*)]
\item If $m=pr$, $p>0$ and $r>0$, then $\omega_m^p=\omega_r$.
\item If $m=pr$, $p>0$, $r>0$ and $u^r=1$, then $\rt_{m,r}(u)^p=u$ and $\rt_{m,r}(u)^m=1$.
\item If $a\in A$ and $a\cm u$, then $a\cm\rt_{m,r}(u)$.
\item If $u'\in A$ and $u\cm u'$, then $\rt_{m,r}(u)\cm\rt_{m,r}(u')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We have $m>0$, $r\mid m$ and $m/r=p$, so \cref{lem:roots}(e) gives $\omega_m^p=\omega_m^{m/r}=\omega_r$.

(b) The root of unity $\omega_r$ is primitive by \cref{lem:roots}(a). By \cref{lem:spectral-sums}(b),
$\rt_{m,r}(u)^p=s^{r,\omega_r}_u(k\mapsto\omega_m^{kp})$, and $\omega_m^{kp}=(\omega_m^p)^k=\omega_r^{k\cdot1}$
by (a); so \cref{lem:spectral-sums}(c) with $N=1$ gives $\rt_{m,r}(u)^p=u$. Then
$\rt_{m,r}(u)^m=(\rt_{m,r}(u)^p)^r=u^r=1$.

(c) \Cref{lem:spectral-sums}(d).

(d) By (c), $u'\cm\rt_{m,r}(u)$, and by (c) again, applied to $a=\rt_{m,r}(u)$ and $u'$,
$\rt_{m,r}(u)\cm\rt_{m,r}(u')$.
\end{proof}

\begin{lemma}\label{lem:tensor-nontrivial}
If $A$ and $B$ are nontrivial $\C$-algebras, then $A\otimes_\C B$ is nontrivial.
\end{lemma}

\begin{proof}
The map $c\mapsto c\cdot1_B$ from the field $\C$ to the nontrivial ring $B$ is an injective
$\C$-linear map, and since $\C$ is a field, tensoring it with $A$ over $\C$ gives an injective map
$A=A\otimes_\C\C\to A\otimes_\C B$, which is $a\mapsto a\otimes1$. Since $A$ is nontrivial,
$0\otimes1\ne1\otimes1$, so $0\ne1$ in $A\otimes_\C B$.
\end{proof}

\begin{lemma}\label{lem:blocks}
Let $A$ and $B$ be $\C$-algebras, $p\in\N$, $D\in A$ and $\beta,\beta'\colon\N\to B$, and write
$\blk=\blk_{p,D}$.
\begin{enumerate}[label=(\alph*)]
\item If $\beta(k)=\beta'(k)$ for every $k<p$, then $\blk(\beta)=\blk(\beta')$.
\item If $p>0$ and $D^p=1$, then $\blk(\beta)\blk(\beta')=\blk(\beta\beta')$.
\item If $p>0$, then $\blk(1)=1$.
\item If $p>0$ and $D^p=1$, then $\beta\mapsto\blk(\beta)$ is a monoid homomorphism from the maps
$\N\to B$ with the pointwise product to $A\otimes_\C B$, and $\blk(\beta)^N=\blk(\beta^N)$ for every
$N\in\N$.
\item For every $c\colon\N\to\C$, $\blk(k\mapsto c(k)\cdot1_B)=s^{p,\omega_p}_D(c)\otimes1$.
\item If $a\in A$ and $a\cm D$, then $(a\otimes1)\cm\blk(\beta)$.
\item If $p>0$, $D^p=1$ and $\beta(k)\cm\beta'(k)$ for every $k<p$, then $\blk(\beta)\cm\blk(\beta')$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $e_k=e^{p,\omega_p}_k(D)$; for $p>0$, $\omega_p$ is a primitive $p$-th root of unity by
\cref{lem:roots}(a).

(a) The terms of the two sums agree.

(b) $\blk(\beta)\blk(\beta')=\sum_{k<p}\sum_{l<p}e_ke_l\otimes\beta(k)\beta'(l)
=\sum_{k<p}e_k\otimes\beta(k)\beta'(k)=\blk(\beta\beta')$ by \cref{lem:spectral-idempotents}(b).

(c) $\blk(1)=\sum_{k<p}e_k\otimes1=\bigl(\sum_{k<p}e_k\bigr)\otimes1=1\otimes1=1$ by
\cref{lem:spectral-idempotents}(c).

(d) By (b) and (c) the map preserves products and $1$; powers are preserved by monoid homomorphisms.

(e) $e_k\otimes c(k)\cdot1_B=c(k)e_k\otimes1$ for every $k$; summing over $k<p$ gives
$s^{p,\omega_p}_D(c)\otimes1$.

(f) By \cref{lem:spectral-idempotents}(d), $a\cm e_k$, so
$(a\otimes1)(e_k\otimes\beta(k))=ae_k\otimes\beta(k)=e_ka\otimes\beta(k)=(e_k\otimes\beta(k))(a\otimes1)$
for every $k$; summing gives the claim.

(g) By (b), $\blk(\beta)\blk(\beta')=\blk(\beta\beta')$ and $\blk(\beta')\blk(\beta)=\blk(\beta'\beta)$, and
these agree by (a), since $\beta(k)\beta'(k)=\beta'(k)\beta(k)$ for $k<p$.
\end{proof}

\subsection{Soundness of the lift}

Throughout this subsection and the next, $r,p,m\in\N$, $L$ is a list of constraints modulo $r$ with
$\cn{cons}_L=\lst{c_0,\dots,c_{N-1}}$, $S$ is a linear system over $\Zm p$, and the notation of
\cref{def:lift} is used.

\begin{lemma}\label{lem:lift-rows}
\begin{enumerate}[label=(\alph*)]
\item For every set $V$, every $k'\in\N$ and every constraint $c$ over $V$ modulo $k'$, the list $\pos(c)$ has no repeated entries.
\item If $p\ge2$, $r\ge2$ and $m=pr$, then for every row $\varrho$ of the lift the first components of
$\row^{\uparrow}(\varrho)$ are pairwise distinct and its second components are nonzero in $\Zm m$.
\item If $p\ge2$, $r\ge2$ and $m=pr$, then $\row_{\Lift mLS}(\varrho)=\row^{\uparrow}(\varrho)$ for every row
$\varrho$.
\item If $r\ge2$ and $r<m$, then $\val\rhs^{\uparrow}(\cn{cons}(i))=\rhs(c_i)$ for every $i\in\nset N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\lst0$ and $\lst{0,1,2}$ have no repeated entries.

(b) Since $p,r\ge2$ and $m=pr$, we have $p<m$ and $r<m$. By \cref{lem:residues}(a),(b), the elements
$1$, $-1$, $\bar p$ and $\bar r$ of $\Zm m$ are nonzero. For $\cn{cons}(i)$ the first components
$\cn{occ}(i,k)$, $k\in\pos(c_i)$, are distinct by (a), and the coefficients are $1$. For the rows
$\cn{occ}(i,k)$, $\cn{var}(v)$, $\cn{root}$, $\cn{copyPow}(d,u)$, $\cn{auxPow}(d)$ and $\cn{link}(d,u)$
the first components have distinct constructors, and the coefficients are among $1$, $-1$, $\bar p$,
$\bar r$. For $\cn{copyRow}(d,\rho)$, the variables $\cn{copy}(d,u)$ for the first components $u$ of
$\row_S(\rho)$ are distinct, since these $u$ are distinct (\cref{def:linsys}), and $\cn{aux}(d)$ has
another constructor. For $(u,a)\in\row_S(\rho)$ we have $a\ne0$, so $0<\val a<p<m$, and
$\overline{\val a}\ne0$ by \cref{lem:residues}(a). If $\rhs_S(\rho)\ne0$, then
$0<\val\rhs_S(\rho)<p<m$, and $-\overline{\val\rhs_S(\rho)}\ne0$ likewise.

(c) By (b) and \cref{lem:normal-rows}(c).

(d) If $c_i=\czero x$, then $\rhs(c_i)=0$ and $\rhs^{\uparrow}(\cn{cons}(i))=0$. If $c_i=\ctri xyz{c'}$, then
$\rhs(c_i)=\val c'<r<m$, so the residue of $\rhs(c_i)$ in $\Zm m$ has $\val$ equal to $\rhs(c_i)$.
\end{proof}

\begin{lemma}\label{lem:lift-sol}
Let $p\ge2$, $r\ge2$, $m=pr$, $H$ a group and $(X,J')$ a solution of $\Lift mLS$ in $H$. For every row
$\varrho$ of the lift, $X(x)\cm X(y)$ for all entries $(x,a)$, $(y,b)$ of $\row^{\uparrow}(\varrho)$, and
$\prod_{(x,a)\in\row^{\uparrow}(\varrho)}X(x)^{\val a}=J'^{\val\rhs^{\uparrow}(\varrho)}$.
\end{lemma}

\begin{proof}
These are conditions (iii) and (iv) of \cref{def:solution}, since $\row_{\Lift mLS}(\varrho)=\row^{\uparrow}(\varrho)$
by \cref{lem:lift-rows}(c) and the right-hand side of $\varrho$ is $\rhs^{\uparrow}(\varrho)$.
\end{proof}

\begin{proposition}\label{prop:lift-copies}
Let $p\ge2$, $r\ge2$, $m=pr$, $H$ a group and $(X,J')$ a solution of $\Lift mLS$ in $H$. Then for every
$d\in\AuxS L$ the pair $\bigl(u\mapsto X(\cn{copy}(d,u)),X(\cn{aux}(d))\bigr)$ is a solution of $S$ in $H$.
\end{proposition}

\begin{proof}
Write $D=X(\cn{aux}(d))$. Since $p<m$, $\val\bar p=p$, and $\val1=1$ by \cref{lem:residues}(b). We
check the conditions of \cref{def:solution}, using \cref{lem:lift-sol}.

(i) The row $\cn{auxPow}(d)$ gives $D^p=J'^{\val0}=1$, and the row $\cn{copyPow}(d,u)$ gives
$X(\cn{copy}(d,u))^p=1$.

(ii) $\cn{copy}(d,u)$ and $\cn{aux}(d)$ are first components of $\row^{\uparrow}(\cn{link}(d,u))$, so
$X(\cn{copy}(d,u))\cm D$.

(iii) If $u,u'$ are first components of pairs of $\row_S(\rho)$, then $\cn{copy}(d,u)$ and
$\cn{copy}(d,u')$ are first components of $\row^{\uparrow}(\cn{copyRow}(d,\rho))$, so their values commute.

(iv) For $(u,a)\in\row_S(\rho)$, $\val\overline{\val a}=\val a$, since $\val a<p<m$. The row
$\cn{copyRow}(d,\rho)$ has right-hand side $0$. Let $b=\rhs_S(\rho)$ and
$\pi=\prod_{(u,a)\in\row_S(\rho)}X(\cn{copy}(d,u))^{\val a}$. If $b=0$, the row gives $\pi=1=D^{\val b}$.
If $b\ne0$, then $0<\val b<m$, so $\val(-\overline{\val b})=m-\val b$ by \cref{lem:residues}(a), and the
row gives $\pi D^{m-\val b}=1$. Since $p\mid m$ and $D^p=1$, $D^m=1$, so $D^{m-\val b}=(D^{\val b})^{-1}$
and $\pi=D^{\val b}$.
\end{proof}

\begin{proposition}\label{prop:lift-sound}
Let $p\ge2$, $r\ge2$, $m=pr$, $H$ a group and $(X,J')$ a solution of $\Lift mLS$ in $H$ such that
$X(\cn{aux}(d))=1$ for every $d\in\AuxS L$. Then $\bigl(v\mapsto X(\cn{var}(v)),J'\bigr)$ is a solution of
the list $L$ in $H$.
\end{proposition}

\begin{proof}
Since $r<m$, $\val\bar r=r$; and $\val1=1$, $\val(-1)=m-1$ by \cref{lem:residues}(b),(c). We use
\cref{lem:lift-sol} and the hypothesis on the error terms.

First, for all $i,k$, $X(\cn{occ}(i,k))=X(\cn{var}(\cv(c_i,k)))$: the row $\cn{occ}(i,k)$ gives
$X(\cn{occ}(i,k))\,X(\cn{var}(\cv(c_i,k)))^{m-1}=1$, and $X(\cn{var}(\cv(c_i,k)))^m=1$ by condition (i)
of \cref{def:solution}, so \cref{lem:residues}(d) applies.

(i) The row $\cn{var}(v)$ gives $X(\cn{var}(v))^r=1$.

(ii) The row $\cn{root}$ gives $1=X(\cn{aux}(\cn{root}))=J'^{\val\bar r}=J'^r$.

(iii) $X(\cn{var}(v))\cm J'$ by condition (ii) of \cref{def:solution}.

(iv) Let $c_i$ be a constraint of $L$. The row $\cn{cons}(i)$ gives
$\prod_{k\in\pos(c_i)}X(\cn{occ}(i,k))=J'^{\rhs(c_i)}$ by \cref{lem:lift-rows}(d), and the values
$X(\cn{occ}(i,k))$, $k\in\pos(c_i)$, pairwise commute. If $c_i=\czero x$, this gives
$X(\cn{var}(x))=X(\cn{occ}(i,0))=J'^0=1$. If $c_i=\ctri xyz{c'}$, substituting
$X(\cn{occ}(i,0))=X(\cn{var}(x))$, $X(\cn{occ}(i,1))=X(\cn{var}(y))$ and $X(\cn{occ}(i,2))=X(\cn{var}(z))$
gives the three commutations and $X(\cn{var}(x))X(\cn{var}(y))X(\cn{var}(z))=J'^{\val c'}$.
\end{proof}

\subsection{Completeness of the lift}

\begin{definition}\label{def:lift-values}
Let $A$ be a $\C$-algebra and $x\colon V_L\to A^\times$; we write $x(v)$ also for the underlying element
of $A$, and $\rt=\rt_{m,r}$. In (i) and (iv) the exponent $m-1$ is the natural number
$\max(m-1,0)$, and the powers are taken in $A$.
\begin{enumerate}[label=(\roman*)]
\item For $u_a,u_b\in A$ and $n\in\N$ let $\Upsilon(u_a,u_b,n)\in A^3$, indexed by $\nset3$, be
\[
\Upsilon(u_a,u_b,n)=\bigl(\rt(u_a),\ \rt(u_b),\ (\omega_m^n\cdot1_A)\,(\rt(u_a)\rt(u_b))^{m-1}\bigr).
\]
\item For $v\in V_L$ let $R_v=\rt(x(v))$.
\item For a constraint $c$ over $V_L$ modulo $r$ and $k\in\nset3$ let $Y_{c,k}=1$ if $c=\czero a$, and
$Y_{c,k}=\Upsilon(x(a),x(b),\val c')_k$ if $c=\ctri abe{c'}$.
\item For $d\in\AuxS L$ let
\[
D_{\cn{occ}(i,k)}=Y_{c_i,k}\,R_{\cv(c_i,k)}^{m-1},\qquad D_{\cn{var}(v)}=R_v^r,\qquad
D_{\cn{root}}=\omega_m^r\cdot1_A.
\]
\item Let $B$ be a $\C$-algebra and $y\colon V_S\to B^\times$, with $y(u)$ also the underlying element of
$B$. For $d\in\AuxS L$ and $u\in V_S$ let $C_{d,u}=\blk_{p,D_d}(k\mapsto y(u)^k)$, and let $\Psi$ be the map
from the variables of the lift to $A\otimes_\C B$ given by
\begin{gather*}
\Psi(\cn{var}(v))=R_v\otimes1,\qquad \Psi(\cn{occ}(i,k))=Y_{c_i,k}\otimes1,\qquad
\Psi(\cn{aux}(d))=D_d\otimes1,\\
\Psi(\cn{copy}(d,u))=C_{d,u},\qquad \Psi(\cn{link}(d,u))=C_{d,u}\,(D_d\otimes1).
\end{gather*}
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:tri-values}
Let $p>0$, $r>0$, $m=pr$, $A$ a $\C$-algebra and $u_a,u_b,u_e\in A$ with $u_a^r=u_b^r=u_e^r=1$,
$u_a\cm u_b$, $u_b\cm u_e$, $u_a\cm u_e$, and let $n\in\N$ with $u_au_bu_e=\omega_r^n\cdot1_A$. Let
$\Upsilon=\Upsilon(u_a,u_b,n)$ and $U=(\rt_{m,r}(u_a),\rt_{m,r}(u_b),\rt_{m,r}(u_e))$, indexed by $\nset3$. Then
\begin{enumerate}[label=(\arabic*)]
\item $\Upsilon_k\cm \Upsilon_{k'}$ for all $k,k'\in\nset3$;
\item $\Upsilon_k\cm U_k$ for every $k$;
\item $\Upsilon_k^m=1$ for every $k$;
\item $(\Upsilon_kU_k^{m-1})^p=1$ for every $k$;
\item $\Upsilon_0\Upsilon_1\Upsilon_2=\omega_m^n\cdot1_A$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $R_a,R_b,R_e$ for the entries of $U$ and $s=\omega_m^n\cdot1_A$, which commutes with every element of
$A$. By \cref{lem:spectral-roots}(d), $R_a,R_b,R_e$ pairwise commute; by \cref{lem:spectral-roots}(b),
$R_\bullet^m=1$ and $R_\bullet^p=u_\bullet$ for $\bullet\in\{a,b,e\}$. Further $m\ge1$, $\omega_r^m=1$
since $r\mid m$, $\omega_m^m=1$, $(R_aR_b)^m=R_a^mR_b^m=1$ and $s^m=(\omega_m^m)^n\cdot1_A=1$. The
element $\Upsilon_2=s(R_aR_b)^{m-1}$ commutes with $R_a$, $R_b$ and $R_e$.

(1) $\Upsilon_0=R_a$, $\Upsilon_1=R_b$ and $\Upsilon_2$ pairwise commute by the above.

(2) $\Upsilon_0=U_0$, $\Upsilon_1=U_1$, and $\Upsilon_2\cm R_e=U_2$.

(3) $\Upsilon_0^m=R_a^m=1$, $\Upsilon_1^m=1$, and $\Upsilon_2^m=s^m((R_aR_b)^m)^{m-1}=1$.

(4) For $k=0,1$, $(\Upsilon_kU_k^{m-1})^p=(U_k^m)^p=1$. For $k=2$, since all factors commute,
\[
\bigl(s(R_aR_b)^{m-1}R_e^{m-1}\bigr)^p=s^p\,(u_au_b)^{m-1}\,u_e^{m-1}
=(\omega_r^n\cdot1_A)\,(\omega_r^n\cdot1_A)^{m-1}=\omega_r^{nm}\cdot1_A=1,
\]
using $s^p=(\omega_m^p)^n\cdot1_A=\omega_r^n\cdot1_A$ by \cref{lem:spectral-roots}(a),
$(u_au_b)^{m-1}u_e^{m-1}=(u_au_bu_e)^{m-1}$ and $\omega_r^m=1$.

(5) $R_aR_b\cdot s(R_aR_b)^{m-1}=s(R_aR_b)^m=s$.
\end{proof}

\begin{lemma}\label{lem:lift-values-pow}
Let $p>0$, $r>0$, $m=pr$, $A$ a $\C$-algebra and $x\colon V_L\to A^\times$ such that $(x,\omU rA)$ is a
solution of the list $L$ in $A^\times$, and use the notation of \cref{def:lift-values}.
\begin{enumerate}[label=(\alph*)]
\item For every $v\in V_L$, $R_v^m=1$ and $R_v^p=x(v)$.
\item For every constraint $c$ of $\cn{cons}_L$, with $Y_k=Y_{c,k}$ and $V_k=R_{\cv(c,k)}$: for all
$k,k'\in\nset3$, $Y_k\cm Y_{k'}$, $Y_k\cm V_k$, $Y_k^m=1$ and $(Y_kV_k^{m-1})^p=1$; and if
$c=\ctri abe{c'}$, then $Y_0Y_1Y_2=\omega_m^{\val c'}\cdot1_A$.
\item $D_d^p=1$ for every $d\in\AuxS L$.
\end{enumerate}
\end{lemma}

\begin{proof}
For every $v$, $x(v)^r=1$ in $A$, since $x(v)^r=1$ in $A^\times$.

(a) \Cref{lem:spectral-roots}(b).

(b) If $c=\czero a$, the constraint gives $x(a)=1$, and $Y_k=1$, so the commutations and $Y_k^m=1$
are clear, and $(V_k^{m-1})^p=(R_a^p)^{m-1}=x(a)^{m-1}=1$ by (a), as $\cv(c,k)=a$. If
$c=\ctri abe{c'}$, the constraint gives that $x(a),x(b),x(e)$ pairwise commute and, by
\cref{def:scalar-unit}, $x(a)x(b)x(e)=\omega_r^{\val c'}\cdot1_A$. Since $V_k$ is the $k$-th entry of
$(\rt(x(a)),\rt(x(b)),\rt(x(e)))$, \cref{lem:tri-values} with $n=\val c'$ gives all claims.

(c) For $d=\cn{occ}(i,k)$ this is (b) for $c_i$. For $d=\cn{var}(v)$,
$(R_v^r)^p=R_v^{pr}=R_v^m=1$ by (a). For $d=\cn{root}$,
$(\omega_m^r\cdot1_A)^p=\omega_m^m\cdot1_A=1$ by \cref{lem:roots}(a).
\end{proof}

\begin{lemma}\label{lem:lift-copies-pow}
Let $p\ge2$, $r\ge2$, $m=pr$, $A$ and $B$ $\C$-algebras, $x\colon V_L\to A^\times$ such that $(x,\omU rA)$
is a solution of the list $L$ in $A^\times$, and $y\colon V_S\to B^\times$ such that $(y,\omU pB)$ is a
solution of $S$ in $B^\times$; use the notation of \cref{def:lift-values}.
\begin{enumerate}[label=(\alph*)]
\item For all $d\in\AuxS L$, $u\in V_S$ and $t\in\N$ with $p\mid t$, $C_{d,u}^t=1$.
\item $\Psi(z)^m=1$ for every variable $z$ of the lift.
\item For all $d\in\AuxS L$ and $\rho\in R_S$,
\[
\prod_{(u,a)\in\row_S(\rho)}\blk_{p,D_d}\bigl((k\mapsto y(u)^k)^{\val a}\bigr)
=D_d^{\val\rhs_S(\rho)}\otimes1.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
By \cref{lem:lift-values-pow}(c), $D_d^p=1$ for every $d$, and hence $D_d^m=1$, as $p\mid m$.

(a) Since $y(u)^p=1$ and $p\mid t$, $y(u)^t=1$. By \cref{lem:blocks}(d),
$C_{d,u}^t=\blk_{p,D_d}\bigl((k\mapsto y(u)^k)^t\bigr)$, and $(y(u)^k)^t=(y(u)^t)^k=1$ for every $k$, so
by \cref{lem:blocks}(a),(c) this is $\blk_{p,D_d}(1)=1$.

(b) The map $a\mapsto a\otimes1$ is a ring homomorphism. $(R_v\otimes1)^m=R_v^m\otimes1=1$ by
\cref{lem:lift-values-pow}(a); $(Y_{c_i,k}\otimes1)^m=1$ by \cref{lem:lift-values-pow}(b);
$(D_d\otimes1)^m=D_d^m\otimes1=1$; $C_{d,u}^m=1$ by (a) with $t=m$; and since $C_{d,u}\cm D_d\otimes1$
by \cref{lem:blocks}(f), $(C_{d,u}(D_d\otimes1))^m=C_{d,u}^m(D_d\otimes1)^m=1$.

(c) Let $b=\rhs_S(\rho)$. The elements $y(u)^{\val a}$, $(u,a)\in\row_S(\rho)$, pairwise commute, by
condition (iii) of \cref{def:solution}, and their product is $\omega_p^{\val b}\cdot1_B$, by condition
(iv) and \cref{def:scalar-unit}. Hence the pointwise product of the maps $(k\mapsto y(u)^k)^{\val a}$
over $\row_S(\rho)$ is, at $k$, $\prod_{(u,a)}(y(u)^{\val a})^k=\bigl(\prod_{(u,a)}y(u)^{\val a}\bigr)^k
=\omega_p^{k\val b}\cdot1_B$, the elements commuting. By \cref{lem:blocks}(d), the left side of the
claim is $\blk_{p,D_d}$ of this product, and by \cref{lem:blocks}(e) it is
$s^{p,\omega_p}_{D_d}(k\mapsto\omega_p^{k\val b})\otimes1$. Since $\omega_p$ is a primitive $p$-th root of
unity (\cref{lem:roots}(a)) and $D_d^p=1$, \cref{lem:spectral-sums}(c) gives
$s^{p,\omega_p}_{D_d}(k\mapsto\omega_p^{k\val b})=D_d^{\val b}$.
\end{proof}

\begin{lemma}\label{lem:lift-value-rows}
Under the hypotheses of \cref{lem:lift-copies-pow}, for every row $\varrho$ of the lift,
$\Psi(z)\cm\Psi(z')$ for all entries $(z,a)$, $(z',b)$ of $\row^{\uparrow}(\varrho)$, and
\[
\prod_{(z,a)\in\row^{\uparrow}(\varrho)}\Psi(z)^{\val a}=(\omega_m\cdot1_{A\otimes_\C B})^{\val\rhs^{\uparrow}(\varrho)}.
\]
\end{lemma}

\begin{proof}
We have $p<m$, $r<m$, $m\ge1$ and $p\mid m$, so $\val1=1$ and $\val(-1)=m-1$
(\cref{lem:residues}(b),(c)), $\val\bar r=r$, $\val\bar p=p$, and $D_d^m=1$ for every $d$. The map $a\mapsto a\otimes1$ is
a homomorphism of $\C$-algebras, so it preserves commuting pairs, products and powers, and sends
$c\cdot1_A$ to $c\cdot1_{A\otimes_\C B}$. For lists of length at most three, pairwise commutation follows
from the commutation of each entry with the later ones (\cref{lem:involutions}(a)). We go through the
rows.

$\cn{cons}(i)$: by \cref{lem:lift-rows}(d), $\val\rhs^{\uparrow}(\cn{cons}(i))=\rhs(c_i)$. The values are
$Y_{c_i,k}\otimes1$, $k\in\pos(c_i)$, which pairwise commute by \cref{lem:lift-values-pow}(b). If
$c_i=\czero a$, the product is $1\otimes1=1=(\omega_m\cdot1)^0$. If $c_i=\ctri abe{c'}$, the product is
$Y_0Y_1Y_2\otimes1=(\omega_m^{\val c'}\cdot1_A)\otimes1=(\omega_m\cdot1)^{\val c'}$ by
\cref{lem:lift-values-pow}(b).

$\cn{occ}(i,k)$: with $Y=Y_{c_i,k}$ and $V=R_{\cv(c_i,k)}$, the values are $Y\otimes1$, $V\otimes1$ and
$YV^{m-1}\otimes1$, which pairwise commute since $Y\cm V$ (\cref{lem:lift-values-pow}(b)). Since
$(YV^{m-1})^p=1$ and $p\mid m$, $(YV^{m-1})^m=1$, and the product
$Y\bigl(V^{m-1}(YV^{m-1})^{m-1}\bigr)\otimes1$ is $1$ by \cref{lem:pow-pred-mul}; the right-hand side
is $0$.

$\cn{var}(v)$: the values $R_v\otimes1$ and $R_v^r\otimes1$ commute, and the product is
$R_v^r(R_v^r)^{m-1}\otimes1=(R_v^m)^r\otimes1=1$.

$\cn{root}$: the product is $D_{\cn{root}}\otimes1=(\omega_m^r\cdot1_A)\otimes1=(\omega_m\cdot1)^r$, and
$\val\bar r=r$.

$\cn{copyPow}(d,u)$: the product is $C_{d,u}^p=1$ by \cref{lem:lift-copies-pow}(a).

$\cn{auxPow}(d)$: the product is $D_d^p\otimes1=1$ by \cref{lem:lift-values-pow}(c).

$\cn{link}(d,u)$: the values $C_{d,u}$, $D_d\otimes1$ and $C_{d,u}(D_d\otimes1)$ pairwise commute, since
$C_{d,u}\cm D_d\otimes1$ by \cref{lem:blocks}(f); the product is
$C_{d,u}(D_d\otimes1)(C_{d,u}(D_d\otimes1))^{m-1}=(C_{d,u}(D_d\otimes1))^m=C_{d,u}^m(D_d^m\otimes1)=1$ by
\cref{lem:lift-copies-pow}(a).

$\cn{copyRow}(d,\rho)$: every first component is $\cn{copy}(d,u)$ with $u$ a first component of
$\row_S(\rho)$, or $\cn{aux}(d)$. For two first components $u,u'$ of $\row_S(\rho)$,
$y(u)\cm y(u')$, so $y(u)^k\cm y(u')^k$ for every $k$, and $C_{d,u}\cm C_{d,u'}$ by \cref{lem:blocks}(g),
since $D_d^p=1$; and $C_{d,u}\cm D_d\otimes1$ by \cref{lem:blocks}(f). For $(u,a)\in\row_S(\rho)$,
$\val\overline{\val a}=\val a$ since $\val a<p<m$, and
$C_{d,u}^{\val a}=\blk_{p,D_d}\bigl((k\mapsto y(u)^k)^{\val a}\bigr)$ by \cref{lem:blocks}(d). So the product
of the entries $(\cn{copy}(d,u),\overline{\val a})$ is $D_d^{\val b}\otimes1$ with $b=\rhs_S(\rho)$, by
\cref{lem:lift-copies-pow}(c). The right-hand side is $0$. If $b=0$, the list has no further entry and
$D_d^0\otimes1=1$. If $b\ne0$, then $0<\val b<m$, $\val(-\overline{\val b})=m-\val b$ by
\cref{lem:residues}(a), and the product is
$(D_d^{\val b}\otimes1)(D_d\otimes1)^{m-\val b}=D_d^m\otimes1=1$.
\end{proof}

\begin{theorem}\label{thm:lift-complete}
Let $p\ge2$, $r\ge2$, $m=pr$, $A$ and $B$ $\C$-algebras, $x\colon V_L\to A^\times$ such that
$(x,\omU rA)$ is a solution of the list $L$ in $A^\times$, and $y\colon V_S\to B^\times$ such that
$(y,\omU pB)$ is a solution of $S$ in $B^\times$. Then there is a map $X$ from the variables of the lift
to $(A\otimes_\C B)^\times$ such that $(X,\omU m{A\otimes_\C B})$ is a solution of $\Lift mLS$ in
$(A\otimes_\C B)^\times$.
\end{theorem}

\begin{proof}
We apply \cref{lem:units-sol} to $T=\Lift mLS$, $m>0$, the ring $A\otimes_\C B$, the map $\Psi$ of
\cref{def:lift-values} and $z=\omega_m\cdot1_{A\otimes_\C B}$. Its hypotheses hold: $\Psi(v)^m=1$ by
\cref{lem:lift-copies-pow}(b); $z^m=\omega_m^m\cdot1=1$; $z$ commutes with every element; and since
$\row_T(\varrho)=\row^{\uparrow}(\varrho)$ by \cref{lem:lift-rows}(c), the row conditions are
\cref{lem:lift-value-rows}. Let $X(v)=\widehat{\Psi(v)}$. The unit $\hat z$ has the underlying element
$\omega_m\cdot1$, so $\hat z=\omU m{A\otimes_\C B}$ by \cref{def:scalar-unit}.
\end{proof}

\subsection{The induction}

\begin{lemma}\label{lem:detects-linof}
Let $q>0$ and $S$ a linear system over $\Zm q$ with $\Det_q(P,w;\mathrm{Sol}(S))$. Then
$\Det_q(P,w;\mathrm{Sol}(\LinOf qS))$.
\end{lemma}

\begin{proof}
(T) and (F): for (T), assume $\wrd w=1$ and let $(Y,j)$ be a solution of $\LinOf qS$ in a group $H$;
for (F), assume that $\wrd w$ does not survive in a finite quotient and let $(Y,j)$ be a solution of
$\LinOf qS$ in a finite group $H$. In either case $(v\mapsto Y(\cn{base}(v)),j)$ is a solution of $S$
in $H$ by \cref{lem:listsol-linof}(a), since $q>0$, and the corresponding condition (T), respectively
(F), of the hypothesis on $S$ gives $j=1$. (A) and (FA): for (A), assume $\wrd w\ne1$; for (FA), assume
that $\wrd w$ survives in a finite quotient. The corresponding condition of the hypothesis on $S$ gives
a nontrivial, respectively nontrivial finite-dimensional, $\C$-algebra $A$ and a map $X$ such that
$(X,\omU qA)$ is a solution of $S$ in $A^\times$, and \cref{lem:listsol-linof}(b) gives the solution
$(Z,\omU qA)$ of $\LinOf qS$ in $A^\times$, with the same $A$.
\end{proof}

\begin{proposition}\label{prop:detects-lift}
Let $p$ be a prime, $r\ge2$, $m=pr$ and $L$ a list of constraints modulo $r$ with
$\Det_r(P,w;\mathrm{Sol}(L))$. Then $\Det_m\bigl(P,w;\mathrm{Sol}(\Lift mL{\PrS pPw})\bigr)$.
\end{proposition}

\begin{proof}
We have $p\ge2$. Write $S=\PrS pPw$; by \cref{thm:prime-detects}, $\Det_p(P,w;\mathrm{Sol}(S))$.

(T) Let $\wrd w=1$ and let $(X,J')$ be a solution of $\Lift mLS$ in a group $H$. For every
$d\in\AuxS L$, \cref{prop:lift-copies} gives the solution $(u\mapsto X(\cn{copy}(d,u)),X(\cn{aux}(d)))$ of
$S$ in $H$, so $X(\cn{aux}(d))=1$ by (T) for $S$. By \cref{prop:lift-sound}, $(v\mapsto X(\cn{var}(v)),J')$
is a solution of $L$ in $H$, and $J'=1$ by (T) for $L$.

(F) The same argument for a finite group $H$, with (F) for $S$ and for $L$.

(A) Let $\wrd w\ne1$. By (A) for $L$ there are a nontrivial $\C$-algebra $A$ and $x$ with $(x,\omU rA)$ a
solution of $L$ in $A^\times$, and by (A) for $S$ a nontrivial $\C$-algebra $B$ and $y$ with $(y,\omU pB)$ a
solution of $S$ in $B^\times$. \Cref{thm:lift-complete} gives $X$ with $(X,\omU m{A\otimes_\C B})$ a
solution of $\Lift mLS$, and $A\otimes_\C B$ is nontrivial by \cref{lem:tensor-nontrivial}.

(FA) The same argument with (FA) for $L$ and for $S$; the tensor product of two finite-dimensional
$\C$-algebras is finite-dimensional over $\C$, being spanned by the tensors of the elements of two
finite bases.
\end{proof}

\begin{theorem}\label{thm:detects-reducelin}
Let $m\ge2$, let $P$ be a finite presentation and let $w$ be a word over $n_P$ letters. Then
$\Det_m(P,w;\mathrm{Sol}(\RL mPw))$.
\end{theorem}

\begin{proof}
Strong induction on $m$. Let $p=\minfac m$; it is prime since $m\ne1$, and $m=p\cdot(m/p)$ since
$p\mid m$.

If $m/p\ge2$, then $\RL mPw=\LinOf m{\Lift m{\RL{m/p}Pw}{\PrS pPw}}$ by \cref{def:reducelin}. Since
$m/p<m$, the induction hypothesis at $m/p\ge2$ gives $\Det_{m/p}(P,w;\mathrm{Sol}(\RL{m/p}Pw))$;
\cref{prop:detects-lift} with $r=m/p$ gives the claim for the lift, and \cref{lem:detects-linof} with
$q=m>0$ gives it for $\RL mPw$.

Otherwise $\RL mPw=\LinOf m{\PrS mPw}$. Since $p\le m$ and $p>0$, $m/p\ge1$, so $m/p=1$ and $m=p$ is
prime. \Cref{thm:prime-detects} at the prime $m$ and \cref{lem:detects-linof} with $q=m$ give the claim.
\end{proof}

\section{Exact orders and the proofs for every modulus}\label{sec:everymod-proofs}

This section passes from the invariant of \cref{thm:detects-reducelin} to the statements of
\cref{thm:everymod,thm:separating-everymod}. For $m>0$ and a list of constraints modulo $m$, a solution
$(X,j)$ in a group with $\ord j=m$ gives an operator solution, finite-dimensional
if the group is finite (\cref{prop:listsol-opsol}); for $m\ge2$, a finite-dimensional operator
solution makes $J$ survive in a finite quotient (\cref{prop:finopsol-survives}); and if $m>0$ and $g$
is an element of a finitely generated group $G$ with $g^m=1$ whose image under a homomorphism
$G\to\GL_d(\C)$ has order $m$, with $d\in\N$, then its image in some finite quotient has order $m$
(\cref{prop:finite-order}). The proofs of the two theorems and of \cref{cor:everymod} follow.

\subsection{Exact orders, operator solutions and finite quotients}

We use the notation $\ell^2(\Omega)$, $\delta^c_y$, $\lambda(g)$ and $W(j,c)$ introduced before
\cref{prop:eigenspace}.

\begin{lemma}\label{lem:eig-nonzero}
Let $\Omega$ be a group, $q>0$ and $j\in\Omega$ with $\ord j=q$. Then there is $f\in W(j,\omega_q)$ with
$f\ne0$.
\end{lemma}

\begin{proof}
Step 3 of the proof of \cref{prop:eigenspace} applies with $H=\Omega$: its hypotheses $j^q=1$,
$j\ne1$ and $q$ prime are used there only to obtain $\ord j=q$, which holds here by assumption, and
the identity $\lambda(g)\delta^c_y=\delta^c_{gy}$ of Step 1 holds for every group. It gives
$f=\sum_{i=0}^{q-1}\delta^{\omega_q^{q-i}}_{j^i}\in W(j,\omega_q)$ with $f(1)=1$, so $f\ne0$.
\end{proof}

\begin{lemma}\label{lem:holds-injective}
Let $V$ be a set, $m\in\N$, $f\colon G\to K$ an injective homomorphism of groups, $X\colon V\to G$,
$j\in G$ and $c$ a constraint over $V$ modulo $m$. If $c$ holds for $(f\circ X,f(j))$, then $c$ holds
for $(X,j)$.
\end{lemma}

\begin{proof}
If $c=\czero x$, then $f(X(x))=1=f(1)$, so $X(x)=1$. If $c=\ctri xyz{c'}$, each of the conditions
$X(x)X(y)=X(y)X(x)$, $X(y)X(z)=X(z)X(y)$, $X(x)X(z)=X(z)X(x)$ and $X(x)X(y)X(z)=j^{\val c'}$ is an
equation in $G$ whose image under $f$ is the corresponding condition for $(f\circ X,f(j))$; injectivity of
$f$ gives it.
\end{proof}

For linear systems over $\Zm d$ with $d>1$, Qassim and Wallman prove that a quantum solution exists if
and only if $J$ has order $d$ in the solution group \cite[Theorem~4, p.~6]{QassimWallman2020};
the next proposition gives, for lists of constraints, an operator solution from a solution $(X,j)$
with $\ord j=m$.

\begin{proposition}\label{prop:listsol-opsol}
Let $m>0$, $L$ a list of constraints modulo $m$, $H$ a group and $(X,j)$ a solution of $L$ in $H$ with
$\ord j=m$. Then $L$ has an operator solution, and if $H$ is finite, then $L$ has a finite-dimensional
operator solution.
\end{proposition}

\begin{proof}
Let $C=Z_H(j)$ be the centraliser of $j$; it contains $j$, and it contains every $X(v)$, since
$X(v)\cm j$ by \cref{def:listsol}(iii). Read in $C$, the pair $(X,j)$ is a solution of $L$ in $C$: the
conditions (i) to (iii) of \cref{def:listsol} are equations that hold in $H$, and the constraints hold by
\cref{lem:holds-injective} for the inclusion $C\to H$. By \cref{lem:eig-nonzero} applied to
$\Omega=H$ and $q=m$, the space $W=W(j,\omega_m)$ is nonzero. The argument of Step 2 of the proof
of \cref{prop:eigenspace}, which uses neither that $q$ is prime nor the system $S$, gives for
$c=\omega_m$ a homomorphism $\rho\colon C\to\UB W$ with $\rho(g)f=\lambda(g)f$ for $f\in W$ and
$\rho(j)=\omU mW$. By
\cref{lem:listsol-map}, $(\rho\circ X,\omU mW)$ is a solution of $L$ in $\UB W$; by
\cref{def:listsol}(i),(iv), $(\rho\circ X)(v)^m=1$ for every $v$ and every constraint of $\cn{cons}_L$
holds for $(\rho\circ X,\omU mW)$, so $\rho\circ X$ is an operator solution of $L$ on the nonzero space
$W$. If $H$ is finite, then $\ell^2(H)$ is finite-dimensional by Step 5 of the proof of
\cref{prop:eigenspace}, and so is its subspace $W$.
\end{proof}

\begin{proposition}\label{prop:finopsol-survives}
Let $m\ge2$ and let $L$ be a list of constraints modulo $m$ that has a finite-dimensional operator
solution. Then $J$ survives in a finite quotient of $\IG m{\dA L}{\db L}$.
\end{proposition}

\begin{proof}
Let $W\ne0$ be finite-dimensional and $Y$ an operator solution of $L$ on $W$. By \cref{def:linlist} and
\cref{lem:roots}(f),(g), $(Y,\omU mW)$ is a solution of $L$ in $\UB W$, and \cref{lem:listsol-universal}(b)
gives a homomorphism $\varphi\colon\IG m{\dA L}{\db L}\to\UB W$ with $\varphi(J)=\omU mW$. Let $r$ be the
dimension of $W$ and fix a basis of $W$ indexed by $\nset r$. Taking matrices in this basis is an
injective multiplicative map $\Phi$ from operators on $W$ to $\nset r\times\nset r$ matrices over $\C$,
which sends invertible operators to $\GL_r(\C)$; so $\Phi\circ\varphi$ is a homomorphism
$\IG m{\dA L}{\db L}\to\GL_r(\C)$. If $\Phi(\varphi(J))=1$, then $\Phi(\omU mW)=\Phi(1)$, so $\omU mW=1$,
contradicting \cref{lem:roots}(d), as $m\ge2$ and $W\ne0$. The group $\IG m{\dA L}{\db L}$ is finitely
generated (\cref{lem:listsol-universal}(c)), and \cref{thm:malcev}(a) gives a finite group $F$ and a
homomorphism $\psi$ from $\IG m{\dA L}{\db L}$ to $F$ with $\psi(J)\ne1$.
\end{proof}

\begin{proposition}\label{prop:finite-order}
Let $G$ be a finitely generated group, $m>0$, $g\in G$ with $g^m=1$, $d\in\N$ and
$\psi\colon G\to\GL_d(\C)$ a homomorphism with $\ord\psi(g)=m$. Then there are a finite group $F$ and a
homomorphism $\chi\colon G\to F$ with $\ord\chi(g)=m$.
\end{proposition}

\begin{proof}
If $m=1$, then $m$ has no prime factor and the product $F$ below is the trivial group. Let $q$ be a
prime factor of $m$. Since $0<q\le m$ and $q>1$, we have $0<m/q<m$, so
$\psi(g^{m/q})=\psi(g)^{m/q}\ne1$, the exponent being positive and less than $\ord\psi(g)$. By
\cref{thm:malcev}(a) there are a finite group $F_q$ and a homomorphism $\chi_q\colon G\to F_q$ with
$\chi_q(g^{m/q})\ne1$. Let $F$ be the product of the groups $F_q$ over the finitely many prime factors
$q$ of $m$, a finite group, and $\chi\colon G\to F$ the homomorphism with components $\chi_q$. Then
$\chi(g)^m=\chi(g^m)=1$, and for every prime factor $q$ of $m$, $\chi(g)^{m/q}\ne1$, since its component
at $q$ is $\chi_q(g^{m/q})\ne1$. Let $o=\ord\chi(g)$; then $o\mid m$. If $o<m$, then $m/o>1$ has a prime
factor $q$, which divides $m$, and $o\mid m/q$, so $\chi(g)^{m/q}=1$, a contradiction. Hence $o=m$.
\end{proof}

\begin{lemma}\label{lem:units-unitary}
\begin{enumerate}[label=(\alph*)]
\item Let $A$ be a $\C$-algebra that is finite-dimensional over $\C$. There are $d\in\N$ and an injective
homomorphism $A^\times\to\GL_d(\C)$.
\item Let $G$ be a group, $F$ a finite group, $\chi\colon G\to F$ a homomorphism, $g\in G$ and $m\in\N$
with $\ord\chi(g)=m$. Then there are $d\in\N$ and a homomorphism $\varphi\colon G\to\Ud d$ with
$\ord\varphi(g)=m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $d$ be the dimension of $A$ and fix a basis of $A$ indexed by $\nset d$. For $a\in A$ let $M(a)$
be the matrix in this basis of the $\C$-linear map $a'\mapsto aa'$. Then $M(aa')=M(a)M(a')$ and $M(1)=1$,
so $M$ sends units to $\GL_d(\C)$ and its restriction to $A^\times$ is a homomorphism. It is injective,
since $M(a)$ determines the map $a'\mapsto aa'$ and hence its value $a$ at $1$, and two units with the
same underlying element are equal.

(b) Let $\varrho_F\colon F\to\Ud{|F|}$ be the homomorphism of the proof of \cref{prop:fin-unitary}; it
satisfies $\varrho_F(h)\ne1$ for $h\ne1$, so it is injective. Let $\varphi=\varrho_F\circ\chi$. Injective
homomorphisms preserve orders, so $\ord\varphi(g)=\ord\chi(g)=m$.
\end{proof}

\subsection{Proofs of the theorems for every modulus}

\begin{proof}[Proof of \cref{thm:everymod}]
Let $m\ge2$, let $P$ be a finite presentation, $w$ a word over $n_P$ letters, $L=\RL mPw$ and
$\Gamma=\IG m{\dA L}{\db L}$. By \cref{thm:detects-reducelin}, $\Det_m(P,w;\mathrm{Sol}(L))$. By
\cref{lem:listsol-universal}(a), $(g,J)$ with $g(v)=g_v$ is a solution of $L$ in $\Gamma$, and $J^m=1$ by
\cref{lem:dense}(a).

(1) If $\wrd w=1$, condition (T) of \cref{def:detects} for the solution $(g,J)$ gives $J=1$.

(2) Let $\wrd w\ne1$. Since $J^m=1$, $\ord J$ divides $m$. Condition (A) gives a nontrivial
$\C$-algebra $A$ and $X$ with $(X,\omU mA)$ a solution of $L$ in $A^\times$, and
\cref{lem:listsol-universal}(b) gives a homomorphism $\varphi_{X,\omU mA}\colon\Gamma\to A^\times$ with
$J\mapsto\omU mA$. The order of the image of $J$ divides the order of $J$, and
$\ord(\omU mA)=m$ by \cref{lem:scalar-order}, since $m>0$. So $m$ divides $\ord J$, and $\ord J=m$.

(3) Let $\wrd w$ survive in a finite quotient. Condition (FA) gives a nontrivial finite-dimensional
$\C$-algebra $A$ and $X$ with $(X,\omU mA)$ a solution of $L$ in $A^\times$. By
\cref{lem:units-unitary}(a) there are $d$ and an injective homomorphism $\theta\colon A^\times\to\GL_d(\C)$.
The homomorphism $\psi=\theta\circ\varphi_{X,\omU mA}\colon\Gamma\to\GL_d(\C)$ satisfies
$\ord\psi(J)=\ord\theta(\omU mA)=\ord(\omU mA)=m$, by \cref{lem:listsol-universal}(b), the injectivity
of $\theta$ and \cref{lem:scalar-order}. The group $\Gamma$ is finitely generated
(\cref{lem:listsol-universal}(c)), $m>0$ and $J^m=1$, so \cref{prop:finite-order} gives a finite group
$F$ and $\varphi\colon\Gamma\to F$ with $\ord\varphi(J)=m$.

(5) Let $\wrd w$ not survive in a finite quotient, $F$ a finite group and $\varphi\colon\Gamma\to F$ a
homomorphism. By \cref{lem:listsol-map}, $(\varphi\circ g,\varphi(J))$ is a solution of $L$ in $F$, and
condition (F) gives $\varphi(J)=1$.

(4) Let $\wrd w$ survive in a finite quotient. By (3) there are a finite group $F$ and $\chi\colon\Gamma\to F$
with $\ord\chi(J)=m$, and \cref{lem:units-unitary}(b) gives $d$ and $\varphi\colon\Gamma\to\Ud d$ with
$\ord\varphi(J)=m$.

(6) Let $\wrd w$ not survive in a finite quotient, $d\in\N$ and $\varphi\colon\Gamma\to\Ud d$ a
homomorphism. If $\varphi(J)\ne1$, then \cref{thm:malcev}(b), applicable since $\Gamma$ is finitely
generated, gives a finite group $F$ and $\psi\colon\Gamma\to F$ with $\psi(J)\ne1$, contradicting (5). So
$\varphi(J)=1$.

(7) Let $L$ have an operator solution. By \cref{prop:order-J}, as $m>0$, $\ord J=m$. If $\wrd w=1$, then
$J=1$ by (1), so $m=\ord1=1$, contradicting $m\ge2$; hence $\wrd w\ne1$. Conversely, if $\wrd w\ne1$,
then $\ord J=m$ by (2), and \cref{prop:listsol-opsol} for the solution $(g,J)$ of $L$ in $\Gamma$ gives an
operator solution.

(8) Let $L$ have a finite-dimensional operator solution. By \cref{prop:finopsol-survives}, as $m\ge2$,
there are a finite group $F$ and $\varphi\colon\Gamma\to F$ with $\varphi(J)\ne1$. If $\wrd w$ did not
survive in a finite quotient, (5) would give $\varphi(J)=1$; so $\wrd w$ survives in a finite quotient.
Conversely, let $\wrd w$ survive in a finite quotient. By (3) there are a finite group $F$ and
$\chi\colon\Gamma\to F$ with $\ord\chi(J)=m$. By \cref{lem:listsol-map}, $(\chi\circ g,\chi(J))$ is a
solution of $L$ in $F$, and \cref{prop:listsol-opsol}, for the finite group $F$, gives a
finite-dimensional operator solution.
\end{proof}

\begin{proof}[Proof of \cref{thm:separating-everymod}]
We first prove (2). Let $m\ge2$ and $L=\RL m{\bs}{\bsw}$. By \cref{prop:bs-nontrivial},
$\wrd{\bsw}\ne1$ in $\Grp(\bs)$, so $\ord J=m$ in $\IG m{\dA L}{\db L}$ by \cref{thm:everymod}(2) for
$P=\bs$ and $w=\bsw$. By \cref{prop:bs-finite}(c), $\wrd{\bsw}$ does not survive in a finite quotient,
so $\varphi(J)=1$ for every $d\in\N$ and every homomorphism $\varphi\colon\IG m{\dA L}{\db L}\to\Ud d$ by
\cref{thm:everymod}(6).

(1) Let $m\ge2$ and $L=\RL m{\bs}{\bsw}$. Then $k=|\cn{cons}_L|$, $n=|V_L|$, $A=\dA L\in\Z^{k\times n}$
and $b=\db L\in\Z^k$ have the two properties by (2).
\end{proof}

\Cref{thm:everymod} gives the following three equivalences.

\begin{corollary}\label{cor:everymod}
Let $m\ge2$, let $P$ be a finite presentation and $w$ a word over $n_P$ letters, let $L=\RL mPw$ and
$\Gamma=\IG m{\dA L}{\db L}$, and let $J\in\Gamma$ be its central generator. Then:
\begin{enumerate}[label=(\arabic*)]
\item $J\ne1$ if and only if $\wrd w\ne1$ in $\Grp(P)$;
\item $J$ survives in a finite quotient if and only if $\wrd w$ survives in a finite quotient;
\item there are $d\in\N$ and a homomorphism $\varphi\colon\Gamma\to\Ud d$ with $\varphi(J)\ne1$ if and only
if $\wrd w$ survives in a finite quotient.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) If $J\ne1$ and $\wrd w=1$, then $J=1$ by \cref{thm:everymod}(1), a contradiction. If $\wrd w\ne1$ and
$J=1$, then $m=\ord J=\ord1=1$ by \cref{thm:everymod}(2), contradicting $m\ge2$.

(2) Let $J$ survive, through a finite group $F$ and $\varphi\colon\Gamma\to F$ with $\varphi(J)\ne1$. If
$\wrd w$ did not survive in a finite quotient, \cref{thm:everymod}(5) would give $\varphi(J)=1$. Conversely,
if $\wrd w$ survives in a finite quotient, \cref{thm:everymod}(3) gives a finite group $F$ and
$\varphi\colon\Gamma\to F$ with $\ord\varphi(J)=m$; if $\varphi(J)=1$, then $m=\ord1=1$, contradicting
$m\ge2$.

(3) If $\varphi\colon\Gamma\to\Ud d$ satisfies $\varphi(J)\ne1$ and $\wrd w$ did not survive in a finite
quotient, \cref{thm:everymod}(6) would give $\varphi(J)=1$. Conversely, if $\wrd w$ survives in a finite
quotient, \cref{thm:everymod}(4) gives $d$ and $\varphi\colon\Gamma\to\Ud d$ with $\ord\varphi(J)=m$, and
$\varphi(J)=1$ would give $m=1$, contradicting $m\ge2$.
\end{proof}

For $m\ge3$ the following corollary answers Problem~2.10 of Slofstra and Zhang with $p=m$
(\cref{sec:intro}, where the earlier systems of He for even $m\ge4$ are described).

\begin{corollary}\label{cor:problem-2-10}
\leavevmode
\begin{enumerate}[label=(\arabic*)]
\item For every $m\ge2$ there are $k,n\in\N$, $A\in\Z^{k\times n}$ and $b\in\Z^k$ such that
$\ord J=m$ in $\IG mAb$, and $\ord\varphi(J)\ne m$ for every $d\in\N$ and every homomorphism
$\varphi\colon\IG mAb\to\Ud d$.
\item For every $m\ge2$, with $L=\RL m{\bs}{\bsw}$, $A=\dA L$ and $b=\db L$: $\ord J=m$ in
$\IG mAb$, and $\ord\varphi(J)\ne m$ for every $d\in\N$ and every homomorphism
$\varphi\colon\IG mAb\to\Ud d$.
\end{enumerate}
\end{corollary}

\begin{proof}
Items (1) and (2) of \cref{thm:separating-everymod} give $\ord J=m$ and $\varphi(J)=1$ for the same
systems. Hence $\ord\varphi(J)=\ord1=1$, and $1\ne m$ since $m\ge2$.
\end{proof}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{thm:modp,thm:linm,thm:separating} they are declarations of batch
\texttt{B0040} of \cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}} and of the Lake
project \texttt{papers/P0011/lean} of \cite{li2026math}. For
\cref{thm:everymod,thm:separating-everymod} they are declarations of batch \texttt{B0064} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\revB}{8}} and of the Lake project
\texttt{papers/P0011/lean-moduli} of \cite{li2026math}, and for
\cref{lem:prefix-action,cor:reducelin-odd-prime,cor:everymod,cor:problem-2-10} they are declarations of
\texttt{papers/P0011/lean-moduli}. For \cref{cor:linm-size,cor:separating-composite,cor:corner-injective}
they are declarations of \texttt{papers/P0011/lean}. For the other numbered statements of
\cref{sec:binary,sec:everymod,sec:everymod-proofs} they are declarations of batch \texttt{B0064},
and for \cref{lem:residues} also of batch \texttt{B0040}; for all other numbered statements they are
declarations of batch \texttt{B0040}.

A path such as \texttt{B0040/Statements/Basic.lean} denotes the file
\path{batches/B0040/B0040/Statements/Basic.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, and the names in it
are relative to the namespace \texttt{B0040}. A path such as \texttt{B0064/Statements/Main.lean}
denotes the file \texttt{batches/B0064/B0064/Statements/Main.lean} of \cite{clarelab2026math} at
commit \href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}, and the names
in it are relative to the namespace \texttt{B0064}. A path such as \texttt{P0011/Theorems.lean} denotes
the file \texttt{papers/P0011/lean/P0011/Theorems.lean} of \cite{li2026math}, and the names in it
are relative to the namespace \texttt{P0011}. A path such as \texttt{P0011Moduli/Theorems.lean} denotes
the file \texttt{papers/P0011/lean-moduli/P0011Moduli/Theorems.lean} of \cite{li2026math}, and the
names in it are relative to the namespace \texttt{P0011Moduli}.

Batch \texttt{B0064} contains, in the directory \texttt{batches/B0064/B0040}, a library
\texttt{B0040} of its own, adapted from batch \texttt{B0040} and reduced to the declarations that
batch \texttt{B0064} uses; in it some modules carry other names. The two libraries named
\texttt{B0040} contain modules and declarations of the same names with different contents, and we
therefore use separate Lake projects for the two batches:
\cref{thm:everymod,thm:separating-everymod} are restated in the project
\texttt{papers/P0011/lean-moduli}, which requires Mathlib and batch \texttt{B0064} and not batch
\texttt{B0040}. The definitions of batch \texttt{B0040}
that the statements of \texttt{R0135} and \texttt{R0136} use coincide in this copy with those of
batch \texttt{B0040} up to the following renaming: \path{NontrivialInFiniteQuotient} for \path{SurvivesFin} (\cref{def:survives}); in
\path{Statements/Reduce.lean}, \path{FinPres.endPref} for \path{FinPres.outPref}, \path{PrefVar} for
\path{Lamp}, \path{PrefVarPair} for \path{LampPair}, \path{ChainIdx} for \path{CtlIdx},
\path{CInst.vPrefVar} for \path{CInst.vLamp}, the constructors \path{pref}, \path{chain},
\path{endpt}, \path{copy} for \path{lamp}, \path{ctl}, \path{out}, \path{priv} and the rows
\path{cube}, \path{link}, \path{final} for \path{template}, \path{output}, \path{readout}; and the
file \path{Statements/CubeSystem.lean} for \path{Statements/Template.lean}, with \path{CubeVar},
\path{CubeRow}, \path{Adjacent} for \path{TV}, \path{TR}, \path{Touch}. The declarations
\path{Word}, \path{FinPres}, \path{FinPres.Grp}, \path{FinPres.word}, \path{LinCons},
\path{LinList}, \path{LinList.HasOpSol}, \path{LinList.HasFinOpSol}, \path{LinList.denseA},
\path{LinList.denseB}, \texttt{IntSys.$\Gamma$}, \path{IntSys.J}, \path{linOf}, \path{reduce},
\path{bs} and \path{bsWord} have the same names in both. The copy has no declaration \path{toLin},
and \cref{cor:reducelin-odd-prime} is stated with \texttt{linOf p (reduce p.minFac P w)}, which is the
definition of \texttt{toLin p P w} in batch \texttt{B0040} (\cref{def:linof}). \Cref{lem:prefix-action}
restates \path{PrefixAction.exists_perm_hom} of the file
\path{batches/B0064/B0040/Reduction/Orbit.lean} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\revB}{8}}. The declarations \path{val_one_of}, \path{val_neg_one_of} and
\path{eq_of_mul_pow_pred} listed for \cref{lem:residues} from \path{B0040/Gadget/Template.lean} occur
with the same statements in the file \path{batches/B0064/B0040/CubeSystem/Solutions.lean} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\revB}{8}}, which batch \texttt{B0064} uses.

\input{leanmap}

\end{document}